\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Adaptive calibration at a fold: sharp constants for shared and varying input errors},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\mathrm d}
\title{Adaptive calibration at a fold\\[4pt]\large Sharp constants for shared and varying input errors}
\author{Atsuo Sadahiro}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A scalar sample is measured through two responses. The first has
a fold, and the second depends on an unknown phase. A calibration
call evaluates the second response at a chosen input subject to a
shared bias of radius $c$ and a separate error of radius $r$.
We determine the optimal worst-case error for a fixed number of
calls made before the sample is observed. Two calls give order
$r(c+r)$. For $m\ge3$ fixed and $c/r\to\infty$, the sharp error
is $C_*(1+1/(m-2))^2r^2+o(r^2)$, where $C_*$ depends only on
local slopes and curvature. Two preliminary calls localize the
desired calibration input. Equal subdivision then attains the
optimal constant even among fully sequential policies. The
lower bound controls how much of a continuum of possible biases
a single reply can exclude. We give an elementary quadratic
example and an application to reciprocal interpolation.
\end{abstract}

\section{The question}
Suppose a first observation leaves two possible sample values.
A second observation separates them if its phase is known. How
accurately can that phase be learned if the calibration standard
itself has uncertain input? An offset common to every standard
can be estimated from two readings on opposite sides of a
minimum. A small additional perturbation on each call changes
the problem: a nonzero uncertainty remains even when the
readout is exact. Our question is how this uncertainty depends
on the number of calls.

Calibration with uncertain standards is a familiar
errors-in-variables problem \cite[Sec.~11.4.3]{gum}.
Pronzato and Walter \cite{pw} minimize the volume of a feasible
parameter set under bounded errors. Cerone and Regruto
\cite{cr} bound feasible parameters with uncertain scheduling
measurements. Here the loss is the radius of the projection
onto the sample coordinate. The bias itself need never be
estimated to the final sample accuracy. The use of indistinguishable data and optimal
worst-case error is related to work on bounded disturbances
\cite{tdt} and noisy nonlinear information \cite{knpu}.
Here the available queries belong to a single translated
response family. Noise acts on the query input, part of it
is shared, and the stopping budget counts only calibration
calls. Our main result concerns the exact finite-budget
coefficient for this experiment. The proof is independent of
the numerical application and requires no probability model.

\subsection{Experiment and assumptions}
Let $I=[A,B]$ and $H$ be compact nondegenerate intervals.
The unknown sample is $s\in I$ and the common phase is $h\in H$.
The final data are exactly
\[
                  f(s),\qquad g(s,h).
\]
Before receiving either, the observer may make $m$ calls. Call
$i$ specifies $a_i\in I_{c+r}=[A+c+r,B-c-r]$ and returns
\begin{equation}\label{call}
               g(a_i+w+e_i,h),\qquad |w|\le c,\quad |e_i|\le r .
\end{equation}
The same $w$ enters every calibration and does not enter the
sample. The $e_i$ may be chosen freely within their bounds.
A deterministic policy selects each command from previous
replies and the known model. No regularity of this rule is
assumed. Let $M_m(c,r)$ be the infimum over policies and
estimators of the supremum of $|\widehat s-s|$ over all
admissible states and errors. The estimator may use the full
record. For any fixed record the optimal radius is half the
diameter of the feasible sample values, by the midpoint of the
extremes. In particular a common transcript is enough for a
lower bound.

Assume $f,g$ are $C^2$ on neighborhoods of their domains.
Subscripts on $g$ indicate partial derivatives. Fix $d>0$
and restrict $c+r\le d$. We impose the following assumptions.
\begin{enumerate}
\item The function $f$ is strictly monotone on each side of an
interior strict extremum $s_0$, with $f'$ nonzero elsewhere.
For a constant $\lambda>0$ and all $s,t\in I$, $h\in H$,
\begin{equation}\label{sep}
 \max\{|f(s)-f(t)|,|g(s,h)-g(t,h)|\}\ge\lambda|s-t|.
\end{equation}
\item Throughout the rectangle $0<\beta\le |g_h|\le\bar\beta$
and $|g_s|\le M$. After changing the output sign if needed,
$g(\cdot,h)$ has a unique stationary point $b(h)$, an interior
minimum with $g_{ss}(b(h),h)>0$.
\item Two fixed commands $a_L,a_R\in I_d$ satisfy
$a_L+d<\min b$ and $a_R-d>\max b$. Write $L=\max_H|b'|$
and assume $LM<\beta$.
\end{enumerate}
The implicit function theorem gives $b\in C^1$. Compactness
gives constants $0<q<K$ with
\begin{equation}\label{slope}
 q|x-b(h)|\le |g_s(x,h)|\le K|x-b(h)|.
\end{equation}
The anchor condition implies $b(h)-w\in I_{c+r}$.
Condition \eqref{sep} implies $|g_s(s_0,h)|\ge\lambda$.

\subsection{Main result}
Define the stationary value and local constants
\begin{align*}
 G(h)&=g(b(h),h), & U(h)&=|G'(h)|=|g_h(b(h),h)|,\\
 \kappa(h)&=g_{ss}(b(h),h),&
 S(h)&=\abs{\frac{g_h(s_0,h)}{g_s(s_0,h)}},\\
 D(h)&=\frac{\kappa(h)}{2U(h)},&
 C(h)&=\frac{S(h)D(h)}{2},\qquad C_*=\max_{h\in H}C(h).
\end{align*}
The ratio $D$ converts a quadratic input excursion into phase
width. The factor $S/2$ converts phase width into sample radius.

\begin{theorem}\label{mainarticle}
For $r=0$, $M_2(c,0)=0$. As $r\downarrow0$ through positive
values, uniformly over $0\le c\le d-r$,
\[
 M_2(c,r)\asymp r(c+r),\qquad M_m(c,r)\asymp r^2\quad(m\ge3).
\]
For each fixed integer $N\ge1$,
\begin{equation}\label{upper}
 \limsup_{r\downarrow0}\frac{M_{2+N}(c,r)}{r^2}
 \le C_*(1+1/N)^2.
\end{equation}
For every sequence with $c/r\to\infty$,
\begin{equation}\label{sharp}
 \boxed{\displaystyle
 \lim_{r\downarrow0}\frac{M_{2+N}(c,r)}{r^2}
       = C_*(1+1/N)^2.}
\end{equation}
The infimum over arbitrary finite budgets divided by $r^2$
tends to $C_*$ for every allowed sequence of $c$.
\end{theorem}

The number $N$ counts calls after two preliminary measurements.
For three, four and six total calls the respective multipliers
in \eqref{sharp} are $4$, $9/4$ and $25/16$. For $c=O(r)$,
two calls already achieve quadratic order. Formula \eqref{sharp}
does not specify the coefficient in that regime.

\paragraph{How the constant arises.}
A command targeting the minimum of the response must account
for the unknown horizontal translation. Two anchor readings
confine the translated minimum to an interval of length $2r$.
With $N$ equally spaced midpoints the nearest command is within
$r/N$. The input uncertainty adds another $r$. Squaring this
sum gives the multiplier in \eqref{upper}. A covering argument
alone would not prove optimality: subsequent commands may react
to the replies. Lemma~\ref{exclude} constructs replies that
retain a common alternative despite this freedom.

\section{From phases to sample error}
\begin{lemma}\label{pair}
Suppose two states give identical sample data and their phases
tend to $h_0$ with difference tending to zero. Then their
sample half-gap is at most
$(S(h_0)/2+o(1))|h_1-h_2|$.
Conversely, for any small half-gap $z>0$ and phase center $h_*$
in a compact subinterval of the interior of $H$, there are
two such states with phases symmetric about $h_*$ and phase
gap $(2/S(h_*)+o(1))z$, uniformly in $h_*$.
\end{lemma}
\begin{proof}
First \eqref{sep} gives $|s_1-s_2|\le\bar\beta|h_1-h_2|/\lambda$.
Distinct equal-$f$ samples straddle $s_0$ and hence converge
to it. Expand the common second reading to obtain the first
assertion. Conversely $f(x+2z)-f(x)$ changes sign on
$[s_0-2z,s_0]$. For the resulting matched samples solve
$g(x,h_*+v)=g(x+2z,h_*-v)$ by monotonicity in $v$.
The derivative of the difference has magnitude at least
$2\beta$, so a root exists with $v=O(z)$ and expansion gives
the stated gap. Compactness gives uniform remainders.
\end{proof}

\paragraph{A lower bound independent of the budget.}
Take $w=0$ and choose an interior phase center $h_*$.
Lemma~\ref{pair} gives common sample data with half-gap
$xr^2$ for any fixed $0<x<C(h_*)$. The phase gap is
$(2x/S(h_*)+o(1))r^2$. At every admissible command the two
reply intervals overlap. Indeed, along a sequence of commands
whose distance from $b(h_*)$ divided by $r$ tends to infinity,
the width divided by $r^2$ tends to infinity by \eqref{slope},
whereas changing phase moves either endpoint by $O(r^2)$.
Otherwise take a subsequence with scaled signed distance tending
to $v$. Taylor expansion gives limiting width in units of $r^2$
equal to
\[
 \frac{\kappa(h_*)}{2}\left((1+|v|)^2-(|v|-1)_+^2\right)
 \ge \frac{\kappa(h_*)}{2},
 \qquad u_+=\max(u,0).
\]
The intervals differ in the limit by a translation of magnitude
$2U(h_*)x/S(h_*)<\kappa(h_*)/2$. The subsequence argument
proves overlap simultaneously for every command for all
small $r$. Thus a common reply can be maintained for any
finite number of calls, even after observing the sample.
Let $x$ increase to $C(h_*)$ and approximate the maximum by
interior phases. This gives a uniform lower coefficient $C_*$.

\section{Constructive upper bounds}
\subsection{Localizing the target}
Use $a_L,a_R$ and consider two explanations of the same
replies. Write $\Delta$ for their differences. Along the
segment between the explanations the two input derivatives
have opposite signs, while both phase derivatives have the
same sign. Thus if $\Delta h\ne0$, the two input differences
$\Delta w+\Delta e_i$ have opposite signs and each has
magnitude at least $\beta|\Delta h|/M$. For $\Delta h=0$
both input differences vanish. In either case
\begin{equation}\label{diamond}
 |\Delta w|+\beta|\Delta h|/M\le 2r,\qquad
 |\Delta(b(h)-w)|\le 2r .
\end{equation}
The second inequality uses $LM<\beta$. At $r=0$ these calls
identify both unknowns, and \eqref{sep} identifies the sample.

Take the smallest interval containing all feasible targets
$b(h)-w$. Divide it into $N$ equal parts and command each
midpoint, repeating the single target if the interval degenerates.
Consider any two surviving explanations ordered by
$G(h_1)\le G(h_2)$. One of these commands is within $r/N$ of
the first target. At that call the common reply is at least
$G(h_2)$ and at most
\[
 G(h_1)+\tfrac12\kappa(h_1)(1+1/N)^2r^2+o(r^2).
\]
As $|G'|\ge\beta$, phase gaps are $O(r^2)$. Along any
subsequence with limiting phase $h$, the scaled gap is at most
$D(h)(1+1/N)^2+o(1)$. Lemma~\ref{pair} and the midpoint
rule prove \eqref{upper}. With the budget-independent lower
bound this also proves the unrestricted infimum assertion by
taking $N$ large after the upper limit.

\subsection{Two calls when the common bias can shrink}
For $t=c+r$ bounded away from zero, \eqref{diamond} suffices.
For small $t$ first command $a_L$, project the reply onto
$g(a_L,H)$ and invert to get $\widehat h$. Then
$|\widehat h-h|\le Mt/\beta$. Command $b(\widehat h)$ next.
Let $p>0$ be the minimum input slope magnitude on the left
anchor strip. Equality of the first replies implies
$|\Delta w|\le2r+\bar\beta|\Delta h|/p$. The second inputs
lie within $2t$ of the minimum at either feasible phase, so
\[
 \beta|\Delta h|\le2Kt(|\Delta w|+2r).
\]
Substitution and absorption for small $t$ give
$|\Delta h|=O(rt)$, which transfers to samples by \eqref{sep}.
The constants depend only on the model and the anchors.

\section{A common transcript for the first two calls}
\begin{lemma}\label{hide}
Fix an interior phase $h_0$ and suppose $c/r\to\infty$.
For any first two sequential commands there is a transcript
with a center $(h_*,w_0)$, $h_*\to h_0$, $|w_0|\le c/2$,
such that both nominal inputs are at distance at least
$\delta\ell/5$ from $b(h_*)$, where $\delta=1-LM/\beta$ and $\ell=\min(c/2,\sqrt r)$.
For each fixed $0<\alpha<1$ these replies remain feasible
for all $|w-w_0|\le\alpha r$ and $|h-h_*|\le J r^2$ for any
fixed finite $J>0$ and sufficiently small $r$.
\end{lemma}
\begin{proof}
Give the first reply $g(a_1,h_0)$. This fixes $a_2$.
For $|w|\le\ell$ solve
$g(a_1+w,h(w))=g(a_1,h_0)$.
The phase derivative bound and $\ell\to0$ give the interior
solution, with $|h'|\le M/\beta$. Thus $b(h(w))-w$ decreases
at speed at least $\delta=1-LM/\beta>0$.
Exclude the two intervals of radius $\delta\ell/5$ around
$a_1$ and $a_2$. Their preimages
of the two excluded intervals have total length at most
$4\ell/5<2\ell$. Choose $w_0$ outside them, put $h_*=h(w_0)$
and give second reply $g(a_2+w_0,h_*)$.
A bias change is canceled by part of each input allowance.
The remaining $(1-\alpha)r$ moves each reply in either
direction by at least $q\delta\ell(1-\alpha)r/10$ for small
$r/\ell$. This dominates the phase cost $\bar\beta J r^2$.
\end{proof}

Here and below all hidden constants are independent of the
policy. In particular the interval of biases in Lemma~\ref{hide}
is available after both replies, although its center may depend
on the first two commands.

For the two-call lower rate replace $\sqrt r$ in the lemma
by a sufficiently small fixed constant. The solution stays in
a compact interior phase interval and now $\ell\gtrsim c$.
At $w_0$ both replies remain feasible over a phase interval
of radius $q\delta\ell r/(20\bar\beta)$ about $h_*$, by the
same slope estimate. Lemma~\ref{pair} yields sample half-gap
at least a fixed positive multiple of $cr$. For bounded $c/r$
the budget-independent bound suffices. A sequence violating a
uniform lower bound has a subsequence with bounded $c/r$ or
$c/r\to\infty$, which proves the claim.

\section{Sharp lower bound for every fixed budget}
One difficulty remains: after two replies, the next commands
may depend arbitrarily on every later reply. We retain a
single explanation at the higher stationary value and a
continuum at the lower one. A reply will remove only a
controlled length from that continuum.

\begin{lemma}[Exclusion by one reply]\label{exclude}
Let $h_-,h_+\to h_0$, with $G(h_-)<G(h_+)$ and
\[
 \frac{G(h_+)-G(h_-)}{\kappa(h_0)r^2/2}\longrightarrow Q>1.
\]
Keep bias $w_0$ at $h_+$ and allow biases $w_0+tr$ at $h_-$
for $t\in[-\alpha,\alpha]$, where $0<\alpha<1$ and all biases
are admissible. At any command there is a reply feasible
at $h_+$ that excludes a set of $t$ of length at most
$2(\sqrt Q-1)+o(1)$, uniformly over the command.
\end{lemma}
\begin{proof}
Fix a command $a$, put $z=a+w_0$, and let $J_+$ be its reply
interval at the higher state with bias $w_0$. Return
\begin{equation}\label{adversary}
              y=\max\{g(z,h_-),\min J_+\}.
\end{equation}
The order of the two phases in output is the same at all
inputs, since $G'$ and $g_h$ have the same sign. Thus
$g(z,h_-)\le g(z,h_+)$ and $y\in J_+$.
Every lower interval contains $g(z,h_-)$ because $|t|<1$.
Consequently the only possible exclusion is when the upper
endpoint of the lower interval is below $\min J_+$.

Put $x_r=(z-b(h_-))/r$. If $|x_r|\to\infty$, the lower
input interval always extends at least $(1-\alpha)r$
from $z$ away from the minimum. By \eqref{slope} the
corresponding increase dominates $r^2$. Since
$g(z,h_+)-g(z,h_-)=O(r^2)$ there are no exclusions.

Otherwise take a subsequence with $x_r\to x\in\R$.
The stationary points differ by $O(r^2)$. Subtract $G(h_-)$
and divide by $\kappa(h_0)r^2/2$. Taylor expansion gives
the limiting upper endpoint at the lower state and the
limiting lower endpoint at the higher state, respectively,
\[
       (1+|x+t|)^2,\qquad Q+(|x|-1)_+^2 .
\]
Convergence is uniform in $t$. Thus the excluded set lies
inside $[-\alpha,\alpha]$ intersected with an interval centered
at $-x$ of radius
\[
                  R(x)=\sqrt{Q+(|x|-1)_+^2}-1
\]
enlarged by $o(1)$. For $|x|\le1$ its length is at most
$2(\sqrt Q-1)+o(1)$. For $|x|>1$ the center lies outside
$[-1,1]$. The intersection length is at most
\[
 [R(x)-(|x|-1)]_++o(1)\le\sqrt Q-1+o(1)
\]
by $\sqrt{Q+v^2}\le\sqrt Q+v$ for $v\ge0$.
These two subsequence cases prove the uniform assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mainarticle}]
Fix $N$ and $1<Q<(1+1/N)^2$. Choose
$N(\sqrt Q-1)<\alpha<1$. Apply Lemma~\ref{hide} at an
interior $h_0$ and construct matched sample states centered
at $h_*$ with half-gap $C(h_0)Qr^2$ by Lemma~\ref{pair}.
The phase gap is $(D(h_0)Q+o(1))r^2$, giving exactly
the limit in Lemma~\ref{exclude}. Label the phases by their
stationary values. Both initial replies remain feasible with
the stated higher bias and all lower biases.

For each of the remaining $N$ commands use \eqref{adversary}.
This fixes the next command, and hence defines a single
transcript without having to select the lower bias in advance.
The union of excluded sets has length at most
$2N(\sqrt Q-1)+o(1)<2\alpha$. Choose one surviving $t$
and use that same lower bias for the entire record.
The input errors can be chosen separately to realize every
reply. This proves the lower bound even for a sequence of
policies depending on $r$. Let $Q$ increase to $(1+1/N)^2$
and approximate the maximum of $C$ from the interior of $H$.
Together with \eqref{upper} this proves \eqref{sharp}.
\end{proof}

\paragraph{Four calls.}
For $N=2$ the two midpoint commands lie at the quarter points
of the feasible target interval. The worst input distance is
at most $3r/2$. In the reverse direction choose
$1<Q<9/4$. Each later reply excludes length at most
$2(\sqrt Q-1)+o(1)<1$ in the scaled bias coordinate.
The two exclusions cannot cover an interval sufficiently
close to $[-1,1]$, even if the fourth command depends on
the third reply. This is the first budget at which the
sequential exclusion argument is needed.

\section{An explicit quadratic experiment}
Take $I=[-1,1]$, $H=[-1/2,1/2]$, $d=1/4$ and
\[
 f(s)=s^2,\quad b(h)=\tfrac14+h/8,\quad
 g(s,h)=h+(s-b(h))^2 .
\]
Here $b(H)=[3/16,5/16]$. Commands $\pm3/4$ bracket the
minimum even after the maximum input perturbation.
The response difference $g(s,h)-f(s)$ has slope $-2b(h)$,
so \eqref{sep} holds with $\lambda=3/16$. Also
$M=21/8$, $\beta=51/64$ and $L=1/8$, hence $LM<\beta$.
At the fold $s_0=0$,
\[
 \kappa=2,\quad U=1,\quad
 C(h)=\frac{1+b(h)/4}{4b(h)},\qquad C_*=\frac{67}{48}.
\]
The worst coefficient is attained at the left phase endpoint.
The lower proof uses interior approximations, so a two-sided
phase neighborhood at that endpoint is unnecessary.

\begin{table}[ht]
\centering
\caption{Leading sample error divided by $r^2$ when $c/r\to\infty$.
The last row is the infimum over finite budgets.}
\label{tab:example}
\begin{tabular}{@{}lrr@{}}
\toprule
Calls before measurement & Multiplier of $C_*$ & Quadratic model\\
\midrule
3 & $4$ & $67/12$\\
4 & $9/4$ & $201/64$\\
6 & $25/16$ & $1675/768$\\
12 & $121/100$ & $8107/4800$\\
Unrestricted & $1$ & $67/48$\\
\bottomrule
\end{tabular}
\end{table}

This example also separates two sources of error. At $r=0$
the difference of the two calibration replies determines
$w-b(h)$ exactly, and substitution determines $h$. With
$r>0$, equal subdivision in the target coordinate uses the
same first two commands but controls the residual ambiguity
through curvature.

\section{Application to reciprocal sampling}
We give the dictionary for a second example. The attached
technical supplement \cite{supp} supplies the analytic and
computer-assisted inputs in this section. No part of the
proof of Theorem~\ref{mainarticle} uses them.

\subsection{From hidden positions to a pair of readings}
In the one-sided family of the supplement the real entire
function $F_s$ has left asymptotic value $s$ and successive
critical values $(-1)^j$. The augmented critical sequence
belongs to the MacLane setting described in \cite{ey}.
Here the positions are hidden. With $R_i=j_i^{2/3}$,
write $\Gamma_s(R_i)$ for the corresponding critical positions.
A reading with site $T$ and Lagrange basis $\ell_i$ at these
nodes is
\[
 (-1)^{j_1}F_s\left(T^{-1}
          \sum_i \ell_i(T)R_i\Gamma_s(R_i)\right).
\]
The supplement treats the design question with known sites,
including the rate $\min(1,\epsilon k^{5/3})$ for the specified
class of value-only experiments. The present application fixes
one integer $k$ and allows the second site to move.

Use $k=233313609$, $X=k^{2/3}$ and the two rows of indices
\[
\begin{array}{rrrr}
263077212&483303700&978137915&10935914347\\
299754749&345823976&2104617697&3866429597 .
\end{array}
\]
Let $p_1=659910540.5$ and $T_1=p_1^{2/3}$. Set
$v_2=X/T_1+\sum_i X/R_{1i}-\sum_i X/R_{2i}$ and
$p_2=k/v_2^{3/2}$. The actual second site is
$T_2=(p_2+h)^{2/3}$. Thus $h$ is an additive phase index.
The two readings are $f(s)$ and $g(s,h)$ in the notation
of this paper. Their signs can be changed without affecting
the experiment.

\subsection{Checking the hypotheses}
Use $I=[0,.75]$, $d=.14$ and
$H=[-.00075-\nu,-.00025+\nu]$ for fixed $0<\nu\le.00020$.
The following references are local to the supplement. Its
Sections 57--60 construct the finite example. Sections 61--68
give the phase and calibration estimates.
\begin{enumerate}
\item The proof of Theorem 82 gives the single fold of the
first reading. The uniform separation argument of Theorem 86
extends the positive derivative estimate (18) to $H$.
In particular it gives \eqref{sep} for a positive constant.
\item The phase derivative bound in Theorem 82 gives
$\beta=2.9366$ and $\bar\beta=2.9618$. The curvature
certificate preceding Theorem 90 and the derivative estimates
in its section give a unique stationary point,
$M=3.89\cdot10^{-11}$ and $L\le3.5\cdot10^{-26}/(2.75\cdot10^{-11})$.
In particular $LM/\beta<1.7\cdot10^{-26}$.
\item Theorem 92 verifies $.28<b(h)<.47$ and the commands
$.14,.61$. The upper and lower estimates of Theorem 94
give the mixed-error rates in these units. The proof above
extends the sharp three-call result to every fixed $m\ge3$.
\end{enumerate}
If the exact reference in the supplement is revealed with
the final sample, a lower-bound pair at any interior phase
can use a common reference displacement. Indeed, write
$h=-.00050+\delta+\xi$ with $|\delta|\le.00025$ and
$|\xi|\le\nu$. At the interior center choose both inequalities
strict and keep $\delta$ fixed for the two nearby phases.
The upper bound ignores the reference. This reasoning does
not allow reference information before the commands.

For $\nu=.00020$ the supplement encloses $C_*$ between
$8.91\cdot10^{18}$ and $2.956\cdot10^{19}$. The four-call
coefficient is consequently between $2.00475\cdot10^{19}$
and $6.651\cdot10^{19}$. The size of these constants matters:
the limiting law alone gives no finite instrument tolerance.

\paragraph{Relation to the first paper.}
The earlier paper \cite{p1} uses finitely many critical-value
gaps to recover a tail coefficient. The data here are values
at interpolated sites and calibration replies. The target is
the left asymptotic value. The supplement states where it
uses the earlier analytic lemmas. The fold theorem and the
quadratic experiment above do not require them.

\section{Scope and reproducibility}
The sharp fixed-budget result assumes exact readout, a common
phase and calibration before the sample. It leaves open the
sharp coefficient when $c/r$ has a finite positive limit.
The fixed-bias readout-noise analysis in the supplement treats
a separate experiment. No claim about random errors or a
physical implementation is needed here.

The separate computational archive checks the rational constants in
Table~\ref{tab:example}, the interval-length inequality on a
finite grid and the transfer of the reciprocal bounds.
The grid is a diagnostic. Lemma~\ref{exclude} supplies the
continuum proof. The supplement and computational archive
document the longer interval calculations separately. The code is not part of this TeX deposit.

\clearpage
\pagestyle{plain}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\setcounter{figure}{0}\setcounter{table}{0}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\renewcommand{\theHtheorem}{supp.\arabic{theorem}}
\renewcommand{\theHtable}{supp.\arabic{table}}
\renewcommand{\theHfigure}{supp.\arabic{figure}}
\renewcommand{\dd}{\,d}
\pdfbookmark[0]{Technical supplement}{technical}
\begin{center}
{\Large Reciprocal sampling of a one-sided critical sequence\par}
\medskip
{\large Technical supplement to \emph{Adaptive calibration at a fold}\par}
\medskip
Atsuo Sadahiro
\end{center}
\begin{quotation}\small\noindent\textbf{Overview.}
This supplement develops the analytic example used in the paper.
For a family with fixed alternating critical values we vary the left
asymptotic value, construct an inverse phase chart and analyze
two reciprocal interpolation readings. We study how the design
controls separation, from regular pairs through exact collisions
and a cubic threshold to an offset with linear separation.
The last sections record finite-index estimates and calibration
calculations in the original units. The abstract results in the
paper can be read independently of these numerical certificates.
\end{quotation}
\section*{Guide to the application}
To check the application directly, use the knot lists in
Section~\ref{sec45}, the phase convention in Section~\ref{unknown49}
and the shifted interval in Section~\ref{cal52}. The stationary
point of the first reading is denoted by $s_c$ here. The function
$b(h)$ of Section~\ref{sharp54} is the stationary point of the
second reading. Earlier sections use $b$ for a chart coefficient.
Theorems~\ref{global55} and~\ref{rate56} concern a fixed index.
The large-index optimal rate of Theorem~\ref{optimal35} concerns
a different experiment in which the sites are known.
All equation, section and theorem numbers here are local.
The separate computational archive includes the source of the earlier
paper cited as P1 and a guide to replaying the certificates.

\paragraph{Reciprocal designs.}
For the design question start at
Theorem~\ref{pair36}, then see Theorems~\ref{recover37}
and~\ref{loss37} for matched sums and Section~\ref{round38} for rounding.
Section~\ref{sharp39} proves subsequential sharpness.
Theorem~\ref{bad40} gives two regimes of exact collisions.
Section~\ref{repair41} gives the repairs and the rate criterion.
Section~\ref{boundary42} resolves the finite-index boundary test.
Theorem~\ref{law43} gives the critical noise law. Theorem~\ref{metric44} gives the leading constant.
Theorem~\ref{fixed48} gives a fixed-index global certificate.
The benchmark is Theorem~\ref{optimal35},
the computer-assisted input is Theorem~\ref{sep35}, and the chart
regularity is developed around Theorem~\ref{end32}. The initial sections give the variation and endpoint arguments.

\section*{Question and relation to earlier work}
Which part of a spatial tail is lost if one retains every successive
critical-value difference but omits the left asymptotic value?
A second question is what becomes observable when spatial positions
are supplied as well. The distinction matters because the two
experiments have different identifiability properties.

The augmented critical sequence and affine uniqueness are classical
MacLane--Vinberg theory \cite{EY}. In particular, a free endpoint
in the augmented sequence is already part of the classification.
Analytic variation of singular values also has a general setting
in finite-type deformation theory \cite{E}. Our local construction
tracks the coefficient of the inverse first power of a normalized
coordinate change. We do not infer differentiability of a tail
coefficient from compact convergence alone.

The reciprocal-product transform used below belongs to the
Schoenberg theory of P\'olya frequency functions \cite{S,HW}.
The centered sum in this paper uses square summability, whereas the
uncentered sum would diverge. The factor at the origin produces
a distribution function rather than its density. The motion of
spatial points has a Bernstein vector field. General evolution
families of Bernstein functions have been studied in \cite{GHP}.
The specific assertions to compare with prior work are the
identification of this law with the tail derivative, the signed
variation at every order (Section~\ref{allorders}), and the weighted finite comparison in
Theorem~\ref{two}. None requires a new classification or a new
general representation theorem.

\paragraph{Reading guide.}
The main analytic chain uses Sections 1--10, the flow concavity in Section~\ref{single}, and
Theorems~\ref{signlaw}, \ref{jointthm}, \ref{right20}, \ref{profile20}, \ref{escape21}, \ref{return21}, \ref{constant22}, \ref{iterate22}, \ref{corr23} and \ref{threshold23}. The numerical sections
are unnecessary for their proofs. The conditional position
comparison in Theorem~\ref{two} and the chart estimates lead to
Theorems~\ref{ordered}, \ref{escape} and \ref{effectiveThm}.
In Theorem~\ref{jointthm} the model-specific step is constructing
the measure. Strict Hankel positivity once its support is known
is classical \cite[Theorem 2.8]{FJS}. Neither the classification
of critical sequences nor the general moment criterion is claimed
as a contribution here.
\section{Statement}
Use the convention of P1 \cite{R}
\[
 P(z)=ze^{cz}\prod_{j\ge1}(1-z/w_j)e^{z/w_j},\quad
 A_i=\int_{w_i}^{w_{i+1}}|P|,\quad A_-=\int_{-\infty}^0|P|,
 \qquad 0=w_0<w_1<\cdots.
\]
The normalized primitive is $F=1-(2/A_0)\int_0^zP$.
The data are $z_i=\log(A_i/A_0)$ for $i\ge1$ and $z_-=\log(2A_-/A_0)$.
Put $Y_j=j^{2/3}$.
\begin{theorem}\label{main}
For $-1\le l<1$ there is a continuous family with
\[
 F_l(-\infty)=l,\qquad F_l(w_j(l))=(-1)^j,\qquad
 w_j(l)=Y_j-h(l)+b(l)/Y_j+O(Y_j^{-2}).
\]
The remainder is uniform on each $[-1,L]$, $L<1$. The positions at fixed indices, $c,h,b$ and
the sequence of weighted remainders
$Y_j^2(w_j-Y_j+h-b/Y_j)$ in the supremum norm are continuous in $l$.
For $l_1<l_2$ one has $b(l_1)>b(l_2)$.
In particular $b(0)>0$.
\end{theorem}
All right data vanish and $z_-=\log(1-l)$. For a fixed P1 class with
strict slack at $l=0$ in the weighted remainder and two node bounds,
an entire interval about zero belongs to that class. Every neighborhood
of the reference in the stated topology therefore contains distinct
coefficients giving identical right data. The strict order in Theorem~\ref{main} will follow from the derivative formula.

\section{Construction before fixing the leading scale}
First take $-1<l<1$. By the Laguerre--P\'olya (LP) existence and
uniqueness statement in the MacLane theorem and its LP specialization on p.~10 of \cite{EY}, choose $f=F-l$
with critical values $(-1)^j-l$ and left limit zero. Translate the first
critical point to zero and normalize $-f''(0)/f(0)=1$. The zeros $u_j$
are positive and simple, one in each gap. The LP product is
\[
 f(z)=(1-l)e^{-Az^2}\prod_{j\ge1}(1-z/u_j)e^{z/u_j},\qquad
 2A+\sum_j u_j^{-2}=1,\quad A\ge0.
\]
In particular $u_j\ge1$, $|F|\le1$ on the real line and
$|f(iy)|\ge(1-l)\sqrt{1+y^2}$. The last inequality follows by
multiplying the squared factors and keeping the linear terms in $y^2$.
The family is locally bounded since
$|(1-w)e^w|\le e^{|w|^2/2}$.

\paragraph{Avoidance of the real segment.}
For $-1<l\le1/2$ we verify $F(x+iy)\notin[-1,1]$ for $x\ge0$, $y>0$.
Use $\log f=U+iV$ continued from the negative ray. Then
\[
 V_x=-2Ay-\sum_j\frac{y}{(x-u_j)^2+y^2}<0,\quad
 V(0,y)=\sum_j(y/u_j-\arctan(y/u_j)).
\]
The latter increases from zero to infinity. At fixed $y$, $V(x,y)\to
-\infty$ as $x\to\infty$: for $u_j>x>y$ the summand is nonpositive
by $\arctan t\ge t/(1+t)$; for $u_j\le x$ all but finitely many
contribute at most $-\pi/4$. Each level $V=k\pi$ is therefore a single
graph over the heights for which it exists, and along it
$dU/dy=-|\nabla V|^2/V_x>0$.
For $k=-j\le0$ the graph starts at the $j$th critical point. Indeed
near that point $(V+j\pi)/y$ extends to $f'/f$ at height zero and
has a simple zero there; uniqueness identifies the branch.
For $j=0$ it enters $x>0$ since $V(0,y)>0$.
Thus the modulus strictly exceeds the corresponding extremal
$|(-1)^j-l|$ along each such graph.
For $k\ge1$ the graph starts at $x=0$, height $y_k$ with
$y_k^2\ge4\pi$ because $s-\arctan s\le s^2/4$ for $s\ge0$
by differentiation. Hence
\[
 |f(iy_k)|\ge (1-l)\sqrt{1+4\pi}>1+|l|.
\]
The restriction $l\le1/2$ suffices for this global comparison.
These alternatives exclude the segment at every real value of $F$
in the indicated quadrant. Conjugation covers the lower quadrant.

\paragraph{Exterior avoidance on an arbitrary compact parameter range.}
There is a stronger estimate that removes the restriction
$l\le1/2$ from the asymptotic argument. Fix $1/2\le L<1$
and work first with $-1<l\le L$ in curvature normalization.
For $z=\rho e^{i\theta}=x+iy$, $x\ge0$, $y>0$, one has
\[
 U-\frac{x}{y}V\ \ge\
 \log(1-l)+\tfrac12\log(1+\rho^2).
\]
Indeed for a factor $E(\zeta)=(1-\zeta)e^\zeta$ put
$B(r)=\log E(re^{i\theta})$ continued from zero. The linear
term cancels and
\[
 \frac{\dd}{\dd r}\big(\Re B-\cot\theta\,\Im B\big)
 =\frac{r}{1-2r\cos\theta+r^2}\ge\frac r{1+r^2}.
\]
The Gaussian contributes $A\rho^2$. Sum at $r=\rho/u_j$
and use $\log(1+\rho^2/u_j^2)\ge u_j^{-2}\log(1+\rho^2)$
by concavity and $u_j\ge1$, together with the curvature identity.
Thus whenever $V\ge0$ we have $|f|\ge(1-L)\sqrt{1+\rho^2}$.
For $V<0$ the preceding negative-level argument applies unchanged.
It follows that $F$ avoids the segment in the open upper and lower
right quadrants outside a common disk. This exterior conclusion is
all that is needed for the phase expansion. We retain the original
global avoidance proof for the numerical charts on their smaller range.

\section{Phase and compactness}
In this section all sectorial constructions are made outside
a fixed disk depending on $L$. We take $-1<l\le L$ until
passing to the endpoint by compactness.
Write $z=-t^2$. For $|\arg t|<\pi/4$ put $V_0=\log(2f(z))$.
In the adjacent sectors $\pi/4<|\arg t|<\pi/2$ let
$W=F+\sqrt{F^2-1}$ with $|W|>1$, and $\alpha=\arccos l$. Use
\[
 V_1=\log(2f(z))-\log(1-e^{i\alpha}/W)-\log(1-e^{-i\alpha}/W).
\]
The last two logarithms are principal and the first is continued
as above. The identity $2f=W(1-e^{i\alpha}/W)(1-e^{-i\alpha}/W)$
gives $e^{V_1}=W$ and $\cosh V_1=F$. Reflect across the imaginary
$t$ axis by $V(t)=-\overline{V(-\bar t)}$ using the imaginary boundary
values. At an extremum the quadratic contact gives a local analytic
square root. At a zero of $f$ use the nonvanishing local branch of
$W$ itself. For sufficiently large indices, at $t=-i\sqrt{w_j}$ the phase is $-ij\pi$:
each preceding zero contributes $-\pi$ to the argument of $f$,
and the two correction arguments cancel at $W=\pm1$.
Here $w_j$ denotes the positions before the final dilation.
No continuation through the excluded disk is required. In
particular the phase index is fixed by counting the zeros of
the product, even when the first several extrema are inside
that disk.

\paragraph{A uniform first expansion.}
These four sectorial definitions obey $|V|\le C(1+|t|^4)$ uniformly.
In the central sector bound each logarithmic product term by
$C|z/u_j|^2$ since $\Re z\le0$. In the adjacent sectors
$0\le\Re V_1\le\log(2|F|+1)$, while the two correction arguments
are bounded and the imaginary part of the product logarithm is bounded
by splitting at $|z/u_j|=1/2$ as in P1. On the four diagonal rays
the jumps are uniformly $O(|t|^{-2})$ at infinity by the imaginary-axis
lower bound for $|f|$ and the displayed formula for $V_1$.
Indeed $|W|\ge 2|F|-1$ and $|f|\ge(1-L)\sqrt{1+|t|^4}$
there. The two correction logarithms are $O(1/|W|)$
uniformly in $\alpha$.

Apply the sectorial Cauchy formula of P1 Lemma 2 to $V(t)/t^5$
outside a fixed large circle. In detail, the outer boundary tends to
zero in the Cauchy integral; combine the opposite oriented ray traces
before expanding $(w-t)^{-1}$. The inner arcs and jumps weighted by
$1/(2\pi i w^5)$ have uniformly bounded absolute moments through order
five. Away from the rays $|w-t|\gtrsim |w|+|t|$ on each ray.
Expansion through degree four, followed by multiplication by $t^5$,
therefore gives a common polynomial of degree at most four with uniform
$O(1/|t|)$ remainder. Reflection and conjugation imply oddness
and real coefficients. In particular
\[
 \log(2f(-t^2))=a_3t^3+a_1t+O(t^{-1}),\qquad t\to+\infty ,
\]
with bounded coefficients. This first step does not assume uniform
bounds on the locations of any zeros.

\paragraph{No escape of the sequence.}
For any sequence of parameters converging in $[-1,L]$, take a
locally uniform subsequential limit of the curvature-normalized $f$,
also extracting limits of $a_3,a_1$. The limit is LP, with the same
curvature normalization, and all zeros in $[1,\infty)$.
The preceding expansion passes to the limit for every large fixed $t$.
A nonzero Gaussian coefficient would force a negative quartic term
or faster decay on this ray, impossible. With no Gaussian, curvature
forces at least one zero. One factor alone gives a negative quadratic
upper bound for large $t$, forcing the limiting cubic coefficient
strictly negative. Finitely many zeros would yield only quadratic
growth of the logarithm, so the limiting function has infinitely many.
This also bounds $-a_3$ away from zero by subsequence contradiction.

For clarity, the derivative of the limit has only real nonnegative
zeros by local convergence. There are infinitely many by Rolle's theorem.
On any bounded interval adjacent critical points cannot coalesce:
their values differ by two and the first derivatives are uniformly
bounded there. Hurwitz's theorem thus gives simple limiting critical
points, convergence at each fixed index, and the prescribed alternating
values for the limiting $F$. The left limit follows from the negative
cubic term. For $l>-1$ uniqueness in \cite{EY} fixes the limit. At
$l=-1$ the shifted minimum value is zero, and the same LP uniqueness
applies, allowing double zeros. Equivalently use the augmented sequence
classification in P1 Lemma 3. The endpoint is the curvature-normalized
version of $2g^2-1$ with $g$ the P1 reference, since $2g^2$ is LP.
There is no residual affine freedom under the two normalizations.
This proves continuity including the endpoint. The first expansion
also identifies its two coefficients uniquely, so they are continuous.

\paragraph{Higher moments and dilation.}
The first $p$ zeros counted with multiplicity are now uniformly bounded
for every fixed $p$ by convergence and Hurwitz. The product on the
imaginary axis then grows faster than every fixed power uniformly.
Repeating the Cauchy expansion to arbitrary finite order gives uniform
odd inverse powers in the remainder, differentiable on smaller sectors.
All coefficients are continuous: extract subsequential limits and
identify them successively on the negative real $z$ ray using the
uniform remainders. The endpoint follows by taking limits. Dilate
$F(z)$ to $F(\lambda z)$ with $\lambda=(\pi/(-a_3))^{2/3}$.
This makes $a_3=-\pi$ and preserves continuity. On the positive ray
$\phi(z)=iV_1(-i\sqrt z)$ has leading term $\pi z^{3/2}$ and
$\phi(w_j)=j\pi$. P1 phase inversion now gives uniformly
\[
 \begin{gathered} w_j=Y_j-h+b/Y_j+d/Y_j^2+O(Y_j^{-3}),\\
 \log f(-h-X)=-\pi X^{3/2}-\log2+
          (3\pi b/2)X^{-1/2}+O(X^{-3/2}).\end{gathered}
\]
Indeed the coefficients of $z^{1/2},z^{-1/2}$ in $\phi$ are
$p_1=a_1$, $p_2=-a_{-1}$ after dilation, and
$h=2p_1/(3\pi)$, $b=h^2/4-2p_2/(3\pi)$. The shift on the negative ray is $-h$ because the $X^{1/2}$ coefficient is $p_1-3\pi h/2=0$. The next coefficient
$d$ is continuous by series inversion. Uniformity for large indices
follows also from uniform escape of $w_j$ on a compact parameter
set (otherwise local convergence would give unbounded zero counts
on a compact set). The uniform tail gives continuity of the weighted
remainders in supremum norm. Interlacing yields order $3/2$ by the
canonical product estimate of P1. Hadamard factorization of $F'$
gives the P1 product up to a negative multiplier and
$c=F'''(0)/(2F''(0))$ is continuous.

\section{Analytic sensitivity in the interior}
Write $\ell=l$ in the interior $-1<\ell<1$. We use only the
construction and normalization above, without assuming strict
order. Let $K=-F''(0)=2/A_0$. The sign of $b(0)$ will follow
after the analytic sensitivity formula.
\begin{theorem}
The functions $b,h$ and each $w_j$ are real analytic on this interval.
For independent unit-rate exponential variables $E_j$, put
\[
 S=\sum_{j\ge1}(E_j-1)/w_j,\qquad
 V(x)=K^{-1}\mathbb E\int_0^{(c-S)_+}e^{-xt}\dd t\quad(x\ge0).
\]
Then, with derivatives in $\ell$,
\[
 \boxed{\displaystyle b'=-\frac{\mathbb P(S<c)}{K}<0},
 \qquad h'=-V(0)<0,\qquad w_j'=V(0)-V(w_j)>0\quad(j\ge1).
\]
In particular $-1/K<b'<0$. All quantities on the right use only
the unperturbed primitive at the chosen parameter.
\end{theorem}

\section{Changing the left limit by analytic gluing}
Fix $q<0$ and orient $L=q+i\mathbb R$ upwards. Use the Cauchy integral
\[
 Cg(z)=\frac1{2\pi i}\int_L\frac{g(s)}{s-z}\dd s.
\]
The left and right traces satisfy $C_L-C_R=I$. On the Sobolev space
$H^2(\mathbb R)$ in the height variable the traces are bounded.
Indeed after rotation the two multipliers are complementary
half-line indicators with opposite signs, by the Cauchy kernel
Fourier formula. Off the line each multiplier gains the factor
$e^{-|\xi|\operatorname{dist}(z,L)}$. Thus the integral and its
first derivative extend continuously on each closed side with supremum
bounded by a constant times the Sobolev norm, by Cauchy--Schwarz
in frequency. Here $H^2$ means two square-integrable derivatives
together with the function, not a Hardy space.

In a fixed strip around $L$, $1/F'$ is holomorphic and decays
faster than every power in height, uniformly on narrower strips.
Indeed compare $|F'(x+iy)|$ to $|F'(x)|$ in the product and retain
arbitrarily many factors. The real interval of comparison lies strictly
left of zero. Let $\Phi_\delta(u)$ be the time-$\delta$ flow of
$1/F'$ there. On a smaller strip it exists for a common complex
time disk by the bounded vector field and derivative bounds
(equivalently, Picard iteration). Then
\[
 F(\Phi_\delta(u))=F(u)+\delta,\qquad
 H_\delta(u)=\Phi_\delta(u)-u .
\]
The displacement and each fixed number of spatial derivatives are
$O_N(|\delta|(1+|\Im u|)^{-N})$ for every $N$, by integration
along the bounded trajectory and Cauchy estimates on narrower strips.

Solve the boundary equation
\[
 g(s)=-H_\delta(s+C_Lg(s)),\qquad s\in L.
\]
It has a unique small analytic solution in $H^2$ with $g_0=0$.
Indeed Taylor expand $H_\delta(s+v)$ in $v$. The coefficients
have $H^2$ norms bounded by $C|\delta|r^{-m}$ at degree $m$ for
some $r>0$, using the strip estimates for two derivatives as well.
Since $H^2$ is a Banach algebra by the one-dimensional Sobolev
embedding and product rule, the series converges for small norm.
The derivative in $g$ of the equation moved to one side at $(0,0)$
is the identity. The analytic implicit function theorem applies.
The equation also gives rapid pointwise decay uniformly on smaller
parameter disks, so all polynomial moments of $g$ are analytic.

Set $U(z)=z+Cg(z)$ separately on each side. On $L$,
$U_R=\Phi_\delta(U_L)$. Consequently
\[
 B_\delta(z)=\begin{cases}
 F(U(z))+\delta,&\Re z<q,\\
 F(U(z)),&\Re z>q
 \end{cases}
\]
extends to an entire function by matching traces and Morera's
theorem. For real $\delta$ conjugation symmetry follows by uniqueness.
On either closed half-plane $|U'-1|<1/2$ and $|U-z|$ is uniformly
small. Each map is injective by integration on segments. The
derivatives of the two formulas for $B_\delta$ match on the cut
by differentiation of the common trace and are nonzero there.
The order is at most $3/2$ by bounded displacement.

\section{Identification and normalization}
For small real $\delta$ the left image lies in $\Re z<0$, and
the real right ray maps increasingly from near $q$ to infinity.
All critical points are therefore $x_j=U_R^{-1}(w_j)$, real and
simple, with unchanged values. The left limit is $\ell+\delta$.

To identify the LP representative, the left formula for
$B_\delta-\ell-\delta$ has no zeros. On the right one must solve
$F(u)-\ell=\delta$. For $\Re u\in[q-1,0]$ the modulus of $F(u)-\ell$
is bounded below by its positive minimum on the corresponding real
interval, by the LP product. For $\Re u\ge0$ use each strip between
$w_j$ and $w_{j+1}$. On the vertical edges $|F(u)-\ell|\ge1-|\ell|$
by the same product. On horizontal ends it tends uniformly to infinity
for that fixed strip, by comparison at height one and retaining
one factor. Rouch\'e's theorem on tall rectangles gives exactly one
zero per strip for $|\delta|<1-|\ell|$, necessarily real by symmetry.
Injectivity and symmetry of $U_R$ give only real preimages.
Thus $B_\delta-\ell-\delta$ is real entire of order below two with
only real zeros, hence LP by Hadamard factorization.

\paragraph{The double zeros at the left endpoint.}
At $\ell=-1$ the preceding one-gap comparison would have
zero margin. Instead apply the same gluing construction at
$F_{-1}$ and use an inward real increment $0<\delta<2$,
sufficiently small for the local construction. The endpoint
identity $F_{-1}+1=2F_0(z/2^{2/3})^2$ follows from the
classification and the leading scale. Between consecutive even
critical points the shifted function has one double zero at the
odd critical point. On both vertical edges its modulus is at
least two, and the horizontal comparison is unchanged.
Rouch\'e's theorem gives two roots counted with multiplicity.
There is one real root on each side of the intervening minimum
by strict monotonicity. Thus the LP identification holds on
the inward interval. The unperturbed double zero itself is
not used as an inverse coordinate: the critical points are
simple zeros of $F'$. For an outward negative increment the
two roots in the same rectangle are nonreal, since $F_{-1}+1$
is nonnegative on the real line. We make no LP identification
on that side.

\paragraph{Recovering the normalization.}
On the positive ray moment expansion gives
\[
 U_R(x)=x+A(\delta)/x+O(x^{-2}),\qquad
 A(\delta)=-\frac1{2\pi i}\int_L g(s)\dd s .
\]
Indeed $|s-x|\ge x-q$ and the absolute first moment is finite.
It follows that $x_j=w_j-A(\delta)/w_j+O(w_j^{-2})$ at large indices.
Translation to $B_\delta(z+x_0)$ fixes the first critical point,
and the leading scale is unchanged. LP uniqueness for the augmented
critical sequence \cite{EY} identifies this with $F_{\ell+\delta}$:
translation and positive dilation are both fixed. Thus
\[
 b(\ell+\delta)=b(\ell)-A(\delta),\quad
 h(\ell+\delta)=h(\ell)+x_0,\quad w_j(\ell+\delta)=x_j-x_0 .
\]
The $x_j$ are analytic by the simple inverse equation. This proves
analyticity without interchanging a tail limit with differentiation.
At $-1$ these same formulas give a real analytic germ agreeing
with the family on the inward side. The local analytic family
of translated entire functions is obtained on every fixed
spatial compact by choosing the cut far enough to the left.
Different cuts give identical germs by agreement for positive
increments and analytic uniqueness.

\section{Evaluation and strict signs}
A dot denotes differentiation at $\delta=0$. The boundary equation
gives $\dot g=-1/F'$, since $H_0$ vanishes identically. Therefore
\[
 A'(0)=\frac1{2\pi i}\int_L\frac{\dd s}{F'(s)},\qquad
 \dot U_R(x)=\frac1{2\pi i}\int_L\frac{\dd s}{(x-s)F'(s)}
 \quad(x\ge0).
\]
The random series converges in mean square and almost surely by
independence and summable variances. On $\Re s=q<0$,
\[
 \mathbb E e^{sS}=\prod_{j\ge1}\frac{e^{-s/w_j}}{1-s/w_j},
 \qquad
 \frac1{F'(s)}=\frac{e^{-cs}}K\frac{\mathbb E e^{sS}}{-s}.
\]
Indeed the finite products at $2q$ are uniformly bounded by convergence
of their logarithms, giving uniform integrability. Put
$D(u)=\mathbb P(S\le u)$, continuous by conditioning on the first
summand. Fubini gives
$\int_{\mathbb R}e^{su}D(u)\dd u=\mathbb E e^{sS}/(-s)$.
The tilted function is integrable and its transform is integrable
by the vertical product estimate. Fourier inversion thus gives
\[
 \frac1{2\pi i}\int_L e^{st}\frac{\dd s}{F'(s)}
 =K^{-1}D(c-t).
\]
Take $t=0$ for $A'(0)$. Integrating for $t\ge0$ against $e^{-xt}$
is justified by $q<0$ and absolute integrability, giving
$\dot U_R(x)=K^{-1}\int_0^\infty e^{-xt}D(c-t)\dd t=V(x)$.
Differentiation of the inverse equation gives $\dot x_j=-V(w_j)$.

For every finite threshold $a$, $D(a)>0$. Indeed the sum of
$1/w_j$ diverges. Choose a long initial block with
$-\sum_{j\le n}1/(2w_j)<a-1$ and tail variance below $1/2$.
The event that all initial $E_j<1/2$ and the independent tail has
absolute value below one has positive probability. Also $D(a)<1$
by the unbounded first exponential. Hence $V$ is positive and
strictly decreasing. Substitution proves all stated signs.
\hfill$\square$

Strict decrease extends to the left endpoint by continuity
and strict decrease between any two interior points.
\paragraph{Sign at the reference.}
With $a=2^{2/3}$ the endpoint is $F_{-1}(z)=2F_0(z/a)^2-1$.
The even critical points are $a w_j(0)$ at indices $2j$,
with one intervening minimum at each scaled zero of $F_0$.
This fixes the leading scale and gives $b(-1)=a^2 b(0)$.
Strict ordering therefore forces $b(0)>0$, completing the proof
of Theorem~\ref{main}.
\section{Second variation}
Let $R(s)=1/F'(s)$, and write
\[
 r(t)=K^{-1}D(c-t)=\frac1{2\pi i}\int_{q+i\mathbb R} e^{st}R(s)\dd s,
 \qquad V(z)=\int_0^\infty e^{-zu}r(u)\dd u .
\]
Here $t$ may be any real number. All negative $q$ give the same
$r$. We write $\partial_\ell$ for parameter derivatives, and use
primes on $V,R,F$ for their complex derivatives. The variable $\ell$
is the left limit itself throughout this section.

\begin{theorem}
For $t\ge0$ one has
\[
 \partial_\ell r(t)=t V(0)r(t)
      +\int_0^\infty (2v+t)r(t+v)r(-v)\dd v>0 .
\]
In particular
\[
 \boxed{\displaystyle b''(\ell)=-2\int_0^\infty v\,r(v)r(-v)\dd v<0},
 \qquad h''(\ell)=-\int_0^\infty\partial_\ell r(t)\dd t<0.
\]
\end{theorem}
\begin{proof}
We first justify uniform estimates at a fixed interior parameter.
For nearby real parameters, $K,c$ are continuous by the local
analytic construction at zero in the spatial variable. Indeed the
translated right formula is analytic near the origin, and
$c=F'''(0)/(2F''(0))$. Each fixed $w_j$ is continuous. On any
compact negative interval of abscissas $x$, $F'(x)$ is uniformly
bounded away from zero locally in the parameter. To see this choose
the gluing line strictly to the left of the interval. Then use the
translated right formula on a neighborhood of the interval and
compactness. For $s=x+iy$,
\[
 |R(s)|=|R(x)|\prod_{j\ge0}
  \left(1+\frac{y^2}{(w_j-x)^2}\right)^{-1/2}.
\]
Retaining arbitrarily many fixed factors gives uniform rapid decay.
Cauchy estimates give the same for $R'$ on smaller strips. In
particular $r(t)=O_a(e^{-at})$ for every fixed $a>0$ on $t\ge0$
by taking $q=-a$, while $r$ is bounded on the whole line by $1/K$.
Thus $V$ is entire, with $V,V'$ uniformly bounded on each such strip.

The first variation of the translated right formula is
\[
 \partial_\ell F(z)=F'(z)(V(z)-V(0)).
\]
Indeed $\dot x_0=-V(0)$, and on the real positive ray $\dot U_R=V$.
For any spatial compact set choose the cut farther left. The
first variation there is holomorphic by the analytic boundary
solution, hence the identity extends from the positive ray on the
connected right side. This argument permits complex differentiation
before taking the reciprocal. It gives
\[
 \partial_\ell R=(V-V(0))R'-V'R .
\]
In particular $\partial_\ell R$ has the uniform rapid bounds just
established on vertical lines. Differentiation under the inversion
integral is now justified by dominated convergence for real parameters.
The resulting $\partial_\ell r(t)$ is also $O_a(e^{-at})$ on $t\ge0$.

Integrate the $R'$ term by parts along the vertical line. The
boundary terms vanish, and the multiplier of $e^{st}R$ becomes
$-t(V(s)-V(0))-2V'(s)$. Substitution of the Laplace integral yields
\[
 \partial_\ell r(t)=tV(0)r(t)+
 \int_0^\infty (2u-t)r(u)r(t-u)\dd u .
\]
Absolute interchange follows from integrability of $R$ on the line
and of $(1+u)e^{-qu}r(u)$ on the positive ray.
For $t\ge0$ the part on $[0,t]$ vanishes under $u\mapsto t-u$.
Setting $u=t+v$ on the remaining part proves the assertion since
$r$ is strictly positive at every finite argument. Use $b'=-r(0)$
and $h'=-V(0)$ for the two consequences.
\end{proof}

\section{Spatial gaps and a finite comparison}
Set $L_j=w_{j+1}-w_j$ for $j\ge0$. These are distances between
critical points. The critical-value gaps stay identically two.
The velocity $W(x)=V(0)-V(x)$ satisfies
\[
 (-1)^{m-1}W^{(m)}(x)=\int_0^\infty u^m e^{-xu}r(u)\dd u>0
 \quad(m\ge1,\ x\ge0).
\]
In particular $W$ is strictly increasing and strictly concave.
The successive secant slopes therefore satisfy
\[
 \partial_\ell\log L_j
 =\frac{W(w_{j+1})-W(w_j)}{w_{j+1}-w_j}
 >\partial_\ell\log L_{j+1}>0 .
\]
For any two interior parameters $\ell_1<\ell_2$, the ratios
$L_j(\ell_2)/L_j(\ell_1)$ decrease strictly with $j$ and exceed one.
Their limit is one by the node expansion, which gives
$L_j\sim(2/3)j^{-1/3}$. Moreover, at each fixed parameter,
\[
 \lim_{j\to\infty}j^{4/3}\partial_\ell\log L_j
 =r(0)=-b'(\ell).
\]
Indeed $x^2 W'(x)=\int_0^\infty y e^{-y}r(y/x)\dd y\to r(0)$
by bounded convergence against the probability weight $y e^{-y}$.
Apply the mean value theorem and $w_j\sim j^{2/3}$.
This identity concerns a derivative with respect to the left limit.
One static spatial gap alone does not supply that derivative.

Strict concavity also gives, for $\ell_1<\ell_2$,
\[
 r_{\ell_1}(0)<\frac{b(\ell_1)-b(\ell_2)}{\ell_2-\ell_1}
 <r_{\ell_2}(0).
\]
For symmetric steps in $\ell$ about zero the loss to the right is
strictly larger than the gain to the left. Symmetric log-data errors
are different since the coordinate change is nonlinear.
\section{Two records at finite separation}\label{finite}
The following comparison needs no measurement of a parameter
derivative. Both records must have the same leading normalization.
In this section take $-1<\alpha<\beta<1$, write
$x_j=w_j(\alpha)$ and let $L_j(s)=w_{j+1}(s)-w_j(s)$.

\begin{theorem}\label{two}
Put $B_*=b(\alpha)-b(\beta)$, $H_*=h(\alpha)-h(\beta)$ and
\[
 Q_j=x_j x_{j+1}\left(\frac{L_j(\beta)}{L_j(\alpha)}-1\right)
 \qquad (j\ge1).
\]
Then
\[
 0<Q_j<Q_{j+1}< B_*,\qquad
 0<B_*-Q_j\le
 \frac{2H_*B_*+2\int_\alpha^\beta w_1(s)/K_s\dd s}{x_j}.
\]
In particular the sequence increases to $B_*$ with error
$O(j^{-2/3})$. The bound involves family parameters, so a
numerical upper enclosure requires further information.
\end{theorem}

\begin{proof}
Let $X_s(x)$ solve
$\partial_s X_s=W_s(X_s)$, $X_\alpha=x\ge0$, with
$W_s(y)=\int_0^\infty(1-e^{-yu})r_s(u)\dd u$.
The locally uniform exponential bounds established in the second
variation argument, and compactness of the parameter interval,
bound $W_s$ and its first two spatial derivatives uniformly on
the positive ray. Hence there is a unique flow over the interval.
It fixes zero, carries $x_j$ to $w_j(s)$ and satisfies
$F_s(X_s(x))=F_\alpha(x)$ by the first variation formula.
Writing $J_s=\partial_x X_s$, one has
\[
 x\le X_s(x)\le x+H_*,\qquad
 J_s=\exp\left(\int_\alpha^s W'_t(X_t(x))\dd t\right)\ge1 .
\]
The upper bound follows by integrating $-h'(s)=V_s(0)$.
This is a special Bernstein evolution in the setting of
\cite{GHP}, with the sign convention $\partial_s X_s=W_s(X_s)$.
We give the weighted comparison directly.

For $x>0$ put $A_s(x)=x^2J_s/X_s(x)^2$. Its logarithmic time
derivative is $W_s'(y)-2W_s(y)/y$ at $y=X_s(x)$. This is negative
by concavity and strictly increasing in $y>0$. Indeed its derivative
is the integral against $r_s(u)\dd u$ of
\[
 \frac{2-(2+2yu+y^2u^2)e^{-yu}}{y^2}>0\qquad (u>0).
\]
Since $A_\alpha=1$ and $X_s$ increases in $x$, it follows that
$A_s$ is nondecreasing in $x$ and
$(x/(x+H_*))^2\le A_s(x)\le1$.

The second factor $P_s(y)=y^2W_s'(y)$ satisfies
\[
 P_s(y)=\int_0^\infty v e^{-v}r_s(v/y)\dd v,\qquad
 0\le r_s(0)-P_s(y)\le 2w_1(s)/(K_s y).
\]
In fact the first centered exponential has density bounded by
$w_1(s)$ and convolution with the remaining probability law
preserves that bound. The distribution has positive mass on
every open interval, since the independent remaining sum has
unbounded lower support by the initial-block argument, and the
first term has a strictly positive density above its lower endpoint.
Thus $r_s$ is strictly decreasing and $P_s$ strictly increasing.

For $\Delta(x)=X_\beta(x)-x$ we now obtain
\[
 x^2\Delta'(x)=\int_\alpha^\beta A_s(x)P_s(X_s(x))\dd s .
\]
This is strictly increasing and lies strictly between zero and
$\int_\alpha^\beta r_s(0)\dd s=B_*$. The two factor estimates
give the claimed error bound at $x$ since
$1-(x/(x+H_*))^2\le 2H_*/x$. Finally $Q_j$ is the weighted
average of $x^2\Delta'(x)$ on $[x_j,x_{j+1}]$ with weight
$x^{-2}$, as the integral of the weight is
$(x_{j+1}-x_j)/(x_j x_{j+1})$. Successive averages are strictly
ordered and the error is bounded at the left endpoint.
\end{proof}

\paragraph{Why the product of two nodes matters.}
The unweighted fractional expansion decreases along the sequence.
Replacing $x_jx_{j+1}$ by $x_{j+1}^2$ need not give a lower bound
by the preceding average argument. The index $j=0$ would give
a zero product and the averaging weight would have infinite mass.
The ordering applies to exact positions. Subtracting nearly equal
gaps may amplify measurement error, and no noisy convergence
claim is made here.

\section{Local uncertainty}
At the reference put $\kappa=D(c)/K$ with reference parameters.
For a zero left record with log tolerance $\eta$, the feasible
interval in this family is $[1-e^\eta,1-e^{-\eta}]$ for small
$\eta>0$. All right data are exact. The conditional minimax absolute
error within the family equals
\[
 \tfrac12[b(1-e^\eta)-b(1-e^{-\eta})]
   =\kappa\eta+O(\eta^3).
\]
Indeed the midpoint of the endpoint coefficients is optimal, and
the composition $b(1-e^t)$ is analytic with derivative $\kappa$
at zero. This is a lower bound for any larger admissible class
containing that interval. It gives no matching upper bound for
the full P1 class.
\section{Finite comparison}
Use the sensitivity formula above for $-1<\ell<1$:
\[
 \begin{gathered} F'(x)=-Kxe^{cx}\prod_{j\ge1}E(x/w_j),\quad
 E(y)=(1-y)e^y,\\
 \kappa=-b'(\ell)=K^{-1}\mathbb P(S<c),\quad
 S=\sum_{j\ge1}(E_j-1)/w_j .\end{gathered}
\]
Here $E_j$ are independent unit-rate exponentials, $K>0$,
$0=w_0<w_1<\cdots$, $w_j\sim j^{2/3}$.
Suppose $w_1,\ldots,w_N$ are given, $N\ge4$.
We use $\int_{w_i}^{w_{i+1}}|F'|=2$ for $i=0,1,2$.
Spatial positions are additional data relative to the right
critical-value record of P1. No velocity measurement is used.

Put $W=w_N$, $v=\sum_{j>N} w_j^{-2}$ and define
\[
 P_N(x)=x\prod_{j=1}^N|E(x/w_j)|,\quad
 L_A(x)=W^2\log E(x/W),\quad L_B(x)=-x^2/2.
\]
For $d=A,B$ choose positive $K_d,a_d$ and real $c_d$. Write
$G_d=K_dP_N\exp(c_dx+a_d L_d)$.
\begin{theorem}
If the three successive integrals of $G_A$ minus two have signs
$(+,-,+)$ and those of $G_B$ minus two have signs $(-,+,-)$, then
\[
 K_B<K<K_A,\qquad c_A<c<c_B,\qquad a_A<v<a_B.
\]
\end{theorem}
\begin{proof}
Cancel the common product in $D_d=\log(|F'|/G_d)$ to extend it
smoothly across the nodes on $[0,w_3]$. The tail log and its first
two derivatives converge uniformly there by summable inverse squares.
For $A$ the integral signs give three ordered interior points where
$D_A$ has signs $(-,+,-)$. Moreover,
\[
 (1-x/W)^2D_A''(x)=a_A-
 \sum_{j>N}w_j^{-2}\left(\frac{1-x/W}{1-x/w_j}\right)^2
\]
is increasing. For $B$, use $-D_B$ instead. It has the same three
signs and $-D_B''=\sum_{j>N}(w_j-x)^{-2}-a_B$ is increasing.
For either function $D$, the mean value theorem gives a positive
derivative followed by a negative derivative. Thus $D''$ is negative
somewhere between these two derivative samples and strictly negative
at all earlier points, since its positive multiple is increasing.
Consequently $D'(0)>0$ and $D$ increases up to the first sign
sample, giving $D(0)<0$. Evaluating all three signs at zero proves
the bounds.
\end{proof}

\section{A computable probability bracket}
Let $a=(a_A+a_B)/2$, $S_N$ the first $N$ terms, $Z$ an independent
standard normal and $H(d)=\mathbb P(S_N+\sqrt a Z<d)$.
Define $p(t)=\prod_{j\le N}(1+t^2/w_j^2)^{-1/2}$ and
\[
 e_T=\frac1\pi\int_0^T p(t)
 e^{-a_A t^2/(2(1+t^2/W^2))}
 \left(\frac{a_B-a_A}{4}t+\frac{a_B}{3W}t^2\right)\dd t,
 \quad \tau_T=\frac{\prod_{j\le N} w_j}{\pi N T^N}.
\]
Use $H_T$ given by
\[
 H_T(d)=\frac12+\frac1\pi\int_0^T p(t)e^{-at^2/2}
 \frac{\sin(td+\sum_{j\le N}(t/w_j-\arctan(t/w_j)))}{t}\dd t .
\]
Then, with $e=e_T+\tau_T$,
\[
 \boxed{\quad\frac{\max(0,H_T(c_A)-e)}{K_A}\le\kappa\le
 \frac{\min(1,H_T(c_B)+e)}{K_B}.\quad}
\]
Indeed the log characteristic function of a centered exponential
term at $y=t/w_j$ is $-iy-\log(1-iy)$. Its difference from
$-y^2/2$ has modulus at most $|y|^3/3$ by integrating its derivative
after adding $y^2/2$. The total log difference for the tail relative
to $-at^2/2$ is at most
$(a_B-a_A)t^2/4+a_B|t|^3/(3W)$. Both log real parts are at most
$-a_A t^2/(2(1+t^2/W^2))$ by $\log(1+x)\ge x/(1+x)$.
Integrate the exponential along the joining segment to obtain the
damped error. In the distribution inversion divide by $\pi t$
and multiply by $p(t)$. The actual omitted integral beyond $T$
is bounded by $\tau_T$ using $p(t)\le\prod_{j\le N}(w_j/t)$.
There is only one truncation charge. Inversion follows directly
by inserting $e^{-\epsilon t}$ into the expected sine integral,
using $\int_0^\infty e^{-\epsilon t}\sin(tx)\dd t/t
=\arctan(x/\epsilon)$, then passing to the limit by continuity
of the distribution, finite first moment and integrable tails.
Finally use monotonicity in the threshold and positivity of $K$.

\section{Width for exact nodes}
For each fixed admissible reference the tests can achieve width
$O(N^{-1})$ for all sufficiently large $N$. The implicit constant
may depend on the reference. To see this, at parameters
$(\log K,c,v)$ the missing log product differs from either $vL_d$
by $O(v/W)=O(N^{-1})$ uniformly on $[0,w_3]$, by the Taylor
remainder and $v\asymp N^{-1/3}$. Use the three area maps in
coordinates $(\log K_d,c_d,a_d)$. Their Jacobians at these parameters
converge to the matrix with row $i$ equal to the integral of
$|F'|(1,x,-x^2/2)$ over gap $i$. This matrix is invertible:
a nonzero quadratic of degree at most two cannot have a sign change
in each of three disjoint open intervals. The second derivatives
are uniformly bounded on a fixed neighborhood by the bounded basis
functions and uniform product convergence. Hence targets
$(2,2,2)\pm(1,-1,1)/N$ are attainable within $O(N^{-1})$ in
parameter space. Explicitly, subtract the inverse base Jacobian
times the area residual from the current parameter vector. On a
ball of radius twice the base step this map has Lipschitz constant
$O(N^{-1})$ and maps the ball into itself for large $N$.
The fitted $a_d$ stay positive.

Thus the two parameter triples differ by $O(N^{-1})$. The first
four factors of $p$ suffice to integrate $p(t)(t+t^2)$ uniformly,
so $e_\infty=O(N^{-1})$. Also $H_T$ is uniformly Lipschitz in its
argument since $\int_0^\infty p(t)\dd t$ is uniformly bounded.
Take $T=2W$ for exponentially small $\tau_T$. This proves the width
claim with exact integrals. Strict sign tests permit rational
approximations to the triples and quadrature to smaller tolerance.
This is an existence rate and gives neither a complexity estimate
nor an optimality claim for noisy data.

\section{Reference and result}
Let $g$ be the P1 Laguerre--P\'olya reference with first critical
point zero, $g(w_j)=(-1)^j$, $g(-\infty)=0$ and
$w_j\sim j^{2/3}$. We use P1 Lemma 2, including the positive-ray
phase expansion, the genus-one product with no Gaussian, and
interlacing. We write $w_j$ for its critical points and $\xi_j$
for the positive zeros. Let $d_j$ be the 24 decimal centers in
\texttt{run/input.json}, field \texttt{v}. They are comparison
targets only. We do not use the residual of the fitted equations.

\begin{theorem}[Computer-assisted estimate]
With the coefficients and interval evaluations specified below,
\[
 |w_j-B(j\pi)|<2.9\cdot10^{-10}\quad(j\ge1),\qquad
 |w_j-d_j|<3\cdot10^{-10}\quad(1\le j\le24).
\]
These enclosures supply the spatial data for the finite comparison.
Using the derivative identity and interval tests below gives
$0.0868629993\le -b'(0)\le0.0940586965$.
\end{theorem}

\section{Two analytic coordinates}
In the upper half-plane use $w=\log g(z)=U+iV$, real on the
negative real boundary. The product gives
\[
 V_x=-\sum_j\frac{y}{(x-\xi_j)^2+y^2}<0,\qquad
 V(iy)=\sum_j(y/\xi_j-\arctan(y/\xi_j))>0 .
\]
At fixed $y>0$, $V\to-\infty$ as $x\to+\infty$.
Indeed for $\xi_j>x>y$ the argument contribution including the
linear correction is nonpositive by $\arctan s\ge s/(1+s)$,
and for $\xi_j\le x$ all but a fixed finite set contribute at most
$-\pi/4$. Thus $V=0$ is a single graph $\Gamma$ starting at zero
(the simple zero of $g'/g$ at zero gives the initial graph by
applying the implicit function theorem to $V/y$).
On it $dU/dy=-|\nabla V|^2/V_x>0$.

For later use, uniformly away from the positive ray,
\[
 w(z)=-\pi(-z)^{3/2}+o(|z|^{3/2}),\qquad -\pi<\arg(-z)<0.
\]
In fact $\xi_j\sim j^{2/3}$, and dividing the product logarithm by
$|z|^{3/2}$ gives the Riemann integral of
$\log(1-\zeta/s^{2/3})+\zeta/s^{2/3}$ on $s>0$,
$\zeta=z/|z|$. Uniform integrable bounds at zero and infinity
are $O(s^{-2/3})$ and $O(s^{-4/3})$, also bounding the discarded
Riemann tails. The integral is $-\pi(-\zeta)^{3/2}$ by differentiation
on the negative axis using
$\int_0^\infty t^{-1/2}/(1+t)\dd t=\pi$, scaling and continuation.
In particular $\Gamma$ approaches angle $\pi/3$, by testing the
signs on nearby rays at each large height. Thus $U$ runs from zero
to infinity on $\Gamma$.

The inverse $z(w)$ exists on $\Re w>0$. Here are details to
justify the metric estimate we need. The derivative of $iw(z)$
has strictly positive real part, so integration on segments proves
injectivity. Also $|w|\to\infty$ uniformly as $|z|\to\infty$ in
the upper half-plane. Only a small sector near the positive ray
needs checking. There $V\to-\infty$ by comparison at the same
height with the edge of that sector if heights tend to infinity,
and by the fixed-height argument above uniformly for bounded
heights. No finite real boundary point has $|g|>1$.
Thus the image intersected with the right half-plane is relatively
closed there, open and nonempty. Applying the disk Schwarz lemma
to the inverse on the disk of radius $w$ about a positive real
$w$, with a half-plane automorphism sending $z(w)$ to zero, gives
\[
 |z'(w)|\le 2\Im z(w)/w\qquad(w>0).
\]

Where $V>0$ put $t=-i\sqrt w$ using the upper square root.
Where $V<0$ put $v=i\log(g+\sqrt{g^2-1})$ using the exterior
root and the continuous logarithm agreeing with the P1 phase.
Here $x>0$ and avoidance of $[-1,1]$ follows by the vertical-strip
argument of P1. More explicitly, with $W$ the exterior root,
$\log W=w+\log 2-\log(1+W^{-2})$. Thus $\Im\log W<0$
when $V\le-\pi/2$. For $-\pi/2<V<0$ this follows from
$\Im g<0$ and $2g=W+1/W$, since the correction argument has
modulus below $\pi/2$. Both $t$ and $v$ have positive real part
in their respective domains. On $\Gamma$ parameterize
\[
 w=\log\cosh u,\quad t=-i\sqrt{\log\cosh u},\quad v=iu,\qquad u>0 .
\]
On the negative real boundary $t$ is real, and on the positive
real boundary $v$ is real with $v(w_j)=j\pi$. At each extremum
quadratic contact gives local analytic continuation of the phase.

\section{The comparison inequality}
For $C=\pi^{-2/3}$ use functions analytic on the closed right
half-plane, real on its real axis, vanishing at zero, with
$A(t)=-Ct^{4/3}+o(|t|^{4/3})$ and
$B(v)=Cv^{2/3}+o(|v|^{2/3})$ uniformly there. Write
\[
 J(u)=A(-i\sqrt{\log\cosh u})-B(iu).
\]
Compose $A$ and $B$ with the respective coordinates and subtract
$z$, calling the result $H$. Reflect by conjugation below the real
axis. Then $H=O(|z|)$ at zero since $g-1$ has a double zero there,
and $H=o(|z|)$ uniformly at infinity. For the latter use the
product asymptotic above in the two angular regions away from the
positive ray, where $\log W=w+O(1)$ on the $V<0$ side at large
radius (there $\Re w$ is large positive away from the positive
ray). The phases give $-Ct^{4/3}\sim z$ and $Cv^{2/3}\sim z$
on the respective sides. In the remaining small sector use the
P1 phase $v\sim\pi z^{3/2}$.

For real $x>0$, integrate $H(s)((s-x)^{-1}-s^{-1})$ on the pieces
of a doubly cut annulus. The circles vanish at both ends and the
two reflected cuts contribute at most
\[
 |H(x)|\le\frac1\pi\int_\Gamma |J|\left(
 \frac1{|s-x|}+\frac1{|s|}\right)|\dd s|
 \le\frac4\pi\int_0^\infty |J(u)|\frac{\tanh u}{\log\cosh u}\dd u .
\]
The second inequality uses the inverse derivative bound and
$|s-x|,|s|\ge\Im s$. One may use transverse radii tending to
infinity. The bound below gives absolute convergence on the cuts.
Since $\tanh$ is concave on the positive ray,
$\log\cosh u\ge u\tanh u/2$. Hence
\[
 \boxed{\displaystyle
 |w_j-B(j\pi)|\le\frac8\pi\int_0^\infty |J(u)|\frac{\dd u}{u}.}
\]

\section{Finite certificate}
Let $s=1+z$, $p=(z-1)/s$. The 229 real coefficients in
\texttt{coef38\_14.txt} are taken as exact decimals in file order.
Use $d$ for the first coefficient and $P_{kj}$ for the six
polynomials of degree at most 37 in lexicographic order
$k=0,1$, $j=0,1,2$, constant term first. All coefficients have
modulus below one. Set
\[
 Q_k(z)=-dz/s+\sum_{j=0}^2 z\,s^{-(5-k+j)/3}P_{kj}(p),
\]
\[
 A(z)=-C/(3s)-Cs^{4/3}(1-4/(3s))+Q_0(z),\qquad
 B(z)=-C/s+Cs^{2/3}+Q_1(z).
\]
These functions meet the stated conditions. How they were fitted
plays no role in the verification.

\paragraph{Panels.}
Test $J(u)/u$ on $[0,1/2]$, then $J(u)$ on seven panels
$[a,2a]$, $a=1/2,1,2,4,8,16,32$. For the last panel set
$r=u^{-1/6}\in[0,1/2]$ and test $J_0(r^{-6})/r$, where $J_0$
uses $w=u-\log 2$. The omitted correction to $w$ is
$\log(1+e^{-2u})\le e^{-2u}$. For $u\ge64$ this changes $t$
by at most $e^{-2u}/\sqrt u$. On the intervening imaginary segment
$|A'|\le10^7(1+u)$ by direct differentiation using $|p|=1$,
$|s|\ge1$, $|P|\le38$, $|P'|\le703$.
Hence the last divided function changes by less than $10^{-40}$.

\paragraph{Analytic bounds.}
Each tested function extends analytically to the filled Bernstein
ellipse of parameter two on its panel and has modulus below $10^{60}$
there. We give generous details since a small residual just at
sampled points would not suffice. The ellipse has semiaxes $1.25$
and $0.75$ times the panel half-length.
On the first panel $|u|\le9/16$.
The series of $\cosh$ gives $|\cosh u-1|\le0.52|u|^2$.
The analytic logarithm has no other zero in this disk, and
$|\log\cosh u|\le0.63|u|^2$. Thus the square root is $u$ times
an analytic function and $|t|\le0.45$. The division by $u$ is
removable. Bound the quotient on the disk circle and use the
maximum principle.

On a middle panel $\Re u\ge0.875a$, $|\Im u|\le0.375a$.
For $a\le1$, $|\cosh u|^2=\sinh^2(\Re u)+\cos^2(\Im u)>1$.
For $a\ge2$ the same follows from $\sinh(\Re u)>1$.
Thus $\Re w>0$ using $w=u-\log2+\log(1+e^{-2u})$.
We have $|w|<80$, $|1+t|\ge1/\sqrt2$ since $\arg t$ lies
between $-3\pi/4$ and $-\pi/4$, and $|1+iu|\ge0.4375$.
Powers may be continued from real panel points. For both the
first and middle panels the arguments $z$ of the profiles have
$|z|<80$, $|1+z|\ge0.4375$ and $|p|<6$. Substituting
$|P|\le38\cdot6^{37}$ gives the asserted bound.

For the tail panel write $t=r^{-3}T$, $T=-i\sqrt{1-r^6\log2}$,
$v=r^{-6}i$. Factor $1+t=r^{-3}(T+r^3)$ and
$1+v=r^{-6}(i+r^6)$ before taking powers, continuing from
positive $r$. On $|r|\le9/16$ both parentheses have modulus
above $0.79$, and the rational coordinates $p$ have modulus below
two. The leading terms of order $r^{-4}$ agree since
$-(-i)^{4/3}=i^{2/3}$. The factor $1-4/(3s)$ cancels the relative
$r^3$ term in the first leading expression. All remaining leading
corrections are $O(r^2)$ in absolute size, and the common constant
$-d$ cancels. The polynomial terms are $O(r^2)$ or smaller.
Thus division by $r$ is removable. Direct substitution on the
circle $|r|=9/16$ gives the same generous bound, hence also inside.

\paragraph{From samples to a uniform bound.}
At the $m=320$ Chebyshev roots on each panel, let $H$ be the
largest sample modulus. The polynomial interpolant written as
$\sum_{k=0}^{m-1} a_k T_k$ satisfies
$|a_0|^2+\tfrac12\sum_{k=1}^{m-1}|a_k|^2\le H^2$
by discrete orthogonality, also for complex data.
Thus its uniform norm is at most $\sqrt{2m-1}\,H<26H$ by
Cauchy--Schwarz. The degree-$k$ Chebyshev coefficient of the
analytic function is bounded by $2\cdot10^{60}2^{-k}$ by the
Laurent formula on the ellipse. Interpolating the discarded tail
therefore costs at most $27\cdot4\cdot10^{60}2^{-320}<10^{-23}$.
With the omitted logarithm included, the same $10^{-23}$ allowance
suffices.

The file \texttt{panels.csv} bounds the largest sampled sum of
absolute real and imaginary parts by $3.90\cdot10^{-13}$.
Use $1.3\cdot10^{-11}$ for the uniform bound on each transformed
panel. Thus
\[
 \frac8\pi\int_0^\infty |J(u)|\frac{\dd u}{u}
 \le\frac8\pi\,1.3\cdot10^{-11}
 \left(\tfrac12+\log128+3\right)<2.9\cdot10^{-10}.
\]
The last term is $6\int_0^{1/2}\dd r$. The 24 individual checks
$|B(j\pi)-d_j|<10^{-13}$ now give the claimed spatial bounds.

\section{Integer interval verification}
Both programs use the Python standard library only. Each real interval
has endpoints on $2^{-300}\mathbb Z$. Decimal inputs are read as
exact fractions before outward rounding. All acceptance tests use
integers. Human-readable floating point logs are excluded from
the tests. Complex boxes use pairs of real intervals.

\paragraph{Elementary functions.}
The exponential uses a degree-43 Taylor polynomial after reducing
the absolute argument to at most $1/64$, followed by repeated
squaring. The remainder before squaring is bounded by
$2(1/64)^{44}/44!$. For the logarithm normalize by powers of two,
then use $2\operatorname{atanh}((x-1)/(x+1))$. Both the hyperbolic
and ordinary arctangent series stop at degree 201, with argument
modulus at most $1/3+8\cdot2^{-300}$. The geometric tail estimate
$q^{203}/(1-q^2)$ at that bound is below one grid unit.
Use $\log 2=2\operatorname{atanh}(1/3)$ and Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$.
Cosine and sine use degrees 112 and 113 on $[-4,4]$.
The remainders $4^{113}/113!$ and $4^{114}/114!$ are also below
one unit. Each series result is widened by one unit on each side
before further operations.

\paragraph{Cube roots and charts.}
For $s=a+ib$ with $a>0$, put $M=(a^2+b^2)^{1/3}$.
The real part $X$ of the principal cube root satisfies
$4X^3-3MX=a$ and $X>\sqrt{3M/4}$. This positive branch increases
in both $M$ and $a$. Bisection at the two endpoint pairs followed
by $Y=b/(4X^2-M)$ encloses the imaginary part. The code uses
integer square roots and integer cube comparisons. In each chart
it accumulates the polynomials by ascending powers and combines
the three fractional denominators using this single cube root.
The decimal coefficients are shared with the baseline calculation. The arithmetic,
sample locations, interpolation norm and evaluation order differ.

\paragraph{Area test at 24 nodes.}
Use the following exact comparison inputs:
\[
\begin{array}{c|ccc}
 &K_d&c_d&a_d\\ \hline
 A&8.76049242&1.41876619&0.87486791\\
 B&8.47621862&1.55430240&1.15585151
\end{array}
\]
On each gap remove the absolute sign using its known alternating
sign. Use 64 equal panels, each with the integral of the interpolant
at 16 equally spaced points including both endpoints. For panel
length $h$ the error per unit length is at most $B(h/R)^{16}$
by the interpolation remainder and Cauchy estimates with $R=1/4$.
Here $B$ bounds the analytic profile on disks of radius $R$ over
$[0,w_3]$. Set $X=w_3+R<W$ for these boxes. Bound the first three
factors by $(1+X/w_j)e^{X/w_j}$. For later factors use
$\log|E(z/w_j)|\le R^2/(2(w_j-X)^2)$ by splitting real and
imaginary parts. For either profile use
$|L_d|\le X^2/(2(1-X/W))$. The resulting bound is checked below
$10^{13}$. Integration weights solve the monomial moment equations
over exact fractions. The minimum signed residual after subtracting
the remainder exceeds $9.93\cdot10^{-5}$ for the six tests.

\paragraph{Probability test.}
Use $T=8$ and $n$ panels. For $e_T$ use left endpoints for the
decreasing factors and right endpoints for the increasing ones.
For $H_T(d)$ use midpoints. With $Y=S_N+\sqrt a Z$ the sine
quotient after expectation equals
$\mathbb E\int_0^{d-Y}\cos(tu)\dd u$. Its second derivative is
bounded by $(|d|+\|Y\|_4)^3/3$. The fourth moment is
$3(a+\sum_{j\le N}w_j^{-2})^2+6\sum_{j\le N}w_j^{-4}$
by independence. Thus the midpoint allowance is
$T(T/n)^2(c_B+\|Y\|_4)^3/(72\pi)$ for these positive tilts.
To avoid evaluating arctangent phases numerically, take the imaginary
part of
\[
 e^{-at^2/2}\exp\left(it(d+\textstyle\sum_{j\le24}1/w_j)\right)
 \prod_{j\le24}(1+it/w_j)^{-1}.
\]
The angular argument is divided by 32 before evaluating the
trigonometric series, then the complex result is squared five times.
The two panel counts give the following outward bounds
using the same input boxes.
\begin{center}
\begin{tabular}{r|cc}
Panels & lower endpoint & upper endpoint\\\hline
1024 & 0.0868256270 & 0.0940973222\\
4096 & 0.0868629993 & 0.0940586965
\end{tabular}
\end{center}
The second row proves the numerical assertion. At this resolution
the probability-scale comparison error is bounded by $0.0095748930$,
the midpoint allowance by $0.0000126430$ and the omitted tail by
$0.0000000044$. Refining the quadrature alone has limited benefit.

\section{Quantitative curvature and a unique zero}\label{zero}
The coefficient $b$ measures the first inverse power of $Y_j$ in
the position expansion. We now show that this term vanishes at
exactly one parameter of the family.

\begin{theorem}[Computer-assisted sign change]
The reference coefficient satisfies
\[
 0.0440645728\le b(0)\le0.0440906941 .
\]
There is exactly one $\ell_*\in(0,0.48)$ with $b(\ell_*)=0$.
In particular $w_j(\ell_*)=Y_j-h(\ell_*)+O(Y_j^{-2})$.
\end{theorem}
\begin{proof}
First there is a general curvature bound in the open interval:
\[
 -b''(s)=2\int_0^\infty v r_s(v) r_s(-v)\dd v
 \ \ge\ \left(\int_0^\infty r_s(v)\dd v\right)^2=h'(s)^2 .
\]
Indeed $r_s(-v)\ge r_s(0)$ and
$v r_s(0)\ge\int_0^v r_s(u)\dd u$.
Multiply the second inequality by $2r_s(v)$ and integrate over
the triangle $0\le u\le v$.

To bound $b(0)$ use the block variant of Theorem~\ref{two}.
For any two indices with initial positions $x<y$, define
$Q=xy((X_\beta(y)-X_\beta(x))/(y-x)-1)$.
The same average argument shows
\[
 Q\le B_*\le Q+2\tau(H_* B_*+M),\qquad
 \tau=\tfrac12(x^{-1}+y^{-1}),\qquad
 M=\int_\alpha^\beta w_1(s)/K_s\dd s .
\]
Here $\tau$ is the average of $1/u$ with weight $u^{-2}$ on $[x,y]$.
Set $\beta=0$ and pass to the limit $\alpha\downarrow-1$.
For interior parameters the identity
$F_s(X_s(x))=F_\alpha(x)$ gives
$K_s J_s(0)^2=K_\alpha$ by differentiating twice at zero.
Thus $K_s$ decreases and $w_1(s)$ increases, so
$M\le w_1(0)/K_0\le w_1(0)/8.47621862$ for these intervals.
Continuity suffices at the endpoint. No endpoint derivative is used.

Put $a=2^{2/3}$. The doubling identity gives
$H_*=(a-1)h(0)$, $B_*=(a^2-1)b(0)$.
Use the indices $2k,2m$ with $1\le k<m$, so that
$x=a w_k(0)$ and $y=a w_m(0)$. The comparison quantity is
\[
 Q=xy\left(\frac{w_{2m}(0)-w_{2k}(0)}{y-x}-1\right).
\]
The chart estimate gives $|h(0)-d|\le 2.9\cdot10^{-10}$, where
$d$ is the first chart coefficient. Indeed
$B(j\pi)-Y_j\to-d$, and the uniform bound applies for every $j$.
In particular $H_*>0.149$. For $2\tau H_*<1$ the outward bounds are
\[
 \frac{Q}{a^2-1}\le b(0)\le
 \frac{Q+2\tau w_1(0)/8.47621862}{(1-2\tau H_*)(a^2-1)}.
\]
Using the all-index chart bound at the four indicated indices
per row, the integer interval computation gives
\begin{center}
\begin{tabular}{rr|cc}
$k$ & $m$ & lower & upper\\\hline
100000 & 1600000 & 0.0440645728 & 0.0440955719\\
500000 & 8000000 & 0.0440593958 & 0.0440906941
\end{tabular}
\end{center}
These are sparse evaluations of $B(j\pi)$, not a fit to millions
of unknown nodes. Intersect the two intervals. The sign argument
also works using only the wider row $k=1000,m=2000$ with
upper bound $0.0446553624$.

Finally by concavity of $h$ and continuity at $-1$,
$-h'(s)\ge h(-1)-h(0)>0.149$ for $0\le s<1/2$.
Integrating the curvature bound twice yields
\[
 b(0.48)\le 0.0440906941-0.48(0.0868629993)
 -\tfrac12(0.48)^2(0.149)^2
 =-0.000161100764 .
\]
The endpoint signs and strict monotonicity prove the assertion.
\end{proof}

\section{The cancellation point and a global threshold}\label{threshold}
For this section set $s=\ell$, $Y_j=j^{2/3}$ and
$\delta_j(s)=w_j(s)+h(s)-Y_j$. Use $d(s),e(s)$ for the coefficients
of $Y_j^{-2},Y_j^{-3}$, respectively. The constant term in a chart
will be denoted by $c_0$ to distinguish it from $d(s)$.

\begin{theorem}[Computer-assisted refinement]\label{refined}
The unique zero of $b$ satisfies
\[
 0.3969365<s_*<0.3969381,\qquad
 0.000672<d(s_*)<0.000828 .
\]
Thus $\delta_j(s_*)\sim d(s_*)j^{-4/3}$. Moreover, within
$[-1,1)$,
\[
 \boxed{\ \delta_j(s)>0\ \text{for every }j\ge1
         \quad\Longleftrightarrow\quad s\le s_*.\ }
\]
For $s>s_*$ the residual is eventually negative. The index ordering beyond the threshold is studied in
Section~\ref{single}.
\end{theorem}

\paragraph{Three new chart tests.}
Write $s_-=0.39693$, $s_+=0.39694$, $s_R=0.3972$. We first justify the spatial
input at all three parameters. In the boundary comparison replace
$\log g$ by $w=\log((F_s-s)/(1-s))$ on the upper half-plane.
The product for the normalized function gives exactly the same
strict decrease of $\Im w$ in the horizontal direction. Its leading
asymptotic away from the positive ray is unchanged by interlacing.
The graph on which $w$ is positive real is now parametrized by
\[
 w_s(u)=\log\frac{\cosh u-s}{1-s},\qquad
 t=-i\sqrt{w_s(u)},\qquad v=iu .
\]
On the side $\Im w<0$ take $v=i\log W$ with the exterior branch
for $F_s$ from the phase construction. The two correction arguments
have sum of modulus below $\pi$. Hence $\Im\log W<0$ if
$\Im w\le-\pi$. For $-\pi<\Im w<0$ we have $\Im F_s<0$,
so that $\sin(\Im\log W)<0$ and $-2\pi<\Im\log W<\pi$.
This again forces $\Im\log W<0$. The real boundary values of $v$
at the critical points are still $j\pi$.

There is a change to the inverse metric estimate. The negative
extrema of $(F_s-s)/(1-s)$ have modulus greater than one. For
any positive real $p$ the disk $|w-p|<p/2$ avoids the boundary
image. Indeed if $p\le2\pi$ then $|\Im w|<\pi$, and the real-axis
boundary trace at height zero has nonpositive real part.
All other finite boundary heights are $-j\pi$ for positive $j$.
For $p>2\pi$ the disk lies to the right of
$\log((1+s)/(1-s))$. As before, injectivity and escape at
infinity imply that the disk is in the image (use relative
openness and closedness in this disk). Thus
$|z'(p)|\le4\Im z(p)/p$. Also $w_s(u)$ is the composition of
$\log\cosh u$ with $x\mapsto\log((e^x-s)/(1-s))$, an increasing
concave function vanishing at zero. Therefore $w_s'/w_s\le2/u$.
The reflected Cauchy estimate becomes
\[
 |w_j(s)-B_s(j\pi)|\le
 \frac{16}{\pi}\int_0^\infty
 |A_s(-i\sqrt{w_s(u)})-B_s(iu)|\,\frac{\dd u}{u}.
\]
The contour argument uses the same leading phase at the positive
ray and the shifted product asymptotic elsewhere.

\paragraph{Numerical specification and interpolation.}
Use the earlier formulas for the two charts, with $68$ coefficients
per polynomial in ascending order instead of $38$. Keep the elementary
leading terms unchanged and replace only $Q_1(z)$ by $Q_1(z/2)$.
The three files named \texttt{fit} followed by the parameter and \texttt{.txt}
in \texttt{test} specify the resulting three sets of 409 exact decimals.
Each has absolute value below one. No fitting error assumption is
made. For the nine panels use $m=420$ Chebyshev roots. On the
last panel $r=u^{-1/6}$ replace $w_s$ by $u-\log(2(1-s))$.
The discarded log is bounded by $2e^{-u}$ for $u\ge64$.
Using $|A_s'|\le10^7(1+u)$ on the intervening imaginary segment
by differentiating the finite sum gives error below $10^{-17}$
after division by $r$. Indeed the square-root arguments differ
after taking roots by at most $2e^{-u}/\sqrt u$.

Here are bounds for the modified ellipses of parameter two.
On $|u|\le9/16$, the modulus of $(\cosh u-1)/(1-s)$ is below
$0.274$, so $|w_s(u)|<0.321$ and $|t|<0.57$. The double zero
at zero is the only zero there. On $[a,2a]$ with $a\le1$ we have
$\cosh(0.875a)\cos(0.375a)>1$ for $a=1/2,1$.
For $a\ge2$ use $\sinh(0.875a)-s>1-s$. These estimates give
$\Re w_s>0$ throughout the middle ellipses. The log continued
from the positive axis has modulus below 80 there: for $a\ge2$
use the leading linear term and the log of
$1-2se^{-u}+e^{-2u}$, and for the two small panels use the
positive real part of $\cosh u-s$. Thus $|1+t|\ge1/\sqrt2$.
For $v=iu$ both $|1+v|$ and $|1+v/2|$ exceed $0.4$ by the
ellipse bounds on $\Re u$ and $\Im u$ (use $|\Im u|\le0.375a$
for $a\le1$ and $\Re u\ge0.875a$ otherwise).
All rational coordinates have modulus at most 6.
On the last disk replace $\log2$ in $T$ by $\log(2(1-s))$.
For the rescaled correction use $i/2+r^6$ of modulus above
$0.46$. The constant terms still cancel and the divided tail
function has a removable singularity as before. These estimates
and $|P|\le68\cdot6^{67}$ give a common bound $10^{80}$,
using the disk circles for the divided functions.

Discrete orthogonality gives norm factor $\sqrt{839}<29$.
The interpolation error is at most $30\cdot4\cdot10^{80}2^{-420}$
which is below $10^{-23}$. The integer tests give a maximum
sample bound below $7.23\cdot10^{-15}$ at $s_\pm$ in the sum of absolute
real and imaginary parts. Including the discarded log we can use
$2.2\cdot10^{-13}$ on each panel. Consequently at either endpoint
\[
 |w_j(s)-B_s(j\pi)|
 \le (16/\pi)(2.2\cdot10^{-13})(1/2+\log128+3)<10^{-11}.
\]
As $B_s(j\pi)-Y_j\to-c_0$, this also bounds $|h(s)-c_0|$.
Hence using $B_s(j\pi)+c_0-Y_j$ for $\delta_j$ costs at most
$2\cdot10^{-11}$. At $s_R$ the sample bound is
$1.25\cdot10^{-14}$, so use $4.5\cdot10^{-13}$ on the panels,
$2\cdot10^{-11}$ on positions and $4\cdot10^{-11}$ on residuals.

\section{A uniform high-order remainder}
An error bound for positions alone does not isolate the second
coefficient. We derive an explicit order-eight bound that avoids
differentiating an unspecified remainder. In this section
$-1\le s\le s_R$. Write $a=2^{2/3}$ and $x=1/Y_j$.
The velocity identity gives $\partial_s\delta_j=-V_s(w_j(s))$.
By the doubling identity $\delta_{2j}(-1)=a\delta_j(0)$. Iterating
and using boundedness as the index grows gives
\[
 \delta_j(0)=\sum_{k\ge1}a^{-k}
 \int_{-1}^0 V_t(w_{2^k j}(t))\dd t,\qquad
 \delta_j(s)=\delta_j(0)-\int_0^s V_t(w_j(t))\dd t .
\]
Use improper limits at $-1$. Since $0<V_t(w_j)\le-h'(t)$,
$0\le\delta_j(0)\le(h(-1)-h(0))/(a-1)=h(0)$.
We have $0<h(s)\le h(-1)<0.41$ from the chart values, monotonicity
and doubling. The two integral formulas give
$-h(0)\le\delta_j(s)\le h(-1)$, and $h(0)<0.26$.
Hence $|h(s)-\delta_j(s)|\le0.70$.

The first seven positions at $s_R$ are bounded above by
\[
 (p_1,\ldots,p_7)=(0.86,1.45,1.94,2.38,2.78,3.16,3.52)
\]
by the chart tests. They bound the earlier positions by monotonicity.
For $s\le0$, $K_s\ge K_0>8.47$. For $0\le s\le s_R$ the product
for $F_s-s$ and its first zero in $(0,w_1)$ give
$K_s\ge(1-s)/w_1(s)^2>0.8$.

Set $C_0=1$ and $C_m=2^{m-1}\prod_{i=1}^m p_i$ for $1\le m\le7$.
Then $K_s\|\partial_u^m r_s\|_\infty\le C_m$.
For $m\ge1$ the first derivative uses the density of the centered
sum. Leave the first exponential density undifferentiated
(supremum $w_1$), and differentiate once each of the next $m-1$
densities as signed measures of total variation $2w_i$.
Convolution with the remaining probability law preserves the bound.
The derivatives have continuous representatives by the remaining
convolution, or by vertical inversion.

For $x\le1/16$ define
\[
 T_m=K_s\int_0^\infty e^{-w_j(s)u}\partial_u^m r_s(u)\dd u .
\]
Writing $q=h(s)-\delta_j(s)$ gives $w_j=1/x-q$.
Integration by parts gives
$T_m=x(K_s\partial_u^m r_s(0)+qT_m+T_{m+1})$ for $m<7$.
Set $U_0=0.70$ and compute in increasing $n$ with $m+n\le8$:
\[
 R_{m,1}=C_m/0.93,\qquad
 R_{m,n}=R_{m+1,n-1}+\sum_{i=0}^{n-2}U_iR_{m,n-1-i}
 \quad(n\ge2),\qquad U_n=0.58R_{0,n}.
\]
We claim that after retaining powers of $x$ strictly below $n$,
the remainders of $T_m$ and $\delta_j$ are bounded by
$R_{m,n}x^n$ and $U_nx^n$, respectively.
Indeed $1-|q|x>0.93$ proves the first $T_m$ bound. In the
recursion, expand $T_m$ in $qT_m$ through degree $n-2$.
Its remainder is multiplied by $U_0$. For each term of degree
$k=1,\ldots,n-2$ use its coefficient bound $R_{m,k}$ and the
remainder bound $U_{n-1-k}$ of $q$. Coefficient bounds follow
by taking $x\to0$ in the preceding remainder estimates.
This proves the stated recurrence for $T_m$. To pass to $\delta_j$
use the two integral formulas at the beginning of this section.
At index $2^k j$ the variable is $x/a^k$. The integrated
remainder multiplier is at most
\[
 \frac{1}{8.47(a^{n+1}-1)}
 +\max\{1/8.47,s_R/0.8\}<0.58 .
\]
Uniform bounds allow termwise integration and summation. This
completes the induction, including the base case for $\delta_j$.
The first coefficients coincide by uniqueness with $b,d,e$.
In particular $U_4<12.13$, $U_8<16092$. On the short positive
bracket the coefficient changes of $d,e$ per unit parameter
are bounded respectively by $R_{0,2}/0.8<2.10$ and
$R_{0,3}/0.8<6.5$, by integrating the corresponding coefficients
of $-T_0/K_s$.

\section{Extraction, zero location and sign at every index}
For $n_i\in\{4,5,7,9,11,15,20\}$ take $j_i=n_i^3$ and
$x_i=n_i^{-2}$. For each $m=1,2,3$ use the rational weights
$\lambda_i$ satisfying
$\sum_i\lambda_i x_i^k=\mathbf1_{k=m}$ for $1\le k\le7$.
The program verifies all these identities. The linear combination
of chart residuals encloses the desired coefficient upon adding
the symmetric allowance
\[
 \sum_i|\lambda_i|(2\cdot10^{-11}+U_8 x_i^8).
\]
The resulting outward intervals are
\begin{center}
\begin{tabular}{c|rr}
Coefficient & $s_-$ & $s_+$\\\hline
$10^6 b$ & $[0.907877,1.109394]$ & $[-0.474008,-0.272491]$\\
$10^6 d$ & $[683.019394,817.299498]$ & $[682.994223,817.274327]$\\
$10^6 e$ & $[-13023.128713,18418.637086]$ & $[-13023.017625,18418.748174]$
\end{tabular}
\end{center}
Strict concavity puts the zero to the right of the zero of
the line joining the two lower bounds. For an upper bound use the
additional point $s_R$. The same weights with twice the chart
allowance give
$-0.000036492835\le b(s_R)\le-0.000036124953$.
By concavity, the magnitude of the secant slope from $s_*$ to
$s_+$ is no larger than the magnitude from $s_+$ to $s_R$:
\[
 \frac{-b(s_+)}{s_+-s_*}\le
 \frac{b(s_+)-b(s_R)}{s_R-s_+}
 \le\frac{0.000036492835-0.000000272491}{0.00026}<0.142 .
\]
Thus
\[
 s_-+(s_+-s_-)\frac{0.907877}{0.907877+0.474008}
 <s_*< s_+-\frac{0.272491\cdot10^{-6}}{0.142}.
\]
Using the nearer endpoint, the distance is at most
$5\cdot10^{-6}$. The coefficient change bounds then give
$0.000672<d(s_*)<0.000828$ and $-0.014<e(s_*)<0.019$.
For $j\ge2049$, $Y_j>160$, hence
\[
 Y_j^2\delta_j(s_*)>
 0.000672-0.014/160-12.13/160^2>0 .
\]
For the first 2048 indices direct interval evaluation at $s_+$
gives $\delta_j(s_+)>2\cdot10^{-8}$ after including both chart
errors. As $\partial_s\delta_j<0$, this proves positivity at and
below $s_*$. Above $s_*$ the leading residual coefficient is
negative. This proves Theorem~\ref{refined}.

\paragraph{Additional replay.}
After the reference checks, use the \texttt{test} directory.
Run \texttt{python seam.py} with a single argument, first
\texttt{0.39693}, then \texttt{0.39694}, then \texttt{0.3972}. Repeat with
\texttt{python extract.py} using the same three arguments.
Run \texttt{python finite.py 0.39694}, then \texttt{python close.py}.
Assertions must be enabled. The interpolation proof uses the
bounds on the saved panel rows verified during extraction.
The real interval grid is unchanged from the reference test.

\section{A single crossing and the last positive residual}
\label{single}
Use $s$ for the left limit and $\delta_j(s)=w_j(s)+h(s)-Y_j$
as in Section~\ref{threshold}. A positive residual places the
shifted critical point to the right of the reference power.
Index zero is excluded. In particular this section concerns the
positions, not the alternating critical values.

\begin{theorem}[Computer-assisted ordering]\label{ordered}
For every $j\ge1$ there is a unique $s_j$ such that $\delta_j(s_j)=0$,
and
\[
 0.42636246<s_1<0.42636247,\qquad
 s_1>s_2>\cdots\downarrow s_* .
\]
On $[-1,s_*]$ all residuals are positive. On $(s_*,s_1)$ there
is a nonempty finite positive prefix followed by negative residuals,
with at most one intervening zero. At $s_1$ only the first residual
is zero and all later ones are negative. On $(s_1,1)$ every
residual is negative. At $s=0.3972$ the last positive index is 116
and the first negative index is 117.
\end{theorem}

\paragraph{Reduction to one record.}
Set $\alpha=0.39693<s_*$ and $p_j=w_j(\alpha)$. We prove below
that $p_j\delta_j(\alpha)$ decreases strictly with $j$. This one
test suffices for the full range of larger parameters.
Indeed the flow of Theorem~\ref{two} satisfies
\[
 p_j\delta_j(s)=p_j\delta_j(\alpha)
 -\int_\alpha^s p_j V_t(X_t(p_j))\dd t .
\]
For every $t\ge\alpha$ in the interior, $X_t$ is increasing,
concave and fixes zero. To see concavity, differentiate its equation
twice in the initial position. The derivative of
$(\partial_x^2 X_t)/(\partial_x X_t)$ with respect to $t$ equals
$W_t''(X_t)\partial_x X_t\le0$ and the initial ratio is zero.
Thus $x/X_t(x)$ is nondecreasing for positive $x$.
Also $yV_t(y)=\int_0^\infty e^{-v}r_t(v/y)\dd v$ is positive
and strictly increasing by the full-support argument in
Theorem~\ref{two}. Hence $xV_t(X_t(x))$ is strictly increasing
as a product of these two factors. The subtracted integral is
increasing in $j$, so the weighted residuals remain strictly
decreasing. Only the signs, not monotonicity of the unweighted
residuals, are asserted here.

\paragraph{Finite part of the one-record test.}
The integer calculation in \texttt{test/prefix.py} uses the same
two chart errors of $10^{-11}$ as in Section~\ref{threshold}.
For $1\le j\le1331$ evaluate the difference as
\[
 p_j(p_j-Y_j)-p_{j+1}(p_{j+1}-Y_{j+1})
       +(p_j-p_{j+1})h(\alpha).
\]
Using the common shift once avoids paying for two unrelated
uncertainties in that shift. Every lower endpoint exceeds
$8.5\cdot10^{-10}$.

\paragraph{Infinite part of the one-record test.}
For $j\ge1331=11^3$ let $x=j^{-2/3}\le1/121$. Write
$\delta_j(\alpha)=P(x)+\epsilon_j$, where $P$ is the polynomial
of degree at most seven without constant term from the uniform
remainder argument and $|\epsilon_j|\le16092x^8$.
We repeat the rational extraction using
$n_i=4,5,7,9,11,15,32$ for all seven coefficients. The larger
final node improves the simultaneous derivative bound. The following
outward comparison uses the unrounded coefficient boxes recorded
in \texttt{test/poly.csv} by \texttt{monotone.py}.
Form the polynomial
\[
 T(x)=P(x)/x-h(\alpha)P(x)+P(x)^2
     =\sum_{k=0}^{14}T_k x^k.
\]
With underlines denoting lower endpoints, the integer checks give
\[
 \underline T_1+
 \sum_{k=2}^{14}\min(0,k\underline T_k\,121^{1-k})
 >9\cdot10^{-5},\qquad
 \sum_{k=1}^7 |P_k|121^{-k}<0.01 .
\]
The first bound is uniform for $T'$ on $[0,1/121]$.
The true product differs from $T(x)$ by
$(x^{-1}-h(\alpha)+2P(x)+\epsilon_j)\epsilon_j$.
Its modulus is at most $1.01\cdot16092x^7$ since $|h(\alpha)|<1$
and $16092x^8<0.01$. For $x'=(j+1)^{-2/3}$ the mean value theorem
gives $x-x'\ge0.66x^{5/2}$, using
$(2/3)(1331/1332)^{5/3}>0.66$.
Consequently the sum of both error bounds divided by the step
is at most
\[
 \frac{2(1.01)16092}{0.66}\,121^{-9/2}<2.1\cdot10^{-5}.
\]
Thus consecutive products decrease. This proof never differentiates
the unspecified error sequence.

\paragraph{Where the positive prefix disappears.}
For $s=0.42636246,0.42636247$ repeat the positive-parameter
chart argument with files
\texttt{fit0.42636246.txt} and \texttt{fit0.42636247.txt}.
The inverse disk argument still works since
$\log((1+s)/(1-s))<\pi$. On the first ellipse
$|\cosh u-1|/(1-s)<0.288$, so $|w_s(u)|<0.34$ and
$|t|<0.59$. Thus $|1+t|>0.41$ and $|p|<6$ for the rational
coordinate. The middle ellipse bounds hold for $s\le0.427$:
for the two smaller middle panels use
$\cosh(0.875a)\cos(0.375a)>1$, and for $a\ge2$ use
$\sinh(0.875a)>1$. The tail disk has
$|\log(2(1-s))|<0.15$ at the two new parameters.
The previous $10^{80}$ bound and discarded-log allowance apply.
The nine panel checks at 420 roots each give uniform bounds
below $2\cdot10^{-12}$ including the discarded correction.
The reflected integral therefore costs less than
$(16/\pi)(1/2+\log128+3)2\cdot10^{-12}<9\cdot10^{-11}$
per position or shift. No high-order tail estimate outside
$[-1,0.3972]$ is required.

The following enclosures include both position and shift errors.
At $0.3972$ their combined allowance is $4\cdot10^{-11}$.
\begin{center}
\begin{tabular}{r r r r}
$s$ & $j$ & lower bound on $10^9\delta_j$ & upper bound\\\hline
0.3972 &116&4.955751&5.035752\\
0.3972 &117&$-4.961952$&$-4.881951$\\
0.42636246 &1&0.221809&0.581810\\
0.42636247 &1&$-1.099052$&$-0.739051$
\end{tabular}
\end{center}
By strict decrease in $s$, $\delta_1$ has a unique zero $s_1$
in the claimed interval. At $s_1$ all later residuals are
negative by the weighted ordering. At $s_*$ all are positive
by Theorem~\ref{refined}. Therefore every $s_j$ exists uniquely.
At $s_j$ the next residual is already negative, giving
$s_{j+1}<s_j$. For each fixed $s>s_*$ eventual negativity
forces the limit of $s_j$ to be $s_*$. The signs at 116 and 117
give the stated example. This completes Theorem~\ref{ordered}.

\section{Escape rate and the discrete transition}
Let $\kappa_*=-b'(s_*)>0$, $d_*=d(s_*)$ and abbreviate
$e_*=e(s_*)$. Put
\[
 A=\frac{d_*}{\kappa_*},\qquad
 B=\frac{\tfrac12 b''(s_*)A^2+d'(s_*)A+e_*}{\kappa_*}.
\]
The letters $A,B$ here are scalar constants, unrelated to the charts.
For $s>s_*$ write $N(s)=\#\{j\ge1:\delta_j(s)>0\}$, excluding
a possible zero.

\begin{theorem}\label{escape}
As $j\to\infty$,
\[
 s_j=s_*+A j^{-2/3}+B j^{-4/3}+O(j^{-2}),\qquad
 s_j-s_{j+1}\sim\tfrac23 A j^{-5/3}.
\]
For $\varepsilon=s-s_*\downarrow0$,
\[
 \boxed{\displaystyle N(s)=A^{3/2}\varepsilon^{-3/2}
       +\frac{3B}{2\sqrt A}\varepsilon^{-1/2}+O(1).}
\]
In particular the power $3/2$ concerns the index. The leading
power for the position $Y_{N(s)}$ is one.
\end{theorem}
\begin{proof}
The coefficient $d$ is analytic locally. In the gluing argument
expand $U_R(x)$ one term further as
$x+A_1(\lambda)/x+A_2(\lambda)/x^2+O(x^{-3})$
for a local parameter increment $\lambda$.
Here $A_k=-(2\pi i)^{-1}\int_L z^{k-1}g_\lambda(z)\dd z$ are
analytic by the rapid trace bounds. The inverse expansion has
the corresponding negative coefficients at these two orders.
Since $1/w_j=Y_j^{-1}+hY_j^{-2}+O(Y_j^{-3})$ and recentering
only changes the constant term,
$d(s+\lambda)=d(s)-h(s)A_1(\lambda)-A_2(\lambda)$.
For $e$ the local Lipschitz estimate already proved suffices.

Divide $\delta_j(s_j)=0$ by $x=j^{-2/3}$. For all sufficiently
large $j$, the uniform remainder gives
$0=b(s_j)+d(s_j)x+e(s_j)x^2+O(x^3)$.
Since $s_j\to s_*$ and $\kappa_*>0$, the mean value theorem
first gives $s_j-s_*=O(x)$. Taylor expansion then gives $Ax+O(x^2)$,
and substitution once more gives $Ax+Bx^2+O(x^3)$.
Taking adjacent differences is justified because the individual
errors are $O(j^{-2})=o(j^{-5/3})$.

For $N=N(s)\ge1$ one has $s_{N+1}\le s<s_N$, including the
case of equality at the first nonpositive index. Inverting the
two-term smooth approximation at $s_j-s_*$ gives
\[
 A^{3/2}(s_j-s_*)^{-3/2}
 +\frac{3B}{2\sqrt A}(s_j-s_*)^{-1/2}=j+O(j^{-1/3}).
\]
This expression is decreasing in the positive increment near zero,
so the two adjacent indices give the stated bounded rounding error.
\end{proof}

A conservative scale follows from the concavity of $b$.
The slope to the reference and the right secant used in
Section~\ref{threshold} give
$0.0440645728/0.3969381<\kappa_*<0.142$.
Thus $0.00473<A<0.00746$. These are bounds on the limiting scale,
not a finite-index accuracy statement. Section~\ref{amp} sharpens these estimates and determines the sign of $B$.

\paragraph{Replay of the additional tests.}
In \texttt{test} run \texttt{python replay12.py} with assertions
enabled. It recomputes the four relevant sets of panel bounds,
the prefix and polynomial certificates, and the four sign boxes.
The earlier tests remain inputs for the enclosure of $s_*$ and
the coefficient bounds. The computations use the same integer
arithmetic as the preceding sections.

\section{The sign of the second correction}
\label{amp}
We sharpen the estimates in Sections 21--25. The first step
controls the normalization without numerically differentiating
a chart. Write $s_T=0.42636246$ and keep the three earlier
parameters $s_-,s_+,s_R$.

\paragraph{An upper bound for curvature.}
The chart constants and errors give $h(s_R)<0.14724$,
$h(s_T)>0.13672$. Concavity of $h$ gives
\[
 V_s(0)=-h'(s)\le
 \frac{h(s_R)-h(s_T)}{s_T-s_R}<0.365\qquad(0\le s\le s_R).
\]
The variation equation for $F$ at the origin yields
\[
 \partial_s K=2KV'(0),\qquad
 \partial_s c=cV'(0)+\tfrac32 V''(0).
\]
Indeed insert $F'(z)=-Kz-Kcz^2+O(z^3)$ and compare the
quadratic and cubic coefficients of $F'(z)(V(z)-V(0))$.
Consequently $c/\sqrt K$ increases. The 24-node comparison
at zero gives $c/\sqrt K>1.418/\sqrt{8.77}>0.47$
on this interval. Thus
$0.365>V(0)=\mathbb E(c-S)_+/K\ge c/K>0.47/\sqrt K$,
so $K>1.65$.

Since $w_j(s)\ge w_j(0)\ge Y_j-0.26\ge0.74Y_j$,
$\operatorname{Var}S\le4/0.74^2$ by integral comparison.
The second variation and $r(-v)\le1/K$ give
\[
 0<-b''(s)\le \frac{\mathbb E (c-S)_+^2}{K^2}
 \le V(0)^2+\frac{\operatorname{Var}S}{K^2}<2.83 .
\]
For the middle inequality use $(c-S)_+^2\le(c-S)^2$ and $c>0$.

\paragraph{A smaller uniform remainder.}
Throughout $[-1,s_R]$, $|q|=|Y_j-w_j|\le0.41$.
For negative parameters use $0\le\delta_j\le h(-1)$,
and for nonnegative ones use monotonicity of $w_j$ for the upper
bound on $q$ and $\delta_j(s)\le\delta_j(0)$ for the lower one.
The multiplier in the integrated recurrence is now at most
$1/(8.47(2^{4/3}-1))+\max(1/8.47,s_R/1.65)<0.35$.

For $1\le m\le6$ use Fourier inversion of the density of $S$:
\[
 K\|\partial_u^m r\|_\infty\le
 \frac1\pi\int_0^\infty t^{m-1}
 \prod_{i=1}^{24}(1+t^2/p_i^2)^{-1/2}\dd t .
\]
Take the previous seven $p_i$ and the upward rounded $i^{2/3}$
for $8\le i\le24$, checked at $s_R$. The omitted characteristic
factors have modulus at most one. On $[0,16]$ use steps of $0.01$,
the power at the right endpoint and the product at the left.
Beyond 16 the integrated bound before division by $\pi$ is
$(\prod p_i)16^{m-24}/(24-m)$. This gives admissible constants
\[
 (C_1,\ldots,C_6)=(0.262,0.151,0.145,0.191,0.318,0.638).
\]
With $C_0=1$, $U_0=0.41$ and $U_n=0.35 R_{0,n}$ the same
recursion gives $U_7<3$.

\paragraph{Refining the panel estimate.}
For $m=420$ reflect the angular Chebyshev samples evenly to a
grid of $2m$ points. Convolution with
$D_{m-1}(v)=\sum_{|k|<m}e^{ikv}$ divided by $2m$ gives the
degree $m-1$ interpolant by discrete orthogonality. In order of
circular distance from the evaluation point, sample $k\ge2$
is at distance at least $(k-1)\pi/(2m)$. The normalized kernel
is bounded by one and by $\pi/(2m|v|)$ for $0<|v|\le\pi$.
Thus the norm is at most $1+\sum_{k=1}^{839}1/k<9$.
The earlier analytic approximation and discarded logarithm
bounds still apply. With sample upper bound $H$, use
$9H+1.001\cdot10^{-17}$ on each panel. The reflected integral
then costs less than $3\cdot10^{-12}$ per position or shift at
$s_\pm$, and $5\cdot10^{-12}$ at $s_R$.

\paragraph{Six evaluation indices.}
Take $j=64,126,263,490,1361,13378$ and $x_j=j^{-2/3}$.
Interpolate $\delta_j/x_j$ by a polynomial of degree five.
The first three coefficients enclose $b,d,e$ when each input
residual is padded by twice its chart error plus $3x_j^7$
before division. Indeed the exact truncated polynomial is then
one of the possible interpolants. The calculation uses interval
Lagrange weights, including the cube roots.
The relevant outward bounds are
\[
\begin{array}{c|rr}
 &\text{lower}&\text{upper}\\\hline
 10^{14}b(s_+)&-38117315&-36532627\\
 10^{14}b(s_R)&-3632145051&-3629633746\\
 10^{14}d(s_+)&74689474005&75337378352\\
 10^{14}e(s_+)&227506096157&312067344158
\end{array}
\]

\begin{theorem}[Computer-assisted second correction]
With the notation of Theorem~\ref{escape},
\[
\begin{aligned}
 0.39693723&<s_*<0.39693736, &
 0.137739&<\kappa_*<0.138293,\\
 0.00074644&<d_*<0.00075344, &
 0.002257&<e_*<0.003139,\\
 0.0053975&<A<0.0054700, &
 0.01518&<B<0.02930 .
\end{aligned}
\]
In particular $N(s)-A^{3/2}(s-s_*)^{-3/2}\to+\infty$
as $s\downarrow s_*$ from above.
\end{theorem}
\begin{proof}
Set $L=(b(s_+)-b(s_R))/(s_R-s_+)$.
Averaging the derivative and using the curvature bound gives
\[
 L-2.83\big((s_R-s_+)/2+s_+-s_-\big)
 \le -b'(s)\le L\qquad (s_-\le s\le s_+).
\]
Apply these bounds to $s_*=s_++b(s_+)/\bar\kappa$, with
$\bar\kappa$ the average of $-b'$ from $s_*$ to $s_+$.
The second velocity coefficient gives
$d'(s)=-h(s)r_s(0)-\partial_u r_s(0)$ by the $T_m$ recursion.
Since $0<h<0.148$ on the bracket and $-b'<0.14$, the density
bound gives $-0.021<d'<0.164$. Transport the intervals from $s_+$
using these one-sided bounds and the earlier Lipschitz constant
$6.5$ for $e$. Divide the resulting positive $d_*$ interval by the
one for $\kappa_*$. Finally
\[
 e_*-0.021 A-2.83 A^2/2\le \kappa_* B\le e_*+0.164 A .
\]
Using the rational endpoints before display rounding gives the
stated inequalities. The positive second term in
Theorem~\ref{escape} dominates the bounded rounding error.
\end{proof}

The asymptotic comparison uses the true $A$ and $s_*$.
An effective version follows in Section~\ref{effective}.
Run \texttt{python replay13.py} in \texttt{test} to regenerate
the four panel records and the additional bounds, with assertions
enabled. The reference comparison and earlier analytic estimates
are retained as inputs.

\section{Finite precision for the crossing index}\label{effective}
Write $H(t)=A^{3/2}t^{-3/2}+3Bt^{-1/2}/(2\sqrt A)$.
The following bound uses the exact constants. A second procedure
below accepts a decimal parameter directly.

\begin{theorem}[Effective inversion]\label{effectiveThm}
For $j\ge1000$ and $x=j^{-2/3}$,
\[
 |s_j-s_*-Ax-Bx^2|\le0.32x^3 .
\]
For $0<t=s-s_*\le0.00005$,
\[
 \boxed{H(t)-1-2020\sqrt t\le N(s)<H(t)+1260\sqrt t.}
\]
In particular $N(s)-A^{3/2}t^{-3/2}>28$ throughout this range.
\end{theorem}

\paragraph{Derivative estimates.}
Work on $[s_*,s_R]$. Here $h<0.148$, $V(0)<0.365$,
$1.65<K<8.77$, $0<r(0)<0.14$ (use the curvature bound from
$s_*$), $r<0.61$ and $|\partial_u r|<0.164$.
Put $M_i=\int_0^\infty v^i r(v)\dd v
=\mathbb E(c-S)_+^{i+1}/((i+1)K)$.
Then $M_1<2.34$ by maximizing
$(0.365^2 K+4/(0.74^2K))/2$ at the two endpoints.
Also $c<3.21$ and $\|S\|_4^4\le9(\operatorname{Var}S)^2$
by expanding the fourth moment of finite centered exponential sums
and using Fatou's lemma. Hence $\|c-S\|_4<8$,
$M_2<104$ and $M_3<621$.

For $v\ge0$ the two integral formulas of the second variation give
\[
 |\partial_s r(-v)|\le 2.83+0.46v,\qquad
 \int_0^\infty v\partial_s r(v)\dd v
 \le 0.365M_2+0.61 M_3 .
\]
For the first use $2M_1/K\le V(0)^2+\operatorname{Var}S/K^2<2.83$.
For the second, at fixed $y=u+v$ integrate
$v(2u+v)$ from $v=0$ to $y$ with $u=y-v$,
giving $2y^3/3$. Differentiating the curvature integral therefore gives
\[
 |b'''|\le 2(0.365M_2+0.61M_3+2.83M_1+0.46M_2)<1000 .
\]
These differentiations follow by local uniform rapid decay on the
positive ray and the linear majorant on the negative ray.
Differentiating the all-real second variation in its spatial
argument at zero gives
$|\partial_s\partial_u r(0)|\le
2(0.365)(0.61)+2(0.164)M_1$ by dominated convergence.
Thus $d'=-hr(0)-\partial_u r(0)$ gives $|d''|<2$.

\paragraph{A fourth coefficient.}
Denote the coefficient of $x^4$ in $\delta_j$ by $f$.
In the six-index interpolation of Section~\ref{amp} take the
cubic coefficient of the interpolant of $\delta_j/x$ at $s_+$.
The same padded inputs give $-0.02143<f(s_+)<0.02529$.
The improved recurrence gives
$R_{0,4}/1.65<1$, $R_{0,3}/1.65<0.6$, $U_5<0.8$.
The coefficient integration argument thus gives Lipschitz
constants one and $0.6$ for $f,e$ respectively on $[s_-,s_R]$.
In particular $|f|<0.0256$ on our interval.

\begin{proof}[Proof of Theorem~\ref{effectiveThm}]
Put $t_0=Ax+Bx^2$, $T=0.00547+0.0293/100$.
Both $t_0\pm0.32x^3$ lie in $(0,s_R-s_*)$.
In $\delta_j(s_*+t_0)/x$ expand $b,d,e$ through degrees
two, one and zero in $t_0$ respectively. The terms of degrees
one and two in $x$ cancel by the definitions of $A,B$.
The remaining absolute value divided by $x^3$ is bounded by
\[
 0.0256+0.8x+0.6T+T^2+1000T^3/6
 +0.164(0.0293)+2.83(0.0293)T<0.0432 .
\]
Here $|d'(s_*)|<0.164$. On the entire interval,
$r(u)\ge0.137739-0.164u$ for $u\ge0$. Consequently
\[
 -\partial_s(\delta_j/x)=V(w_j)/x
 \ge\frac{0.137739}{1+0.41x}
 -\frac{0.164x}{(1-0.41x)^2}>0.135 .
\]
As $0.0432/0.135=0.32$, the claimed bracket follows.

Write $v=Bx/A$, $u=(s_j-s_*)/(Ax)-1$.
Both are positive and $|u-v|\le0.32x^2/A$.
Now $H(s_j-s_*)/j=G(u)$ where
$G(y)=(1+y)^{-3/2}+(3v/2)(1+y)^{-1/2}$.
On the positive ray $|G'|\le1.5+0.75v$.
Also $0\le G(v)-1\le(15/8)v^2$ by differentiating the
diagonal expression in $v$ and bounding its derivative by $15v/4$.
Substitution of the amplitude bounds gives
\[
 j-92j^{-1/3}\le H(s_j-s_*)\le j+148j^{-1/3}.
\]
Since $s_{1000}-s_*>0.00005$, we have $N\ge1000$.
Use $s_{N+1}-s_*\le t<s_N-s_*$ and monotonicity of $H$.
Then $(N+1)^{-1/3}\le\sqrt{t/A}$ and
$N^{-1/3}\le1.001\sqrt{t/A}$. This proves the result,
including the rounding term. For the last claim substitute
$B>0.01518$, $A<0.00547$ and $t\le0.00005$ in the lower bound.
\end{proof}

\paragraph{Direct finite brackets.}
There is a useful concavity property of the individual residuals.
Along the moving node $w=w_j(s)$, differentiation gives
\[
 -\delta_j''(s)=\int_0^\infty e^{-wu}
 \left[uV(w)r(u)+\int_0^\infty(2v+u)r(u+v)r(-v)\dd v\right]\dd u .
\]
Indeed the node velocity cancels the $V(0)$ term except for
$V(w)$. This proves strict concavity for every interior parameter.
On $[s_+,s_R]$ use $r(u+v)\le r(v)$ and $V(w)\le V(0)$ to get
\[
 0<-\delta_j''(s)\le C_j=\frac{2.83}{Y_j-0.26}
                 +\frac{0.46}{(Y_j-0.26)^2}.
\]
Between consecutive anchors $l,h$ interpolate their interval
residuals linearly. Add $[0,C_j(s-l)(h-s)/2]$ by the chord
error formula. A positive lower endpoint at $i$ and a negative
upper endpoint at $k$ certify $i\le N(s)\le k-1$ by
Theorem~\ref{ordered}. Search is only a way to find these witnesses.

Use anchors $0.39694,0.39697,0.397,0.3972$. The two middle
records use the same chart formulas and ellipse estimates as
Section~\ref{amp}, with the same number and ordering of coefficients.
The maximum sample bounds are below $6.68\cdot10^{-15}$ and
$1.371\cdot10^{-14}$ respectively. With the factor nine this
permits residual radii $6\cdot10^{-12}$ at the first two anchors
and $11\cdot10^{-12}$ at the last two. Examples are
\[
\begin{array}{c|rrrrrr}
s&0.39695&0.39696&0.39697&0.397&0.39705&0.3971\\\hline
N\text{ lower}&8926&3777&2206&854&370&222\\
N\text{ upper}&8967&3783&2207&854&370&222
\end{array}
\]
In \texttt{test} run \texttt{python replay14.py} after the
earlier certificates, then e.g.\ \texttt{python predict.py 0.397}.
The last two output columns give the signed witness bounds
in units of $10^{-20}$. The procedure can return a range even
when the parameter is specified exactly.

\section{All orders of parameter variation}\label{allorders}
Here $s$ is the left limit. At $s=-1$ derivatives refer to the inward germ. The order law is analytic and uses
no numerical input. Recall $L_j=w_{j+1}-w_j$ for $j\ge0$ and
$\delta_j=w_j+h-Y_j$ for $j\ge1$.

\begin{theorem}[All-order signs]\label{signlaw}
For $-1\le s<1$, every integer $n\ge1$ and every $j\ge1$,
\[
 b^{(n)}(s)<0,\qquad h^{(n)}(s)<\delta_j^{(n)}(s)
 <\delta_{j+1}^{(n)}(s)<0 .
\]
In particular $w_j^{(n)}>0$ and $L_i^{(n)}>0$ for $i\ge0$.
Moreover
\[
 \lim_{j\to\infty}Y_j\delta_j^{(n)}(s)=b^{(n)}(s).
\]
\end{theorem}

\begin{proof}
For real $t$ remove the translation term by putting
$Q_s(t)=e^{h(s)t}r_s(t)$. The all-real second variation formula
and $h'=-V_s(0)$ give
\[
 \boxed{\displaystyle
 \partial_s Q_s(t)=\int_{\max(t,0)}^\infty
 (2u-t)Q_s(u)Q_s(t-u)\dd u .}
\]
Indeed the exponential factors multiply to $e^{h(s)t}$.
When $t>0$ the integral on $[0,t]$ cancels by reflection;
when $t<0$ there is no interval to remove. Both arguments of
$Q$ must be retained, including the negative one.

The same equation holds at $s=-1$ with right derivatives.
Indeed the vertical-line product estimate is uniform up to $-1$:
the first finitely many positions are continuous, and the
glued germ gives uniform control on compact negative abscissas.
The first variation follows there by the inward construction.
Thus inversion and its first parameter derivative have the same
dominating bounds as in Section 8. This matters for strictness:
taking a limit of positive derivatives alone would yield only
weak inequalities.

For clarity, set $Q_k=\partial_s^k Q_s$. On any compact
parameter interval in $[-1,1)$, for each $k$ and every $a>0$,
\[
 |Q_k(t)|\le C_{k,a}e^{-at}\ (t\ge0),\qquad
 |Q_k(-t)|\le C_k e^{Mt}\ (t\ge0)
\]
with a fixed $M>\sup|h|$. For $k=0$ this follows from the
vertical-line estimate and $r\le1/K$. In the induction the
integrand for $Q_{k+1}$ is $(2u-t)$ times
$\sum_{i=0}^k \binom{k}{i}Q_i(u)Q_{k-i}(t-u)$.
For $t\ge0$ put $u=t+v$ and use decay rate $a+M+2$
on the first factor. For $t=-z\le0$, a bound with the same
$M$ needs some slack. More precisely, start with any
$M_0$ between $\sup|h|$ and $M$ and use
$M_k=M-(M-M_0)2^{-k}$ at order $k$.
With positive-side rate $M+2$ the integral is bounded by a
constant times $(1+z)e^{M_kz}$, absorbed at $M_{k+1}$.
These bounds also justify each differentiation by dominated
convergence locally in $t,s$ and preserve continuity.
Since $Q_0$ is strictly positive, the recurrence gives
$Q_k(t)>0$ for every $k$ and every real $t$.
At zero, $-b'=Q_s(0)$ yields the assertion for $b$.

Define the translated velocity and a sequence of functions by
\[
 D_0(s,y)=\int_0^\infty e^{-yt}Q_s(t)\dd t,\qquad
 D_{k+1}=\partial_s D_k+D_0(-\partial_y)D_k .
\]
For all $p,m\ge0$ and real $y$,
$\partial_s^p(-\partial_y)^mD_0>0$ by the integral.
The operators commute and the product rule has positive
coefficients, so the same property holds for every $D_k$.
Writing $y_j=w_j+h$, including $y_0=h$, gives
$y_j'=-D_0(s,y_j)$ and hence $-y_j^{(n)}=D_{n-1}(s,y_j)$.
Strict decrease in $y$ and $y_0<y_1<\cdots$ give the stated
ordering and all gap signs.

Finally $\partial_s^p(-\partial_y)^mD_0=O(y^{-m-1})$ as
$y\to+\infty$ and $y\partial_s^p D_0\to Q_p(0)$ by scaling
$t$ by $1/y$. In the expanded recurrence the only single
factor is $\partial_s^kD_0$. Every other term has at least
two factors and a spatial derivative, hence is $O(y^{-3})$.
Since $y_j/Y_j\to1$, this proves the limit without
differentiating a node asymptotic.
\end{proof}

\paragraph{A one-sided Taylor guarantee.}
Let $g$ be any of $-b,-h,-\delta_j,w_j,L_i$, and let $P_m$
be its Taylor polynomial at $a$ of degree $m\ge0$.
For $-1\le a<s<d<1$,
\[
 0<g(s)-P_m(s)\le
 \left(\frac{s-a}{d-a}\right)^{m+1}
 \bigl(g(d)-P_m(d)\bigr)
 \le\left(\frac{s-a}{d-a}\right)^{m+1}(g(d)-g(a)).
\]
Indeed after division by $(s-a)^{m+1}$ the integral remainder
is the integral of $(1-u)^m g^{(m+1)}(a+u(s-a))/m!$
over $[0,1]$, increasing in $s$. Thus the rightward Taylor
expansion converges to the given function at every $s<1$ to
the right of the center. The sharp radius is proved in
Section~\ref{radius20}.

\paragraph{A new integer certificate from existing records.}
For a fixed $j$, let $P$ interpolate $\delta_j$ at $m$ distinct
interior parameters $a_i$. Away from the nodes,
\[
 \operatorname{sign}(\delta_j(s)-P(s))
 =-\operatorname{sign}\prod_{i=1}^m(s-a_i)
\]
by the interpolation remainder. This works also for extrapolation
within the parameter interval. At $s=0.39699$ the chord through
$0.39697,0.397$ gives $\delta_{1098}>2.57\cdot10^{-11}$.
For index 1099 the quadratic through
$0.39697,0.3972,0.42636246$ is an upper bound since the
product is positive. Interval evaluation gives
$\delta_{1099}<-1.06\cdot10^{-12}$. Therefore
$N(0.39699)=1098$ by Theorem~\ref{ordered}.
This example needs only the second and third signs.

In \texttt{test}, run \texttt{python order15.py} on the earlier
certified records. The program intersects the curvature bounds
with all one-sided interpolants on subsets of the six anchors
(the four in Section~\ref{effective}, $s_-$ and $s_T$).
It checks the Lagrange identities with rational arithmetic.
The residual radii at $s_-,s_T$ are respectively
$6\cdot10^{-12}$ and $1.8\cdot10^{-10}$.
The CSV records endpoint witnesses, independently of the search
path. The command \texttt{python order15.py 0.39699} evaluates
one parameter. The all-order sign proof is independent of these
finite tests.

\section{Joint moments of finite displacements}\label{joint}
Fix $-1\le a<1$, put $R=1-a$ and set
$y_j(s)=w_j(s)+h(s)$, including $y_0=h$.
Define a normalized displacement for $0<x<R$ by
\[
 U_j(x)=\frac{y_j(a)-y_j(a+x)}{x}.
\]
We use the initial translated position as spatial coordinate.
This is essential because the moving position depends on $x$.

\begin{theorem}[Joint moment representation]\label{jointthm}
There is a positive measure $\mu_a$ on
$\mathbb N_0\times(0,\infty)$ with positive density in the second
variable at every integer level, such that
\[
 U(x,y)=\int x^k e^{-yt}\dd\mu_a(k,t),\qquad
 U(x,y_j(a))=U_j(x)
\]
for $0<x<R$, $y\ge h(a)$. For $y>h(a)$ put
$E=x\partial_x$, $T=-\partial_y$, and
$M_{p,q}=E^pT^qU(x,y)$. Then for every finite list of distinct
pairs $(p_i,q_i)$ of nonnegative integers,
\[
 [M_{p_i+p_j,q_i+q_j}]_{i,j}\quad\text{is positive definite}.
\]
At any fixed $q$ the Hankel matrix $[M_{i+j,q}]_{i,j\ge0}$
is strictly totally positive, as is $[M_{p,i+j}]_{i,j\ge0}$
at fixed $p$. Here this means every finite minor with strictly
increasing row and column indices has positive determinant.
\end{theorem}

\begin{proof}
Expand $D_k$ as in Theorem~\ref{signlaw}. Each factor
$\partial_s^p(-\partial_y)^mD_0(a,y)$ is the Laplace transform
of $t^m Q_p(t)\dd t$ on the positive half-line, evaluated at
the base parameter. Products correspond to convolution by
Tonelli's theorem. The finite sum gives a positive measure
$\nu_k$ with transform $D_k(a,y)$ for every real $y$.
It contains the summand $Q_k(t)\dd t$ with coefficient one.
Set $\mu_a(\{k\},\dd t)=\nu_k(\dd t)/(k+1)!$.
The Taylor formula of Section~\ref{allorders} applied to $-y_j$
now gives the claimed equality. The case $j=0$ bounds the
series for every $y\ge h(a)$ by positivity.

In the interior, enlarging $x$ and decreasing $y$ slightly
dominates every polynomial weight in $k,t$. Therefore $M_{p,q}$
is the moment of $k^pt^q$ under $x^ke^{-yt}\dd\mu_a$.
A nonzero polynomial cannot vanish almost everywhere for this
measure: vanishing at each integer level forces all its coefficients
as a polynomial in $t$ to vanish on infinitely many integers.
Integrating a square proves strict positive definiteness.

For either marginal with the other variable raised to a fixed
nonnegative power, write the resulting measure as $\lambda$.
It has infinitely many positive support points. For increasing
nonnegative integer lists $i_r,j_r$ of length $d$, expansion and
symmetrization give
\[
 \det\left[\int z^{i_r+j_s}\dd\lambda(z)\right]
 =\int_{z_1<\cdots<z_d}
 \det[z_s^{i_r}]\det[z_s^{j_r}]\prod_s\dd\lambda(z_s).
\]
Both determinants are positive at strictly increasing positive
points. Indeed a nonzero combination of $d$ distinct powers has
at most $d-1$ distinct positive zeros by dividing by its lowest
power and applying Rolle's theorem inductively. Thus the sign is
constant, and substitution $z_s=c^{s-1}$ with $c>1$ gives a
positive Vandermonde determinant. Continuity covers zero and the
positive support proves strictness.
\end{proof}

\paragraph{Which parameter derivatives are controlled?}
The moments use $E$, not plain differentiation. For example,
$M_{0,0}M_{2,0}>M_{1,0}^2$ gives
$U U_{xx}+U U_x/x>U_x^2$. There are also direct inequalities
for ordinary derivatives. For $g$ as in the Taylor guarantee,
$p\ge1$, $f=g^{(p)}$, $s=a+x$ and any integer $m\ge0$,
\[
 \boxed{x^2 f''(s)-2mx f'(s)+m(m+1)f(s)>0.}
\]
Indeed the positive series for $f(a+x)$ follows by termwise
differentiation inside its radius. The displayed operator multiplies
each term of degree $k$ by $(k-m)(k-m-1)$, nonnegative on the
integers and positive except at two levels. The same marginal
proof applies to $E^n f(a+x)$. This argument does not settle
the Hankel signs of the untransformed ordinary derivatives.
Even strict positivity of every derivative alone is insufficient:
$g(s)=(1+s)^2+e^{1+s}$ on the present interval has
$g'g'''-(g'')^2<0$ at $s=0$.

\paragraph{A bound across different records.}
For $i<j<k$ let
$\theta=(y_j(a)-y_i(a))/(y_k(a)-y_i(a))$.
If $0<x_1,x_2<R$ and $0<x\le x_1^{1-\theta}x_2^\theta$, then
\[
 \boxed{U_j(x)<U_i(x_1)^{1-\theta}U_k(x_2)^\theta.}
\]
Indeed $U$ increases in $x$. At the geometric mean, apply
H\"older's inequality to the joint representation. Equality
is impossible since the two exponential weights have different
spatial arguments and each integer level has full positive support.
This also gives strict spatial log convexity for equal increments.

Take $a=0.39693$, $(i,j,k)=(1095,1098,1099)$,
$x_1=0.00004$, $x_2=0.00007$, $x=0.00006$.
The geometric mean with the stated weights exceeds $0.0000608648$.
The two outer displacements and the three initial positions give
\[
 \delta_{1098}(0.39699)>
 y_{1098}(a)-Y_{1098}-x U_{1095}(x_1)^{1-\theta}
 U_{1099}(x_2)^\theta>1.34\cdot10^{-11}.
\]
No later position of node 1098 is used here. The upper witness
for node 1099 in Section~\ref{allorders} still applies.
This is a second lower certificate using the same underlying charts.

Run \texttt{python moment16.py} in \texttt{test} after verifying
the earlier records. It uses the radii in Section~\ref{allorders}
and evaluates powers by the interval logarithm and exponential.
It compares 25 equal-increment and five unequal-increment bounds
against chart evaluations, then verifies the unobserved example.
The CSV gives the increment ceiling, the observed displacement
and its predicted upper bound, with outward rounding. Only the
examples use interval data.

\section{Parameter identification and kernel reconstruction}
Within this normalized family one exact labelled $w_j$, $j\ge1$,
already determines the parameter by strict increase. For instance,
even without velocities the limit of $Y_j-w_j$ along any unbounded
subsequence gives $h$, also strictly decreasing. The reconstruction
below has a different purpose: it obtains the entire kernel from
data without first inverting a calibrated scalar map.

\begin{theorem}[Raw positions with bounded errors]\label{native}
Let $[l,r]\subset[-1,1)$ and let the unknown be $s\in[l,r]$.
Allow any positive number of observations of labelled raw positions
$w_j(s)$ with $1\le j\le J$, each subject to arbitrary absolute
error at most $\eta$. Even allowing deterministic adaptive choices,
the minimax absolute error in $s$ is
\[
 \frac12\left[w_J^{-1}\big(\min\{w_J(r),w_J(l)+2\eta\}\big)-l\right].
\]
\end{theorem}
\begin{proof}
For $s<t$, $w_j(t)-w_j(s)$ increases in $j$ since every spatial
gap increases. For fixed $t-s$, the difference at $J$ is smallest
when $s=l$ by convexity from Theorem~\ref{signlaw}.
Consequently the largest separation of two parameters whose
$J$-positions differ by at most $2\eta$ is twice the displayed
radius. One measurement at $J$ and the midpoint of its feasible
parameter interval attain this bound. Conversely the extremal
pair can answer every query with the midpoint of its two
positions at that index. Each answer is admissible in both worlds,
including when later queries depend on earlier answers.
\end{proof}

For $p<l$ let $m$ be the secant slope of $w_J$ on $[p,l]$
and $M$ that on $[l,r]$. If $2\eta<m(r-l)$, convexity brackets
the radius between $\eta/M$ and $\eta/m$.
For $(p,l,r)=(0.39693,0.39694,0.3972)$ and $\eta=10^{-5}$,
the certified intervals for $J=1$ and $16$ are respectively
$[4.4553,4.4565]10^{-5}$ and $[3.0324,3.0332]10^{-5}$
by \texttt{test/location19.py}. This assumes exact knowledge
of the forward family and a common raw-position error budget.
The experiment of predicting a normalized displacement over
a larger probability class has a different target and data model.

\begin{theorem}[Sparse recovery within the flow]\label{sparse17}
At one interior base the labelled pairs
$(w_j(a),w'_j(a))$ on any unbounded index set determine the
canonical joint measure, all initial positions, and $K,c$.
No reciprocal-sum condition is needed. Here the derivative is
with respect to the left limit.
\end{theorem}
\begin{proof}
Along the given set $Y_j-w_j\to h$ and
$w'_j\to-h'$ by Theorem~\ref{signlaw}. Thus we know the samples
\[
 z_j=w_j+h,\qquad
 -w'_j-h'=\int_0^\infty e^{-z_jt}Q_a(t)\dd t .
\]
Crucially $Q_a$ is entire in $t$. On a fixed line $q+i v$,
$q<0$, the vertical product for $1/F'$ contains at least
$c_1|v|^{3/2}$ factors with $w_j-q\le |v|$ for large $|v|$,
each of modulus at most $2^{-1/2}$ in the product for the
absolute value. This follows from $w_j\sim j^{2/3}$.
The inversion integral for $r_a(t)$ therefore converges
locally uniformly even for complex $t$. Multiplication by
$e^{ht}$ preserves this property.

For every fixed $m$, writing $q_n=Q_a^{(n)}(0)$ for spatial
derivatives in $t$, the samples have the expansion
\[
 -w'_j-h'=\sum_{n=0}^m q_n z_j^{-n-1}+O(z_j^{-m-2}).
\]
This is the elementary Laplace expansion of Watson type \cite{Wat}. Taylor expansion near zero and exponential suppression of the
remaining integral prove this directly. Subtract the already
known terms, multiply by $z_j^{m+1}$ and pass to the limit
to recover $q_m$. The entire Taylor series determines $Q_a$
also at negative arguments. The recursion in
Section~\ref{allorders} now determines each parameter derivative
of $Q$ at $a$, hence all convolution measures of
Theorem~\ref{jointthm}.

Finally $r_a(t)=e^{-ht}Q_a(t)$ gives $1/K$ by the limit at
$-\infty$. The probability density $-K r_a'(t)$ is that of
$c-S$, with mean $c$. The resulting law of $S$ determines the
entire function
\[
 (\mathbb E e^{zS})^{-1}=\prod_{j\ge1}(1-z/w_j)e^{z/w_j}
\]
initially near zero and then by analytic continuation, since
$\sum_j w_j^{-2}<\infty$. Its ordered positive zeros give all
positions. This last step uses the normalized model.
\end{proof}

In particular exact increments tending to zero suffice in place
of velocities if the base positions and the corresponding
difference quotients are known. This proof uses limits at
unbounded indices and analytic continuation. It gives no
noise stability for the recovered measure. The point here is
a reconstruction from the pairs without supplying the base
parameter as a numerical input. If the parameter and the entire
forward model are already given, the normalized family is fixed
by construction.

\section{The limiting parameter and Taylor radii}\label{radius20}
The following argument uses no numerical chart. We work in the
leading-scale normalization. Statements about derivatives at
$-1$ refer to the analytic germ obtained by inward identification.

\begin{theorem}[Right boundary]\label{right20}
As $s\uparrow1$, $w_1(s)\to\infty$ and $K_s w_1(s)^2\to0$.
For every fixed $j\ge1$ and $i\ge0$ the functions
\[
 -b,\quad -h,\quad -\delta_j,\quad w_j,\quad L_i
\]
have first derivatives tending to $+\infty$. At every real
center $-1\le a<1$ each of their Taylor series has radius
exactly $1-a$.
\end{theorem}
\begin{proof}
Use $s\ge0$ and abbreviate $w=w_1(s)$,
$P=Kw^2$, $C=cw$, $A=\sum_{j\ge1}(w/w_j)^2$.
Here $A$ denotes a scaled variance, unrelated to the amplitude.
We have $c>0$: in the product of $F_s-s$ centered at zero
the first logarithmic derivative vanishes there and the third
is $-2\sum u_j^{-3}<0$ with zeros in the current scale.
Thus $F_s'''(0)<0$ and $F_s''(0)<0$.
Concavity of the flow from zero parameter, proved in
Section~\ref{single} directly from the velocity, gives
\[
 1\le w_j/w\le d_j^*:=w_j(0)/w_1(0),\qquad
 P\le P_0:=K_0w_1(0)^2 .
\]
Here $j\ge1$. Indeed $X(x)/x$ decreases and is at most $X'(0)$;
$K_sX'(0)^2=K_0$ follows by differentiating the flow identity.
All these comparisons apply on each compact subinterval.

In the variable $v=z/w$ the absolute derivative times $\dd z$
on the real axis has density
\[
 P |v|e^{Cv}\prod_{j\ge1}|E(vw/w_j)|.
\]
Its integrals on $(-\infty,0),(0,1),(1,w_2/w)$ equal
$1-s,2,2$, respectively. Put $D=d_2^*>1$. On the third interval
the first factor is bounded by a constant depending only on $D$,
and the remaining product is at most $e^{-(A-1)v^2/2}$.
Consequently $2\le P_0 C_D e^{CD-(A-1)/2}$ with a fixed
$C_D>0$, so $A\le 2DC+C'_D$ for a positive constant $C'_D$.

If $C$ were bounded along a sequence tending to the endpoint,
then $A$ would be bounded and the middle integral would give
$2\le P e^C/2$, bounding $P$ away from zero.
On $[-1,0]$ the product is at least $e^{-Av^2/2}$ by
$\log(1+x)-x\ge-x^2/2$ for $x\ge0$. This contradicts the
vanishing first integral. Hence $C\to\infty$.
On $[d,2d]$ for $d=1/(16D)$, the product is at least
$e^{-Av^2}$ since $\log E(x)\ge-x^2$ for $0\le x\le1/2$.
There $Cv-Av^2\ge Cv/2-C'_D v^2$.
The middle integral therefore forces $P\to0$.

If $w$ stayed bounded on a subsequence, then $c=C/w\to\infty$
and $w_2\le Dw$ would stay bounded. Put $\Delta=L_1(0)>0$.
On $[w+\Delta/3,w+2\Delta/3]$ the absolute product in
$F'$ is bounded below uniformly on this subsequence. The first
factor stays away from zero, all later arguments are bounded
away from one by $w_2-w\ge\Delta$, and the logarithmic tails
are uniformly summable by $w_j(s)\ge w_j(0)$. On $[0,w]$
the product is at most one. Comparing the two positive gap
integrals, their ratio is thus at least a positive constant
times $e^{c\Delta/3}$, contradicting equality. This proves escape.

To estimate derivatives write $\sigma^2=\mathbb E S^2$.
The fourth-moment estimate $\mathbb E S^4\le9\sigma^4$
and H\"older give $\mathbb E|S|\ge\sigma/3$.
Since $S$ is centered, Cauchy--Schwarz applied to its negative
part gives $\mathbb P(S<0)\ge1/36$.
Its density is bounded by $w$ by conditioning on the first
exponential. As $c>0$,
\[
 r_s(u)\ge1/(72K)\qquad(0\le u\le1/(72w)).
\]
Hence $-b'=r_s(0)\to\infty$ and for each fixed $j\ge0$
\[
 -y_j'=V_s(w_j)\ge\frac{e^{-d_j^*/72}}{72^2Kw},
 \qquad d_0^*:=0 .
\]
Here $y_0=h$ and $y_j'= \delta_j'$ for $j\ge1$.
Also on $0\le z\le w_{i+1}$ one has
$W_s'(z)\ge e^{-d_{i+1}^*/72}/(2\cdot72^3P)$.
The identity $L_i'=W_s(w_{i+1})-W_s(w_i)$ and
$L_i\ge L_i(0)>0$ prove divergence for the gaps,
and summation gives it for positions.

Finally the Taylor bound of Section~\ref{allorders} applies
for every $a<s<d<1$, including $a=-1$. Thus the radius is
at least $1-a$. A larger radius would give a finite continuous
first derivative at one, contrary to the preceding bounds.
\end{proof}

\paragraph{The same radius for the joint transform.}
For each $-1\le a<1$ and each finite $y\ge h(a)$ the power
series in $x$ for $U(x,y)$ has radius exactly $1-a$.
Indeed at $y_j(a)$ this follows from the result for $y_j$
by subtracting a constant and dividing by $x$. At an intermediate
position the positive coefficients are bounded above and below
by those at the two adjacent positions by Theorem~\ref{signlaw}.
Comparison gives the same radius. In particular
\[
 \limsup_{k\to\infty}
 \left(\frac{D_k(a,y)}{(k+1)!}\right)^{1/k}=\frac{1}{1-a}.
\]
This assertion concerns the exponential rate of the coefficients.
It does not assign a power-law exponent to the singularity.

\begin{theorem}[Local profile and failure of global avoidance]\label{profile20}
As $s\uparrow1$, with $c=c(s)$, one has
\[
 \frac{(1-s)c^2}{K}\longrightarrow1,\qquad
 \frac{F_s(z/c)-s}{1-s}\longrightarrow (1-z)e^z
\]
locally uniformly in complex $z$ for the second limit.
For all sufficiently large $s<1$ there are nonreal points in
the open right half-plane at which $F_s$ takes a value in $(-1,1)$.
\end{theorem}
\begin{proof}
Retain the notation of Theorem~\ref{right20}.
The key estimate is
$\sum_j(cw_j)^{-2}=A/C^2\to0$ since $A=O(1+C)$.
Thus $P_s(z)=\prod_j E(z/(cw_j))\to1$ locally uniformly:
on each fixed disk eventually all arguments have modulus below
$1/2$ and the logarithms are bounded by twice the squared moduli.
On the negative real axis $0<P_s(-v)\le1$ for $v\ge0$.
Integrate the derivative product to get
\[
 \frac{(1-s)c^2}{K}=\int_0^\infty v e^{-v}P_s(-v)\dd v,\qquad
 \frac{c^2}{K}(F_s(z/c)-1)=-\int_0^z u e^u P_s(u)\dd u .
\]
Dominated convergence in the first and compact convergence
in the second give the limits, since $((1-z)e^z)'=-ze^z$.
In particular in curvature coordinates the spatial scaling
$\sqrt{(1-s)/K}$ is asymptotic to $1/c$.

Take $z_0=1+3\pi i/2$. Then $E(z_0)=-3\pi e/2$ and
$E'(z_0)\ne0$. By local convergence on a small circle in the
first quadrant, the scaled function assumes this same value
at some $z_s$ inside the circle for all $s$ sufficiently close
to one. Hence $F_s(z_s/c)=s-(1-s)3\pi e/2$ lies in $(-1,1)$.
This disproves global segment avoidance on the extended range.
The exterior construction in Section 3 only requires a disk
uniform on each compact parameter interval.
\end{proof}

\paragraph{Consequences for the first derivatives.}
Since $\mathbb E(S/c)^2=A/C^2\to0$,
$-Kb'\to1$ and $-Kh'/c=\mathbb E(1-S/c)_+\to1$.
For $j\ge1$,
\[
 -K w_j\delta_j'=\int_0^\infty e^{-v}
 \mathbb P\left(S/c\le1-v/(cw_j)\right)\dd v\longrightarrow1 .
\]
The convergence is uniform over positive indices by $cw_j\ge C$.
The same argument with weight $ve^{-v}$ gives
$K z^2W_s'(z)\to1$ uniformly for real $z\ge w_1$.
Integrating this relative estimate on each gap yields
\[
 K w_i w_{i+1}\frac{L_i'}{L_i}\longrightarrow1
 \qquad(i\ge1)
\]
uniformly, with index zero excluded. These estimates use
parameter-dependent scales and do not evaluate $c(s)$ itself.

\section{Rate of escape and the translated limit}
Put $H=-h(s)$, $T=\log(1/(1-s))$, $\alpha=3\pi/2$ and
$B=(T/\pi)^{2/3}$ for $s>0$. Write $w=w_1(s)$.
All limits in this section are as $s\uparrow1$.

\begin{theorem}[Escape scale and first correction]\label{escape21}
For a finite real constant $\gamma$,
\[
 c=\alpha\sqrt H+O(H^{-3/2}),\qquad
 T=\pi H^{3/2}+\tfrac32\log H+\gamma+O(H^{-1/2}).
\]
In particular $H=B+o(1)$, $K\sim(1-s)\alpha^2 B$ and
$b\sim-2\sqrt B/\alpha$.
\end{theorem}
\begin{proof}
By Theorems~\ref{right20} and \ref{profile20},
$H'=V(0)\sim c/K$ and $w'/H'=1-V(w)/V(0)\to1$ since $cw\to\infty$.
Thus $H\to\infty$ and $w\sim H$. Gap monotonicity and the
velocity bound $w_j'\le H'$ imply
\[
 w_j(0)+w-w_1(0)\le w_j(s)\le w_j(0)+H-H(0).
\]
In particular $w_j=Y_j+H+o(H)$ uniformly over $j\ge1$.

\paragraph{Extracting the linear exponential coefficient.}
For each fixed $s$, the differentiable negative-ray expansion
in Section 3 gives $F''(-X)/F'(-X)=\alpha\sqrt X+o(1)$:
differentiate $\log f$ and add $(\log f)''/(\log f)'$.
The derivative product therefore gives
\[
 c=\lim_{X\to\infty}\left[\alpha\sqrt X-
 \sum_{j\ge1}\left(\frac1{w_j}-\frac1{w_j+X}\right)\right].
\]
Take $H>1$. For $g_R(u)=(R+u^{2/3})^{-1}$ put
$e(R)=\lim_{N\to\infty}(\sum_{j=1}^N g_R(j)-\int_0^N g_R(u)\dd u)$.
The trapezoid error gives $e(R)=-1/(2R)+O(R^{-2})$ for $R\ge1$.
Indeed on $[0,1]$ the oscillation is at most $R^{-2}$,
and on the remaining intervals the errors sum to at most
$\int_1^\infty |g_R''|=|g_R'(1)|$ by convexity.
Now $\int_0^\infty(g_H-g_{H+X})=\alpha(\sqrt{H+X}-\sqrt H)$
by substituting $u=v^3$. Subtracting this model and taking
$X\to\infty$ at fixed $H$ gives exactly
\[
 c=\alpha\sqrt H-e(H)+
 \sum_{j\ge1}\frac{\delta_j}{(H+Y_j)w_j}.
\]
The subtracted differences are summably dominated by boundedness
of $\delta_j$ at fixed $s$. Since
$\sum(H+Y_j)^{-2}\sim\alpha/(2\sqrt H)$ by integral comparison,
the uniform estimate above gives $c\sim\alpha\sqrt H$ and
$\sigma^2=\sum w_j^{-2}\sim\alpha/(2\sqrt H)$.

\paragraph{The motion relative to the translation.}
With $M=KV(0)=\mathbb E(c-S)_+$ we have
$0\le M-c\le\sigma^2/c$. Uniformly for $x\ge w$,
\[
 0\le1-KxV(x)\le4\sigma^2/c^2+e^{-xc/2}
\]
by splitting at $S=c/2$. Thus
$-\dd\delta_j/\dd H=V(w_j)/V(0)\le C_1/(\sqrt H(H+Y_j))$
for large $H$, with a constant independent of $j$.
Integration from a fixed large $H_0$, using the fixed-parameter
tail at $H_0$, gives $|\delta_j|=O(Y_j^{-1/2})$ uniformly.
The formula for $c$ now gives $c=\alpha\sqrt H+O(H^{-1})$
by integral comparison. Substituting back yields
\[
 -\frac{\dd\delta_j}{\dd H}
 =\frac{1+O(H^{-1})}{\alpha\sqrt H(H+Y_j)},\qquad
 \delta_j=-\frac{2}{\alpha\sqrt{Y_j}}
 \arctan\sqrt{H/Y_j}+O(Y_j^{-1}).
\]
Indeed the integrated error is bounded by a constant times
$Y_j^{-1}\int_{H_0}^\infty R^{-3/2}\dd R$ and extension of the
main integral to zero costs $O(Y_j^{-1})$.

\paragraph{Two contributions of the same order.}
In the sum for $c$, replacing $w_j$ by $H+Y_j$ costs
$O(\sum Y_j^{-1}(H+Y_j)^{-3})=O(H^{-5/2})$.
The residual error contributes $O(\sum Y_j^{-1}(H+Y_j)^{-2})
=O(H^{-3/2})$. Replace the positive decreasing main summand
in absolute value by its integral, at cost $O(H^{-2})$ from
the first unit interval. With $x=u^{2/3}/H$ the signed integral is
\[
 -\frac{3}{\alpha H}\int_0^\infty
 \frac{\arctan(1/\sqrt x)}{(1+x)^2}\dd x=-\frac1{2H}.
\]
Here inversion $x\mapsto1/x$ preserves the weight and the paired
angles sum to $\pi/2$. This term cancels $-e(H)$, so
\[
 c=\alpha\sqrt H+O(H^{-3/2}).
\]

\paragraph{Conversion to the left limit.}
Integral comparison with the bounded residual now gives
$\sigma^2=\alpha/(2\sqrt H)+O(H^{-3/2})$.
Also $M-c\le\mathbb E S^4/c^3=O(H^{-5/2})$ by the fourth moment
estimate. Write $m_k=\sum_j(cw_j)^{-k}$ for $k\ge2$.
Then $m_2=\sigma^2/c^2=O(H^{-3/2})$ and
$m_3\le m_2/(cw)=O(H^{-3})$.
With the product of Theorem~\ref{profile20}, for $v\ge0$,
\[
 0\le-\log P_s(-v)\le m_2v^2/2,\qquad
 0\le m_2v^2/2+\log P_s(-v)\le m_3v^3/3 .
\]
These follow by integrating $x/(1+x)$.
Using $0\le e^{-u}-1+u\le u^2/2$ for $u\ge0$ in the
weighted integral gives
\[
 (1-s)c^2/K=1-3m_2+O(H^{-3}),\qquad
 \frac{\dd T}{\dd H}=\frac{K}{(1-s)M}
 =\alpha\sqrt H+\frac{3}{2H}+O(H^{-3/2}).
\]
Integration proves the assertion with a finite integration constant.
Inversion gives $H=B+O(B^{-1/2}\log B)$.
Finally $\dd b/\dd H=-\mathbb P(S<c)/M\sim-1/(\alpha\sqrt H)$,
giving the stated equivalent.
\end{proof}

\begin{theorem}[Return to the left endpoint]\label{return21}
In the leading-scale normalization,
\[
 -F_s(w+z)\longrightarrow F_{-1}(z)
\]
locally uniformly on the complex plane. Uniformly for $j\ge1$,
\[
 w_j=H+h(-1)+w_{j-1}(-1)+O(H^{-1/2}).
\]
More precisely, uniformly in the same range,
\[
 w_j-H-h(-1)-w_{j-1}(-1)=
 \frac{2}{\alpha\sqrt{Y_j}}\arctan\sqrt{Y_j/H}
 \left(1+O(H^{-1})\right).
\]
In particular $w_1-B\to h(-1)$.
For fixed $j\ge1$ the error in the displayed node formula
is asymptotic to $2/(\alpha\sqrt H)$.
\end{theorem}
\begin{proof}
The derivative estimate for $\delta_j$ shows that its limit
$\eta_j$ exists, with $|\eta_j|=O(Y_j^{-1/2})$ and
$0<\delta_j-\eta_j=O(H^{-1/2})$ uniformly, by integration
to infinity. For fixed $j$ that integral is asymptotic to
$2/(\alpha\sqrt H)$. Thus $q_k=w_{k+1}-w$ tends to
$p_k=Y_{k+1}+\eta_{k+1}-1-\eta_1$ for each $k\ge1$.
Moreover $q_k\ge w_{k+1}(0)-w_1(0)>0$ by gap monotonicity,
so $\sum q_k^{-2}$ is uniformly bounded.

Put $G_s(z)=-F_s(w+z)$. By translating the derivative product,
\[
 G_s'(z)=-a_s z e^{d_s z}E(-z/w)\prod_{k\ge1}E(z/q_k)
\]
with $a_s>0$ and $d_s$ real. This follows also by Hadamard
factorization since the order is below two.
The product converges locally uniformly to $\prod E(z/p_k)$
by the summable bound. The integrals of $|G_s'|$ on $[-w,0]$
and $[0,q_1]$ both equal two. On both intervals the product
lies between zero and one. On a fixed short subinterval on
each side of zero away from the endpoints and zero it is
uniformly bounded below. Thus $d_s$ stays bounded. Indeed
if $d_s\to+\infty$, after division by $a_s$ the left integral
is at most $1/d_s^2$ and the right diverges, and conversely
for $d_s\to-\infty$. The right integral now bounds $a_s$
above and away from zero since $q_1$ stays bounded.

Along any convergent subsequence of these two coefficients
we obtain a locally uniform limit $G$ with $G(0)=1$ and
successive simple critical points $0,p_1,p_2,\ldots$ with
alternating values. No mass escapes on the negative axis:
for $0\le v\le w$ the factor $E(-v/q_1)$ alone need not
dominate the linear exponential, but for any fixed $N$
the first $N$ positive zeros give
\[
 |G_s'(-v)|\le C_N v(1+v)^N
 \exp\{v(|d_s|-\textstyle\sum_{k=1}^N1/q_k)\}.
\]
Since $p_k\sim k^{2/3}$, choose $N$ so that the exponent is
at most $-v$ eventually. Dominated convergence, extending the
integrand by zero past $w$, gives $G(-\infty)=-1$.
Also $G+1$ is LP as the nonzero locally uniform limit of
$G_s+s$, by translation and sign reversal of $F_s-s$.
The same augmented-sequence uniqueness as in Section 2
identifies $G=F_{-1}$, since $p_k/Y_k\to1$ fixes dilation.
This identifies every subsequential limit.
Finally $p_k-Y_k\to-1-\eta_1=-h(-1)$, so $1+\eta_1=h(-1)$ and
$Y_j+\eta_j=w_{j-1}(-1)+h(-1)$ also for $j=1$.
For the relative estimate, integrate the formula for
$-\dd\delta_j/\dd H$ from $H$ to infinity. The relative error
is bounded throughout by a constant times $H^{-1}$ and the
positive main term integrates to
$2\arctan\sqrt{Y_j/H}/(\alpha\sqrt{Y_j})$. This gives the
claimed uniform estimate and the fixed-index equivalent.

If $Y_j/H\to x\in[0,\infty)$, the error scaled
by $\sqrt H$ tends to $2\arctan\sqrt x/(\alpha\sqrt x)$, interpreted
continuously at zero. It tends to zero when $Y_j/H\to\infty$.
\end{proof}

\section{Matching the two ends}\label{match22}
We give a second proof of the return limit, using a derivative
at a point between the two centers in place of compactness of
the translated exponential coefficients. This also fixes the
constant left open by Theorem~\ref{escape21}.

\begin{theorem}[Connection constant]\label{constant22}
In the normalization $Y_j=j^{2/3}$,
\[
 \gamma=\log(8\alpha)=\log(12\pi),\qquad
 1-s=\frac{e^{-\pi H^{3/2}}}{12\pi H^{3/2}}
 (1+O(H^{-1/2})).
\]
Consequently, writing $h_*=h(-1)$, we have
\[
 w_1=B+h_*+
 \frac{2-\tfrac32\log B-\log(12\pi)}{\alpha\sqrt B}
 +O(B^{-1}).
\]
\end{theorem}
\begin{proof}
Use only Theorem~\ref{escape21} and its proof to start.
Write $r_j=w_j-H=Y_j+\delta_j$ and $D_H(z)=-F_s'(H+z)$.
For $R_0\le X<H$, with $R_0$ a sufficiently large absolute
constant, the derivative product gives
\[
 J_H(X):=\frac{D_H'(-X)}{D_H(-X)}-\frac1{H-X}
 =\alpha\sqrt X-e(X)+
 \sum_{j\ge1}\frac{\delta_j}{(X+Y_j)(X+r_j)} .
\]
Indeed add $\sum(1/w_j-1/(X+r_j))$ to the formula for $c$,
then use the same integral subtraction with $X$ replacing $H$.
The singular term has been removed exactly.

The bounds $|\delta_j|\le C Y_j^{-1/2}$ and
$\delta_j=-2\arctan\sqrt{H/Y_j}/(\alpha\sqrt{Y_j})+O(Y_j^{-1})$
are uniform. The sum-to-integral estimates in the proof of
Theorem~\ref{escape21} apply with $X$ in the denominators,
keeping $H$ in the angle. In detail, the denominator replacement
costs $O(X^{-5/2})$, the residual error $O(X^{-3/2})$, and
the decreasing integrand on the first unit interval has integral
$O(X^{-2})$ since the angle is bounded. Thus the sum equals
\[
 -\frac3{\alpha X}\int_0^\infty
 \frac{\arctan(\sqrt{H/X}/\sqrt u)}{(1+u)^2}\dd u+O(X^{-3/2})
 =-\frac1{X(1+\sqrt{X/H})}+O(X^{-3/2}).
\]
For $a>0$ the integral with angle $\arctan(a/\sqrt u)$
is $\pi a/(2(1+a))$: put $u=v^2$, integrate by parts
using $v^2/(1+v^2)$, then integrate
$av^2/((1+v^2)(a^2+v^2))$ by partial fractions
and use continuity at $a=1$.

Since $D_H(-X)/(H-X)$ tends to $K$ at $H$, integrating
$J_H$ gives, uniformly for $R_0\le R<H$,
\begin{align*}
 \log D_H(-R)
 &=\log K+\log(H-R)+\pi(H^{3/2}-R^{3/2})\\
 &\quad-\tfrac12\log(H/R)+
 2\log\frac{2}{1+\sqrt{R/H}}+O(R^{-1/2}).
\end{align*}
Here the error is integrated only from $R$ to $H$.
Theorem~\ref{escape21} and its proof give
$\log K=-\pi H^{3/2}-\tfrac12\log H+2\log\alpha-\gamma
+O(H^{-1/2})$.
Hence $0<D_H(-R)\le C\sqrt R\,e^{-\pi R^{3/2}}$ on this
range, with a positive lower bound at fixed $R$ as $H\to\infty$.

\paragraph{Identification from a fixed point.}
Independently of the first return proof, integration of
$-\dd\delta_j/\dd H$ in Theorem~\ref{escape21} gives
$r_j\to r_j^*=Y_j+O(Y_j^{-1/2})$ for each $j$,
with strictly positive limiting gaps by monotonicity.
Fix $R=R_0$. The normalized derivative has the product
\[
 \frac{D_H(-R+z)}{D_H(-R)}
 =e^{z(J_H(R)+1/(H-R))}E(-z/(H-R))
 \prod_{j\ge1} E(z/(R+r_j)).
\]
Its exponential coefficient converges by dominated convergence
in the exact sum for $J_H(R)$, and the product converges
on compact sets by the summable squared reciprocals.
Extract a subsequence of the positive bounded amplitudes at
$-R$. Integrating gives a locally uniform limit $G$ of
$-F_s(H+z)$ since the first maximum at $r_1$ has value one.
The preceding integrable bound gives $G(-\infty)=-1$:
integrate from $-H$, where the value is $-1$, and extend
the derivative by zero to the left for this real integral.
The product gives precisely the simple critical points $r_j^*$,
with alternating values, and $G+1$ is LP by closure.
By the uniqueness in Section 2 and $r_j^*/Y_j\to1$,
$G(z)=F_{-1}(z-r_1^*)$. Comparing
$r_j^*=r_1^*+w_{j-1}(-1)$ with $Y_j+o(1)$ yields
$r_1^*=h_*$. This proves the return limit without the
two-area compactness argument. Every subsequence gives the same limit.

\paragraph{Matching amplitudes.}
First let $H\to\infty$ at fixed $R$ in the integrated estimate.
Then as $R\to\infty$ we obtain
\[
 \log F_{-1}'(-h_*-R)
 =-\pi R^{3/2}+\tfrac12\log R+\log(4\alpha^2)-\gamma
 +O(R^{-1/2}).
\]
Section 3 applied at the single parameter $-1$ gives the
same expansion with constant $\log(\alpha/2)$, by
differentiating the logarithm and using the amplitude $1/2$.
Equating constants proves the claim. The factor four comes
from integrating the varying angle, which cannot be frozen at
either end. Finally invert the formula for $T$ at $B$ by
Taylor expansion and use the uniform relative estimate of
Theorem~\ref{return21} at $j=1$.
\end{proof}

\section{Iteration at consecutive critical points}
The translated family at a finite parameter still has the old
critical point on the negative axis. Thus the shift is not a
self-map of the original one-sided family. We retain that
point and normalize the next gap to one. For functions with
a maximum of value one at zero, successive alternating critical
values and first positive critical point at one, define
\[
 (\mathcal R f)(z)=-f(1+(\xi_2-1)z),
\]
where $\xi_2$ is the second positive critical point of $f$.
We apply this only to the functions below and their limits.

\begin{theorem}[Uniform iteration limit]\label{iterate22}
With $L_k=w_{k+1}-w_k$ and
$U_{s,k}(z)=(-1)^kF_s(w_k+L_kz)$, we have
$\mathcal R U_{s,k}=U_{s,k+1}$ and, locally uniformly in $z$,
\[
 \lim_{s\uparrow1}U_{s,k}=U_{-1,k-1}\quad(k\ge1\text{ fixed}),
 \qquad
 \lim_{k\to\infty}U_{s,k}=\cos(\pi z)
 \quad\text{uniformly for }-1\le s<1.
\]
The cosine is fixed by $\mathcal R$. In particular both iterated
limits for $k\ge1$ agree, as does every joint limit with
$k\to\infty$ and $s\uparrow1$.
\end{theorem}
\begin{proof}
The operation follows by substitution, and the fixed-index
limit follows from Theorem~\ref{return21} by translation and
dilation. For $i\ge1$ the gap sign law and the return limit give
\[
 L_i(-1)\le L_i(s)\le L_{i-1}(-1).
\]
At $-1$ the expansion in Section 3 gives
$L_i(-1)\sim(2/3)i^{-1/3}$. Thus this equivalent holds
uniformly for all parameters, and $L_i(s)$ is bounded above
and below by positive multiples of $i^{-1/3}$ for $i\ge1$.
Only a positive lower bound is needed for $L_0$.

Write $x_n=(w_{k+n}-w_k)/L_k$ for $n\ge-k$.
For each fixed integer $n$, $x_n\to n$ uniformly.
For $k\ge2$ and $n>0$, summing the gap bounds gives
$x_n\ge C n(k/(k+n))^{1/3}\ge C' n^{2/3}$.
For $-k\le n<0$ they give $|x_n|\ge C''|n|$,
including the last gap to the original zero.
Consequently the product
\[
 P_{s,k}(z)=\prod_{n\ge-k,\ n\ne0} E(z/x_n)
 \longrightarrow\prod_{n=1}^\infty(1-z^2/n^2)
 =\frac{\sin\pi z}{\pi z}
\]
converges locally uniformly in $z$, uniformly in $s$,
by the squared reciprocal tail bound and Euler's sine product.

By factorization $U_{s,k}'=-a z e^{dz}P_{s,k}(z)$ with
$a>0$ and real $d$. The absolute integrals on $[x_{-1},0]$
and $[0,1]$ equal two. The products are bounded on both
intervals and uniformly positive on fixed inner subintervals
for large $k$. Thus $d$ stays bounded, since divergence to
either sign forces the ratio of the two integrals to zero
or infinity. The right integral bounds $a$ above and away
from zero. Along any sequence $k\to\infty$ and arbitrary
parameters take convergent subsequences of $a,d$. Equality
of the limiting areas implies
\[
 \int_0^1(e^{dz}-e^{-dz})\sin(\pi z)\dd z=0,
\]
so the limiting $d$ vanishes. The right area now forces
$a\to\pi^2$. Integrating from $U_{s,k}(0)=1$ gives the
cosine limit, with uniformity by the arbitrary sequence argument.
Direct substitution proves the fixed point assertion.
\end{proof}

\section{Uniform correction and transition near the endpoint}
\label{rate23}
Use $H=-h(s)$, $H_+=\max(H,0)$, $\alpha=3\pi/2$,
$Y=k^{2/3}$ and define
\[
 \widehat b(s)=b(s)+2\sqrt{H_+}/\alpha,\qquad
 P(q)=\frac{2}{3\alpha}\int_0^q\frac{\dd v}{\sqrt v(1+v)^3}.
\]
Put $C(z)=\cos(\pi z)$, $Z=z(1-z)$ and
\[
 A=-Z/6,\quad B=Z(z+4)/54,\qquad
 \Psi=C'A,\quad \Phi=C'B+\tfrac12 C''A^2 .
\]

\begin{theorem}[Uniform expansion]\label{corr23}
Uniformly over $-1\le s<1$, on each compact subset of the complex plane,
\begin{align*}
 U_{s,k}(z)&=C(z)+\frac{\Psi(z)}k+
 \frac{\Phi(z)-C'(z)Z P(H_+/Y)}{k^2}\\
 &\quad+\frac{2 C'(z)Z}{3k^{7/3}}\,\widehat b(s)+O(k^{-3}).
\end{align*}
The remainder can be differentiated any fixed number of times
in $z$ on compact sets. Moreover
\[
 P(0)=0,\quad P(\infty)=1/6,\qquad
 \widehat b(s)=b(-1)+O(H^{-3/2})\quad(s\uparrow1).
\]
In particular $kU_{s,k}(1/2)\to\pi/24$ uniformly.
\end{theorem}

\begin{proof}
We first compute the correction at the left endpoint.
Write $b_*=b(-1)$. At the single parameter $-1$ take the inverse
$g$ of $\phi/\pi$ near the large positive ray in Section 3.
There $F_{-1}(g(t))=\cos(\pi t)$ and
\[
 g(t)=t^{2/3}-h(-1)+b_*t^{-2/3}+O(t^{-4/3}).
\]
To justify differentiation, rescale the phase as
$\phi(k^{2/3}u)/(\pi k)$ on a small disk about one.
It converges with derivatives to $u^{3/2}$. A smaller fixed
disk about one in the target has a unique inverse there by
Rouch\'e's theorem. Substitution of the expansion and the derivative
bound away from zero give the indicated error uniformly on that
disk after rescaling. Cauchy estimates give a factor $k^{-1}$
per derivative of the error in the original variable.

Set $p=2/3$, $a=g''(k)/(2g'(k))$, $d=g'''(k)/(6g'(k))$.
Then
\[
 a=-1/(6k)+p b_* k^{-7/3}+O(k^{-3}),\qquad
 d=2/(27k^2)+O(k^{-3}).
\]
For bounded $z$ solve
$g(k+u)=g(k)+z(g(k+1)-g(k))$. Dividing the increments by
$g'(k)$ gives $u+a u^2+d u^3=z(1+a+d)+O(k^{-3})$.
The exact normalized increment converges to the identity
with its derivative on bounded disks, so substitution gives
\[
 u=z+A/k+B/k^2+p b_* Z k^{-7/3}+O(k^{-3}).
\]
Taking $C(u)$ gives the reference expansion since $H(-1)<0$.
Indeed $h(-1)=2^{2/3}h(0)>h(0)$ by doubling and strict order.

\paragraph{A normalized variation identity.}
In this proof $x=w_k(s)$ and $L=L_k(s)$. The first variation
and the node velocities give exactly
\[
 \partial_s U_{s,k}(z)=U_{s,k}'(z)
 \frac{W_s(x)+z(W_s(x+L)-W_s(x))-W_s(x+Lz)}{L}.
\]
The prime on $U$ is spatial. By the gap bounds of
Theorem~\ref{iterate22} and the differentiable reference expansion,
$L=p k^{-1/3}(1+O(k^{-1}))$. Also
$x=Y+H+O(Y^{-1/2})$ by Theorem~\ref{escape21} and its proof
for large $H$, and by Section 3 on the remaining compact interval.
In particular $x$ is comparable to $Y+H_+$ and $L/x=O(k^{-1})$.

Use $H$ as time, starting at $H_0=-h(-1)<0$.
Write $M=K V(0)$, $D(v)=\mathbb P(S\le v)$ as before,
and $\rho(H)=D(c)/M=-\dd b/\dd H$. Since $\dd s/\dd H=K/M$,
Taylor expansion of $W_s$ on a bounded $z$ disk yields
\[
 \partial_H U_{s,k}=U_{s,k}'\left[
 -Z\,\frac{L}{2M}\int_0^\infty t^2e^{-xt}D(c-t)\dd t
 +O\left(\frac{L^2}{M x^4}\right)\right].
\]
Indeed $\Re(x+Lz)\ge x/2$ eventually and the third spatial
derivative of $KW_s$ there is bounded by $96/x^4$.
All bounds below are independent of the upper limit in $H$.

\paragraph{Uniform control of the density.}
We have $M^{-1}=O((1+H_+)^{-1/2})$ and
\[
 \rho(H)=1/(\alpha\sqrt H)+O(H^{-5/2})\qquad(H\to\infty).
\]
This follows from $M-c=O(H^{-5/2})$, the expansion of $c$,
and $1-D(c)\le\mathbb E S^4/c^4=O(H^{-3})$.
Thus $\widehat b$ is bounded, has a limit at infinity, and
$\rho(H)-{\bf1}_{H>0}/(\alpha\sqrt{H_+})$ (second term
defined as zero for $H\le0$) is integrable with finite absolute
first moment.

For large $H$ the density of $S$ at $v\ge c/2$ is $O(H^{-2})$.
In fact write $S=(E_1-1)/w_1+S_2$ with independent remainder.
Conditioning on $S_2$ bounds the density by
$w_1(e^{-cw_1/4}+\mathbb P(S_2>c/4))$.
The fourth moment bound also applies to $S_2$ with variance
at most $\sigma^2$, giving the claim. Consequently
\[
 \left|\int_0^\infty t^2 e^{-xt}(D(c-t)-D(c))\dd t\right|
 \le C_1(1+H_+)^{-2}x^{-4}.
\]
For large $H$ split at $c/2$, using the density on the first
part and exponential decay on the second ($x\ge w_1\sim H$).
On bounded parameter intervals use the density bound $w_1$.

\paragraph{Integration.}
By Theorem~\ref{iterate22} and Cauchy estimates, $U_{s,k}'$
is uniformly bounded on each disk for large $k$.
The integral of $L^2/(Mx^4)$ over all time is
$O(k^{-2/3}Y^{-7/2})=O(k^{-3})$.
The integrated density error is $O(k^{-1/3}Y^{-4})=O(k^{-3})$.
The leading term has total absolute weight
\[
 \int_{H_0}^\infty L\rho(H)x^{-3}\dd H
 =O(k^{-1/3}Y^{-5/2})=O(k^{-2}).
\]
Hence $U_{s,k}-U_{-1,k}=O(k^{-2})$ on every disk.
By Cauchy estimates and the reference expansion,
$U_{s,k}'=C'+O(k^{-1})$, so replacing $U_{s,k}'$ by $C'$
costs $O(k^{-3})$ after integration. The same is true of
replacing $L$ by $p k^{-1/3}$ and $x$ by $Y+H_+$:
for $H\ge0$ the relative error is $O(Y^{-3/2})$,
and for $H<0$ the integrated denominator error is
$O(k^{-1/3}Y^{-4})$. It follows that
\[
 U_{s,k}-U_{-1,k}=-C' Z p k^{-7/3}
 \int_{H_0}^H\frac{\rho(v)}{(1+v_+/Y)^3}\dd v+O(k^{-3}).
\]
The part $1/(\alpha\sqrt v)$ on $v>0$ gives
$-C' Z P(H_+/Y)/k^2$. In the remaining signed integral,
replace the weight by one at cost $O(Y^{-1})$ inside the
integral, by the first moment bound and
$1-(1+v_+/Y)^{-3}\le3v_+/Y$.
The unweighted remainder is $b_*-\widehat b(s)$.
Combining with the reference proves the expansion.

\paragraph{Endpoint consistency.}
Substitution $v=\tan^2\theta$ gives $P(\infty)=1/6$.
Let $s\uparrow1$ at each fixed large $k$ using the uniform
bound. By Theorem~\ref{iterate22} the result is $U_{-1,k-1}$.
Re-expanding the reference at $k-1$ adds $\Psi$ to the
second coefficient, precisely $-C'Z/6$. At order $k^{-7/3}$
the coefficient is unchanged, forcing $\widehat b(\infty)=b_*$
by evaluation at $z=1/2$ and passage to large $k$.
Integration of the density remainder gives the claimed rate.
\end{proof}

\paragraph{Which terms are universal?}
For fixed $s$, $P(q)=4\sqrt q/(3\alpha)+O(q^{3/2})$ near zero,
so the coefficient at $k^{-7/3}$ after expanding the transition
term is $2 C' Z b(s)/3$. The first correction is universal.
The second is universal on compact parameter intervals, but
not over the full range. If $H_+/Y\to q\in[0,\infty]$,
the second coefficient tends to $\Phi-C'ZP(q)$.
For example, at the midpoint
\[
 k^2\left(U_{s,k}(1/2)-\frac{\pi}{24k}\right)
 \longrightarrow -\frac{\pi}{48}+\frac{\pi}{4}P(q).
\]
The limits at zero and infinity are opposite. The scale
$H\asymp k^{2/3}$ corresponds to $\log(1/(1-s))\asymp k$
by Theorem~\ref{constant22}.

\begin{theorem}[A moving midpoint threshold]\label{threshold23}
For all sufficiently large integers $k$ there is exactly one
$s_k\in(-1,1)$ such that $U_{s_k,k}(1/2)=\pi/(24k)$.
Let $q_*>0$ be the unique solution of $P(q_*)=1/12$. Then
\[
 \frac{H(s_k)}{k^{2/3}}=
 q_*+\frac{2b(-1)}{3P'(q_*)}k^{-1/3}+O(k^{-2/3}),
 \qquad
 \lim_{k\to\infty}\frac{\log(1/(1-s_k))}{k}
 =\pi q_*^{3/2}.
\]
\end{theorem}
\begin{proof}
For every real $0<z<1$, $U_{s,k}'(z)<0$ by the alternating
critical values and absence of internal critical points.
The chord of the strictly concave $W_s$ is strictly below
its graph. Thus the normalized variation identity gives
$\partial_s U_{s,k}(z)>0$. The two opposite midpoint limits
prove existence by continuity and uniqueness follows from this
strict sign. More precisely, any fixed positive $q$ can be
realized by $H=qY$ for large $k$. Bracketing $q_*$ by two
such values proves $q_k=H(s_k)/Y\to q_*$. The midpoint equation
now reads
\[
 P(q_k)-P(q_*)=\tfrac23\widehat b(s_k) k^{-1/3}+O(k^{-1}).
\]
Use $\widehat b(s_k)=b(-1)+O(k^{-1})$, invert at the positive
derivative, then apply Theorem~\ref{constant22}.
\end{proof}
For orientation $q_*\simeq0.105615$ and $\pi q_*^{3/2}\simeq0.107829$.
These approximations use $\theta=\arctan\sqrt q$ and
$36\pi P(q)=12\theta+8\sin(2\theta)+\sin(4\theta)$.
Theorem~\ref{all24} below removes the large-index restriction.

\section{Every positive index and the inverse observation}
\label{finite24}
Write $m_k(s)=U_{s,k}(1/2)$, $m_j^*=m_j(-1)$ and $D=\pi/24$
in this section. The results here use the certified reference
chart and curvature bounds, in addition to the analytic results.

\begin{theorem}[All-index midpoint test]\label{all24}
For every integer $k\ge1$ the map $m_k$ increases strictly
from $m_k^*$ to the excluded limit $m_{k-1}^*$, and
\[
 m_k^*<D/k<m_{k-1}^*.
\]
Thus the threshold of Theorem~\ref{threshold23} exists uniquely
in $(0,1)$ starting at $k=1$. For $k\ge2$ one has the finite bounds
\[
 -\frac{D}{k(k+1)}<m_k(s)-D/k<\frac{D}{k(k-1)} .
\]
For $k=1$ the difference lies between $-0.062$ and $0.00138$.
\end{theorem}

\begin{proof}
The range statement follows from the normalized variation and
the return theorem. We prove $D/(j+1)<m_j^*<D/j$ for $j\ge1$
and the lower inequality at zero.

\paragraph{Continuous phase.}
Let $g_s(t)$ denote the increasing position with
$F_s(g_s(t))=\cos(\pi t)$ in the gap of index $\lfloor t\rfloor$,
including $g_s(j)=w_j(s)$. It is analytic with positive derivative
at positive integers by quadratic contact. Write $g=g_{-1}$,
$p=2/3$, $a=2^p$. The flow $X$ from $-1$ to zero and doubling give
\[
 g(2t)=a g_0(t)=a X(g(t)).
\]
Indeed the flow preserves each value and each gap, and doubling
splits every gap into two. The endpoint flow follows by continuity
of the velocity and its derivatives on compact intervals.
For $t>0$, $t^p-h(-1)\le g(t)\le t^p$: the residual iteration
of the uniform high-order remainder section applies verbatim
at real $t$, since the phase expansion gives a bounded residual
at $2^nt$ and $\partial_s g_s(t)=W_s(g_s(t))$.
Explicitly $g_0(t)-t^p+h(0)$ equals
$\sum_{n\ge1}a^{-n}\int_{-1}^0 V_s(g_s(2^nt))\dd s$,
between zero and $h(0)$. The same bounds for $g$ follow by dilation.

Set $q(t)=-g''(t)/g'(t)$. Differentiation gives
\[
 g'(t)=\frac{2g'(2t)}{aX'(g(t))},\qquad
 q(t)=2q(2t)+(\log X')'(g(t))g'(t).
\]
For $x>0$, $1\le X'(x)\le\exp(1/(8.47x^2))$, since
$W_s'(y)\le1/(K_sy^2)$, $K_s\ge8.47$ and $X_s(x)\ge x$
over this time interval. Also
\[
 0\le-(\log X')'(x)
 \le \frac{2\exp(1/(8.47x^2))}{8.47 x^3}
\]
by differentiating the flow integral and bounding $-W_s''(y)$
by $2/(K_sy^3)$. Iterate to infinity using the differentiable
reference expansion from Theorem~\ref{corr23}. We obtain
$g'(t)\le pt^{-1/3}$ and $q(t)\le1/(3t)$. For $t\ge1$,
$g(t)\ge0.59t^p$ gives
\[
 g'(t)\ge pt^{-1/3}
 \exp\left(-\frac{1}{8.47(0.59)^2(1-2^{-4/3})}\right)
 >0.3t^{-1/3}.
\]
For $t\ge125$, $g(t)\ge d t^p$ with $d=1-0.41/25$.
Summing the bound on the logarithmic derivatives gives
\[
 0\le\frac1{3t}-q(t)\le
 \frac{2p\exp(1/(8.47(25d)^2))}
 {8.47 d^3(1-2^{-4/3})}t^{-7/3}<0.28t^{-7/3}.
\]

\paragraph{The tail.}
For integer $j\ge125$ put $m=j+1/2$ and define $e$ by
$g(m-e)=(g(j)+g(j+1))/2$. Then $m_j^*=\sin(\pi e)$.
Since $q>0$, $e>0$. Since $q\le\mu=1/(3j)$, the ratio
$g'(j+u)/\exp(-\mu u)$ is nondecreasing. Normalizing both
densities on $[0,1]$ therefore places the median of the first
at least as far right as that of the second (split at their
single crossing). Hence
$e\le\log\cosh(\mu/2)/\mu\le1/(24j)$.
For $0<v\le1/2$ the average of $q$ over $[m-v,m+v]$ is
at least $\lambda=1/(3m)-0.28j^{-7/3}$ by convexity of $1/t$.
Thus $g'(m-v)-g'(m+v)\ge2v\lambda g'(m)e^{-\mu/2}$.
Integration yields
\[
 2e\,g'(m)e^{\mu e}\ge2\int_{m-e}^m g'(t)\dd t
 \ge\lambda g'(m)e^{-\mu/2}/4 .
\]
Here $3j\lambda\ge1-0.668/j$ since $j^{1/3}\ge5$.
Using $e^{-\mu(1/2+e)}\ge1-0.168/j$ and
$\sin(\pi e)\ge\pi e(1-\pi^2 e^2/6)$ gives
$m_j^*\ge(D/j)(1-0.84/j)>D/(j+1)$.
The strict upper bound follows from $\sin(\pi e)<\pi e$.

\paragraph{Finite phase certificates.}
The comparison inequality before the reference panel test
bounds $|B(v)-g_0(v/\pi)|$ by $2.9\cdot10^{-10}$ at every
real $v>0$: the contour bound was for every real $x>0$,
so take $x=g_0(v/\pi)$. At zero use the exact value.
Thus $g(t)/a$ is enclosed by the reference chart at $\pi t/2$.
For $0\le j\le124$ bracket $e$ by bisection in $[0,1/2]$,
comparing the enclosure at $j+1/2-e$ with the average of
the two endpoint boxes. If boxes overlap try the two quarter points and keep the inner half only if both comparisons are strict in the required directions. Otherwise retain the last
strict bracket and stop. The file \texttt{check24.py} uses the
integer interval operations of the reference calculation,
at most 32 splits, then outward sine bounds. It verifies
$m_j^*<0.14$ and the following lower margins:
\[
 \min_{0\le j\le124}(m_j^*-D/(j+1))>0.00000338,\qquad
 \min_{1\le j\le124}(D/j-m_j^*)>0.00000496 .
\]
Thus $m_0^*\in[0.132272138253,0.132272149854]$ and
$m_1^*\in[0.069006178281,0.069006201633]$.
These inverse phase evaluations use no truncation of the correction
expansion. Finally $g_0(t)=g(2t)/a$ gives
$-g_0''(t)/g_0'(t)=2q(2t)\le1/(3t)$ everywhere on $t>0$.
The same exponential median comparison gives $m_k(0)<D/k$
for every $k\ge1$ (a nonpositive median offset already suffices).
This puts the threshold strictly above zero. For $1\le k\le124$
the accompanying inverse table also encloses $m_k(0)$ directly,
using $B(\pi t)$ in the same bisection. Substitution gives
the stated error bounds.
\end{proof}

\begin{theorem}[One midpoint with bounded error]\label{inv24}
For $k\ge1$ the derivative satisfies
\[
 m_k'(s)\ge 10^{-17}(k+1)^{-7/3}\qquad(-1\le s<1)
\]
with the inward derivative at $-1$. For an observation $y$
with absolute error at most $\epsilon$, intersect
$[y-\epsilon,y+\epsilon]$ with $[m_k^*,m_{k-1}^*)$ and
apply the increasing inverse. This gives exactly the compatible
parameters, with diameter at most
$\min(2,2\cdot10^{17}(k+1)^{7/3}\epsilon)$ when nonempty.
The constant is conservative. On any fixed compact parameter
interval the sharper asymptotic is
\[
 k^{7/3}m_k'(s)\longrightarrow \frac{\pi}{6}(-b'(s))
\]
uniformly, so the exponent of the inverse sensitivity is sharp.
\end{theorem}
\begin{proof}
Write $w=w_1(s)$, $x=w_k(s)$, $y_1=w_{k+1}(s)$, $L=y_1-x$.
The density $-U_{s,k}'$ is positive and log concave inside
the gap, by differentiating the derivative product twice
in the logarithm. On at least one half it is at most its
midpoint value by the tangent bound. The two half integrals
are $1\pm m_k(s)$, so $-U_{s,k}'(1/2)\ge2(1-0.14)$.
The magnitude of the chord defect at the midpoint is exactly
\[
 \tfrac12\int_0^\infty e^{-xu}(1-e^{-Lu/2})^2r_s(u)\dd u
 \ge\frac{L^2 e^{-1/72}}{24\cdot72^4 K_s y_1^3}.
\]
Indeed use $1-e^{-v}\ge v e^{-v}$ and integrate up to
$1/(72y_1)$ with the density bound from Theorem~\ref{right20}.
That bound holds also for negative parameters by the same
fourth moment argument and $c>0$ from the third logarithmic
derivative, including the double zeros at $-1$.
The normalized variation divides this defect by $L$.
Gap monotonicity and the preceding bound on $g'$ give
$L\ge0.3(k+1)^{-1/3}$.

We record details to make the constant independent of $s$.
The LP product for $F_{-1}+1$ has double zeros at the odd
critical points and order below two, hence
$K_s\le K_{-1}=4\sum_{j\ {\rm odd}}g(j)^{-2}<46$
using $g(j)\ge0.59 j^{2/3}$ and $\sum j^{-4/3}\le4$.
We claim $K_s w^3\le2\cdot10^6$. For $w<4$ this follows immediately from $K_s<46$. For $w\ge4$, $s>0$.
Subtract the finite-part formula for $c(0)$ from that for
$c(s)$ in Theorem~\ref{escape21}. All summand differences
are nonnegative. Retaining $j\le(w/2)^{3/2}$ and using
$w_j(0)\le j^{2/3}$ gives
$c(s)\ge\lfloor(w/2)^{3/2}\rfloor/w>0.17\sqrt w$.
Also $w_j(s)\ge w+w_j(0)-w_1(0)\ge w/2+j^{2/3}$,
so $\sum w_j^{-2}\le4/\sqrt w$ by integral comparison.
On $[w/100,w/50]$ the inequality $\log E(v)\ge-v^2$
for $0\le v\le1/2$ yields
$|F_s'(u)|\ge K_s u\exp(w^{3/2}/1250)$.
The first gap integral is two, giving
$K_s w^3\le(40000/3)w\exp(-w^{3/2}/1250)<2\cdot10^6$
by maximization. The gap comparison in Theorem~\ref{iterate22}
gives $y_1\le w+g(k)\le w+k^{2/3}$. Thus
$K_s y_1^3\le16\cdot10^6(k+1)^2$.
Combining the inequalities proves the asserted lower bound.
The inverse estimate follows by integration.
Finally on compact intervals the chord integral is
$L^2(r_s(0)+o(1))/(4x^3)$ by scaling $u=v/x$ and dominated
convergence using continuity and the uniform density bound.
Use $r_s(0)=-b'(s)$, $-U_{s,k}'(1/2)\to\pi$,
$L\sim(2/3)k^{-1/3}$ and $x\sim k^{2/3}$.
\end{proof}

\paragraph{A decision without numerical inversion.}
The sign of $s-s_k$ is certified whenever the observation
interval lies strictly on one side of $D/k$. The full inverse
interval requires evaluations of $m_k$ at trial parameters.
The reference chart certifies the range endpoints, not an
arbitrary-parameter solver.

\section{Point design and recovery in one normalized gap}\label{design25}
The observation here is a value of $U_{s,k}$ at a chosen
real fraction $z$ of one known gap index $k\ge1$. The observer
does not receive the raw gap length or its endpoints.
Write $f=-\partial_z U_{s,k}$, $S_k=\partial_s U_{s,k}$,
$x=w_k(s)$, $L=L_k(s)$, and set
\[
 A(z)=\{W_s(x+Lz)-(1-z)W_s(x)-zW_s(x+L)\}/L.
\]
Thus $S_k=fA$ and $f,A$ are positive on $(0,1)$.
Use $Z=z(1-z)$ and $G(z,v)=\min(z,v)-zv$.

\begin{theorem}[Finite improvement and spatial optimum]\label{design25a}
For every $k\ge1$ and $-1\le s<1$,
\[
 m_k'(s)\ge 2\cdot10^{-4}(k+1)^{-7/3}.
\]
Thus the compatible diameter in Theorem~\ref{inv24} is at most
$\min(2,10^4(k+1)^{7/3}\epsilon)$.
There is a unique maximizer $z_k(s)$ of $S_k$ on $[0,1]$.
With $q=H_+/k^{2/3}$, $N=\pi^2+8$ and
$J(q)=1/3+\pi^2/24-2/(3(1+q))$, uniformly in $s$,
\[
 z_k(s)=\tfrac12+\frac{J(q)}{Nk}+O(k^{-5/3}),\qquad
 \frac{S_k(s,z_k(s))}{m_k'(s)}
 =1+\frac{J(q)^2}{2Nk^2}+O(k^{-8/3}).
\]
Here and below $S_k(s,z)$ displays both arguments.
\end{theorem}
\begin{proof}
The Green kernel for the negative second derivative gives
\[
 A(z)= L\int_0^1G(z,v)\int_0^\infty
 u^2e^{-(x+vL+h)u}Q_s(u)\dd u\,\dd v .
\]
The inner expression increases with $s$: $x+vL+h$ interpolates
two strictly decreasing translated positions, and $Q_s$ increases
by Theorem~\ref{signlaw} and its proof. In particular
$\partial_s\log A\ge L'/L$, with $L'$ a parameter derivative.

\paragraph{A reference bound.}
At $s=-1$ write $g(j)=w_j(-1)$ as above.
The reference chart at $\pi/2$ and doubling give
$0.70<g(1)<0.71$ (see \texttt{check25.py}).
For odd $j\ge3$, $g(j)\ge0.8j^{2/3}$.
The double-zero product of $F_{-1}+1$ gives
\[
 K_{-1}=4\sum_{j\ {\rm odd}}g(j)^{-2}<18,\qquad
 c(-1)=\frac{\sum_{j\ {\rm odd}}g(j)^{-3}}
 {\sum_{j\ {\rm odd}}g(j)^{-2}}>0.64 .
\]
Indeed $\sum_{j\ge3,\ {\rm odd}}j^{-4/3}\le3/2$ and the
ratio is at least $1/(g(1)+(3/2)g(1)^3/0.8^2)$.

For clarity, the centered exponential sum at this reference
has distribution function $D$ satisfying $D(0)\ge e^{-1}$.
Its finite sums have log concave distribution functions.
To see this, start with one exponential. Convolution of a
distribution function $B$ with a positive exponential of rate
$\lambda$ gives $\lambda e^{-\lambda t}\int_{-\infty}^t
e^{\lambda v}B(v)\dd v$. For a log concave integrand $p$
the primitive is log concave, since
$\int_0^\infty p(t-u)/p(t)\dd u$ increases on the positive
support, making the logarithmic derivative nonincreasing.
Translations preserve this property. Pass to the continuous limit
and apply Jensen to $\log D$ at the centered sum:
$\log D(0)\ge\int_0^1\log v\dd v=-1$.
The density is at most $g(1)$. Thus for
$0\le u\le1.3/(k+1)^{2/3}$ one has $D(c-u)>0.23$.
Since $g(k+1)\le(k+1)^{2/3}$ and $\int_0^1G(1/2,v)\dd v=1/8$,
the reference lower bound in the integral for $A$, together
with $f(1/2)\ge1.72$ and $L\ge0.3(k+1)^{-1/3}$, yields
\[
 (k+1)^{7/3}m_k'(s)\ge
 \frac{1.72\cdot0.3\cdot0.23}{8\cdot18}
 \int_0^{1.3}v^2 e^{-v}\dd v>2\cdot10^{-4}.
\]

\paragraph{Locating the maximum.}
The product for $F_s'$ makes $f$ log concave in the gap.
Since $\partial_z^2 A=L W_s''(x+Lz)<0$, $S_k=fA$ is strictly
log concave there and vanishes at both ends.
For $j=2,3,4$ put $M_j=\int_0^\infty u^j e^{-xu}r_s(u)\dd u$.
Uniformly,
\[
 M_j=j!\,r_s(0)x^{-j-1}(1+O(x^{-1})).
\]
Indeed $K_sr_s(0)=D_s(c)\ge e^{-1}$ by the same argument.
For large $H$ use the density estimate in Section~\ref{rate23}
on $u\le c/2$ and the exponential tail beyond. On the remaining
compact interval the density is uniformly bounded.
Expanding the chord integral gives on fixed complex disks
\[
 A(z)=\tfrac12 LM_2 Z
 \left(1-\frac{LM_3}{3M_2}(1+z)+O(k^{-2})\right).
\]
The fourth moment integral at $x/2$ controls the Taylor remainder;
division by $Z$ is harmless on a larger enclosing circle and
then inside by analyticity. As $L/x=2/(3k(1+q))+O(k^{-2})$,
the logarithmic derivative of $A$ at $1/2$ is
$-2/(3k(1+q))+O(k^{-5/3})$.
From Theorem~\ref{corr23}, that of $f$ at $1/2$ is
$(1/3+\pi^2/24)/k+O(k^{-2})$. The normalized sensitivity
$S_k(s,z)/S_k(s,1/2)$ tends uniformly to $4Z\sin(\pi z)$
with spatial derivatives, with error $O(k^{-1})$.
Thus its maximum tends uniformly to $1/2$, the log curvature
there is $-N+O(k^{-1})$ and the third logarithmic derivative
is bounded nearby. Taylor expansion of the stationarity
equation and then of the log gain gives both formulas.
\end{proof}

\begin{theorem}[One reading versus the full profile]\label{design25b}
For every $k\ge10$, $S_k(s,z)$ is strictly
increasing in $s$ for every $0<z<1$. Fix $-1\le a<B\le1$,
adjoining the continuous return limit at $B=1$ if needed.
For a deterministic error at most $\epsilon$ per reading and
absolute loss in $s$, define
\[
 d(t)=\max_{0\le z\le1}\{U_{a+t,k}(z)-U_{a,k}(z)\},\qquad
 t_*=\max\{0\le t\le B-a:d(t)\le2\epsilon\}.
\]
The minimax error on $[a,B]$ is exactly $t_*/2$ even with the
whole profile observed with that uniform error. One measurement
at any maximizing point for $d(t_*)$ attains it if $\epsilon>0$.
At zero noise use any interior point. The midpoint alone has
minimax error at most $(1+O(k^{-2}))t_*/2$, uniformly in the
interval and noise level.
\end{theorem}
\begin{proof}
We first prove strict convexity in the parameter. Use
$\lambda=L'/L>0$, the average of $W_s'$ over the gap.
The function $y^2 W_s'(y)$ increases since $r_s$ decreases in
its argument. Hence $-W_s''(x)\le2W_s'(x)/x$ and
$W_s'(x)\le(1+L/x)^2\lambda$. As $-W_s''$ decreases,
\[
 |\partial_z A|\le L(-W_s''(x))=O(\lambda/k),\qquad
 A/Z\le L(-W_s''(x))/2=O(\lambda/k)
\]
uniformly on the real gap. Also $Z|\partial_z\log f|$ is
uniformly bounded for large $k$: $f/Z$ converges with one
derivative to the strictly positive extension of
$\pi\sin(\pi z)/Z$ by the complex cosine limit and division
at the two fixed simple zeros.
Differentiating $\partial_s U=fA$ gives
$\partial_s\log f=-\partial_z A-A\,\partial_z\log f$,
so $\partial_s\log S_k\ge\lambda(1-O(k^{-1}))>0$.
All constants are independent of $s,z$.

\paragraph{An explicit sufficient index.}
Here are details avoiding any ineffective start in this convexity
argument. Take $k\ge10$. The derivative product bound for $g$
in Theorem~\ref{all24} improves for $t\ge10$ to
\[
 g'(t)\ge pt^{-1/3}
 \exp\{-1/[8.47(t^{2/3}-0.41)^2(1-2^{-4/3})]\}
 \ge0.64t^{-1/3},\qquad p=2/3,
\]
by using $g(2^nt)\ge 2^{2n/3}(t^{2/3}-0.41)$.
Thus $L\le p(k-1)^{-1/3}$ by the return comparison, and
$x\ge k^{2/3}-0.41$, giving $L/x<0.08$.
For $l(z)=\log(f(z)/Z)$, the derivative product yields
$-l''(z)$ as the sum of inverse squared distances to the
other normalized critical points, excluding zero and one.
For $1\le m\le k$ the $m$th point to the left of zero has
distance at least $0.43m$ from $[0,1]$, by summing the lower
gap bound $0.3k^{-1/3}$, also valid for the initial gap.
The $m$th point to the right of one has distance at least
\[
 \frac{0.64}{p}m\left(\frac{k-1}{k+1+m}\right)^{1/3}
 \ge0.85m^{2/3}\qquad(m\ge1).
\]
Consequently $0\le-l''\le2/0.43^2+4/0.85^2<17$.
At some point $|l'|\le8$. Otherwise $l'>8$ throughout or
$l'<-8$ throughout. In the former case the right half integral
of $f$ divided by the left is at least
$e^2\int_{3/4}^1 Z\dd z/\int_0^{1/2} Z\dd z=5e^2/16$,
exceeding $1.14/0.86$. Reflection excludes the latter case.
It follows that $|l'|\le25$ and $Z|\partial_z\log f|\le7.25$.
The preceding chord estimates now imply
\[
 |\partial_s\log f|\le(2+7.25)(0.08)(1.08)^2\lambda<\lambda .
\]
This proves strict parameter convexity already for $k\ge10$.

\paragraph{Optimal design.}
For each fixed separation, the smallest pointwise difference is
therefore attained starting at $a$. The function $d$ is continuous,
strictly increasing and convex, with $d(0)=0$. The two profiles
at $a,a+t_*$ admit their arithmetic mean as a common corrupted
record. This also defeats adaptive sampling, giving the lower
bound. A maximizing point when $t_*>0$ is interior. At that
point any larger separation has difference strictly greater than
$2\epsilon$ unless the interval is already exhausted.
Return the center of the compatible parameter interval to obtain
the upper bound. An excluded endpoint at one gives the same
supremal risk by approximation from below.
Finally Theorem~\ref{design25a}, integrated in $s$, gives
$d(t)\le(1+O(k^{-2}))(m_k(a+t)-m_k(a))$.
Apply convexity of $d$ to the largest midpoint-compatible
separation to get the ratio bound, with saturation immediate.
\end{proof}

\paragraph{Where to take the single reading.}
The sensitivity maximizer assumes a known parameter, while
the minimax choice uses only the interval, the error allowance and
the family. On each fixed $[a,B]\subset[-1,1)$, for all sufficiently
large $k$ and every $0<t\le B-a$, the maximizer defining $d(t)$
is unique and equals
\[
 \tfrac12+\frac{\pi^2-8}{24(\pi^2+8)k}+O(k^{-5/3}).
\]
Indeed the difference divided by its midpoint value is an
average of $S_k(s,z)/m_k'(s)$ with positive normalized weights
proportional to $m_k'(s)$ on $[a,a+t]$. It converges in $C^3$
to $4Z\sin(\pi z)$ uniformly in $t$, so every maximum lies in
a fixed small neighborhood of the center with strictly negative
second derivative. The derivative at the center is
$J(0)/k+O(k^{-5/3})$ since $q=O(k^{-2/3})$ on this interval,
and the second derivative there is $-N+O(k^{-1})$.
This proves the claim by Taylor expansion, including choices
$t=t_*$ tending to zero. It does not impose this same coefficient
when the parameter interval reaches the open boundary.

\paragraph{Noise scale and repeated observations.}
On a fixed nondegenerate compact interval $[a,B]\subset[-1,1)$
we have, uniformly for $0<t\le B-a$,
\[
 d(t)=\frac{\pi}{6k^{7/3}}(b(a)-b(a+t))(1+o(1)),
\]
where $b(\cdot)$ denotes the tail coefficient. This follows by integrating the compact
derivative estimate of Theorem~\ref{inv24} and the gain bound.
For positive $\epsilon$ with $\epsilon k^{7/3}\to0$ the minimax
error is asymptotic to $6\epsilon k^{7/3}/(\pi(-b'(a)))$.
For fixed positive noise it eventually equals half the interval
length. These statements allow arbitrary point choices within
the same normalized gap.

For independent centered Gaussian errors of known standard
deviation $\sigma>0$, the minimax root mean squared error with
$n\ge1$ readings, allowing adaptive designs and repeats, is
bounded above and below by positive interval-dependent multiples of
\[
 \min\{B-a,\ \sigma k^{7/3}/\sqrt n\}
\]
for large $k$. For the upper bound average at the midpoint,
clip to the noiseless range and invert, using the compact
lower derivative bound. For the lower bound choose two parameters
at separation $t$ equal to a sufficiently small fixed multiple
of the displayed minimum. Their difference at every site is
at most $D=C_1 t k^{-7/3}\le\sigma/\sqrt n$ by the uniform
sensitivity estimate. Even an adaptive experiment on this pair
can be simulated from $n$ independent normals with means
$0$ or $D$ and variance $\sigma^2$. At each chosen site multiply
the next normal by the site difference divided by $D$, add the
first profile value, and add fresh independent centered normal
noise to restore variance $\sigma^2$. The equal-prior testing
error for the source normals is at least
$\mathbb P(N(0,1)>1/2)$ by the sample mean likelihood test.
Nearest-parameter decoding of any estimate therefore forces
mean squared error at least $(t/2)^2$ times this probability
at one of the two parameters. The conclusion concerns the
specified value observations only.

\section{Separate versus shared normalization}\label{multi26}
We compare two experiments with known indices and value noise.
Neither reports raw positions or lengths. In the first experiment
each gap is mapped separately to $[0,1]$. In the second, just
the two outermost nodes of a block are mapped to zero and one,
so relative positions of internal nodes affect the readings.
Write $p=2/3$, $\alpha=3\pi/2$. Parameter intervals $I=[a,B]$
in this section are fixed, nondegenerate and contained in $[-1,1)$,
except where uniformity up to one is stated.

\begin{theorem}[Separate gaps]\label{sep26}
For all sufficiently large $k$, every $j>k$, $0<z<1$ and
$-1\le s<1$,
\[
 0<\partial_s U_{s,j}(z)<\partial_s U_{s,k}(z).
\]
Thus with pointwise bounded errors the full separately normalized
tail starting at $k$ has exactly the one-gap minimax error of
Theorem~\ref{design25b}. With $n$ independent Gaussian readings
of standard deviation $\sigma$, allowing adaptive sites and repeats,
the minimax root mean squared error on $I$ has order
$\min\{B-a,\sigma k^{7/3}/\sqrt n\}$.
If at most one reading per gap is allowed, replace $n$ by
$\min(n,k)$ in this order bound.
\end{theorem}
\begin{proof}
Use $g_s$ from Theorem~\ref{all24}. At the reference,
$-g_{-1}''/g_{-1}'\ge1/(4t)$ for sufficiently large $t$.
The increasing concave flow from $-1$ to $s$ preserves this
lower bound by the chain rule. Integration and comparison of
adjacent unit intervals give
$L_{k+1}/L_k\le(1+1/(k+1))^{-1/4}$.
In the Green integral for $A$ in Theorem~\ref{design25a},
the inner integral decreases when both nodes advance.
Thus $A_{k+1}/A_k\le L_{k+1}/L_k$.
On the other hand, $f_{k+1}/f_k=1+O(k^{-2})$ uniformly inside
the gap: Theorem~\ref{corr23} gives the same first correction
and a uniform second-order error in spatial derivatives.
Divide by $Z$ as in Theorem~\ref{design25b} to include the ends
by continuity. Multiplication proves strict ordering.
The pair giving the one-gap lower bound consequently admits
a common corrupted record at all later gaps. The one-gap
estimator still attains the bound.

For Gaussian errors the one-gap simulation proof applies with
the same uniform difference bound when repeats are allowed.
Without repeats, a separation $t$ gives site differences at
most $C t j^{-7/3}$ in gap $j$, by the compact sensitivity
bound. Along any path of the experiment the sum of their squares
is at most $C' t^2 k^{-14/3}\min(n,k)$ by integral comparison.
For completeness, the expected log likelihood ratio under the
first parameter is at most this bound divided by $2\sigma^2$:
condition on the past, use the two normal densities and sum.
The same argument conditions on any independent design seed.
For densities $P,Q$ the affinity $\int\sqrt{PQ}$ is at least
$\exp(-\int P\log(P/Q)/2)$ by Jensen, and Cauchy--Schwarz
bounds total variation by the square root of one minus squared
affinity. Taking $t$ a small multiple of the claimed rate thus
keeps the equal-prior testing error bounded below. Conversely,
average midpoint readings from the first $\min(n,k)$ gaps and
invert their average mean after clipping. Its derivative is at
least a constant times $k^{-7/3}$ throughout $I$.
\end{proof}

\subsection*{A common coordinate}
For integers $k,m\ge1$ define
\[
 B_{s;k,m}(z)=(-1)^k F_s((1-z)w_k+zw_{k+m}),\quad 0\le z\le1.
\]
Use $X=k^p$, $Y=(k+m)^p$, $T=(1-z)X+zY$ and set
\[
 E(z)=\alpha\frac{(Y-X)^2z(1-z)}{XY\sqrt T},\qquad
 E_*=\max_{[0,1]}E,\qquad
 T_*=\frac{X+Y+\sqrt{(X+Y)^2+12XY}}{6}.
\]
Here $E$ denotes an envelope only in this section.
Differentiating $(T-X)(Y-T)/\sqrt T$ shows that the unique
maximum occurs at $T_*$, with $1/3\le z_*\le1/2$.

\begin{theorem}[Distance between shared profiles]\label{block26}
Let $k\to\infty$ and $m=m(k)\to\infty$ at any rate.
For $s<t$ in $I$ put $\Delta=b(s)-b(t)>0$ and $D=E_*\Delta$.
Uniformly over such pairs,
\[
 \|B_{t;k,m}-B_{s;k,m}\|_\infty
 =2\sin\!\left(\tfrac12\min(D,\pi)\right)+o(\min(D,1)).
\]
The envelope has the following scales:
\[
 E_*\sim\frac{\pi}{6}m^2 k^{-7/3}\quad(m=o(k)),\qquad
 E_*\asymp k^{-1/3}\quad(m\asymp k),\qquad
 E_*\sim\frac{\pi}{\sqrt3}\frac{m^{1/3}}{k^{2/3}}\quad(m/k\to\infty).
\]
For bounded $m$, $\|B_t-B_s\|_\infty\asymp k^{-7/3}\Delta$
with constants allowed to depend on the bound on $m$.
\end{theorem}
\begin{proof}
Let $\theta_s(z)=\phi_s((1-z)x+zy)-k\pi$ with
$x=w_k(s)$, $y=w_{k+m}(s)$ and $\phi_s$ the increasing phase
of Section 3. Thus $B_s=\cos\theta_s$ and the phase runs from
zero to $m\pi$. With $u=(1-z)x+zy$, the flow gives
\[
 -\partial_s\theta_s(z)=\phi_s'(u)
 [W_s(u)-(1-z)W_s(x)-zW_s(y)] .
\]
This holds at critical points by the inverse phase identity
$\phi_s(g_s(v))=\pi v$. For $r\ge x$,
$-W_s''(r)=2(-b'(s))r^{-3}(1+O(1/X))$ by the Laplace
moment bound of Theorem~\ref{design25a}. Positivity of the
Green kernel therefore compares the bracket, with the same
relative error, to the chord defect of $-(-b'(s))/r$, namely
\[
 (-b'(s))\frac{(y-x)^2 z(1-z)}{xyu}.
\]
The comparison remains relative even for narrow blocks.
By Section 3, $x=X+O(1)$, $y=Y+O(1)$,
$\phi_s'(u)=\alpha\sqrt T(1+O(1/X))$ and
$y-x=(Y-X)(1+O(1/X))$. The last estimate follows by integrating
the differentiated inverse phase expansion on $[k,k+m]$,
uniform on $I$ by the disk argument in Theorem~\ref{corr23}.
Consequently
\[
 -\partial_s\theta_s(z)=(-b'(s))E(z)(1+O(1/X)),\qquad
 \partial_z\theta_s(z)=\alpha(Y-X)\sqrt T(1+O(1/X)).
\]
Integration gives a phase difference $\Delta E(z)(1+O(1/X))$.
The cosine difference formula gives the claimed upper bound.

For the lower bound choose $z_0\in[z_*,1]$ with
$\Delta E(z_0)=\min(D,\pi)$. On $[1/4,1]$ the spatial
phase derivatives are bounded above and below by positive
multiples of $m$, since $(Y-X)\sqrt Y\asymp m$.
Also $|E'|\le C E_*$ there by the explicit expression.
Within $O(1/m)$ of $z_0$ choose the mean of the two phases
to be $\pi/2$ modulo $\pi$. This is possible even next to
the right endpoint. The resulting phase difference is
$\min(D,\pi)+O(\min(D,1)/X+D/m)$ since $E_*/m\to0$
and $\Delta$ is bounded. The difference formula proves the
lower bound. The three scales follow by substitution, with
$z_*\to1/2$ for narrow blocks and $z_*\to1/3$ for wide ones.
For each fixed $m$, $\theta_s(z)\to m\pi z$ uniformly by
the derivative formula, so a point such as $1/(2m)$ proves
the last assertion by integration.
\end{proof}

\begin{theorem}[Recovery under a common normalization]\label{risk26}
Write $R=b(a)-b(B)$ and $\beta=b(a)-b(s)\in[0,R]$.
For pointwise deterministic errors $0<\epsilon\le\epsilon_0<1$
and $m,k\to\infty$, the full-profile minimax absolute error
in $\beta$ is
\[
 (1+o(1))\,\min\{R/2,\ \arcsin(\epsilon)/E_*\}.
\]
For $E_*\to0$ one fixed reading attains this equivalent.
With independent Gaussian errors of standard deviation $\sigma$,
in this last regime the minimax root mean squared error with $n$
adaptive readings and repeats has order
$\min\{R,\sigma/(E_*\sqrt n)\}$.
For $E_*\to\infty$ and a fixed $0<\epsilon<1$, the number
of adaptive point readings required for worst absolute error
$O(1/E_*)$ is of order $\log E_*$ under bounded errors.
Rates up to constant factors also hold in $s$ on $I$.
\end{theorem}
\begin{proof}
Two parameters admit a common corrupted profile exactly when
the sup distance is at most $2\epsilon$. The optimal worst
error is half the supremum of such parameter separations:
use a common profile for the lower bound and the center of
the hull of all compatible parameters for the upper bound.
By Theorem~\ref{block26} this supremum is asymptotic to
$\min(R,2\arcsin(\epsilon)/E_*)$. Indeed insert factors
$1\pm\eta$ about the distance threshold in phase units
for any fixed sufficiently small $\eta>0$, then let $\eta$
decrease to zero. The sine is uniformly separated from saturation
at the threshold and the distance error is relative near zero.

When $E_*\to0$, choose a point within $O(1/m)$ of $z_*$
with $\theta_a=\pi/2$ modulo $\pi$. At this single site all
phases differ from the reference by $O(RE_*)$, so the value
has derivative of constant sign and magnitude $(1+o(1))E_*$
in $\beta$ throughout the interval. This gives the same
bounded-error equivalent: in the nonsaturated regime
$\epsilon=O(E_*)$, hence $\arcsin\epsilon\sim\epsilon$.
For Gaussian errors average and invert at this point. The
two-parameter simulation from Section~\ref{design25} applies
since every point has derivative bounded by $(1+o(1))E_*$.

\paragraph{Choosing sites when the phase can wind.}
Keep a closed interval of candidate $\beta$ values of width
$W$, initially $R$. Choose constants $0<c<\pi$ and $0<\delta<1/2$
such that $\sin(c(1/2-\delta))>\epsilon$.
While $W\ge c/E_*$, select a site on the decreasing side of
the envelope with $E=c/W$, then adjust by $O(1/m)$ to put the
phase at the current parameter center at $\pi/2$ modulo $\pi$.
Such a site exists by the same argument as in Theorem~\ref{block26}.
Throughout the interval the magnitude of the phase derivative
in $\beta$ is $(c/W)(1+o(1))$, uniformly over steps, because
$WE_*/m\le RE_*/m\to0$. The phase excursion on either side
is less than $\pi/2$ for large $k$. The two extreme subintervals
of length $\delta W$ have value sets separated by more than
$2\epsilon$. No observation can retain both. Intersect with the
compatible set and take the hull, reducing the width by at least
a fraction $\delta$. This gives the upper bound with a number of
steps logarithmic in $E_*$. This argument assumes access to the
model phase at trial parameters.

Conversely an adversary may round every value in $[-1,1]$
to one of $\lceil1/\epsilon\rceil$ equal-bin centers. Each
error is at most $\epsilon$. A deterministic adaptive tree of
depth $n$ then has at most $\lceil1/\epsilon\rceil^n$ leaves.
Covering $[0,R]$ by their error intervals of radius $C/E_*$
requires at least $RE_*/(2C)$ leaves. This proves the lower
bound. Finally $-b'$ is bounded above and away from zero on $I$.
\end{proof}

The gain uses a common, exactly specified horizontal fraction.
It does not assert that recovering the internal registration
from noisy independent records is free. In particular a horizontal
error $\delta z$ changes a value by at most $O(m|\delta z|)$
by the spatial phase bound. A tolerance $o(\epsilon/m)$ suffices
to make this extra error negligible relative to $\epsilon$.

\begin{theorem}[Location error and choice of span]\label{jitter26}
At a requested fraction $z$ allow a value error at most
$\epsilon$ and an unreported location in $[0,1]$ within $\delta$
of $z$. Errors may vary adversarially with the request. Choose
one block length $m$ before observing the full profile.
For $0\le\epsilon\le\epsilon_0$ with a sufficiently small
absolute $\epsilon_0$ and $0<\delta\le1$, the optimal worst
absolute error in $\beta$ over integer block lengths has order
\[
 \min\left\{R,\
 \begin{cases}
 k^{4/3}\delta,&\epsilon\le k\delta,\\
 k^{2/3}\epsilon^{2/3}\delta^{1/3},&\epsilon> k\delta .
 \end{cases}\right.
\]
One may take $m=\max(k,\lceil\epsilon/\delta\rceil)$.
The constants may depend on $I$. The noise bounds here are
in value units and fractional units of the full chosen block.
\end{theorem}
\begin{proof}
A fixed phase level moves horizontally at speed
$|\partial_\beta\theta/\partial_z\theta|$. The proof of
Theorem~\ref{block26} bounds this uniformly by $C E_*/m$,
including bounded $m$: indeed $T\ge zY$,
$E_*\asymp(Y-X)^2/(XY\sqrt Y)$ and
$m\asymp(Y-X)\sqrt Y$. In particular the position having
a prescribed phase in one profile can be moved to the matching
position in another at cost at most $C E_*\Delta/m$.
The endpoints have identical phases. Thus two candidates
separated by a sufficiently small multiple of
$\min(R,m\delta/E_*)$ admit identical data by horizontal
displacement alone. The vertical derivative bound similarly
gives a lower bound proportional to $\min(R,\epsilon/E_*)$.
Together these give a constant times
$\min(R,(\epsilon+m\delta)/E_*)$ for every $m$.

For $m\le k$ the envelope is comparable to $m^2 k^{-7/3}$,
so the unsaturated lower scale decreases up to $k$.
For $m\ge k$ it is comparable to $m^{1/3}k^{-2/3}$, so one
minimizes, up to constants,
$k^{2/3}(\epsilon m^{-1/3}+\delta m^{2/3})$.
This gives the asserted choice and lower bound.
For that choice the total vertical error is at most
$\epsilon+C_2 m\delta$ with an absolute constant $C_2$
for sufficiently large $k$, since
$\partial_z\theta\le2\alpha(Y-X)\sqrt Y\le 2\alpha m$.
If $\epsilon>k\delta$, this is at most
$(1+2C_2)\epsilon_0$, which we take below $1/2$.
For $m=k$ it is also below $1/2$ whenever $k\delta$ is
sufficiently small. In both cases Theorem~\ref{risk26}
gives the matching upper order using this effective error.
Otherwise $k^{4/3}\delta$ tends uniformly beyond the fixed
range and the trivial interval center suffices.
\end{proof}

\paragraph{Finite reference comparison.}
The following check uses the chart in Theorem~\ref{all24}
rather than the large-index expansion. At $s=-1$ choose a
half-integer phase index $t$ near $T_*^{3/2}$ inside the block.
Use the same fraction
$z=(g_{-1}(t)-g_{-1}(k))/(g_{-1}(k+m)-g_{-1}(k))$
at $s=0$. The first value vanishes. Enclose $z$ by doubling,
then bracket the second phase index $t-d$ by bisection using
the reference chart error at every real argument.
In all 15 tests $0<d<1/2$, so the absolute difference is
$\sin(\pi d)$. For $k=40$ outward bounds are
\[
\begin{array}{rcc}
 m&\text{lower}&\text{upper}\\\hline
 1&0.000006366619&0.000006460247\\
 40&0.004539290474&0.004539477726\\
 1600&0.096933260130&0.096933632875
\end{array}
\]
These single-site differences at the specified fractions
give lower bounds on the full sup distances.
\section{Which coordinate rules retain separation?}\label{class27}
Keep the fixed compact parameter interval $I=[a,B]\subset[-1,1)$
and $k,m\ge1$ from Section~\ref{multi26}. A continuous strictly
increasing map $u_s$ from $[0,1]$ onto $[w_k(s),w_{k+m}(s)]$
gives the profile
\[
 P_s(z)=(-1)^k F_s(u_s(z))=\cos\theta_s(z),\qquad
 \theta_s(z)=\phi_s(u_s(z))-k\pi .
\]
Here $\phi_s=\pi g_s^{-1}$ on the positive ray. Only $P_s$
is reported. A common increasing relabeling of $z$ preserves
all full-profile sup distances. Our question concerns rules
whose physical positions move with the unknown parameter.

\begin{theorem}[Phase registration and value separation]\label{lift27}
For any two such profiles let $d=\|\theta_s-\theta_t\|_\infty$
and $e=\|P_s-P_t\|_\infty$. Then
\[
 1-\cos(\min(d,\pi)/2)\le e\le 2\sin(\min(d,\pi)/2).
\]
The profiles coincide exactly when $u_t=X_{s,t}\circ u_s$,
where $X_{s,t}=g_t\circ g_s^{-1}$ is the phase-preserving
flow. For differentiable families the profile is independent
of $s$ precisely when $\partial_s u_s=W_s(u_s)$.
\end{theorem}
\begin{proof}
The upper bound follows from the cosine difference.
Suppose $e<1$ and put $r=\arccos(1-e)<\pi/2$.
At extremum $j$ of the first profile the second phase
lies within $r$ of a multiple of $\pi$ of parity $j$.
These multiple indices are strictly increasing by monotonicity
and parity, and range from zero to $m$, so each equals $j$.
The same holds on interchanging profiles. If the phases lie
in different half periods at a point, they therefore straddle
just one boundary and are each within $r$ of it: compare with
where each phase crosses that boundary.
Within a common half period a phase separation $v$ gives a
cosine difference at least $1-\cos v$, hence $v\le r$.
Thus $d\le2r$. For $e\ge1$ the lower bound is immediate.
Equality of phases is the stated flow condition. The last
claim follows by uniqueness for the flow equation.
\end{proof}

\subsection*{Positive averages of registered positions}
For each $z$ take a probability measure $\mu_z$ on $[k,k+m]$,
weakly continuous in $z$ and independent of the unknown $s$.
Require $u_s(z)=\int g_s(v)\dd\mu_z(v)$ to be a position map
as above for every $s\in I$. This includes adjacent integer
nodes, the outer pair, and continuous phase landmarks.
The last are an idealization requiring access to phase positions.
Write $R=v^{2/3}$, $X=k^{2/3}$, $Y=(k+m)^{2/3}$,
$T=\mathbb E_{\mu_z}R$ and
\[
 \mathcal J(z)=\alpha\sqrt T\left(\mathbb E_{\mu_z}R^{-1}-T^{-1}\right)
 =\frac{\alpha}{T^{3/2}}\mathbb E_{\mu_z}\frac{(R-T)^2}{R},
 \qquad \alpha=3\pi/2 .
\]

\begin{theorem}[Classification by a weighted variance]\label{variance27}
Either all $\mu_z$ are point masses and the profile is
parameter independent, or the profile identifies $s$ exactly.
For $s<t$, with $\Delta=b(s)-b(t)$,
\[
 \theta_s(z)-\theta_t(z)=\Delta\mathcal J(z)(1+O(k^{-2/3}))
\]
uniformly over $z$, the measures, all $m\ge1$ and both parameters.
At zeros of $\mathcal J$ both sides vanish identically.
For a sequence of rules as $k\to\infty$ let
$J_*=\max_z\mathcal J(z)$. For each fixed distinct pair of parameters,
sup distance tends to zero if and only if $J_*\to0$,
and stays bounded away from zero if and only if $\liminf J_*>0$.
At fixed mean $T$,
\[
 0\le\mathcal J(z)\le
 \alpha\frac{(T-X)(Y-T)}{XY\sqrt T}.
\]
Equality on the right requires support on the outer two
landmarks. On integer landmarks only, the minimum at fixed mean
is attained by the two adjacent nodes bracketing $T$ in the
$R$ coordinate, degenerating to one at a node.
\end{theorem}
\begin{proof}
Suppress $z$ and set $V=g_s(v)$. Differentiation gives
\[
 -\partial_s\theta_s=\phi_s'(\mathbb EV)
 [W_s(\mathbb EV)-\mathbb E W_s(V)] .
\]
Strict concavity of $W_s$ and Theorem~\ref{lift27} prove the
finite identification assertion. In fact, for $s<t$ the flow
$X_{s,t}$ is strictly concave. At fixed mean of the physical
positions at $s$, the mean at $t$ lies between the endpoint
chord and the flow at that mean, by Jensen. Thus outer
interpolation gives the largest phase lag at that fixed
initial position even before taking limits.

The curvature comparison in Theorem~\ref{block26} gives
$-W_s''(r)=2(-b'(s))r^{-3}(1+O(1/X))$ on the physical block.
Comparing second derivatives with constant multiples of the
curvature of $-1/r$ and applying Jensen bounds the bracket by
\[
 (-b'(s))\left(\mathbb E V^{-1}-(\mathbb EV)^{-1}\right)
 (1+O(1/X)).
\]
For an independent copy $V'$ one has
\[
 \mathbb E V^{-1}-(\mathbb EV)^{-1}
 =\frac{\mathbb E[(V-V')^2/(VV')]}{2\mathbb EV}.
\]
Section 3 and differentiated phase inversion give
$V=R+O(1)$ and $\dd V/\dd R=1+O(1/X)$ uniformly.
Thus each squared difference, including arbitrarily small ones,
is preserved up to relative $O(1/X)$ on replacing $V$ by $R$.
The same is true of the positive denominators.
Finally $\phi_s'(\mathbb EV)=\alpha\sqrt T(1+O(1/X))$.
Integrate in $s$ to obtain the claim. The distance criteria
follow from Theorem~\ref{lift27}. The chord of $1/R$ at the
outer endpoints majorizes it. The piecewise linear interpolant
of $1/R$ on the discrete grid is convex. Jensen for that
interpolant gives the discrete minimum, with equality only on
a single linear segment. Both extrema are attained by monotone
rules as the mean sweeps from $X$ to $Y$.
\end{proof}

\paragraph{A general flow version.}
The same asymptotic proof works with a positive increasing reference
scale $R(v)$ tending to infinity, whenever $g_s/R\to1$ and
$\dd g_s/\dd R\to1$ uniformly on the tail,
$-W_s''(r)\sim2c_s/r^3$ with $c_s>0$, and
$\phi_s'(r)\sim C r^\nu$ with $C>0$, uniformly on $I$.
For a phase-preserving flow with these properties, replace
$\alpha\sqrt T$ by $C T^\nu$, $\Delta$ by
$\int_s^t c_\ell\dd\ell$ and the relative error by $o(1)$.
No assertion is made that all coordinate rules or all entire
families satisfy these hypotheses.

\subsection*{Interpolating between the two experiments}
Parameterize $T=(1-z)X+zY$. Let $\mu_z^{\rm out}$ interpolate
the outer two indices at mean $T$ in the $R$ coordinate and
$\mu_z^{\rm adj}$ interpolate adjacent integers at the same mean.
Use $\mu_z=\lambda\mu_z^{\rm out}+(1-\lambda)\mu_z^{\rm adj}$
with $0\le\lambda\le1$ allowed to depend on $k,m$.
Both position maps increase strictly and so does their mixture.
The adjacent case is precisely the separately normalized profile
after a known piecewise linear relabeling with alternating signs.

\begin{theorem}[Least separating rule on integer landmarks]\label{least27}
For every integer-supported rule above, $s<t$ and $k,m\ge1$,
\[
 \|P_s-P_t\|_\infty\ \ge\
 \|U_{s,k}-U_{t,k}\|_\infty.
\]
For all sufficiently large $k$ the adjacent rule attains
this minimum simultaneously for every parameter pair and every
block length. Consequently it has the largest full-profile minimax
absolute error among these rules under a common pointwise error
allowance. The minimum distance statement is exact, without
an asymptotic factor.
\end{theorem}
\begin{proof}
Fix a fraction $r\in[0,1]$ in the first physical gap at $s$.
Choose $z$ so that $u_s(z)=(1-r)w_k(s)+rw_{k+1}(s)$.
The polygonal interpolant through
$(w_j(s),w_j(t))$ for $k\le j\le k+m$ is concave by concavity
of $X_{s,t}$. Jensen on the integer support gives
\[
 w_k(t)\le u_t(z)\le (1-r)w_k(t)+rw_{k+1}(t).
\]
Since the signed profile decreases throughout its first gap,
$P_t(z)\ge U_{t,k}(r)\ge U_{s,k}(r)=P_s(z)$.
Maximizing over $r$ proves the lower bound.
For adjacent interpolation the full distance is the maximum
of the separate distances. By Theorem~\ref{sep26} this equals
the first for large $k$. The minimax conclusion follows by
the common corrupted record argument of Theorem~\ref{risk26}:
the worst error is half the largest compatible separation
in parameter, interpreted as a supremum. The first-gap proof
uses integer support essentially. Continuous phase landmarks
allow the distance to vanish identically.
\end{proof}

\begin{theorem}[How much common registration is needed?]\label{mix27}
As $k,m\to\infty$, uniformly for $s<t$ in $I$, write
$E_*$ as in Theorem~\ref{block26}. Then
\[
 \|P_s-P_t\|_\infty\asymp
 \min\{1,\Delta(k^{-7/3}+\lambda E_*)\}.
\]
If $\lambda E_* / k^{-7/3}\to\infty$, the distance equals
\[
 2\sin(\min(\Delta\lambda E_*,\pi)/2)
       +o(\min(1,\Delta\lambda E_*)).
\]
Among all positive averages in Theorem~\ref{variance27}, the
outer rule attains the largest full-profile distance up to
relative $o(1)$ for each pair, uniformly. In particular no such
rule maintains a positive distance for a fixed distinct pair
if $m=o(k^2)$. In the wide regime $m/k\to\infty$, the mixture
keeps that distance bounded away from zero exactly when
$\liminf \lambda^3 m/k^2>0$.
\end{theorem}
\begin{proof}
At fixed mean the variance expression is affine in the law.
Thus $\mathcal J=\lambda E+(1-\lambda)\mathcal J_{\rm adj}$,
where $0\le\mathcal J_{\rm adj}\le C k^{-7/3}$ by the single
gap formula. Also $E_*/k^{-7/3}\to\infty$.
The phase estimate gives the upper bounds, including the one
over all rules by setting $\mathcal J\le E_*$ and applying
Theorem~\ref{lift27}. The latter upper bound matches
Theorem~\ref{block26} to relative $o(1)$, using the cap of two
when the phase bound exceeds $\pi$.

On $[1/4,1]$ the spatial derivative of the mean phase of the
mixture is comparable to $m$ for both parameters, off the
finitely many knots. Indeed each physical slope there equals
$(Y-X)(1+O(1/X))$ by differentiated inverse phase, and the
physical position is $T+O(1)$. If $D=\Delta\lambda E_*\le\pi$,
take $z$ within $O(1/m)$ of $z_*$ where the mean of the phases
is $\pi/2$ modulo $\pi$. The phase lag is at least
$D(1-o(1))$ and at most $D(1+o(1))+O(\Delta k^{-7/3})$.
If $D>\pi$, do this instead at a right-side solution of
$\Delta\lambda E(z)=\pi$. The phase lag is then $\pi+o(1)$
since $D/m\to0$. These estimates prove the sharp equivalent
in the stated regime and the order lower bound whenever
$\lambda E_*\ge k^{-7/3}$.

In the remaining case $\lambda=o(1)$. Take $T$ halfway
between $X$ and $(k+1)^{2/3}$. There the adjacent term is
asymptotic to $\pi k^{-7/3}/6$. The adjacent physical point
differs from the outer one by $O(k^{-1/3})$ since each lies
within this distance of $w_k$. Mixing therefore changes the
phase by $O(\lambda)=o(1)$ at this point. Both adjacent phases
tend to $\pi/2$ by the differentiated phase expansion, so the
cosine difference is asymptotic to the phase lag there.
This proves the missing lower bound. The last claims follow
from the envelope scales, including the bounded-$m$ estimate.
\end{proof}

\paragraph{Consequences for design.}
For $m=o(k)$ with $m\to\infty$, the gain over separate gaps
in the small-signal range has order $1+\lambda m^2$.
For $m\asymp k^2$ a vanishing outer weight loses separation
even though the span alone is quadratic. For $m\gg k^2$ the
weight can tend to zero at rate $(k^2/m)^{1/3}$.
These statements concern exact fractions in the chosen coordinates.
They do not remove the location cost in Theorem~\ref{jitter26}.

\begin{theorem}[Concentration near an extremum]\label{blind27}
In the larger class allowing continuous landmarks, the quadratic
order of the lower bound in Theorem~\ref{lift27} is necessary.
Even for $m=2$ and a fixed pair $a<B$ there are position rules
with $d\asymp k^{-7/3}$ and $e\asymp k^{-14/3}$.
\end{theorem}
\begin{proof}
Write $v=k+2z$ and $h=k^{-7/3}$. Set
\[
 q(v)=\frac{g_a(v)-g_a(k)}{g_a(k+2)-g_a(k)},\qquad
 C_s(v)=(1-q(v))g_s(k)+q(v)g_s(k+2).
\]
Use $u_s=g_s(v)+\eta(v)(C_s(v)-g_s(v))$ where
$\eta(v)=c(1-|v-k-1|/h)_+$ and $c>0$ is fixed sufficiently
small. The weights depend on the fixed reference $a$, not on $s$.
Uniformly on $I$, $C_s-g_s(v)=O(k^{-1/3}h)$: at $a$ the
difference vanishes, and the outer phase lag from $a$ to $s$
at $q(v)$ is $O(h)$ by Theorem~\ref{block26} and its phase
estimate. The inverse phase derivative is $O(k^{-1/3})$.
Both $g_s'$ and $C_s'$ in $v$ are bounded below by a positive
constant times $k^{-1/3}$. The extra derivative
$\eta'(C_s-g_s)$ has magnitude at most $O(c k^{-1/3})$, so
the piecewise smooth map increases strictly for small $c$.

Outside the tent the two phases coincide. Inside, the reference
phase is within $\pi h$ of $\pi$ and the phase change is $O(h)$.
At the center $q\to1/2$ and the unmixed chord phase lag for
the pair is bounded below by a positive multiple of $h$ by
the two-node phase estimate. The mixture retains a fixed
positive fraction by the spatial phase derivative bounds.
Thus $d\asymp h$ and the cosine difference is $O(h^2)$
throughout, with matching lower order at the center.
\end{proof}

\paragraph{Interval tests for the mixture.}
At $T=(j^{2/3}+(j+1)^{2/3})/2$ the adjacent rule uses
equal weights. We compared $s=-1$ and $t=0$ at that same
mean for all three outer weights below. For $(k,m,j)=(10,100,42)$
the absolute differences at this one location satisfy
\[
\begin{array}{ccc}
 \lambda & \text{lower} & \text{upper}\\\hline
 0   &0.000005687798&0.000005781425\\
 1/4 &0.017857614179&0.017857754586\\
 1   &0.071198388285&0.071198667848
\end{array}
\]
The script \texttt{check27.py} computes $z=(T-X)/(Y-X)$
by integer interval arithmetic. It encloses the averaged
positions with the reference chart and doubling as in
Theorem~\ref{all24}, then brackets both phases within gap $j$
by bisection and bounds their cosines by monotonicity.
For all six tested triples the intervals for $\mathcal J$,
phase difference and absolute value difference are strictly
ordered at the three weights. These are checks at selected sites.
No pointwise ordering of absolute cosine differences beyond
the tested configurations is inferred.

\section{Signed weights and cancellation}\label{signed28}
We use the same compact parameter interval $I=[a,B]\subset[-1,1)$
and the same value-only observation as in Section~\ref{class27}.
Write $G_s(R)=g_s(R^{3/2})$ and $\alpha=3\pi/2$. Section 3
and the inverse disk argument of Theorem~\ref{corr23} give
\[
 G_s(R)=R-h(s)+\sum_{n=1}^N a_n(s)R^{-n}+O(R^{-N-1}),
 \qquad (a_1,a_2,a_3)=(b,d,e).
\]
Here $N$ is arbitrary and each fixed number of spatial derivatives
of the remainder gains the corresponding inverse powers.
Indeed inversion of the odd phase expansion after division by
the leading power is a series inversion in $1/R$ on the
rescaled disks, with uniform remainders there.

Fix $r\ge2$ and integers $k=j_1<\cdots<j_r=k+m$.
Write $R_i=j_i^{2/3}$, $X=R_1$, $Y=R_r$, $D=Y-X$,
$T=X+zD$, $0\le z\le1$, and assume
$R_{i+1}-R_i\ge\eta D$ for a fixed $\eta>0$.
For $0\le q\le r-2$ an integer define
\[
 \ell_i(T)=\prod_{l\ne i}\frac{T-R_l}{R_i-R_l},
 \qquad \lambda_i(T)=(R_i/T)^q\ell_i(T),
 \qquad u_s(z)=\sum_i\lambda_i(T)G_s(R_i).
\]
The rule reproduces the powers $T^{-q},\ldots,T^{r-1-q}$:
multiply by $T^q$ and apply polynomial interpolation. Thus the
weights sum to one and have mean $T$ in the $R$ coordinate.
They may be negative. For $q=0$ the first nonzero centered
moment away from a knot is
\[
 \sum_i\ell_i(T)(R_i-T)^r=-\prod_i(T-R_i).
\]
Indeed lower positive orders vanish and the degree-$r$
interpolation error is the monic nodal polynomial.

\begin{theorem}[Signed interpolation law]\label{law28}
For sufficiently large $k$ the maps $u_s$ are strictly
increasing with the prescribed endpoints, uniformly in $s,m$
under the spacing assumption. Put
\[
 H_q(T)=(-1)^{r+1}\alpha
 \frac{\prod_i(T-R_i)}{T^{q+1/2}\prod_i R_i}.
\]
For $\theta_s=\phi_s(u_s)-k\pi$ we have
\[
 \theta_s(z)-\pi(T^{3/2}-k)
 =H_q(T)\left(a_{q+1}(s)+O(X^{-1})\right).
\]
The error inside parentheses is absolute. In particular,
for fixed $s,t$ with distinct $a_{q+1}$ the phase difference
has leading factor $H_q(T)(a_{q+1}(s)-a_{q+1}(t))$ with uniform
relative error $O(X^{-1})$ off the knots. At the knots both
phases agree exactly.
\end{theorem}
\begin{proof}
After multiplication by $R^q$, the polynomial part of
$G_s$ through $a_q$ is reproduced. The remaining function
$B_s(R)$ is $a_{q+1}(s)/R+O(R^{-2})$ with differentiated
remainders. Write $\mathcal L$ for interpolation at the $R_i$.
Exactly,
\[
 \mathcal L(1/R)(T)-1/T
 =(-1)^{r+1}\frac{\prod_i(T-R_i)}{T\prod_iR_i},
\]
as seen by multiplying through by $T$ and evaluating at zero.
For the $O(R^{-2})$ remainder its $r$th derivative is at most
$C/X$ times the absolute $r$th derivative of $1/R$ on $[X,Y]$.
This comparison passes to divided differences of order $r$:
the two bounding differences have fixed derivative sign, hence
the same divided-difference sign by repeated Rolle's theorem.
Multiplying by the common nodal polynomial and dividing by
$T^q$ gives
\[
 u_s-G_s(T)=
 \frac{H_q(T)}{\alpha\sqrt T}
 \left(a_{q+1}(s)+O(X^{-1})\right).
\]
This argument does not subtract nearly equal asymptotic estimates.

To check admissibility, the basis and its $T$ derivative
are bounded by $C$ and $C/D$, with $C$ depending only on
$r,\eta$. Here the basis means the unweighted $\ell_i$.
Thus $\mathcal L B_s=O(X^{-1})$ and
$(\mathcal L B_s)'=O(X^{-2})$ by subtracting $B_s(X)$
and bounding the oscillation by $CD/X^2$.
It follows that $u_s=T-h(s)+O(X^{-1})$ and
$\partial_T u_s=1+O(X^{-2})$. The phase derivative between
$u_s$ and $G_s(T)$ is $\alpha\sqrt T(1+O(1/X))$.
The mean value theorem completes the proof.
\end{proof}

\paragraph{Ordinary moments versus reciprocal powers.}
For $q=0$ the signed extension of the expression
$\mathcal J$ in Theorem~\ref{variance27} equals $H_0$ even
when the ordinary second centered moment vanishes.
For $q\ge1$ that expression vanishes identically because
$1/R$ is reproduced. The first surviving coefficient can
then change. The nondegeneracy hypothesis is essential:
the expansion alone gives only an upper bound when the two
selected coefficients coincide.

\begin{theorem}[Orders of separation]\label{scales28}
Fix a pair with distinct $a_{q+1}$. Let $P_s(z)=\cos\theta_s(z)$,
$M_q=\max_{X\le T\le Y}|H_q(T)|$. Then
\[
 \|P_s-P_t\|_\infty\asymp\min(1,M_q).
\]
For $k\to\infty$ the scales are
\[
\begin{array}{c|c}
 \text{span}&M_q\\\hline
 m=o(k)&m^r k^{-r-(2q+1)/3}\\
 m\asymp k&k^{-(2q+1)/3}\\
 m/k\to\infty,\ q=0&m^{1/3} k^{-2/3}\\
 m/k\to\infty,\ q\ge1&k^{-(2q+1)/3}
\end{array}
\]
where the entries denote orders up to constant factors.
For $q\ge1$ the bound $M_q=O(k^{-(2q+1)/3})$
holds at every span, including arbitrarily large $m$.
\end{theorem}
\begin{proof}
When $Y/X$ is bounded, the maximum of the absolute nodal
polynomial is comparable to $D^r$ by spacing, and this
comparison holds on a subinterval of length comparable to $D$.
Thus $M_q\asymp D^r/X^{r+q+1/2}$, giving the first two rows.
For $Y/X\to\infty$ all $R_i$ except $X$ are at least $\eta Y$.
It follows that
\[
 |H_q(T)|\le C\frac{T-X}{XT^{q+1/2}} .
\]
For $q=0$ the matching lower order holds on a fixed small
fraction of the block with $T\asymp Y$ before the second knot.
For $q\ge1$ the maximum has order $X^{-q-1/2}$,
already obtained throughout $[2X,3X]$ for large $Y/X$.
In fact in this last regime
\[
 X^{q+1/2}M_q\longrightarrow
 \alpha\max_{v\ge1}(v-1)v^{-q-1/2},\qquad
 v_{\rm max}=\frac{q+1/2}{q-1/2},
\]
by uniform convergence for bounded $v=T/X$ and the displayed
tail bound. Splitting at a fixed large $Y/X$ gives the
all-span upper estimate.

The upper value bound follows from the phase estimate.
If $M_q$ stays bounded below, Theorem~\ref{lift27} gives the
lower order. When $M_q\to0$, use the subintervals above on
which $|H_q|\ge c M_q$. The mean phase has derivative comparable
to $\sqrt T$ in $T$ by Theorem~\ref{law28} and its proof.
Its variation there is bounded below by a fixed positive
constant, even for bounded $m$ since $D\sqrt X\asymp m$
in that case. At some point the absolute sine of the mean
phase is therefore bounded below. The cosine difference formula
gives the matching lower bound. The cases cover all sequences
by passage to subsequences.
\end{proof}

\paragraph{A sharp narrow-span interpretation.}
For fixed integer offsets $j_i=k+n_i$ with $0=n_1<\cdots<n_r=m$,
write $T=(k+v)^{2/3}$, $0\le v\le m$. Uniformly in $v$,
\[
 \begin{split}
 k^{r+(2q+1)/3}(P_s-P_t)
 \ \longrightarrow\ &(-1)^r\alpha(2/3)^r
 (a_{q+1}(s)-a_{q+1}(t))\\
 &{}\cdot\sin(\pi v)\prod_i(v-n_i).
 \end{split}
\]
This follows by expanding each factor of $H_q$ and linearizing
the cosine about $\pi v$. For ordinary interpolation the
two-, three- and four-node exponents are $7/3,10/3,13/3$.
For three nodes with $q=1$ the exponent is $4$ when the two
$d$ coefficients differ. Suppression at fixed span need not
imply suppression at large span: all the ordinary fixed-degree
rules retain the quadratic threshold of Section~\ref{multi26},
whereas even one reproduced reciprocal power forces the
distance to zero for every span.

\paragraph{Conditioning of the signed rule.}
For $q=1$, the sum of absolute weights stays bounded even
for $Y/X\to\infty$. Indeed the first weight has $X/T\le1$,
and every other cardinal polynomial contains the factor
$(T-X)/(R_i-X)$, whose product with $R_i/T$ is bounded by
$Y/(\eta D)$ for $Y\ge2X$. Bounded aspect ratios are immediate.
Thus the all-span suppression already occurs without unbounded
amplification of independent errors in the landmark positions.
For $q>1$ this argument allows growth of order $(Y/X)^{q-1}$
in the wide regime.

\subsection*{Finite tests and a collision at one interior site}
We need a smaller spatial error than in the earlier reference
test. Let $P$ be the degree-319 Chebyshev interpolant of a
tested panel function after mapping its panel to $[-1,1]$.
Discrete orthogonality (or exactness for $|P|^2$ of degree at
most 638) gives
\[
 \int_{-1}^1\frac{|P(v)|^2}{\sqrt{1-v^2}}\dd v
 \le\pi H^2,\qquad
 \int_{-1}^1|P(v)|\dd v\le\pi H/\sqrt2 ,
\]
where $H<3.90\cdot10^{-13}$ is the sample bound from
\texttt{run/panels.csv}. The second bound is Cauchy--Schwarz.
The earlier $10^{-23}$ uniform interpolation and tail allowance
is absorbed by replacing $H$ with $3.901\cdot10^{-13}$.
The panel half-length times the maximum integration weight
is $1/4$ on the first panel, $1/2$ on each of seven middle
panels and $6/4$ on the last. Their sum is $5.25<5.5$.
With the comparison factor $8/\pi$ this gives the error
\[
 |g_0(v)-B(\pi v)|<1.22\cdot10^{-11}\qquad(v>0),
\]
where $B$ denotes the reference chart. The same bound holds
for the shift by taking the limit.

Apply the six-point coefficient extraction of the smaller
uniform remainder section at $s=0$, now with $j=n^3$ for
$n=4,5,6,8,11,17$. For $x=n^{-2}$ pad each residual by
twice the new chart bound plus $3x^7$. The coefficient of
$x$ in the degree-five interpolant of the residual divided
by $x$ gives
\[
 0.0032695<d(0)<0.0032941,\qquad d(-1)=4d(0).
\]
The identity follows by doubling. Thus both $q=0$ and $q=1$
have nonzero leading coefficient differences for the reference
pair $s=-1,t=0$.

\begin{theorem}[A finite signed cancellation]\label{collision28}
Take nodes $k,k+1,k+3$ and evaluate at $T=(k+1/2)^{2/3}$.
For $q=1$ the phase difference $\theta_{-1}-\theta_0$ is
negative at $k=11$ and positive at $k=12$.
For $k=8$ mix the two position maps as
$(1-\tau)u^{(0)}_s+\tau u^{(1)}_s$ with the same knots.
Some $0.988<\tau<0.990$ gives identical values at this
interior site for the two parameters, even though the signed
reciprocal discrepancy there is nonzero. The mixed position
map is increasing on the whole block for every $-1\le s\le0$.
\end{theorem}
\begin{proof}
We detail the integer interval tests in \texttt{check28.py}.
For $k=8,11,12$ the residual at each node lies between zero
and $0.2/(R_i-0.41)$ throughout the parameter interval.
Indeed $\delta_j(s)\le\delta_j(-1)$, and the doubling recursion
sums the velocity integrals at $2^n j$, $n\ge0$, with weights
$2^{-2n/3}$. Using $V_s(w_l)\le1/(8.47 w_l)$ and
$w_l\ge l^{2/3}-0.41$ gives the factor
$1/[8.47(1-2^{-4/3})]<0.2$. Nonnegativity follows from
the reference residual series. On each of 16 equal subintervals
in $T$ the interval lower endpoint of
$1+\sum_i\lambda_i'(T)\delta_{j_i}(s)$ is positive for both
rules. Convex mixtures preserve this derivative bound.

At the two reference parameters use the chart with the
improved error, and doubling for $-1$. Bracket both phase
indices in $[k,k+1]$ by 36 bisections for each endpoint
of the comparison, moving a bound inward only on a strict
interval comparison. The following enclosures are in radians,
multiplied by $10^9$:
\[
\begin{array}{rc|rr}
 k&\tau&\text{lower}&\text{upper}\\\hline
 11&1&-25.464&-23.955\\
 12&1&0.868&2.423\\
 8&0.988&39.681&41.054\\
 8&0.990&-39.362&-37.990
\end{array}
\]
Continuity gives a zero in the last bracket. At the fixed mean
the signed extension of $\mathcal J$ is $(1-\tau)H_0(T)$,
nonzero away from the knots for this mixture. The zero is
a single-site statement, not a claim that the profiles coincide.
\end{proof}

\section{A second connection formula and recovery after cancellation}
\label{second29}
Write $H=-h(s)$, $H_0=-h(-1)$, $\alpha=3\pi/2$ and use
$D,M,K,c,S$ from Section~\ref{rate23}. Let $f=D'$ be the density
of $S$. In integrals below the distribution and all coefficients
are evaluated at the indicated time $H$. This is a strictly
increasing time coordinate since $\dd H/\dd s=M/K>0$.

\begin{theorem}[Second connection formula]\label{connection29}
The second inverse coefficient satisfies
\[
 \frac{\dd d}{\dd H}=\frac{H D(c)+f(c)}{M},\qquad
 d(s)=\frac{2}{3\alpha}H^{3/2}+d(-1)-\alpha^{-2}
       +O(H^{-1/2})\quad(H\to\infty).
\]
It increases strictly on $H\ge0$. On the full slice every
level in $[0.000754,0.013078]$ occurs at least twice, once
on each side of $s_*$. For example $d(t)=d(0)$ for some
$t>s_*$. A global minimum is attained with $H<0$.
\end{theorem}
\begin{proof}
Set $\rho=D(c)/M$, $\beta=f(c)/M$. With $Y=j^{2/3}$ and
$x=w_j=Y+H+\delta_j$, the velocity law gives
\[
 -\partial_H\delta_j=\frac1M\int_0^\infty e^{-xt}D(c-t)\dd t
 =\frac{\rho}{x}-\frac{\beta}{x^2}+E_H(x).
\]
On compact time intervals $E_H=O(x^{-3})$ by the density
derivative bounds from convolution of the first two exponential
laws (differentiate one and bound the other). Integrating on
any such interval and comparing the first two coefficients
gives $b_H=-\rho$ and $d_H=H\rho+\beta$ by continuity.
The density is strictly positive since the remaining centered
sum after removing the first exponential has unbounded lower
support (divergent sum of inverse positions and vanishing tail
variance). This also proves strictness at zero.

By Section~\ref{rate23}, for $H\ge1$ we have
$\beta=O(H^{-5/2})$, and
$A(H)=\rho(H)-{\bf1}_{H>0}/(\alpha\sqrt{H_+})$
is $O(H^{-5/2})$, taking the subtracted function as zero for
$H\le0$. Consequently
\[
 d(s)-\frac{2H_+^{3/2}}{3\alpha}\longrightarrow
 d(-1)+J,\qquad J=\int_{H_0}^\infty (HA+\beta)\dd H
\]
with error $O(H^{-1/2})$. We evaluate $J$ by following one
landmark all the way to the returning endpoint.

For clarity, $\int E_H(x)\dd H=o(Y^{-2})$. Indeed on $t<c/2$
the density bound in Section~\ref{rate23} gives
$|D(c-t)-D(c)+tf(c)|\le C H^{-2}t$ for large $H$.
On the rest use $1+tf(c)$ and $x\ge Y/2+H$ for large $Y$.
After multiplication by $Y^2/M$ and integration in $t$ this
gives an integrable majorant $C H^{-5/2}$, since $c\asymp\sqrt H$.
The compact estimate and dominated convergence apply.
In the $\beta$ term $Y^2/x^2\to1$ with a uniform bound.
Expand $1/x$ about $1/(Y+H)$ to first order in $\delta_j$.
The integrated quadratic error is $O(Y^{-1})$ times
$\int\rho(Y+H)^{-3}\dd H=O(Y^{-5/2})$, by
Theorem~\ref{escape21} and its proof. Also $\int A=0$ by
Theorem~\ref{corr23}, so
$-\int A/(Y+H)=Y^{-2}\int HA+o(Y^{-2})$ by dominated convergence.
The model integral of $1/(\alpha\sqrt H(Y+H))$ on the positive
axis equals $\pi/(\alpha\sqrt Y)$. Thus
\[
 \delta_j(\infty)-\delta_j(H_0)
 =-\frac{\pi}{\alpha\sqrt Y}+\frac{J}{Y^2}
 +\int_{H_0}^\infty\frac{\rho\,\delta_j}{(Y+H)^2}\dd H+o(Y^{-2}).
\]
In the last integral the $A$ part is $O(Y^{-5/2})$.
Insert the uniform angle approximation from Theorem~\ref{escape21}
for $H>0$ (on bounded positive intervals both terms are
$O(Y^{-1})$). With $H=Y\tan^2 v$ the limit after multiplication
by $Y^2$ is
\[
 -\frac4{\alpha^2}\int_0^{\pi/2}v\cos^2v\dd v
 =-\frac19+\alpha^{-2}.
\]
On the other hand Theorem~\ref{return21} identifies the left
side exactly with $w_{j-1}(-1)-w_j(-1)$. Its expansion is
$-2/(3\sqrt Y)-1/(9Y^2)+o(Y^{-2})$ by the expansion through
$d$ at both indices. Hence $J=-\alpha^{-2}$.

Finally $d(-1)=4d(0)>0.013078$ by Section~\ref{signed28}
and $d(s_*)<0.00075344$ by the second correction certificate.
Continuity and divergence give both preimages. The minimum
exists by divergence, lies away from $-1$ by these inequalities,
and must precede $H=0$ by strict positivity of the derivative
there and thereafter.
\end{proof}

\begin{theorem}[Two readings for a fixed pair]\label{read29}
Use the reciprocal rule $q=1$ of Theorem~\ref{law28}, with
fixed $r\ge3$, the same spacing condition and $m\asymp k$.
Choose two distinct fixed fractions of the first knot gap
(for example $1/4,3/4$). Round each resulting $T^{3/2}$
to a nearest half-integer and transform back to $T$.
For distinct fixed parameters the maximum absolute difference
of the two observed values, and also the full supremum, have
the following orders:
\[
\begin{array}{c|c}
 \text{condition}&\text{order}\\\hline
 \Delta d\ne0 & k^{-1}\\
 \Delta d=0,\ \Delta e\ne0 & k^{-5/3}\\
 \Delta d=\Delta e=0,\ d(s)=d(t)\ne0 & k^{-7/3}.
\end{array}
\]
In particular every distinct pair at any repeated level above
is eventually separated. Constants and the onset may depend
on the pair.
\end{theorem}
\begin{proof}
Put $X=k^{2/3}$, $v=X/T$, $v_i=X/R_i$, $L=\sum_i v_i$,
$B=\sum_{i\le j}v_iv_j$ and write $a_4$ for the fourth
inverse coefficient. Uniformly off the knots the normalized
phase correction is
\[
 \frac{\theta_s-\pi(T^{3/2}-k)}{H_1(T)}
 =d+\frac{e}{X}(v+L)
 +\frac{a_4(v^2+Lv+B)+bd\,v^2}{X^2}+O(X^{-3}).
\]
Indeed, apply the interpolation identity of Theorem~\ref{law28}
to $1/(R-u)$ by translating all arguments by $u$. The ratio
of its interpolation error to that at $u=0$ is
$(1-u/T)^{-1}\prod_i(1-u/R_i)^{-1}$. The first two coefficients
give the displayed polynomials after scaling. The remaining
term is controlled by the same divided-difference bound using
the differentiated $O(R^{-4})$ remainder in $R G_s(R)$.
For conversion to phase use
$\phi_s'(G_s(T))=\alpha\sqrt T/G_s'(T)$ with
$1/G_s'=1+b/T^2+O(X^{-3})$. The position error is
$O(|H_1|/\sqrt X)=O(X^{-2})$, and $\phi_s''=O(X^{-1/2})$
there by inverse differentiation. Hence the nonlinear error
after division by $H_1$ is $O(X^{-3})$.

At the two sites $|H_1|\asymp X^{-3/2}$ and the $v$ values
stay uniformly separated, since rounding perturbs $T$ by
$O(X^{-1/2})$. The absolute sine of the mean phase tends to
one there. The first two rows follow directly. For the last,
the polynomial
\[
 \Delta a_4(v^2+Lv+B)+d\,\Delta b\,v^2
\]
cannot vanish at both sites. Divide by $v^2$ and put $u=1/v$.
The result is $\Delta a_4(1+Lu+Bu^2)+d\,\Delta b$.
The two values of $1+Lu+Bu^2$ are bounded and separated by
a positive constant, since their difference factors as
$(u_2-u_1)(L+B(u_1+u_2))$. Thus the two evaluations recover
$d\,\Delta b$ by a uniformly bounded linear combination.
This quantity is nonzero by Theorem~\ref{signlaw}, giving
a lower bound for the larger absolute evaluation for the fixed
pair. The cosine difference identity gives the lower bounds,
and the uniform phase estimates give the upper bounds everywhere.
No assertion of a common finite cutoff for all pairs follows.
\end{proof}
\section{Recovery after any fixed number of cancellations}\label{all30}
The zero-level exception in Theorem~\ref{read29} can be removed.
We first show why a first surviving coefficient always exists.

\begin{lemma}[Nontermination]\label{tail30}
For each $-1\le s<1$ the inverse expansion
$G_s(R)\sim R-h(s)+\sum_{n\ge1}a_n(s)R^{-n}$ has infinitely
many nonzero inverse coefficients. For fixed $q\ge1$ the first
nonzero index beyond $q$ is bounded on each compact parameter
interval in this slice.
\end{lemma}
\begin{proof}
Fix $-1<s<1$. Use the final scale of Section 3.
There is one zero of $F_s-s$ in every gap, so the number
of its zeros up to $y$ is asymptotic to $y^{3/2}$. Each such
zero contributes at least $\sqrt2$ to the product modulus
at $iy$ apart from the common prefactor $1-s$. Consequently
the jumps of $V$ on the four diagonal rays in Section 3
are $O(\exp(-c|t|^3))$ for some $c>0$, by the same two
logarithms and reflection. The positive dilation changes
only the constants.

Here are details of the resulting remainder estimate.
On a closed subsector of $|\arg t+\pi/2|<\pi/4$, expand
the Cauchy kernel for $V(t)/t^5$ in the first $N$ powers
of $w/t$. The remainder after multiplication by $t^5$ is
bounded by
\[
 C |t|^{4-N}\bigl(A^N+
 \int_1^\infty r^N e^{-cr^3}\dd r\bigr)
 \le C |t|^4 (B N^{1/3}/|t|)^N,\qquad N\ge1.
\]
The inner circle gives the first term, and on each ray
$|w-t|\ge c_1|t|$. For the last bound maximize
$r^N e^{-cr^3/2}$ and integrate the remaining exponential.
Thus if the formal Laurent series converges near infinity,
$V$ differs from its sum by $O(e^{-c_2|t|^3})$ on this
subsector. Indeed take $N=\lfloor\epsilon |t|^3\rfloor$
for small fixed $\epsilon$ and bound the convergent tail
geometrically.

Suppose $G_s$ terminates formally at a Laurent polynomial $P$.
Its inverse $B_0(z)$ at infinity is convergent, since
$1/P(1/u)=u+O(u^2)$ is analytic at zero. By formal inversion
the series of $\phi_s(z)=iV(-i\sqrt z)$ is the convergent
expansion of $\pi B_0(z)^{3/2}$ with the positive branch
on the positive ray. Hence their difference is exponentially
small in $|z|^{3/2}$ throughout $|\arg z|\le\theta$ outside
a disk, for any fixed $\pi/3<\theta<\pi/2$.

For completeness, put $z=\zeta^{2/3}$ in this difference
and call it $E(\zeta)$. It is analytic on a right half-plane
$\Re\zeta>a$ with $|E|\le C e^{-c_3|\zeta|}$. On a line
$\Re\zeta=b>a$ the integral of $E(\zeta)e^{p\zeta}\dd\zeta$
is analytic for $|\Im p|<c_3/2$. For real $p<0$ it is zero
by moving the line to the right, the horizontal edges vanishing
by exponential decay. Analytic continuation and Fourier uniqueness
on the line now give $E=0$. Thus
$F_s(P(R))=\cos(\pi R^{3/2})$ for large positive $R$.
Both sides are single-valued analytic on the punctured plane
by the even cosine series. At $R=-x$ the left side tends to
$s$ and the right side is $\cosh(\pi x^{3/2})$, a contradiction.

For $s=-1$ use $\delta_{2j}(-1)=2^{2/3}\delta_j(0)$
and uniqueness of coefficients to get
$a_n(-1)=2^{2(n+1)/3}a_n(0)$. Finally the open sets
$\{s:a_n(s)\ne0\}$, $n>q$, cover the compact interval
by continuity and nontermination. Take a finite subcover.
\end{proof}

\begin{theorem}[Two readings at arbitrary fixed order]\label{pair30}
Fix $q\ge1$, $r\ge q+2$, and the separated knots of
Theorem~\ref{law28} with $m\asymp k$. Use the two rounded
sites of Theorem~\ref{read29}, independently of the parameters.
For any fixed $s\ne t$ put
\[
 n=\min\{j>q:(a_j(s),a_j(t))\ne(0,0)\}.
\]
Choose $l=0$ if $\Delta a_n\ne0$, $l=1$ if $\Delta a_n=0$
and $\Delta a_{n+1}\ne0$, and $l=2$ otherwise. Then
\[
 \max_{i=1,2}|P_s(z_i)-P_t(z_i)|
 \asymp \|P_s-P_t\|_\infty
 \asymp k^{-(2n-1+2l)/3}.
\]
Here $z_i$ are the block fractions after rounding. In particular
the two readings eventually distinguish every fixed pair, including
pairs with any finite run of common zeros. The constants and
starting index are pair dependent.
\end{theorem}
\begin{proof}
Write $X=k^{2/3}$, $v=X/T$, $v_i=X/R_i$, $p=n-q-1$.
Define $C_j$ and $B_j$ by
\[
 \sum_{j\ge0}C_j y^j=\prod_i(1-v_i y)^{-1},\qquad
 B_j(v)=\sum_{a=0}^j C_a v^{j-a}.
\]
All variables $v,v_i$ stay in a fixed compact subset of
$(0,\infty)$, so for fixed indices these positive polynomials
are bounded above and away from zero. Off the knots put
$D_s=(\theta_s-\pi(T^{3/2}-k))/H_q(T)$. For either parameter
the following expansion holds uniformly:
\[
 X^pD_s=a_n B_p+\frac{a_{n+1}B_{p+1}}{X}
 +\frac{a_{n+2}B_{p+2}+b(s)a_n v^2 B_p}{X^2}
 +O(X^{-3}).
\]
Indeed multiply $G_s$ by $R^q$ and discard the reproduced
polynomial. The remaining powers start at $R^{-1-p}$.
The translated interpolation identity in Theorem~\ref{read29}
gives the error for $R^{-1-j}$ relative to $R^{-1}$ as
$X^{-j}B_j(v)$. The differentiated remainder $O(R^{-4-p})$
contributes $O(X^{-3-p})$ in that ratio by divided differences.
The position error is $O(|H_q|X^{-p-1/2})=O(X^{-n})$.
As before the linear phase factor contributes $1+b/T^2+O(X^{-3})$.
The quadratic error in $X^pD_s$ is
$O(|H_q|X^{-p-3/2})=O(X^{-n-1})$, sufficient since $n\ge2$.

At the rounded sites $|H_q|\asymp X^{-q-1/2}$ and the mean
phase has absolute sine tending to one. The first two cases
follow by positivity. In the last case $a_n$ is common and
nonzero. Divide the coefficient difference at order two
by $v^2B_p$ and put $u=1/v$, $S_j(u)=\sum_{a=0}^j C_a u^a$.
The result is
\[
 \Delta a_{n+2} W_p(u)+a_n\Delta b,\qquad
 W_p(u)=\frac{S_{p+2}(u)}{S_p(u)}
 =1+\frac{C_{p+1}u^{p+1}+C_{p+2}u^{p+2}}{S_p(u)}.
\]
For $j>p$ the derivative of $u^j/S_p$ equals
$\sum_{a=0}^p(j-a)C_a u^{j+a-1}/S_p^2$ and is uniformly
positive on the allowed compact range. The rounded $u$ values
remain separated, so the two evaluations recover the nonzero
intercept $a_n\Delta b$ by a bounded linear combination.
Here $\Delta b\ne0$ by Theorem~\ref{signlaw}. This proves
the last lower bound via the cosine difference formula.
The same expansion gives each upper bound over the entire
block, with zero difference at knots.
\end{proof}

\paragraph{What the infinite noiseless record determines.}
For a single parameter use its own first nonzero $n>q$.
At the rounded sites the base phase is an odd multiple of
$\pi/2$ and the correction tends to zero. Thus it is exactly
$\arcsin(-P_s/\sin(\pi(T^{3/2}-k)))$ eventually.
From either site $p=-\lim\log|D_s|/\log X$ and
$a_n=\lim X^pD_s/B_p$. Subtract $a_n B_p$ from $X^pD_s$,
multiply by $X/B_{p+1}$ and take the limit to obtain $a_{n+1}$.
Subtract both known terms from $X^pD_s$ and multiply by
$X^2/(v^2 B_p)$ at each site, giving $Z_i$.
Writing $W_i=W_p(u_i)$, one obtains
\[
 b(s)=\frac1{a_n}\lim_{k\to\infty}
 \frac{W_2Z_1-W_1Z_2}{W_2-W_1}.
\]
All geometric factors use the actual rounded sites at each
index. Strict order of $b$ identifies $s$ in the known family.
This limit procedure uses exact data and does not give uniform
stability near a vanishing coefficient.

\begin{theorem}[Four readings across three scales]\label{four30}
For a fixed parameter use the same design at $k,8k,27k$,
multiplying every knot index by $1,8,27$ respectively.
Take the first rounded site on all three blocks and the
second on the first block only. These four values determine
an estimate of $b$ with error $O(X^{-1})$ for all sufficiently
large $k$, without supplying $p$ or any $a_j$.
The same rate holds for absolute observation errors
$O(X^{-n-5/2})$, with $n$ the first nonzero index beyond $q$.
\end{theorem}
\begin{proof}
For the three scales write $\lambda=1,4,9$, so $X$ becomes
$\lambda X$ and the $v_i$ are unchanged. The first-site
$v$ values differ by $O(k^{-1})$ due to rounding. The ratio
of the first-site $D_s$ at $8k$ to that at $k$ tends to
$4^{-p}$. Thus rounding the negative base-four logarithm of
its absolute value gives $p$ eventually. The stated noise
changes each $D_s$ by $O(X^{-p-3})$ since the arcsine is
locally Lipschitz here and $|H_q|\asymp X^{-q-1/2}$.

For each reading take response $(\lambda X)^p D_s$ and row
\[
 (B_p,\ B_{p+1}/\lambda,\ B_{p+2}/\lambda^2,\
 v^2 B_p/\lambda^2)
\]
at the actual site. The coefficient vector is
$(a_n,a_{n+1}/X,a_{n+2}/X^2,b a_n/X^2)$ up to response
errors $O(X^{-3})$. The matrix has uniformly bounded inverse.
Indeed before rounding, a null vector gives a quadratic in
$1/\lambda$ vanishing at three distinct arguments at the first
site. Its first two coefficients vanish, and the remaining
two unknowns vanish by the two-site determinant above.
Compactness of the allowed normalized geometries gives the
uniform bound, preserved by the small rounding perturbation.
Solve the system and multiply the fourth component divided
by the first by $X^2$. Since $a_n\ne0$ is fixed this yields
the asserted accuracy. The required precision depends on
the unknown index, and the statement gives no fixed noise floor.
\end{proof}
\section{Exchanging a knot and a reading}\label{swap31}
We count function values. The indexed landmark positions used
to form each query are supplied to the interpolation device.
The estimator receives only the value and the design indices.
This distinction matters for lower bounds. Keep $q\ge1$ and
$r\ge q+2$ fixed. All noise bounds below are deterministic.

\begin{theorem}[Two adaptive readings]\label{two31}
Take the pool of indices $k,2k,\ldots,(r+1)k$. In the first
query omit $3k$ from the knots and read at $T=(3k+1/16)^{2/3}$.
In the second omit $2k$ instead and read at $(2k+\delta)^{2/3}$
with the offset below. For each fixed parameter, let
$n=q+1+p$ be the first nonzero index after $q$. With absolute
value errors at most $\epsilon$ and
$\epsilon X^{n+3/2}=o(1)$, the estimate satisfies
\[
 |\widehat b-b|\le C_s(X^{-1}+\epsilon X^{n+3/2}),
 \qquad X=k^{2/3}.
\]
Thus the accuracy of Theorem~\ref{four30} is retained with two
queries. The knot lists differ and use $r+1$ distinct landmarks.
\end{theorem}
\begin{proof}
For the full pool put $x_i=i^{-2/3}$ and let $h_j$ denote the
complete homogeneous polynomial of degree $j$ in all pool
variables ($h_0=1$). Write $L=h_{p+1}/h_p$, $M=h_{p+2}/h_p$.
For query $i$ replace $x_i$ in this list by
$v_i=(i+\delta_i/k)^{-2/3}$, where $\delta_3=1/16$.
Use superscript $(i)$ for evaluation on this perturbed list.
The $B_j$ of Theorem~\ref{pair30} are exactly $h_j^{(i)}$.

At the pool $0<L_3\le L_2$ for $L_i=\partial_{x_i}L$.
Indeed the $h_j$ are log concave in $j$: each geometric
sequence has a lower triangular Toeplitz matrix with
nonnegative two-row minors by direct inspection. Convolution
preserves this by matrix multiplication and Cauchy--Binet on
finite truncations. Adjacent minors give the assertion.
Differentiating the generating function and putting $h_{-1}=0$
gives
\[
 L_i=\sum_{a=0}^p x_i^a
 \frac{h_{p-a}h_p-h_{p-1-a}h_{p+1}}{h_p^2}.
\]
All coefficients are nonnegative and the last is positive.

Decode the phase correction at each reading by locally
inverting cosine about the known base phase, then divide by
$H_q$ to obtain $\widetilde D_i$. For example, remove the
known sign $(-1)^{ik-k}$ before applying $\arccos$ and subtract
$\pi\delta_i$. First estimate $p$ by rounding
$-\log|\widetilde D_3|/\log X$ to the nearest nonnegative
integer. This is eventually correct since $X^p D_3$ tends
to $a_n h_p\ne0$ and $|H_q|\asymp X^{-q-1/2}$.
Set
\[
 \delta_2=\frac1{16}(2/3)^{5/3}L_3/L_2 .
\]
This is positive and below $1/16$, independent of $k$ once
the index is correct. Thus both local inverse derivatives
are bounded for the fixed parameter. Outside the eventual
regime use an arbitrary fallback on invalid inputs.
Taylor expansion at the common pool gives
$L^{(3)}-L^{(2)}=O(k^{-2})$: the first variations
$-(2/3)i^{-5/3}\delta_i L_i/k$ agree. Also
$M^{(3)}-M^{(2)}=O(k^{-1})$.

Write $Y_i=X^p\widetilde D_i/h_p^{(i)}$. The proof of
Theorem~\ref{pair30} applies at either interior site and gives
\[
 Y_i=a_n+\frac{a_{n+1}L^{(i)}}X+
 \frac{a_{n+2}M^{(i)}+b a_n v_i^2}{X^2}
 +O(X^{-3}+\epsilon X^{n-1/2}).
\]
Consequently take
\[
 \widehat b=\frac{X^2(Y_3-Y_2)}{(v_3^2-v_2^2)Y_3}.
\]
The two nuisance terms cost $O(X/k^2+1/k)$ after scaling,
and $Y_3=a_n+O(X^{-1})$. This proves the bound.

If $d(s)=0$, the deterministic $X^{-1}$ term improves to
$X^{-3/2}=k^{-1}$. Indeed $n\ge3$ and the reciprocal phase
derivative factor is $1+b/T^2+O(X^{-4})$. The relative
quadratic error is $O(X^{-n-1})$. Retaining one further
term in the position expansion shows that the coefficient
of $X^{-3}$ in $Y_i$ is
\[
 a_{n+3}h_{p+3}^{(i)}/h_p^{(i)}
 +b v_i^2 a_{n+1}L^{(i)} .
\]
The first part differs by $O(1/k)$ between sites. The second,
after subtraction and scaling, supplies exactly the order
$X^{-1}$ correction to $bY_3$, up to $O(X^{-1}k^{-2})$.
The residual cost is $O(X^{-2}+k^{-1})$ by the same
divided-difference estimate through one further power.
\end{proof}

\begin{theorem}[Limits of one reading and noise]\label{limits31}
For $q=1$ one regular value cannot estimate $b$ uniformly
consistently even in the given family on a sufficiently large
compact interval. Here regular means $m\asymp k$ with the
spacing condition, a site separated from every knot by a
fixed fraction of the span, and base phase sine bounded away
from zero. In a comparison model with freely varying coefficients,
two regular readings are minimal for uniform consistency on
the rectangle below, and the noise term of Theorem~\ref{two31}
has optimal order there up to saturation.
\end{theorem}
\begin{proof}
For $q=1$ take any level strictly inside the interval of
Theorem~\ref{connection29}. Choose fixed points on both sides
of $s_*$ close enough to have $d$ below this level, and outer
points $-1$ and $t<1$ with $d$ above it. The normalized
one-site phase correction converges uniformly to $d$ on
$[-1,t]$ by Theorem~\ref{law28}. Thus two points in the two
disjoint closed outer subintervals give exactly the chosen
normalized level for every sufficiently large $k$, hence the
same value. Their $b$ separation is bounded below by strict
order. This is a worst-case assertion with moving pairs.

For general $q$ fix $n>q$ and consider local inverse maps
$G(R)=R+b/R+A/R^n$ for large $R$, $0\le b\le1$, $1\le A\le2$.
Define the observation by the same interpolation followed by
the phase $\pi(G^{-1})^{3/2}$ and the same sign convention.
These maps need not belong to the original family.
For one regular query $X^pD/B_p=A+O(X^{-2})$ uniformly.
At $b=0$ and $b=1$ continuity in $A$ yields identical
normalized level $3/2$ and hence identical values.
For the noise bound keep $A$ fixed. The position error
$E=u-G(T)=O(X^{-n})$ is independent of $b$ by reproduction.
Writing $y=G^{-1}(G(T)+E)$ gives $|y-T|=O(X^{-n})$ and
\[
 \partial_b y=(1/T-1/y)/G'(y)=O(X^{-n-2}).
\]
The value derivative is $O(X^{-n-3/2})$ uniformly for designs
with fixed geometry bounds and comparable scales. Two values
of $b$ separated by $c\min(1,\epsilon X^{n+3/2})$ therefore
admit the same midpoint reply at each query, for sufficiently
small $c>0$, even adaptively. Half this separation lower
bounds worst-case absolute error. Conversely the two-query
estimate is uniform on this rectangle for fixed $n$.
In this model the position error is exactly the single
$A$ term. Linear phase conversion has relative factor
$1+b/T^2+O(X^{-3})$ and quadratic conversion costs
$O(X^{-n-1})$ relatively. For the noise term alone one can
remove the expansion bias: use the exact output map with the
two offsets fixed by $n$. Its normalized responses
$(Y_3,X^2(Y_3-Y_2)/(v_3^2-v_2^2))$ converge in $C^1$
to $(A,Ab)$. Indeed $y-T=E/\int_0^1G'(T+t(y-T))\dd t$,
so the same expansions hold after one parameter derivative
by implicit differentiation, with denominator bounded away
from zero. The limit has a Lipschitz inverse on its image.
The perturbation has vanishing Lipschitz constant on the
convex rectangle. Minimum-distance fitting therefore gives
error $O(\min(1,\epsilon X^{n+3/2}))$, using a constant
estimate in the saturated regime. This lower bound does
not transfer automatically to the one-parameter family.
\end{proof}

\begin{theorem}[Uniform recovery on compact parameter intervals]\label{compact31}
On a fixed compact interval in the original slice, choose
$P$ bounding the first surviving offset $p$ by Lemma~\ref{tail30}.
There is a nonadaptive design with $2P+4$ values and uniform
error $O(X^{-1}+\epsilon X^{q+P+5/2})$ for $b$, hence also
for the parameter after projection onto the known range.
\end{theorem}
\begin{proof}
Use the two rounded sites of Theorem~\ref{pair30} on blocks
with all indices multiplied by $j^3$, $1\le j\le P+3$,
retaining the second site only for $j\le P+1$. Put
$\lambda=j^2$, $c_i=a_{q+1+i}X^{-i}$ and
$U=\max_{0\le i\le P}|c_i|$. Compactness gives
$U\ge c X^{-P}$ since the first $P+1$ coefficients never
vanish simultaneously. With $B_i$ at each actual rounded site,
the unscaled normalized response is
\[
 D=\sum_{i=0}^{P+2} c_i B_i\lambda^{-i}
 +\sum_{i=0}^P \frac{bc_i}{X^2}v^2 B_i\lambda^{-i-2}
 +O(U X^{-3}).
\]
Indeed the omitted linear tail is $O(X^{-P-3})$ by
Section~\ref{all30}'s divided-difference estimate.
The position error is $O(U X^{-q-1})$ and the normalized
quadratic error $O(U^2X^{-q-2})$. The remaining inverse
derivative terms cost $O(U X^{-3})$.

Fit the $P+3$ first coefficients and $P+1$ products as
independent unknowns. Before rounding, the first-site
polynomial in $1/\lambda$ vanishes identically for a null
vector by its $P+3$ zeros. This kills the first two unknowns.
The second-site polynomial then has a double zero at zero
and $P+1$ further zeros, hence also vanishes. At each degree
$i+2$ the two equations are invertible by the strict ratio
inequality for $W_i$ in Theorem~\ref{pair30}. Compactness
and small rounding perturbations give a uniformly bounded
inverse. Each fitted unknown has error
$O(U X^{-3}+\epsilon X^{q+1/2})$ after local phase decoding.
Select the largest fitted magnitude among the first $P+1$
coefficients, and multiply the corresponding fitted product
divided by this coefficient by $X^2$. In the small-error
regime the denominator is at least $U/2$, giving the stated
bound. Clip to the compact range, using a fixed in-range
fallback if undefined, to cover larger errors. Finally
$-b'$ is continuous and strictly positive on the compact
interval by Theorem~\ref{signlaw}. The proof gives existence
of $P$, not a numerical cutoff.
\end{proof}
\section{Finite exceptional sets and three generic readings}\label{generic32}
We retain the value-only convention of Section~\ref{swap31}.
The following results separate the length of a zero run from
the number of function values needed in the known family.

\begin{theorem}[Endpoint signs at every fixed order]\label{end32}
Each $a_n$ is real analytic, including an inward analytic germ
at $-1$. For fixed $n\ge1$, as $H=-h(s)\to\infty$,
\[
 a_n(s)\sim\frac{(-1)^n H^{n-1/2}}{\alpha(n-1/2)},
 \qquad \alpha=3\pi/2.
\]
In particular each coefficient has only finitely many zeros
on $[-1,1)$. For each fixed $q$ the first nonzero offset $p$
after $q$ is bounded even on this entire half-open interval.
\end{theorem}
\begin{proof}
Expand the gluing map $U_R$ of Section 5 through any fixed
inverse power using the rapid trace bounds. All moments are
analytic in the parameter increment. Formal inverse composition
at the landmarks followed by translation, as for $d$ in
Theorem~\ref{escape}, gives analyticity of each coefficient.
We also need one parameter derivative of remainders on compact
intervals. The flow $\partial_s G_s(R)=V_s(0)-V_s(G_s(R))$
and the Laplace integral in Theorem~\ref{connection29} give
an expansion of the derivative to every fixed order uniformly
there. Indeed convolution of finitely many exponential densities
bounds any fixed number of density derivatives uniformly
(differentiate distinct factors once and leave two undifferentiated).
Taylor expansion at the Laplace endpoint with bounded remainder
then applies. Integration over arbitrary parameter subintervals
identifies the coefficients with the corresponding derivatives.
The same spatial derivative estimates follow by differentiating
the Laplace integral, which inserts powers of its argument,
and using the differentiated expansion of $G_s$.

In time $H$, the inverse-power part of the velocity is formally
\[
 -\frac1M\sum_{\ell\ge0}(-1)^\ell
 D^{(\ell)}(c)\,G_s(R)^{-1-\ell},
\]
where $D^{(0)}=D$ and derivatives are spatial. We compare
coefficients first at fixed $H$. For fixed $\ell\ge1$,
$D^{(\ell)}(c)=o(H^\ell)$ as $H\to\infty$.
Indeed center and scale the first $\ell+1$ exponential
summands by multiplying them by $H$. Their rates $w_j/H$
tend to one by Theorem~\ref{escape21}. The convolution density
has derivative of order $\ell-1$ uniformly bounded and
exponentially decreasing on the right: differentiate
$\ell-1$ distinct factors as measures and leave two as
densities, all with a common small exponential weight.
For the remaining centered sum $S'$,
$\Pr(S'>c/2)\le4\sigma^2/c^2=o(1)$.
Condition on this remainder, evaluate the scaled derivative
at $H(c-S')$ and scale back by $H^\ell$. This proves the claim.

Induct on $n$. In the coefficient of $R^{-n}$ in
$G^{-1-\ell}$ (here a reciprocal power), the contribution
using only $R+H$ is
$(-1)^{n-1-\ell}\binom{n-1}{\ell}H^{n-1-\ell}$ for
$0\le\ell<n$. Each occurrence of a lower $a_j$ replaces
weight $H^{j+1}$ by $O(H^{j-1/2})$ by induction.
Since $D(c)\to1$ and $M\sim\alpha\sqrt H$, only $\ell=0$
contributes at leading order. Thus
$\partial_H a_n\sim(-1)^n H^{n-3/2}/\alpha$,
including the base case. Integration proves the formula.
The eventual sign and analyticity imply finiteness of the
zero set. At the finitely many zeros of $a_{q+1}$ apply
Lemma~\ref{tail30}; elsewhere $p=0$.
\end{proof}

\begin{theorem}[Three nonadaptive values]\label{three32}
Fix $q\ge1$, $r\ge q+2$, a compact interval $I\subset[-1,1)$
and any bound $P$ on $p$ there. A design coordinate consists
of $(z,v)$ in the open rectangle
$\Omega=(1/2,1)\times(3/4,9/10)$.
Take $K$ nearest to $k z^{-3/2}$ and the $r$ knots
$K,2K,\ldots,rK$. Read at the nearest half-integer phase
index to $K v^{-3/2}$, transformed back to the $R$ coordinate.
For an open dense set of full measure in $\Omega^3$,
the three values $\mathcal R_k(s)$ obey, for all sufficiently
large $k$ and all $s,t\in I$,
\[
 \|\mathcal R_k(s)-\mathcal R_k(t)\|_\infty
 \ge c X^{-q-P-5/2}|s-t|,\qquad X=k^{2/3}.
\]
Consequently nearest fitting to the exact known family gives
uniform error $O(\min(1,\epsilon X^{q+P+5/2}))$ for both
$s$ and $b$ under absolute noise $\epsilon$. The number of
readings does not require knowing $P$. The bound is not claimed
optimal. Each reading may use its own knot list.
\end{theorem}
\begin{proof}
Set $x=1/X$, $c_i(s)=x^i a_{q+1+i}(s)$,
$U_s=\max_{0\le i\le P}|c_i(s)|\ge c x^P$.
Use the finite vector
\[
 F_x(s)=((c_i(s))_{i=0}^{P+2},(x^2 b(s)c_i(s))_{i=0}^P).
\]
For $s\ne t$ put $N=\|F_x(s)-F_x(t)\|_\infty$.
By subtracting $x^2 b(t)\Delta c_i$ from the product
differences, and using $\inf_I|b'|>0$, we get
\[
 N\ge c x^2\max(U_s,U_t)|s-t|\ge c' x^{P+2}|s-t|.
\]
For actual rounded coordinates $z'=(k/K)^{2/3}$,
$v'=K^{2/3}/T$, define the polynomial row
\[
 L(z,v)=((z^i B_i(v))_{i=0}^{P+2},
 (z^{i+2}v^2 B_i(v))_{i=0}^{P}),
\]
where the knot variables in $B_i$ are $j^{-2/3}$,
$1\le j\le r$. For the normalized phase correction
$D_s$ using the local $H_q$ we claim
\[
 D_s-D_t=L(z',v')\big(F_x(s)-F_x(t)\big)+O(xN).
\]
The relative error matters for arbitrarily close pairs.
To see it, normalize the position error $u_s-G_s(T)$ by
multiplying by $\alpha\sqrt T/H_q$. The result $A_s$ equals
$\sum_{i=0}^{P+2}c_i(s)(z')^i B_i(v')+O_{C^1(I)}(x^{P+3})$
by interpolation as in Theorem~\ref{compact31} and the first
proof above. The site stays separated from all knots, so
bounded interpolation weights suffice for the remainder.
Thus $|A_s|\le C U_s$ and $|\Delta A|\le C N$.
Writing $G_s(T+w)=u_s$ gives $w=O_{C^1(I)}(x^{q+1})$
by the implicit equation and the position error bound.
Integrating the derivatives of $\pi R^{3/2}$ and $G_s(R)$
along the segment from $T$ to $T+w$ yields
\[
 D_s=A_s\left(1+x^2(z'v')^2 b(s)+O_{C^1(I)}(x^3)\right).
\]
Indeed $w/T=O_{C^1}(x^{q+2})$ and
$G_s'(T)=1-b(s)/T^2+O_{C^1}(x^3)$.
Taking differences, the last error costs
$O(x^3(N+U_t|s-t|))=O(xN)$, and omitted product terms
cost $O(x^{P+3}|s-t|)$. This proves the claim.
Rounding changes the row by $O(k^{-1})$.

We now choose three rows simultaneously for all small $x$.
Only the finite coefficient vector enters this step.
Use the dimension properties of restricted analytic geometry
in \cite[Sections 5--7, especially 6.3--6.5 and 7.1]{Tressl}.
The graph of
\[
 (s,t,x)\longmapsto (F_x(s)-F_x(t))/N,\quad
 s,t\in I,\quad s\ne t,\quad 0<x<1
\]
is definable in $\mathbb R_{\rm an}$ by analytic extension
on the compact parameter interval. Its dimension is at most
three. The part of its closure at $x=0$ lies in the frontier,
so its projection $E$ to the vector coordinates is compact
of dimension at most two. All its elements have norm one.

For any nonzero vector $e$, $L(z,v)e$ is a nonzero polynomial.
Indeed equate coefficients of $z$: at each degree $i+2$
the two possible factors $B_{i+2}(v)$ and $v^2B_i(v)$ are
independent by their constant terms. Degrees zero and one
are immediate. The zero set in $\Omega$ has dimension at most
one. The incidence set of $e\in E$ and three designs all
annihilating $e$ therefore has dimension at most $2+3=5$.
Its projection in the six-dimensional design domain is
relatively closed by compactness of $E$, and null with empty
interior by cell decomposition. Outside this projection the
maximum of the three absolute evaluations has a positive
minimum on $E$. By compactness the bound persists, with a
smaller constant, for all normalized differences at sufficiently
small $x$. This argument requires no definability of the
rounding operation or of the full phase.

The relative estimate above now yields maximum normalized
phase difference at least $cN$. Each $|H_q|\asymp x^{q+1/2}$,
and the absolute sine of the mean phase tends uniformly to
one at the rounded sites. This proves the value bound.
A minimizing fit exists by continuity and has value discrepancy
at most $2\epsilon$ from the truth. Apply the bound and the
Lipschitz continuity of $b$.
\end{proof}

For fixed $q,r$, a countable compact exhaustion shows that
almost every triple works on every compact interval, with
interval-dependent constants and onset. This argument neither
certifies a particular triple nor excludes simultaneous zeros
of adjacent coefficients. The endpoint signs bound the number
of exceptional parameters qualitatively, not numerically.
\section{An explicit moving design and a two-value criterion}\label{explicit33}
All queries here are fixed before the first response. As in
Section~\ref{generic32}, each query may have its own list of
landmarks. The design depends on the starting index, while
the parameter interval, the exceptional sets and the first
surviving order are not used to choose the sites.

\begin{theorem}[Explicit three-value design]\label{rule33}
Keep $q,r,I,P,X$ as in Theorem~\ref{three32}. For $k\ge3$ put
\[
 B=\log\log k,\qquad
 t_j=\tau_j+\frac1{100}\exp(-B^{j/4}),\qquad
 (\tau_1,\tau_2,\tau_3)=(0.81,0.84,0.87).
\]
Use $z_j=t_j^3$, $v_j=t_j$ in that theorem. Explicitly take
\[
 K_j=\lfloor k t_j^{-9/2}+1/2\rfloor,\quad
 J_j=\lfloor K_j t_j^{-3/2}\rfloor+1/2,\quad T_j=J_j^{2/3}.
\]
Read at $T_j$ using knots with indices $K_j,2K_j,\ldots,rK_j$.
For each $\eta>0$ and all sufficiently large $k$,
\[
 \|\mathcal R_k(s)-\mathcal R_k(t)\|_\infty
 \ge c_\eta (\log k)^{-\eta}X^{-q-P-5/2}|s-t|,
 \qquad s,t\in I.
\]
Thus exact nearest fitting has parameter error at most
$C_\eta\min(1,\epsilon(\log k)^\eta X^{q+P+5/2})$ for
absolute value noise at most $\epsilon$. No effective onset
is asserted. In particular the unperturbed limiting triple
is not certified by this result.
\end{theorem}

\begin{lemma}[Separated rates]\label{rates33}
Suppose $A$ is compact and definable in $\mathbb R_{\rm an}$
in $\mathbb R^d$, with $\dim A<d$. Let $u_j>0$ tend to zero,
with $u_{j+1}=o(u_j^m)$ for every fixed positive integer $m$.
Then $\operatorname{dist}((u_1,\ldots,u_d),A)\ge c u_d$
eventually, with the empty set understood as having infinite
distance.
\end{lemma}
\begin{proof}
We use polynomial boundedness of $\mathbb R_{\rm an}$
\cite[Remark 2]{Wilkie}. In particular a nonnegative definable
function $f(t)$ tending to zero at $0+$ is $O(t^\gamma)$ for
some $\gamma>0$. Unless eventually zero it is eventually
strictly increasing by monotonicity. Apply polynomial boundedness
to $1/f^{-1}(1/y)$ as $y\to\infty$.

For $d=1$ the set is finite. For $d>1$ let $A_0$ be the
projection onto the first $d-1$ coordinates of the trace at
height zero of the closure of $A\cap\{y_d>0\}$.
This trace lies in the frontier of the positive part, hence
$\dim A_0\le d-2$ by \cite[Theorem 6.5]{Tressl}.
If empty, positive heights are bounded away from zero.
Otherwise the maximum distance of the projections of points
of $A$ at heights in $(0,t]$ from $A_0$ (take the supremum,
or zero for an empty slice) tends to zero by compactness.
It is definable, hence $O(t^\gamma)$. At heights between
$u_d/2$ and $2u_d$ this is $o(u_{d-1})$, whereas the
horizontal target has distance at least $c' u_{d-1}$ from
$A_0$ by induction. At all other heights the vertical
distance alone suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rule33}]
Use the feature vector, norm $N$, row $L$ and compact set $E$
from Theorem~\ref{three32}, taking a nontrivial interval.
Restrict the row to $R(t)=L(t^3,t)$. Its entries are
\[
 t^{3i}B_i(t)\ (0\le i\le P+2),\qquad
 t^{3(i+2)+2}B_i(t)\ (0\le i\le P).
\]
Their lowest degrees are all distinct, since $B_i(0)>0$.
Thus $R(t)e$ is a nonzero polynomial for every $e\in E$.
For a fixed $e$ its zeros are finite. On the closed box
$Q=\prod_j[\tau_j,\tau_j+0.01]$ define
\[
 m(a)=\min_{e\in E}\max_j|R(a_j)e|.
\]
This continuous definable function has a compact zero set
$A$ of dimension at most two by the finite-fiber dimension
formula applied to the incidence set over $E$.
Lemma~\ref{rates33} applied to $A-\tau$ shows that the
displayed design stays at distance at least $c\exp(-B^{3/4})$
from $A$. If $A$ is nonempty the minimum of $m$ over $Q$
at distance at least $\rho$ from $A$ is bounded below by
$c'\rho^M$ for some $M>0$: apply polynomial boundedness to
its reciprocal at $\rho=1/y$. If empty, use a constant.
Consequently $m((t_j))\ge c''\exp(-M B^{3/4})$.

For $x=X^{-1}$ the supremum of the distances of the normalized
feature differences to $E$ is definable and tends to zero by
the definition of $E$ and compactness of the unit sphere.
The power bound in Lemma~\ref{rates33}'s proof makes it
$O(x^\gamma)$. The rows are bounded, so this loss, the
$O(k^{-1})$ rounding loss and the $O(x)$ relative remainder
of Theorem~\ref{three32} are negligible compared with the
last lower bound. For every $\eta>0$ we have
$M B^{3/4}<\eta B$ eventually. Conversion to values and
nearest fitting now proceed exactly as in that theorem.
The slowly varying offsets themselves need not be definable.
\end{proof}

\begin{theorem}[Two fixed queries away from repeated zero levels]\label{two33}
Use the pool and omissions of Theorem~\ref{two31}, now with
both offsets fixed in advance:
\[
 \delta_3=1/16,\qquad \delta_2=(2/3)^{5/3}/16 .
\]
Write $a=a_{q+1}$. If $a$ has at most one zero on $I$,
and any such zero is simple, the two values satisfy
\[
 \|\mathcal R_k(s)-\mathcal R_k(t)\|_\infty
 \ge c X^{-q-5/2}|s-t|\qquad(s,t\in I)
\]
for all sufficiently large $k$. Without the zero hypothesis,
the same two queries give pointwise consistent estimation
of $b$ for each fixed parameter under the noise regime of
Theorem~\ref{two31}, with error
$O_s(X^{-1/2}+\epsilon X^{n+3/2})$.
\end{theorem}
\begin{proof}
Use the normalized corrections $D_i$ for omissions $i=3,2$,
with local cosine inversion as before. Uniformly in $C^1(I)$,
\[
 D_i=a+X^{-1}a_{q+2}h_1^{(i)}+
 X^{-2}(a_{q+3}h_2^{(i)}+ba v_i^2)+O(X^{-3}).
\]
This is the expansion in Section~\ref{generic32} through
degree two with no division by $a$, valid for either knot
list by the same position argument. The offsets match
the first variations of $h_1$, so $\Delta h_1=O(k^{-2})$
between sites and $\Delta h_2=O(k^{-1})$. It follows that
\[
 \left(D_3,\frac{X^2(D_3-D_2)}{v_3^2-v_2^2}\right)
 =(a,ba)+O_{C^1(I)}(X^{-1}).
\]
The limiting curve is injective: away from zero take the
ratio and use strict order of $b$, and at zero use uniqueness.
Its derivative never vanishes by $b'\ne0$ and simplicity.
The divided-difference vector extends continuously across
the diagonal and has positive minimum norm on $I^2$.
This persists under the stated perturbation. Undo the linear
transformation, the normalizations and the local cosine
inversions to obtain the claim.

For a fixed parameter estimate $p$ from the first value as
in Theorem~\ref{two31}, but only use it in processing the
two responses. For general $p$ the difference of the two
ratios $h_{p+1}^{(i)}/h_p^{(i)}$ is $O(k^{-1})$ by smoothness.
The same estimator now incurs $O(X/k)=O(X^{-1/2})$ in place
of the matched first-order cost. The noise argument is unchanged.
\end{proof}

\paragraph{A limitation of this pair.}
If $a$ has two distinct simple interior zeros, this particular
pair actually fails to be injective for every sufficiently large
$k$. At the two zeros the limiting curve above has equal values
and independent tangents $a'(s)(1,b(s))$ by strict order.
The difference map in the two parameters therefore has an
invertible derivative there. Its zero persists under the
displayed $C^1$ perturbations: on a small closed ball in
disjoint parameter neighborhoods, subtract the perturbed
difference map multiplied by the inverse limiting derivative
from the identity. This is a contraction mapping the ball
into itself for large $k$. Equality of the transformed outputs
implies equality of the two readings. This conditional result
does not assert the existence of such zeros in the given family
or rule out other two-query designs.
\section{No zeros of the second coefficient}\label{positive34}
We close the zero question for $q=1$ by combining a shape
constraint with twelve interval certificates. The shape
constraint is also useful when pointwise samples alone give
no control between anchors.

\begin{lemma}[A convex auxiliary function]\label{convex34}
On any interval on which $C\ge h(s)$, the function
$g_C=d-Cb$ is strictly increasing and strictly convex.
\end{lemma}
\begin{proof}
Use $Q_s$ from Section~\ref{allorders}, and write
$D$ and $f$ for the distribution function and density of
the centered exponential sum. For $v\ge0$ put
\[
 L_s(v)=(\partial_v+C)Q_s(-v)
 =\frac{e^{-hv}}{K}\big[(C-h)D(c+v)+f(c+v)\big]>0 .
\]
Here $\partial_v$ acts on the composite function. By
Theorem~\ref{connection29} and $b'=-D(c)/K$,
$g_C'=L_s(0)$. Apply $\partial_v+C$ to the negative-argument
evolution equation in Section~\ref{allorders} to obtain
\[
 \partial_s L_s(v)=\int_0^\infty Q_s(u)
 \big[Q_s(-v-u)+(2u+v)L_s(v+u)\big]\dd u>0.
\]
For $v$ bounded, the negative-side function and its derivative
grow at most exponentially by the density bound, whereas
$Q_s(u)$ decays faster than any exponential, locally uniformly
in $s$. One may first integrate the evolution over a parameter
interval and then differentiate in $v$ from the right.
This justifies the mixed derivative at zero as well.
\end{proof}

\begin{theorem}[Computer-assisted positive minimum]\label{min34}
Throughout $-1\le s<1$ we have
\[
 \boxed{d(s)>0.000570.}
\]
The global minimum is less than $0.000671$ and every minimizer
belongs to $(0.40,0.55)$. No uniqueness assertion is needed.
\end{theorem}
\begin{proof}
We first explain the enclosure between anchors. In increasing
order use
\[
 -1,\ -0.5,\ 0,\ 0.2,\ 0.35,\ 0.40,\ 0.45,\ 0.50,\
 0.55,\ 0.60,\ 0.65,\ 0.70,\ 0.75 .
\]
The first anchor uses doubling from zero. On consecutive
anchors $u<v$ write $s=(1-z)u+zv$. Let $C_u$ be an upper
bound for $h(u)$ rounded upward to a multiple of $0.001$.
Use $b(s)\ge(1-z)b(u)+zb(v)$ by concavity.
Since $h$ decreases, Lemma~\ref{convex34} gives three affine
lower bounds for $d(s)$, the latter two whenever the required
neighbor exists:
\begin{enumerate}
\item Use $g_{C_u}(u)$ as a lower bound for $g_{C_u}(s)$.
\item Extend the secant of $g_{C_u}$ through $v$ and the next
anchor to the left.
\item Extend the secant of $g_{C_w}$ through the preceding
anchor $w$ and $u$ to the right.
\end{enumerate}
In each case add the corresponding nonnegative constant times
the chord of $b$. Combine equal terms at each endpoint before
taking lower interval bounds. For example the second line has
value $d(v)$ at $v$ and at $u$ its value is
\[
 (1+r)d(v)-r d(t)+C_u[b(u)-(1+r)b(v)+r b(t)],
 \qquad r=(v-u)/(t-v),
\]
where $t$ follows $v$. The third line is the reversed formula
with $C_w$. Minimize the maximum of the available lines at
endpoints and all in-range pairwise intersections.
The resulting lower bounds, rounded down in units of $10^{-6}$,
are as follows.
\[
\begin{array}{c|r@{\qquad}c|r}
 {}[u,v]&10^6 d\ \text{lower}&[u,v]&10^6 d\ \text{lower}\\\hline
 {}[-1,-.5]&8071 &[.45,.50]&570\\
 {}[-.5,0]&3235 &[.50,.55]&651\\
 {}[0,.2]&1713 &[.55,.60]&849\\
 {}[.2,.35]&882 &[.60,.65]&1188\\
 {}[.35,.40]&731 &[.65,.70]&1767\\
 {}[.40,.45]&606 &[.70,.75]&2684
\end{array}
\]
The unrounded bound on $[.45,.50]$ exceeds $0.00057012$.
At $s=.45$ the upper bound is $0.00067017475460$.
At $.75$, $h<0$ and $d>0.00409$, so Lemma~\ref{convex34}
with $C=0$ covers the entire remaining tail.

\paragraph{Verification of the anchors.}
Use the two charts of Section~\ref{threshold} at the twelve
parameters other than $-1$. The comparison applies as follows.
On the side $\Im w<0$ only negative levels $-j\pi$ can give
real $F_s$, and there $x>0$. The strict increase of the modulus
on those graphs from the corresponding critical point excludes
$[-1,1]$ as in Section 2; positive levels play no role.
The inverse disk argument still holds since
$\log((1+s)/(1-s))\le\log 7<\pi$. For $s=-1/2$, writing
$y=\log\cosh u$, the map $y\mapsto\log((e^y-s)/(1-s))$
has derivative between $2/3$ and one. Thus $w_s'/w_s\le3/u$
there, and the earlier $2/u$ applies for $s\ge0$.
Use the common comparison factor $24/\pi$.

Use the same 68-term polynomials per component and the same
last-panel replacement, with the 409 exact decimal entries
per anchor in \texttt{num34}. Split the first panel into
$[0,1/4]$ for $J/u$ and $[1/4,1/2]$ for $J$. On the first
disk $|u|\le9/32$ we have $|\cosh u-1|/(1-s)<0.165$,
so $|w_s|<0.181$ and $|t|<0.43$. On the added middle ellipse
$\cosh(0.875/4)\cos(0.375/4)>1$. For $a\ge2$ use
$\sinh(0.875a)-|s|>1-s$; the other small ellipses are unchanged.
In the tail $|\log(2(1-s))|\le\log 3$ and the discarded
logarithm is bounded by $2e^{-u}$ for $u\ge64$.
These inequalities preserve the $10^{80}$ ellipse bound
and $10^{-17}$ divided tail allowance of Section~\ref{threshold}.

With 420 Chebyshev roots on each of ten panels, the integer
interval upper bound on the sum of absolute components is
below $3\cdot10^{-14}$ at every sample. Use the integrated
interpolant estimate of Section~\ref{signed28}. The sum of
half-lengths times maximum weights is
$1/8+8/2+6/4=5.625$. The interpolation error below $10^{-23}$
and the discarded tail are covered by adding $10^{-17}$
to the sample bound (the last divided tail estimate is in
fact below $10^{-18}$ by the derivative bound at $u=64$).
Thus the position error, also valid for the shift by passage
to the limit, is below
\[
 (24/\sqrt2)\,5.625\,(3\cdot10^{-14}+10^{-17})<4\cdot10^{-12}.
\]

\paragraph{Uniform extraction remainder.}
The shift enclosures give $h(-1)<.41$, $h(0)<.26$ and
$-.04<h(.75)<0$. For $0\le s\le.75$, the velocity bound
and the reference residual give
\[
 Y_j-.26\le w_j(s)\le w_j(0)+h(0)-h(.75)\le Y_j+.30 .
\]
For negative parameters the earlier $.41$ bound applies.
In particular $|Y_j-w_j|\le.41$ throughout, and all positions
are bounded above by $Y_j+.30$ since they increase in $s$.
The formula for $c$ in the proof of Theorem~\ref{escape21}
shows that $c$ is nondecreasing: each subtracted difference
$1/w_j-1/(w_j+X)$ decreases. Therefore for $s\ge0$,
$M\ge c\ge c(0)>1.418$ by the 24-node comparison. It follows
that
\[
 \int_0^{.75}\frac{\dd s}{K_s}
 =\int_{-h(0)}^{-h(.75)}\frac{\dd H}{M}<\frac{.30}{1.418}.
\]
In the recurrence of Section~\ref{amp} retain the multiplier $.35$
since
\[
 1/[8.47(2^{4/3}-1)]+\max(1/8.47,.30/1.418)<.35 .
\]
With the 24 upward rounded bounds $Y_i+.30$, we obtain
\[
 (C_1,\ldots,C_6)=(.323,.222,.252,.385,.731,1.658),\quad U_7<5.
\]
At $j=64,126,263,490,1361,13378$ pad the
computed residuals by $8\cdot10^{-12}+5x^7$, $x=j^{-2/3}$.
As in Section~\ref{amp} extract the constant and linear
coefficients of the degree-five interpolant of the padded
residual divided by $x$. This encloses $b,d$ and completes
the certificate.
\end{proof}

\begin{theorem}[Sharp count for reciprocal reproduction]\label{count34}
For $q=1$ the fixed pair of Theorem~\ref{two33} has uniform
value separation at least $c_I X^{-7/2}|s-t|$ on every
compact interval $I\subset[-1,1)$ for sufficiently large $k$.
On any such interval containing $[0,.75]$, two readings are
minimal for uniform consistency in the noiseless value-only
model of Section~\ref{swap31} among the separated-knot
reciprocal rules of Section~\ref{signed28} with fixed $r$.
\end{theorem}
\begin{proof}
The upper count follows from Theorems~\ref{min34} and
\ref{two33}; under absolute noise $\epsilon$, nearest fitting
has error $O_I(\min(1,\epsilon X^{7/2}))$.
For one reading at a knot the value is independent of $s$.
Elsewhere the normalized phase correction of
Theorem~\ref{law28} equals $d(s)+O(X^{-1})$ uniformly,
even arbitrarily close to knots and at any allowed span.
The level $.002$ is strictly below $d(0)$ and $d(.75)$
and strictly above $d(.2)$ and $d(.55)$ by the certificate.
For every sufficiently large $k$ this normalized level thus
occurs in both $[0,.2]$ and $[.55,.75]$. The phases, hence
the observed values, agree exactly. The parameter separation
is at least $.35$, so every deterministic single-value
estimate has worst-case error at least $.175$. This argument
allows the query to depend on $k$, but not on hidden landmark
measurements. It does not claim optimality of the noise exponent.
\end{proof}
\section{The optimal noise exponent for reciprocal rules}\label{noise35}
For the original one-parameter family it is possible to improve
the noise exponent of Theorem~\ref{count34} without increasing
the number of readings. The key is a second coordinate which
resolves the repeated levels of $d$ already at the next order.

\begin{theorem}[A separating combination, computer assisted]\label{sep35}
Write $K_s=-F_s''(0)$ and $H=-h(s)$. Then
\[
 K_s\left(e'(s)+\tfrac7{10}d'(s)\right)>0.019
       \qquad(-1\le s\le0.89).
\]
On every compact interval $I\subset[-1,1)$ the map
$s\mapsto(d(s),e(s))$ is bi-Lipschitz.
\end{theorem}
\begin{proof}
Use the notation $D,f,c$ of Theorem~\ref{connection29}.
The coefficient of $R^{-3}$ in the velocity there gives
$K_s e'=(b-H^2)D(c)-2Hf(c)-f'(c)$, since
$G_s(R)=R+H+b/R+O(R^{-2})$.
Thus the quantity to enclose is
\[
 V=(b-H^2+0.7H)D(c)+(0.7-2H)f(c)-f'(c).
\]
The interval calculation below proves the displayed lower bound.

To pass beyond the certificate, $d(.89)>.0143$ whereas
$\max_{[-1,.75]}d<.01331$. For the latter assertion take each
consecutive pair $u,v$ through $.75$ on the grid below and
its next anchor $t$. Convexity of $d-.41b$ and the
backward extension of the $b$ secant at $v,t$ bound $d$ above by
\[
 \max(d(u),d(v))+.41
 \left[b(v)+\frac{v-u}{t-v}(b(v)-b(t))-b(u)\right].
\]
This uses concavity of $b$ and maximizes the chord discrepancy
at the left endpoint. The twenty comparisons are in the replay.
Since $d'>0$ on $[.75,1)$ by Theorem~\ref{connection29},
any distinct pair with common $d$ lies in $[-1,.89]$.
There the strict derivative inequality separates it by $e$.
The derivative vector is nonzero throughout the slice.
Continuity of the vector divided difference, with the derivative
on the diagonal, proves the compact bi-Lipschitz assertion.
\end{proof}

\subsection*{Certificate for the separating combination}
The following specifies the interval calculation in
\texttt{check35.py} and \texttt{num35}. All numerical
bounds used for a sign are outward bounds. In particular
\texttt{num35/fixed.py} uses integer endpoints in units of
$2^{-300}$. The exponentials and trigonometric functions use
the same enclosures as the reference calculation, with the
centered trigonometric argument reduced to modulus at most four. The grid consists
of the thirteen anchors in Theorem~\ref{min34} together with
\[
 -.875,\ -.75,\ -.625,\ -.375,\ -.25,\ -.125,\
 .10,\ .275,\ .80,\ .84,\ .88,\ .89 .
\]

\paragraph{Additional chart enclosures.}
Keep the earlier anchor enclosures and use the same chart
method for the twelve additions. The largest boundary
logarithm $\log(1.89/.11)$ is below $\pi$. For negative
parameters the derivative of the change in logarithmic
coordinate is between $1/2$ and one, so the comparison factor
$32/\pi$ suffices. Bisect the first panel of the previous
calculation once more, dividing by $u$ only on $[0,1/8]$
at the origin. On $|u|\le9/64$,
$|\cosh u-1|/.11<.092$. On the new middle ellipse use
$\cosh(.875/8)\cos(.375/8)>1$.
For $a\ge2$, $\sinh(.875a)-|s|>1-s$ throughout this
range. The largest absolute tail logarithm is below $1.52$,
so the tail factors on the disk in the earlier estimate
remain bounded away from zero (in particular
$|T+r^3|\ge\sqrt{1-1.52(9/16)^6}-(9/16)^3>.79$
for the tail variable $T$ there). The same $10^{80}$ ellipse
bound and divided tail allowance therefore apply.
All 420 roots on each of eleven panels give component-sum
bounds below $8\cdot10^{-14}$. The integrated factor is at
most $32(6.1)/\sqrt2$, giving position and shift errors below
$2\cdot10^{-11}$ including interpolation and tail terms.

Here $H(.89)<.21$, so $|w_j-Y_j|\le.47$ by the velocity
comparison as in Theorem~\ref{min34}. The integrated multiplier
is below $.45$ since
$1/[8.47(2^{4/3}-1)]+.47/1.418<.45$.
Using $Y_j+.47$ for the 24 Fourier bounds gives
\[
 (C_1,\ldots,C_6)=(.345,.252,.302,.485,.969,2.300),
 \qquad U_0=.47,\quad U_2<.5,\quad U_7<15 .
\]
The same six-node extraction with residual padding
$4\cdot10^{-11}+15x^7$ yields the new $b,d$ boxes.
In particular $|b|<.13$ by monotonicity.

\paragraph{Intervals between anchors.}
Divide each interval into four equal parts in $H$, allowing
outward error at both ends. Keep the full anchor bounds on
$b$. For $j\le64$ evaluate the charts at the two anchors,
using $2^{2/3}g_0(j/2)$ at $-1$ and padding by
$5\cdot10^{-11}$. Intersect the increasing-position enclosure
with the enclosure from $w_j-H$ decreasing, adding the
current $H$ box to the latter. Denote the resulting positions
again by $w_j$ when used in interval expressions.

\paragraph{Tail of the characteristic product.}
Put $N=64$, $S_m=\sum_{j>N}Y_j^{-m}$ and
$T_m=\sum_{j>N}w_j^{-m}$. The trapezoid bound for $u^{-a}$
on $[N,\infty)$ is $a N^{-a-1}/8$, by integrating the
second derivative against the unit-interval error kernel.
Consequently
\[
 |S_2-.74805|<.00002,\quad |S_3-.0155|<.000004,\quad
 S_4\le3/5120 .
\]
The formula for $c$ in Theorem~\ref{escape21} gives
\[
 C=c+\sum_{j\le N}1/w_j
 =12.03125+\sum_{j>N}(1/Y_j-1/w_j)+E,\quad
 |E|\le (2/3)N^{-5/3}/8 .
\]
Indeed subtract the integral of
$u^{-2/3}-(u^{2/3}+L)^{-1}$, which equals $\alpha\sqrt L$,
from the corresponding sum on the tail and let $L\to\infty$.
The second term has vanishing trapezoid error and boundary
value at $N$; the first gives the half-endpoint correction.
Replacing $Y_j$ by $w_j$ in the difference of the two
resolvents is justified by summable domination.

Write $w_j=Y_j+H+\delta_j$. For $j>N$ we have
$|\delta_j-b/Y_j|\le.5/Y_j^2$,
$|\delta_j|\le.16/Y_j$ and $w_j\ge.97Y_j$.
Expansion with remainders gives
\[
\begin{aligned}
 |C-12.03125-.74805H-.0155(b-H^2)|&<.0011,\\
 |T_2-.74805+.031H|&<.001,\\
 |T_3-.0155|&<.0012,\qquad T_4<.00075 .
\end{aligned}
\]
For example with $a=.47$, $z=.97$ the errors in the tail
of $C$, $T_2$ and $T_3$ before rounding the sums are bounded
by $S_4$ times $.5+2a(.16)+a^3/z$,
$2(.16)+3a^2/z^4$ and $3a/z^4$, respectively.

\paragraph{Inversion and error budget.}
Let $\chi(t)=\mathbb E\exp(it(S-c))$. Its finite factors
after extracting $e^{-itC}$ are
$\prod_{j\le64}(1-it/w_j)^{-1}$. The remaining log product
is $-T_2t^2/2-iT_3t^3/3$ with error at most $T_4t^4/4$,
by integrating the geometric remainder on the imaginary axis.
Use midpoints for $C$ and the model $.74805-.031H$, and
dyadic rates $r_j$ obtained by rounding the interval midpoints
down to multiples of $2^{-36}$. The finite product at these
rates and rational quadrature nodes is formed exactly before
outward division. For a log error use
\[
 E_t=t\left(\Delta C+\sum_{j\le64}|1/w_j-1/r_j|\right)
 +\Delta T_2\,t^2/2+.0012t^3/3+.00075t^4/4 ,
\]
where the deltas are maximal distances from the centers
including tail allowances. This uses the log derivative bound
$t$ with respect to inverse rate. Pad each component of
the centered approximation $\chi_0$ by
$|\chi_0| E_t\exp(E_t)$.

Integrate $-\Im\chi/t$, $\Re\chi$, $t\Im\chi$ on the
positive axis and divide by $\pi$, adding $1/2$ to the
first result, to obtain $D(c),f(c),f'(c)$. Their integrands
at zero are $c,1,0$. Composite Simpson quadrature on $[0,6]$
uses step $1/32$. The interval checks give $0<c<3.5$,
$\operatorname{Var}S<8$ using $.82$ for the variance tail.
The fourth-moment inequality in Section~\ref{rate23} gives
$\|S-c\|_4<8.4$, hence fourth and third absolute moments
below 5000 and 600. For the third integrand the fourth derivative is
bounded by $6(5000)+4(600)=32400$, and for the second by 5000.
For the first, $\sin(ty)/t=\int_0^y\cos(tu)\dd u$ requires
a fifth absolute moment. The centered exponential sum $S$
has cumulants $\kappa_m=(m-1)!\sum_j w_j^{-m}$ for $m\ge2$,
by expanding the log product at zero. With $v=\kappa_2<8$,
$\kappa_m\le(m-1)!v^{m/2}$. Expanding the exponential gives
\[
 \mathbb E S^6=\kappa_6+15\kappa_4 v+10\kappa_3^2+15v^3
 \le265v^3 .
\]
Thus $\|S-c\|_6\le265^{1/6}\sqrt8+3.5<11$ and the first
fourth derivative is bounded by $11^5/5<32400$.
After division by $\pi$ the error is below $.00049$.
At $t=6$ the tail product beyond 64 has modulus at most
$\exp(-.30\cdot36)<1/40000$ by $T_2>.72$, $w_j>15$
and $\log(1+x)\ge x/(1+x)$. Beyond 6 its modulus decreases.
The first six factors contribute at most $(4/t)^6$,
giving an additional error below $.00001$ for each integral.
With padding $.0005$ the smallest downward rounded lower
endpoint for $V$ over the 96 cells is $0.019948360$.

\begin{theorem}[Optimal deterministic noise rate]\label{optimal35}
Use reciprocal reproduction $q=1$ and the value-only oracle
of Section~\ref{swap31}. Let $I$ be a compact interval
containing $[0,.75]$ in the slice. Allow queries starting at
any integer $K\ge k$, with fixed knot count $r\ge3$ and
fixed spacing fraction as in Theorem~\ref{law28}. Assume
the class includes the knots $k,2k,\ldots,rk$.
Each reply has arbitrary absolute error at most $\epsilon$.
For large $k$ the minimax absolute parameter error is
\[
 \boxed{\asymp\min(1,\epsilon k^{5/3})}.
\]
Two fixed readings attain this order; the lower bound holds
even for arbitrarily many adaptive readings. For the particular
fixed exchanged pair of Theorem~\ref{count34}, the minimax
error instead has order $\min(1,\epsilon k^{7/3})$.
\end{theorem}
\begin{proof}
For the upper bound take the indicated common knot list and
phase indices $\lfloor 5k/4\rfloor+1/2$ and
$\lfloor 7k/4\rfloor+1/2$. Set $X=k^{2/3}$.
With $v_i=X/T_i$ at the two sites, the normalized phase
responses of Theorem~\ref{three32} satisfy in $C^1(I)$
\[
 D_i=d+X^{-1}(\ell+v_i)e+O(X^{-2}),\qquad
 \ell=\sum_{j=1}^r j^{-2/3}.
\]
Thus $(D_1,X(D_1-D_2)/(v_1-v_2))$ converges in $C^1$ to
$(d,e)$. The site variables stay separated, so
Theorem~\ref{sep35} and the divided-difference argument of
Theorem~\ref{two33} give uniform lower separation
$c X^{-1}|s-t|$ for the normalized pair. The sine factors
stay away from zero and $|H_1|\asymp X^{-3/2}$ at both
sites. Nearest fitting gives the stated upper bound, in
fact on any compact interval.

For a general query put $Y=K^{2/3}$. Uniformly over the
allowed spans and off the knots,
\[
 \|D-d\|_{C^1(I)}\le C/Y,\qquad |H_1|\le C Y^{-3/2}.
\]
For clarity the differentiated position estimate follows
by applying the divided-difference argument of
Theorem~\ref{law28} to the parameter derivative as well,
using the differentiated remainders of Theorem~\ref{end32}.
The position error is $O_{C^1}(|H_1|/\sqrt T)$.
The integral ratio for phase conversion used in
Theorem~\ref{three32} is $1+O_{C^1}(Y^{-2})$ since
$T\ge Y$; the implicit shift and its derivative are bounded
by the same order as the position error. This proves both
estimates by Theorem~\ref{scales28}. At a knot there is
no parameter dependence.

For any $0<\delta\le.1$ there exist $s,s+\delta$ in
$[0,.75]$ with equal $d$. Take a minimum point $s_0\in(.40,.55)$ from Theorem~\ref{min34}.
The continuous difference $d(s+\delta)-d(s)$ is nonpositive
at $s_0-\delta$ and nonnegative at $s_0$.
For this same pair every possible value query differs by
at most $C X^{-5/2}\delta$. Choose
$\delta=c\min(1,\epsilon X^{5/2})$ for small $c$ when
$\epsilon>0$. Midpoint replies are admissible under both
parameters at every step, forcing error at least $\delta/2$.

For the exchanged pair $D_3=d+O_{C^1}(X^{-1})$ and
$D_3-D_2=O_{C^1}(X^{-2})$ by Theorem~\ref{two33}.
The minimum of $D_3$ on $[0,.75]$ lies in $(.40,.55)$
eventually by the strict bounds in Theorem~\ref{min34}.
Use the same sliding difference argument for $D_3$ itself.
The first reply agrees and the second differs by at most
$C X^{-7/2}\delta$. This proves the matching lower bound
for that pair. The upper bound was given in
Theorem~\ref{count34}.
\end{proof}
\section{Which two readings attain the optimal rate?}\label{criterion36}
The design test below depends only on the prescribed indices and
sites. We give the argument with explicit inputs so that the
statistical conclusion can be checked separately from the analysis
of the entire functions.

\paragraph{Model and inputs.}
Fix a compact interval $[0,.75]\subset I\subset[-1,1)$.
The known family has a smooth increasing inverse phase chart
$F_s(G_s(R))=\cos(\pi R^{3/2})$ for large $R$, with
\[
 G_s(R)=R+H(s)+b(s)/R+d(s)/R^2+e(s)/R^3+O(R^{-4}).
\]
Assume the error after $j$ spatial derivatives is $O(R^{-4-j})$
also after zero or one parameter derivative, through $j=r+2$.
Assume the coefficients are $C^1$, $(d,e)$ is bi-Lipschitz on $I$,
and $d(.45)<\min(d(0),d(.75))$. In this supplement these inputs
come from the differentiated chart expansion, the separating
combination and three anchor boxes, respectively. The boxes give
$d(.45)<.000671$ and both endpoint values exceed $.003$.
No precise location, uniqueness or positivity of the minimum is required.

Fix $r\ge3$, $X=k^{2/3}$. Each reading uses integer indices
$k\le K=j_1<\cdots<j_r$, $R_i=j_i^{2/3}$, $R_1<T<R_r$,
with consecutive gaps at least $\eta(R_r-R_1)$ for fixed $\eta>0$.
For the Lagrange basis $L_i$ on these nodes the device returns
\[
 y_s=(-1)^K F_s(u_s),\qquad
 u_s=T^{-1}\sum_i L_i(T) R_i G_s(R_i),
\]
up to an arbitrary absolute error $\epsilon$. The estimator knows the
design and family but receives no positions. For two fixed readings
let $\mathcal E_k$ be the infimum over estimators of the worst
absolute error in $s$, over $I$ and both allowed perturbations.
Call a sequence of readings regular if for fixed $A,a>0$
\[
 R_r\le AX,\quad \min_i |T-R_i|\ge aX,\qquad
 |\sin(\pi T^{3/2})|\ge a.
\]
Define the observable design numbers
\[
 B=X\left(T^{-1}+\sum_i R_i^{-1}\right),\qquad
 g=|B_1-B_2|.
\]

\begin{theorem}[Two-reading criterion]\label{pair36}
For two regular readings, uniformly in $\epsilon\ge0$ for large $k$,
\[
 \mathcal E_k\ \gtrsim\
 \min\{1,\epsilon X^{5/2}/(g+X^{-1})\}.
\]
If $Xg\to\infty$, then
$\mathcal E_k\asymp\min\{1,\epsilon X^{5/2}/g\}$.
In particular the optimal order $\min\{1,\epsilon k^{5/3}\}$
holds uniformly in noise level if and only if $\liminf g>0$.

For identical node lists the sharper law
\[
 \boxed{\mathcal E_k\asymp\min\{1,\epsilon X^{5/2}/g\}}
\]
holds for every $g>0$, however small. For $g=0$ with identical
lists the worst error is bounded below by a positive constant even
without noise. Constants may depend on the input family, $I,r,A,a,\eta$.
\end{theorem}

\begin{proof}
Write $\alpha=3\pi/2$, $\omega(T)=\prod_i(T-R_i)$ and
\[
 P=(-1)^{r+1}\frac{\alpha\omega(T)}{T^{3/2}\prod_i R_i},
 \qquad D_s=\frac{\pi[(G_s^{-1}(u_s))^{3/2}-T^{3/2}]}{P}.
\]
On regular sites $|P|\asymp X^{-3/2}$. We claim
\[
 D_s=d(s)+X^{-1}B e(s)+X^{-2}Q_s,\qquad
 \|Q\|_{C^1(I)}\le C. \tag{*}
\]
Moreover for fixed nodes the same bound holds for
$\partial_\tau Q$ with $\tau=T/X$ on all sites at distance
at least $aX$ from the nodes, without a sine condition.

Indeed let $\mathcal L$ interpolate at the nodes. Multiplying the
interpolant of $1/(R+z)$ by $T+z$ and evaluating at $-z$ yields
\[
 (\mathcal L-\mathrm{Id})[(R+z)^{-1}](T)
 =\frac{(-1)^{r+1}\omega(T)}{(T+z)\prod_i(R_i+z)} .
\]
Negative differentiation at zero yields the second reciprocal.
Apply to $RG_s(R)$, whose polynomial part is reproduced exactly.
Its remaining error after the two reciprocals is $O(X^{-3})$
in scaled coordinates, including derivatives in $\tau,s$ and
their mixed derivative. The scaled nodes are uniformly separated
since $R_r-R_1\ge2aX$. Thus the interpolant of this error and
its scaled derivative have the same bound. Dividing by $T$ gives
\[
 u_s-G_s(T)=\frac{P}{\alpha\sqrt T}
 (d+X^{-1}Be+O(X^{-2})).
\]
Here and below these bounds include the indicated derivatives.
To check conversion, put $p=G_s^{-1}(u_s)-T$. In
$p\int_0^1 G_s'(T+vp)\,dv=u_s-G_s(T)$ the slope is
$1+O(X^{-2})$. Implicit differentiation gives
$p=O(X^{-2})$ also for $p_s,p_\tau,p_{s\tau}$:
each scaled differentiation of the slope at fixed $p$ costs
$X$ but gains an inverse power by the chart bounds, and the
implicit denominator is $G_s'(T+p)$. The ratio of the averages
of $\sqrt{1+vp/T}$ and $G_s'(T+vp)$ is therefore
$1+O(X^{-2})$ with these derivatives. This proves (*).

Write $\Delta$ for subtraction across two parameters $s,t$.
By the sine condition and the mean value theorem,
$|\Delta y_i|\asymp X^{-3/2}|\Delta D_i|$.
For $g>0$ the vector
\[
 \left(D_1,\frac{X(D_1-D_2)}{B_1-B_2}\right)
\]
differs from $(d,e)$ in $C^1$ by $O(X^{-1}+1/(Xg))$.
For common nodes this improves to $O(X^{-1})$: indeed
$g=|\tau_1^{-1}-\tau_2^{-1}|\asymp|\tau_1-\tau_2|$.
Within one gap integrate the mixed bounds in (*) along the segment.
Across different gaps the distance is at least $2a$ in scaled
coordinates, so boundedness alone gives
$\|Q_1-Q_2\|_{C^1}\le Cg$.
In either asserted upper-bound regime the perturbation has
Lipschitz constant tending to zero. Thus
$\max_i|\Delta y_i|\gtrsim X^{-5/2}g|s-t|$.
A closest fit in the maximum norm exists by compactness and has
signal error at most $2\epsilon$. The diameter bound gives saturation.

For the converse, (*) and the strict anchor inequalities place
every minimum of $D_1$ on $[0,.75]$ at a fixed positive distance
from both endpoints for large $k$, by continuity of $d$.
For every sufficiently small $\delta>0$, the difference
$D_1(s+\delta)-D_1(s)$ changes weak sign between a minimizer
minus $\delta$ and that minimizer. At a zero the first responses
agree and (*) bounds the second difference in value by
\[
 C X^{-5/2}\delta(g+X^{-1}).
\]
For common nodes replace the parenthesis by $g$ using the
preceding mixed estimate. Choose $\delta$ a sufficiently small
constant times the claimed lower rate for positive noise.
The midpoint replies are admissible at both parameters, forcing
error at least $\delta/2$. Identical sites allow fixed $\delta$
even at zero noise. Finally if $g\to0$ along a subsequence,
take $\epsilon=X^{-5/2}(g+X^{-1})$ there. The lower bound stays
positive while $\epsilon k^{5/3}\to0$, proving necessity.
\end{proof}

\paragraph{A design continuum.}
Use $j_i=ik$ and phase indices $T_1^{3/2}=\lfloor5k/4\rfloor+1/2$,
$T_2^{3/2}=T_1^{3/2}+m$, $1\le m\le k/2$ integral.
Both sine magnitudes equal one. The mean value theorem gives
$g\asymp m/k$, hence
\[
 \mathcal E_k\asymp\min\{1,\epsilon k^{8/3}/m\}.
\]
Adjacent readings cost a factor $k$ relative to macroscopic spacing.
Taking $m=\lfloor\sqrt{k}\rfloor$ gives exponent $13/6$.
For different node lists with $g=O(X^{-1})$ the general lower
bound does not supply a matching upper bound.

\subsection*{Second integration of the separation certificate}
The auxiliary script \texttt{audit36.py} retains the anchor boxes,
position enclosures and analytic tail estimates of Theorem~\ref{sep35}.
It uses five subdivisions per anchor interval, interval arithmetic
from mpmath 1.3.0 and the composite $3/8$ rule with step $1/60$.
At $t=j/60$ replace each inverse rate by $m_i/10^{12}$ near its
midpoint. The resulting finite product is exactly the ratio of
$(60\cdot10^{12})^{64}$ to $\prod_l(60\cdot10^{12}-\mathrm{i}jm_l)$
(where the imaginary unit in this expression is understood as
$\sqrt{-1}$ and the product runs over the 64 factors).
Carry $C,T_2,T_3$ as intervals in the exponential. For the sum
$\rho$ of maximal inverse-rate deviations, enlarge each component
by the upper modulus of the approximation times
$\exp(t\rho+.00075t^4/4)-1$.
On each three-step panel the cubic interpolation error uses
$|x(x-1)(x-2)(x-3)|\le1$ for $0\le x\le3$, by completing the
square. Including the tail, $6(32400)/(24\pi\,60^4)+.00001<.0003$.
The smallest lower endpoint for $V$ was $.021433147$.
All 192 overlaps of the two partitions had intersecting enclosures
for each of $V,c,D,f,f'$. This checks the integration implementation
with shared inputs. The original integer certificate remains the
basis of Theorem~\ref{sep35}.
\section{When reciprocal sums coincide}\label{second37}
We use the regular two-reading model above. In addition assume
the differentiated chart expansion through $a_5/R^5$ with
$O(R^{-6})$ remainder, $d>0$, $b'<0$, and
$(e+.7d)'>0$ on $[-1,.89]$. Assume that every distinct
equal-$d$ pair, and every zero of $d'$, lies there.
These are inputs from the full manuscript: the positive minimum,
the velocity formula, and the proof of the separating combination
(in particular $d'>0$ from $.75$ onwards). Only the sign test
below uses the extra shape assumptions.

For a reading write $x_i=X/R_i$, $v=X/T$, and define
\[
 \sum_{m\ge0}h_m z^m=(1-vz)^{-1}\prod_i(1-x_i z)^{-1},
 \qquad h_1=B,\quad 2h_2=B^2+v^2+\sum_i x_i^2 .
\]
Use $\Delta$ for first reading minus second, and put
\[
 (\lambda,\mu,\nu)=(X\Delta B,\Delta h_2,\Delta(v^2)),
 \qquad \rho=|\lambda|+|\mu|+|\nu|.
\]
All three numbers are known before measurement. For a $C^1$ function
$f$ let $[f]_{st}=(f(t)-f(s))/(t-s)$, extended by $f'(s)$
on the diagonal. Write $Z=\{(s,t)\in I^2:[d]_{st}=0\}$.

\begin{theorem}[Recovery at the second scale]\label{recover37}
For any two regular readings the minimax error satisfies
\[
 \mathcal E_k\gtrsim
 \min\{1,\epsilon X^{7/2}/(\rho+X^{-1})\}.
\]
Suppose $X\rho\to\infty$. If every limit point $(l,m,n)$ of
$(\lambda,\mu,\nu)/\rho$ satisfies
\[
 l[e]_{st}+m[a_4]_{st}+n[bd]_{st}\ne0
 \quad\text{on } Z, \tag{S}
\]
then $\mathcal E_k\asymp\min\{1,\epsilon X^{7/2}/\rho\}$.
A sufficient design-only test is
$\mu=o(\rho)$ and $\max(0,\lambda\nu)=o(\rho^2)$.
In particular, if $\Delta B=0$, $\Delta h_2=o(1)$ and
$|\Delta(v^2)|$ stays bounded below, the sharp exponent is $7/3$.
\end{theorem}

\begin{proof}
Let $\alpha=3\pi/2$, $\omega=\prod_i(T-R_i)$,
$P=(-1)^{r+1}\alpha\omega/(T^{3/2}\prod_i R_i)$ and
$D=\pi((G_s^{-1}(u_s))^{3/2}-T^{3/2})/P$.
Regularity gives $|P|\asymp X^{-3/2}$, and absolute differences
of noiseless readings across parameters are comparable to
$X^{-3/2}$ times those of $D$, by the sine bound.
Uniformly in $C^1(I)$,
\[
 D=d+X^{-1}Be+X^{-2}(h_2a_4+v^2bd)+O(X^{-3}).
 \tag{1}
\]
Indeed, for the degree $r-1$ interpolator $\mathcal L$,
\[
 (\mathcal L-\mathrm{Id})[(R-z)^{-1}](T)
 =\frac{(-1)^{r+1}\omega}{(T-z)\prod_i(R_i-z)} .
\]
Multiplication by $T-z$ and evaluation at $T=z$ fixes the
constant multiplying $\omega$. Apply this identity coefficientwise
to $RG_s(R)$, whose polynomial part is reproduced. Thus
$u_s-G_s(T)=P A/(\alpha\sqrt T)$ where
\[
 A=d+X^{-1}Be+X^{-2}h_2a_4+X^{-3}h_3a_5+O(X^{-4}).
\]
The bound follows from bounded scaled Lagrange weights and
$|P|/\sqrt T\asymp X^{-2}$. For later use retain one more order
of phase conversion:
\[
 D=A(1+X^{-2}bv^2+2X^{-3}dv^3)
     +X^{-3}Jd^2+O(X^{-4}),\qquad
 J=\frac{X^3P}{4\alpha T^{3/2}} . \tag{2}
\]
In fact $\phi=\pi(G_s^{-1})^{3/2}$ has derivative
$\alpha\sqrt T/G_s'(T)$ at $G_s(T)$ and second derivative
$\alpha/(2\sqrt T)+O(X^{-5/2})$ there by the chain rule.
The third derivative on the short displacement is $O(X^{-3/2})$.
These bounds persist under parameter differentiation along
the segment by the differentiated chart bounds and $G_s'\to1$.
Taylor expansion gives (2), hence (1).

Consequently $X^2\Delta D=\lambda e+\mu a_4+\nu bd+O_{C^1}(X^{-1})$.
The strict anchor inequalities keep a minimum of $D_1$ on
$[0,.75]$ a fixed distance from the endpoints. For each sufficiently
small $\delta>0$, $D_1(s+\delta)-D_1(s)$ has opposite weak signs
at the minimizer minus $\delta$ and at the minimizer. At a zero
the first responses agree and the second differ by at most
$C X^{-7/2}(\rho+X^{-1})\delta$. Choose $\delta$ a small constant
times the proposed lower bound for positive noise and use midpoint
replies, forcing error at least $\delta/2$.

For the upper bound, $(D_1,X^2\Delta D/\rho)$ has subsequential
$C^1$ limits $(d,le+ma_4+nbd)$. Condition (S) makes their vector
divided differences nonzero everywhere. Compactness gives a
uniform positive lower bound: otherwise a failing sequence has
a convergent direction and parameter pair, contradicting (S)
by $C^1$ convergence. Since $\rho=O(X)$, undoing the transformation
gives value separation at least $c X^{-7/2}\rho |t-s|$.
A closest fit in maximum norm has signal discrepancy at most
$2\epsilon$, proving the bound after using the diameter of $I$.
On $Z$ we have $[e]_{st}>0$ and $[bd]_{st}=d(s)[b]_{st}<0$,
including the diagonal. The design test gives $m=0$, $ln\le0$
and $|l|+|n|=1$, proving (S).
\end{proof}

\paragraph{Exact matching with recovery.}
From the pool $k,2k,\ldots,(r+1)k$ omit $ik$ for $i=3,2$
respectively. Set $v_i=i^{-2/3}+1/(100k)$ at the omitted site.
Both lists augmented by their reading variable have the same sum.
The phase indices are
$ik-(3/200)i^{5/3}+O(k^{-1})$, so the sine condition holds.
The limiting augmented multisets coincide, giving
$\Delta h_2=O(k^{-1})$, while the two $v_i^2$ have distinct limits.
The theorem gives order $\min(1,\epsilon k^{7/3})$.

\begin{theorem}[Exact matching with further loss]\label{loss37}
There exist two regular four-knot designs with different limiting
node sets and exactly equal $B$ for which
\[
 \mathcal E_k\gtrsim\min\{1,\epsilon k^{10/3}\}.
\]
This is a lower bound only.
\end{theorem}
\begin{proof}
Use target reciprocal nodes
\[
 (1,5,8,12)/13,\qquad(2,3,10,11)/13 .
\]
The unscaled lists have equal power sums $26,234,2366$
through order three (both are symmetric about $6.5$).
For target $x$ round $kx^{-3/2}$ to the nearest integer
and order the resulting indices increasingly. The actual scaled
reciprocals differ by $O(k^{-1})$ from their targets.
Let $L_i$ be the actual sum of reciprocal nodes of list $i$.
Set $v_1=(k/p)^{2/3}$ and $v_2=v_1+L_1-L_2$, so $\Delta B=0$.
Choose $p=\lfloor 2^{3/2}k\rfloor+j/8$, $0\le j<8$ integral,
with both phase indices at distance at least $1/10$ from integers.
Such a choice exists eventually: the second phase $kv_2^{-3/2}$
has derivative $(v_1/v_2)^{5/2}=1+O(k^{-1})$ in $p$.
Its eight residues therefore form a translated eighth-grid up to
$O(k^{-1})$. For each grid at most two points are excluded.
The sites tend in reciprocal coordinates to $1/2$, strictly
inside both spans and away from all nodes.

Equal power sums imply equal limiting $h_1,h_2,h_3$ by the
generating function (take its logarithm). Thus $\Delta h_2$,
$\Delta h_3$ and $\Delta v$ are $O(k^{-1})$. Equation (2) yields
\[
 \Delta D=X^{-3}(\Delta J)d^2+O_{C^1}(X^{-7/2}),
\]
since $k^{-1}=X^{-3/2}$. On the sliding pair with equal $D_1$,
the difference in $d$ is $O(X^{-1}\delta)$ by (1).
Thus the $d^2$ term contributes only $O(X^{-4}\delta)$
to the difference across parameters, even if $\Delta J$ does
not vanish. The second value gap is at most $C X^{-5}\delta$.
Midpoint replies as above give the claim.
\end{proof}
\section{Rounding decides the third scale}\label{round38}
Keep the model and notation of the preceding section.
In this section $A=(1,5,8,12)$ and $C=(2,3,10,11)$
denote the two numerator lists, with $x_n=n/13$ and
$\gamma_n=x_n^{-3/2}$. The two readings always use different
lists. All assertions are uniform over the noise level.

\begin{theorem}[Nearest integers do not give a uniform power law]\label{nearest38}
For the specific nearest-integer construction of
Theorem~\ref{loss37}, with any of its admissible phase choices:
\begin{enumerate}
\item On a set of positive lower natural density,
$\mathcal E_k\asymp\min(1,\epsilon k^{10/3})$.
\item Along an infinite subsequence,
$\mathcal E_k\gtrsim\min(1,\epsilon k^{11/3})$.
\end{enumerate}
Consequently no single exponent $p$ gives
$\mathcal E_k\asymp\min(1,\epsilon k^p)$ for all large $k$.
The matching upper bound on this subsequence is proved in Theorem~\ref{exact39}.
\end{theorem}

\begin{lemma}[Removing the curvature term]\label{remove38}
Suppose actual reciprocal nodes differ from the two target lists
by $O(u)$, $u=o(1)$, and the two regular sites have equal $B$.
Then, with $\mu=\Delta h_2$, $\nu=\Delta(v^2)$, define
\[
 W=\Delta D-X^{-3}(\Delta J)D_1^2 .
\]
Uniformly in $C^1(I)$,
\[
 W=X^{-2}(\mu a_4+\nu bd)+O(X^{-3}u+X^{-4}).
 \tag{3}
\]
In particular
$\mathcal E_k\gtrsim\min(1,\epsilon X^{7/2}/(u+X^{-2}))$.
If $X^2u\to\infty$, $|\nu|\asymp u$, and
$|\mu|\le c_*|\nu|$ for a sufficiently small fixed family-dependent
$c_*>0$, then
$\mathcal E_k\asymp\min(1,\epsilon X^{7/2}/u)$.
\end{lemma}
\begin{proof}
The target power sums agree through degree three and
$\Delta v=O(u)$ by matching $B$. Thus $\mu,\nu,\Delta h_3=O(u)$
even when the common limiting site varies. In (2) all third-order
terms except the one with $J$ have differences $O(u)$ in their
coefficients. Since $D_1^2-d^2=O_{C^1}(X^{-1})$ and $J$ is bounded,
(3) follows. The transformation $(D_1,D_2)\mapsto(D_1,W)$ and
its inverse are uniformly Lipschitz on the bounded response range.
It is used to compare noiseless signals only. For two parameters
at distance $\delta$ with equal $D_1$, constructed by the minimum
argument in Theorem~\ref{recover37}, the second value gap is at most
$C X^{-7/2}(u+X^{-2})\delta$. Midpoint replies give the lower bound.

The map $(d,bd)$ is bi-Lipschitz: recover $b$ by division since
$\min_I d>0$, then invert $b$ since $\min_I |b'|>0$.
Now $(D_1,X^2 W/\nu)$ differs from $(d,bd)$ in $C^1$ by at most
$C(X^{-1}+X^{-2}/u)+c_*\|a_4\|_{C^1}$. For sufficiently small
$c_*$ its lower Lipschitz constant stays positive. Undoing the
scaling and converting to values gives separation at least
$c X^{-7/2}u|s-t|$. Closest fitting proves the upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nearest38}]
Write $r_n=\operatorname{round}(k\gamma_n)-k\gamma_n$,
$c_n=2x_n^{5/2}/3$, and $\sigma_n=1$ on $A$, $-1$ on $C$.
The actual reciprocal is $x_n-c_nr_n/k+O(k^{-2})$.
With $S=\sum_n\sigma_n c_nr_n$, $U=\sum_n\sigma_n x_nc_nr_n$,
matching $B$ gives
\[
 k\nu=S+O(k^{-1}),\qquad
 k\mu=S/2-U+O(k^{-1}).
\]
Indeed $v_1-v_2=S/k+O(k^{-2})$, $v_i=1/2+O(k^{-1})$
and $2\mu=\nu+\Delta\sum x_{\rm actual}^2$.

The independent coordinates can be taken as
$\gamma_n$ for $n=1,5,8,12,10,11$ because
$\gamma_2=8\gamma_8$ and $\gamma_3=8\gamma_{12}$.
The six numbers are nonzero rational multiples of the square
roots of $13,65,26,39,130,143$, respectively. They are rationally
independent together with one. To see this, adjoin the square
roots of the distinct primes involved successively. At each
stage the earlier square-free products form a basis with independent
sign changes. If the next prime had a square root in that field,
every sign change would send it to itself or its negative, so it
would be a rational multiple of one basis product (distinct sign
characters). Prime valuations rule this out. The extension
therefore doubles the basis and admits the new sign change,
proving the induction from the rationals.

Every open box of the six residues modulo one is visited with
positive lower density. Indeed the time average of each nonconstant
integer Fourier mode tends to zero by the finite geometric sum
and independence. To pass to a box, minorize its indicator by a
nonzero product of triangular tents of height one supported inside.
Each tent has an absolutely convergent Fourier series (coefficients
$O((1+|j|)^{-2})$ by piecewise integration), so its product has
time average equal to its positive integral.

Set all target residuals zero except $r_5=t>0$ small and
\[
 r_{11}=-\frac{(1/2-x_5)c_5}{(x_{11}-1/2)c_{11}}t .
\]
This gives $S>0$ and $U=S/2$. The dependent residuals are continuous
near zero on the circle. An open box about this target, small
enough for the lemma, therefore yields $|\nu|\asymp k^{-1}$
and $|\mu|\le c_*|\nu|$ for large $k$. Apply the lemma with
$u=1/k$ to prove the first assertion.

For the second assertion only two linear forms need to be small.
Write $S(r),U(r)$ for the forms above on the residual cube
$[-1/2,1/2]^8$. Partition this cube into a fixed number of
boxes of side at most $1/4$. Further label each point by the
two bins of width $1/Q$ containing $S(r)$ and $U(r)$.
The total number of labels (including the box) is $O(Q^2)$,
since both forms are bounded. Among the first $C Q^2$ positive
integers, for a sufficiently large fixed integer $C$, two
indices $a>b$ have identical labels. For $k=a-b$,
$r(k)=r(a)-r(b)$ exactly: each component on the right has
modulus at most $1/4$ and is congruent to $-k\gamma_n$
modulo one. Thus $|S(r(k))|,|U(r(k))|\le1/Q$.

If the differences are unbounded, this gives a subsequence with
both forms $O(k^{-1/2})$. If they are bounded, one fixed
difference $k_0$ has both forms zero. To handle this alternative,
observe that for an integer vector $j$ of nearest indices,
\[
 S(r(k_0))=\sum_n\sigma_n c_n j_n
 -\tfrac23 k_0\sum_n\sigma_n x_n
 =\sum_n\sigma_n c_n j_n .
\]
The $c_n$ are rational multiples of the same square roots as
$\gamma_n$. In particular the $\sqrt{13}$ component occurs
only for $n=1$ and $j_1>0$, so independence precludes zero.

We obtain $|\mu|+|\nu|=O(k^{-3/2})$ from the first-order
formulas. In (3) keep $u=k^{-1}$ in the remainder. Since
$X^{-2}k^{-3/2}+X^{-3}k^{-1}=O(X^{-4})$, we have
$\|W\|_{C^1}=O(X^{-4})$. The same sliding pair as in the lemma
has second value gap at most $C X^{-11/2}\delta$.
This gives the lower bound with $X^{11/2}=k^{11/3}$.
At $\epsilon=k^{-11/3}$ the error stays bounded below on this
subsequence but is of order $k^{-1/3}$ on the first set.
No uniform power law can have both behaviors.
\end{proof}

\begin{theorem}[A controlled family of sharp rates]\label{controlled38}
Let $m=m(k)$ be any positive integer with $m=o(k)$.
Starting with the same nearest integers, increase the index for
$n=5$ by $1000m$ and decrease that for $n=11$ by $50m$.
There are explicit regular sites with exactly equal $B$ for which
\[
 \boxed{\mathcal E_k\asymp\min(1,\epsilon k^{10/3}/m).}
\]
Thus $m=1$ gives the missing uniform exponent for a modified
design. Taking $m=\lfloor k^\beta\rfloor$, $0\le\beta<1$,
realizes every exponent in $(7/3,10/3]$.
\end{theorem}
\begin{proof}
Use actual reciprocal nodes to form the differences
$L=\Delta\sum x_{\rm actual}$ and $M=\Delta\sum x_{\rm actual}^2$.
Put $u=m/k$. Taylor expansion as above gives
\[
 -L/u=P+E_1+O(u),\qquad -M/(2u)=Q+E_2+O(u),
\]
where $P=1000c_5+50c_{11}$,
$Q=1000x_5c_5+50x_{11}c_{11}$ and
$|E_i|\le\sum c_n/(2m)<.82$. Direct substitution gives
$83<P<84$ and $42<Q<43$. Hence $|L|\asymp u$ and
$w=M/(2L)$ lies in $(.48,.54)$ eventually.
This interval is inside both spans and separated from all target
nodes. First take $v_1^*=w-L/2$, $v_2^*=w+L/2$.
Then $B$ and $h_2$ match exactly since
$v_1^*-v_2^*=-L$ and $(v_1^*)^2-(v_2^*)^2=-M$.

To ensure regular sines choose $p=\lfloor k(v_1^*)^{-3/2}\rfloor
+j/8$ as in Theorem~\ref{loss37}, set $v_1=(k/p)^{2/3}$
and $v_2=v_1+L$. The second phase derivative is $1+O(u)$,
so again an admissible $j$ exists. Both sites move by the same
$O(k^{-1})$. Thus $\Delta B=0$, $|\nu|\asymp u$ and
$2\mu=M-L(v_1+v_2)=O(u/k)$.
The modified indices remain separated and at least $k$ eventually
since $m=o(k)$. Lemma~\ref{remove38} proves the claim.
\end{proof}
\section{Sharpness on the simultaneous small-residual subsequence}\label{sharp39}
The obstruction in Theorem~\ref{nearest38} has a matching upper
bound on the subsequence constructed in its proof. This requires
a new coefficient separation result. We use the differentiated
chart through $a_6/R^6$ with remainder $O_{C^1}(R^{-7})$,
including the corresponding spatial derivatives, as furnished
by the all-order expansion in this supplement.

\begin{theorem}[Sixth coefficient, computer assisted]\label{six39}
With primes denoting parameter derivatives,
\[
 V_6=\frac{a_6'-.16d'}{-b'}<-.004\qquad(-1\le s\le .89).
\]
On every compact interval of the slice, $(d,a_6)$ is bi-Lipschitz.
\end{theorem}
\begin{proof}
Use $z=-b$ as increasing coordinate. In the notation of the
velocity formula of this supplement, write $F_j=D^{(j)}(c)$
for the derivatives of the distribution function of the centered
exponential sum $S$ (here $F_0=D(c)$). Define
\[
 M_i=\sum_{j=0}^i\binom ij H^{i-j}F_j/F_0 .
\]
The inverse-power part of the velocity in $z$ is
$-\sum_{j\ge0}(-1)^j(F_j/F_0)G_s(R)^{-1-j}$.
Put $Y=G_s(R)-H$. Expanding first in $Y^{-1}$ gives coefficients
$(-1)^{i+1}M_i$ at $Y^{-i-1}$. Substitute
$Y=R+b/R+d/R^2+e/R^3+a_4/R^4+\cdots$ to obtain
\[
 \begin{aligned}
 d_z&=M_1,\qquad e_z=b-M_2,\qquad (a_4)_z=M_3-2bM_1+d,\\
 V_6&=M_5-4bM_3+3dM_2+(3b^2-2e-.16)M_1+a_4-2bd .
 \end{aligned}
\]
The interval calculation below proves the asserted sign.
Every distinct equal-$d$ pair and every zero of $d'$ lies
in $[-1,.89]$ by the separating-combination argument in the
full paper. There $a_6-.16d$ has strictly negative derivative.
The vector divided difference of $(d,a_6)$, extended to the
diagonal, thus has no zero. Compactness proves the result.
\end{proof}

\begin{theorem}[An exact subsequential noise exponent]\label{exact39}
In the nearest-integer design of Theorem~\ref{loss37}, on every
subsequence with $|\mu|+|\nu|=o(X^{-2})$ and for any admissible
phase choices, the minimax error satisfies
\[
 \boxed{\mathcal E_k\asymp\min(1,\epsilon k^{11/3}).}
\]
This includes the infinite subsequence from the two-form
argument in Theorem~\ref{nearest38}, where the sum is
$O(k^{-3/2})$. This does not assert a worst exponent over all
subsequences.
\end{theorem}
\begin{proof}
Write $t=X^{-1}$ and retain the exact $J$ of (2). For each
reading the position factor $A$ there has the additional term
$t^4h_4a_6$ with $C^1$ remainder $O(t^5)$ by the reciprocal
interpolation identity. The chart slope gives
\[
 L=1+t^2bv^2+2t^3dv^3+t^4(3e+b^2)v^4 .
\]
Inverting the phase as in (2) yields
$D=LA+t^3JA^2+O_{C^1}(t^5)$.
Indeed the relative correction to the leading second derivative
is $O(t^2)$, and the cubic displacement term divided by $P$
is $O(t^6)$. As $D-A=O_{C^1}(t^2)$, the quadratic term may
use $D^2$ instead of $A^2$ at the same precision.

Let $W=\Delta D-t^3(\Delta J)D_1^2$ as before.
Subtracting the two equations leaves an extra
$t^3J_2(D_1^2-D_2^2)$ of order $O_{C^1}(t^6)$ since
$\Delta D=O_{C^1}(t^3)$ by (2) under the hypothesis.
In $\Delta(LA)$ the first-order term cancels exactly, the
second-order contribution is $t^2(\mu a_4+\nu bd)$, and the
third-order contribution is $O_{C^1}(t^3/k)$ because
$\Delta h_3,\Delta v=O(k^{-1})$. At fourth order all products
involving lower coefficients agree in the limit by matching
the first three power sums and the limiting site. The difference
in fourth power sums of the two numerator lists is $720$.
Taking logarithms of the generating function for $h_j$ gives
$\Delta h_4\to\kappa=180/13^4$. Consequently
\[
 (D_1,X^4W)=(d,\kappa a_6)+o_{C^1}(1).
\]
Theorem~\ref{six39} gives a uniform lower Lipschitz bound.
Undoing the bounded shear, scaling and phase conversion gives
value separation at least $cX^{-11/2}|s-s'|$. For the converse,
on the sliding pair with equal $D_1$ the second value gap is
at most $C X^{-11/2}\delta$ by the same expansion. Closest
fitting and midpoint replies give the two bounds.
\end{proof}

\paragraph{Transition regime.}
More generally, if $X^2(\mu,\nu)\to(p,q)$ is finite, the second
limiting coordinate becomes $\kappa a_6+p a_4+qbd$ by the same
proof. The rate persists whenever its divided difference is
nonzero on $Z$, in particular throughout a neighborhood of
$(0,0)$. The proof does not classify cancelling directions.

\subsection*{Certificate for the sixth coefficient}
The script \texttt{check39.py} uses the same 25 anchor boxes,
first 64 positions, tail bounds and integer interval arithmetic
as this supplement's separating-combination certificate. These
are shared inputs. We describe the additional operations.

\paragraph{Fourier sums.}
Write $\chi(u)=\mathbb E e^{iu(S-c)}$. For $N=24$ or $32$,
sample at $u=j/N$, $0\le j\le7N$. With $x+iy=\chi(u)$,
sum the six components
\[
 (-y/u,\ x,\ uy,\ -u^2x,\ -u^3y,\ u^4x)
\]
with half weight at zero, where the values are $(c,1,0,0,0,0)$.
Divide by $\pi N$, add $1/2$ to the first component, and pad
each by $10^{-5}$ to enclose $F_0,\ldots,F_5$.
Use the characteristic product and logarithmic error enclosure
of the earlier certificate with midpoint rates rounded down
on the grid $1/(3\cdot2^{36})$, so the finite product uses
integer arithmetic for both meshes.

\paragraph{Discretization error.}
Put $P_0=2\pi N$ and $Y_0=S-c$. The checks give $w_1>.5$,
$w_8<5$, $\operatorname{Var} S<8$ and $0<c<3.5$.
For $\lambda=\pm1/4$, $\mathbb E e^{\lambda Y_0}<8$:
use $-u-\log(1-u)\le u^2$ for $|u|\le1/2$ and sum at
$u=\lambda/w_j$. The density $g$ of $Y_0$ satisfies
\[
 |g^{(l)}(y)|\le 16\cdot6^8 e^{-|y|/4},\qquad 0\le l\le4 .
\]
Indeed invert the exponentially tilted density and undo the
tilt, differentiating the combined exponential. The normalized
tilted characteristic function has modulus at most
$\min(1,6^8/|u|^8)$ by the first eight tilted rates
$w_j-\lambda<6$. Integrate with multiplier
$(|u|+1/4)^l$ and use $(5/4)^4(1+1/3)/\pi<2$,
choosing the sign of $\lambda$ according to $y$.

Periodize $g$ with period $P_0$. Its Fourier coefficients are
$\chi(j/N)/P_0$ up to the sign convention. The series and its
first four derivatives converge absolutely by the product bound.
Evaluation at zero gives the infinite density sums above.
The other translates contribute at most
$32\cdot6^8/(e^{P_0/4}-1)<10^{-8}$.
For the distribution function use the Fourier series of the
periodic sawtooth, $\sum_{j\ge1}\sin(2\pi j z)/(\pi j)
=1/2-\{z\}$ off the integers, at $z=Y_0/P_0$.
Taking expectations (or first using Abel means), the zero term
$c/P_0$ cancels the linear term since $\mathbb E Y_0=-c$.
The error is at most $\sum_{m\ge1}\Pr(|Y_0|\ge mP_0)$,
bounded by $16/(e^{P_0/4}-1)$.

\paragraph{Truncation and integration in the parameter.}
The tail product beyond 64 at frequency seven is at most
$e^{-.28\cdot49}$ using the earlier bounds
$T_2>.72$, $w_j>15$ on that tail and
$\log(1+x)\ge x/(1+x)$. Its modulus decreases thereafter.
The first twelve rates have product below $5\cdot10^6$ by
interval checks. Thus the omitted sums after division by
$\pi N$ are bounded by
$5\cdot10^6 e^{-.28\cdot49}/(7^8\pi)<10^{-6}$
by comparison with the integral of $u^{-8}$ from seven.
This and the discretization error fit within the stated padding.

Subdivide each anchor interval uniformly in $H$, using five
cells for $N=24$ and seven for $N=32$. Keep the full monotone
$b$ box. Enclose $d$ from each endpoint using the hull of
$M_1$ times the possible signed change in $z=-b$, and intersect.
Integrate the hulls of $e_z,(a_4)_z$ against the positive
increments of $z$. For $n=3,4$ the initial value is determined by
$a_n(-1)=A_n a_n(0)$, $A_n=2^{2(n+1)/3}$ from doubling:
multiply the integral from $-1$ to zero by $-A_n/(A_n-1)$.
Propagate forward using full increments to the next anchor and
partial increments within each interval. Substitute the resulting
boxes into $V_6$. The maximum upper endpoints rounded upwards
are $-.004795378$ and $-.007670601$, respectively.
Both passes use the same input data and implementation.
\section{Exact collisions for the nearest-integer rule}\label{coll40}

We keep the two four-knot lists, nearest integers and admissible
phase choices of Theorem~\ref{loss37}. Write $\kappa=180/13^4$,
$L=S/2-U$ for the residual forms of Theorem~\ref{nearest38},
and $p_k=X^2\mu$, $q_k=X^2\nu$. This section concerns the
two prescribed readings only. A collision means equality of
both noiseless replies at distinct parameters for the same $k$.

\begin{theorem}[Two regions of exact nonidentifiability]\label{bad40}
For all sufficiently large $k$ satisfying either condition below,
every admissible choice of the sites in the construction has a
collision between $[0,.35]$ and $[.55,.75]$:
\[
\begin{array}{ll}
 {\rm (i)} & L\ge .0004,\quad 29\le S/L\le31,\\[2pt]
 {\rm (ii)} & |p_k/\kappa|\le .01,\quad
              -19.5\le q_k/\kappa\le-18.5 .
\end{array}
\]
In each case $\mathcal E_k\ge .10$ even at $\epsilon=0$.
Condition (i) holds on a set of positive lower natural density.
Condition (ii) holds for at least $cK^{1/3}$ integers in
$[K,2K]$ for all sufficiently large $K$, with $c>0$.
Thus the sharp exponents in the preceding sections coexist
with failure of noiseless identification.
\end{theorem}

\paragraph{Interval inputs.}
Let $z=-b$ and $V_6=(a_6-.16d)_z$.
Applying the same interval calculation as Theorem~\ref{six39}
to the twelve anchor intervals from 0 through $.75$ gives
\[
 .0296<(a_4)_z<.0853,\qquad -.053<V_6<-.0198.
\]
Moreover $d_z<-.027$ on $[0,.35]$ and $d_z>.025$ on
$[.55,.75]$. The endpoint boxes are
\[
\begin{array}{c|rrrr}
 s&0&.35&.55&.75\\ \hline
 10^6d(s)&(3270,3290)&(896,906)&(849,859)&(4090,4110).
\end{array}
\]
The script \texttt{check40.py} recomputes the enclosures using
$M_1$ and $M_3-2bM_1+d$ for the two derivatives and uses both
meshes of the earlier certificate. The numerical inputs are shared.

\begin{proof}[Proof of the collision assertions]
For $s\in[0,.35]$ there is a unique $t(s)\in(.55,.75)$ with
$d(t(s))=d(s)$, by the strict monotonicity and endpoint margins.
The same holds for $D_1$ in place of $d$ for all large $k$:
$D_1\to d$ in $C^1$, and $z'$ has a positive minimum.
Write $t_k(s)$ for this continuous branch. It converges uniformly
to $t(s)$ by the lower derivative bound on the right.
For any function $f$ define
\[
 R_s(f)=\frac{f(t(s))-f(s)}{z(t(s))-z(s)}.
\]
Then $R_s(bd)=-d(s)$ and $R_s(a_6)=R_s(a_6-.16d)$.
The latter is an average of $V_6$ in $z$. In particular
\[
 .0296<R_s(a_4)<.0853,\qquad -.053<R_s(a_6)<-.0198.
\]

On the branch of the first reading, equality of the second is
equivalent to equality of $W$ since $D_1$ is equal and cosine is
locally one-to-one on the relevant phase range.
In case (i), equation (3) and the rounding formulas imply
\[
 (kX^2/L) W=a_4+(S/L)bd+o_{C^1}(1)
\]
uniformly: the scaled remainder is $O(X^{-1}+kX^{-2})$.
The $R_s$ quotient of the leading expression is negative at
$s=0$ and positive at $s=.35$ since
$.0853-29(.00327)<0$ and $.0296-31(.000906)>0$.
In case (ii), the fourth-order calculation gives uniformly
\[
 (X^4/\kappa) W=a_6+(p_k/\kappa)a_4+(q_k/\kappa)bd+o_{C^1}(1).
\]
Now the quotient is positive at zero and negative at $.35$:
\[
 -.053-.01(.0853)+18.5(.00327)>0,\qquad
 -.0198+.01(.0853)+19.5(.000906)<0 .
\]
These margins persist on replacing $t$ by $t_k$, since the
coefficients stay bounded and the denominators stay away from
zero. The intermediate value theorem gives an exact zero of
$W(t_k(s))-W(s)$ for each such $k$. The two parameters differ
by at least $.20$, proving the error bound. The pair can depend
on $k$ and on the chosen sites.
\end{proof}

\paragraph{Occurrence of (i).}
In the six independent residual coordinates take an open box of
radius $10^{-5}$ about $r_5=.2$, $r_{11}=-.006$, with remaining
independent coordinates centered at zero. Here $r_2=8r_8$ and
$r_3=8r_{12}$. Direct interval substitution gives $L>.0004$
and $29.39<S/L<30.14$; \texttt{sample40.py} checks this using
integer square roots. The positive lower density follows from
the six-dimensional rotation argument of Theorem~\ref{nearest38}.
This part does not require a shrinking-target theorem.

\begin{lemma}[Two shrinking linear coordinates]\label{target40}
Let $1,\gamma_1,\ldots,\gamma_n$ be real algebraic numbers
linearly independent over the rationals, and let $B$ be an
invertible real algebraic $n$ by $n$ matrix, $n\ge2$.
For $0<\theta<1/2$, set
$E_K=\operatorname{diag}(K^\theta,K^\theta,1,\ldots,1)$.
For every nonempty bounded open box $\mathcal B$ in
$\mathbb R^{n+1}$, the number of $(k,j)\in\mathbb Z\times
\mathbb Z^n$ satisfying
\[
 (k/K,E_K B(j-k\gamma))\in\mathcal B
\]
is at least $c_{\mathcal B}K^{1-2\theta}$ for all large $K$.
\end{lemma}
\begin{proof}
The displayed points form a lattice of covolume
$|\det B|K^{2\theta-1}$. Its dual consists of
\[
 (K(m+\gamma\cdot h),E_K^{-1}B^{-{\mathsf T}}h),
 \qquad (m,h)\in\mathbb Z\times\mathbb Z^n.
\]
We show that the shortest nonzero dual length tends to infinity.
Otherwise along an unbounded sequence of $K$ we have nonzero
integer vectors with
\[
 |m+\gamma\cdot h|\ll K^{-1},\quad
 |(B^{-{\mathsf T}}h)_i|\ll
 \begin{cases}K^\theta&i\le2,\\1&i>2.\end{cases}
\]
Their height is $O(K^\theta)$ and tends to infinity, since
the first form never vanishes at a nonzero rational vector.

Use Schmidt's Subspace Theorem \cite{Schmidt40}: for $r\ge2$
independent algebraic linear forms in $r$ variables the integer
vectors with product of absolute values below a fixed negative
power of their height lie in finitely many proper rational
subspaces. Choose a rational subspace of smallest dimension $r$
containing infinitely many of our vectors. Dimension one is
impossible by the first form. In an integral lattice basis
of this subspace restrict the displayed forms. They span its
dual and the first form is nonzero there, so select a basis
including it. Their product is $O(K^{-1+2\theta})$, below
the coordinate height to power $-(1-2\theta)/(2\theta)$
eventually, since this height is $O(K^\theta)$.
The theorem contradicts minimality.

For completeness, periodize a smooth nonnegative bump bounded
by one, supported inside $\mathcal B$ and of positive integral.
Evaluating its absolutely convergent Fourier series at zero
gives the lattice sum times the covolume as the sum of the
Fourier transform on the dual lattice. The nonzero terms are
$o(1)$: with shortest length $R$ the shell $lR\le |y|<(l+1)R$
contains $O((l+2)^{n+1})$ points by packing disjoint balls of
radius $R/2$, while the transform decays faster than any power.
The zero term is the integral, proving the claim.
\end{proof}

\paragraph{Occurrence of (ii) and general transition targets.}
Take $\gamma$ in the order $1,5,8,12,10,11$ of numerator
indices used in Theorem~\ref{nearest38}. Near the origin in
residual coordinates $r=j-k\gamma$, form $L,S$ using
$r_2=8r_8$, $r_3=8r_{12}$. Complete $L,S$ to the rows of $B$
by the four coordinates other than $5,11$. The two-column
minor is nonzero because $x_5\ne x_{11}$ and $c_5 c_{11}>0$.
Apply Lemma~\ref{target40} with $\theta=1/3$.
In fact any nonempty open target for $(p_k,q_k)$ is attained
at least $cK^{1/3}$ times per sufficiently large dyadic block.

To see this, let $(p,q)$ be interior to the target. Choose a
small box around
\[
 (u,u^{-1/3}p,u^{-1/3}q,0,0,0,0),\qquad u=3/2 ,
\]
in the coordinates of the lemma. Keep $1<k/K<2$ and the last
four coordinates sufficiently small that all six residuals are
less than $1/32$ in modulus for large $K$, by invertibility.
The two dependent residuals are then also in the nearest
rounding range. Thus $j$ is uniquely determined by $k$.
Finally
\[
 (p_k,q_k)=(k/K)^{1/3}K^{1/3}(L,S)+O(k^{-2/3}).
\]
Continuity and the uniform phase error bound place these points
inside the target for all admissible sites. Taking the interior
of (ii) proves the remaining assertion of Theorem~\ref{bad40}.
The argument is asymptotic and supplies no explicit starting
integer for a collision.
\section{Repair by moving one reading}\label{repair41}
Keep the nearest integers and sites of Theorem~\ref{loss37}.
A shift $h$ below is in phase-index units: replace the second
$T_2^{3/2}$ by $T_2^{3/2}+h$, leaving all eight node indices
and the first reading unchanged. The shift is known to the
estimator and chosen before measurement. We allow the exact
sum match to break. Write $\mathcal E_k(h)$ for the two-reading
risk. All claims are asymptotic, with arbitrary absolute errors
bounded by $\epsilon$.

\begin{theorem}[Two repair scales]\label{scales41}
For the original conditions (i) and (ii) of Theorem~\ref{bad40},
evaluated before shifting, we have the following guarantees:
\[
\begin{array}{c|c|c|c}
 &\mathcal E_k(h)\ge .10\text{ even at zero noise}
 &\text{one sufficient shift}&\text{risk at that shift}\\ \hline
 {\rm (i)} & |h|\le10^{-6}/X &64/X&
 \asymp\min(1,\epsilon k^{10/3})\\
 {\rm (ii)} & |h|\le10^{-5}/k &2/k&
 \asymp\min(1,\epsilon k^{11/3})
\end{array}
\]
Thus the required orders of displacement for this one-site
intervention are sharp up to constants. In fact $64/X$ works
on the entire integer sequence. The fixed shift $h=1$ works
for every sufficiently large $k$ and gives order
$\min(1,\epsilon k^{8/3})$. The choice $h=\lfloor k/8\rfloor$
recovers the optimal order $\min(1,\epsilon k^{5/3})$.
\end{theorem}

\begin{lemma}[A unique nondegenerate minimum]\label{fold41}
The coefficient $d$ decreases strictly to one minimum
$s_0\in(.45,.50)$ and increases strictly thereafter.
Its derivative vanishes only at $s_0$, and $d''(s_0)>0$.
\end{lemma}
\begin{proof}
On $[-1,.89]$ the interval replay of Theorem~\ref{six39}
gives $d_z<0$ through $.45$ and $d_z>0$ from $.50$,
where $z=-b$. For $s\ge .89$ use $d'>0$ from this supplement.
On the intervening interval distinguish the translation
$h_0=-H$ from our shift $h$. Write $K_s=-F_s''(0)$,
$D$ for the distribution function of the centered sum $S_0$,
and $f$ for its density. Use this supplement's negative-argument
evolution identity with auxiliary constant zero:
$Q_s(t)=e^{h_0t}D(c-t)/K_s$,
$d'=\partial_v Q_s(-v)|_{v=0}$, and
\[
 \partial_s Q_s(-v)=\int_0^\infty
 (2u+v)Q_s(u)Q_s(-v-u)\,\dd u .
\]
Differentiation at zero is justified by the same exponential
domination as for the convex auxiliary function. Thus
\[
 K_s^2d''=\int_0^\infty D(c-u)
 \big[D(c+u)+2u(f(c+u)-h_0D(c+u))\big]\,\dd u .
\]
The four original grid boxes over $[.45,.50]$ give
$0<h_0<.128$, $1.947<c<2.018$, $D(c)>.838$ and
$\operatorname{Var}S_0<8$. The two integrals of $D(c-u)$
against $1,2u$ equal the first and second moments of
$(c-S_0)_+$. The first is at least $c$, the second at most
$c^2+8$. Hence
\[
 K_s^2d''>.838(1.947)-.128(2.018^2+8)>.08 .
\]
The opposite derivative signs at the endpoints finish the proof.
\end{proof}

\paragraph{The one-dimensional test.}
Let $I=[a,b_*]$ be the original compact parameter interval.
Use levels $y$ from $d(s_0)$ to $\min(d(a),d(b_*))$.
Let $s_-(y),s_+(y)$ be the left and right inverse branches of $d$.
For a $C^1$ function $f$ set
\[
 R_y(f)=\frac{f(s_+(y))-f(s_-(y))}
 {z(s_+(y))-z(s_-(y))},
 \qquad R_{d(s_0)}(f)=f_z(s_0).
\]
This is continuous, and all the equal-level pairs are included.
The same two interval meshes as before give on $[-1,.89]$
\[
 .019<(e+.7d)_z<1,\quad 0<(a_4)_z<.17,\quad
 -.11<(a_6-.16d)_z<-.004,\quad 0<d<.015 .
\]
Every pair lies there by the earlier separation result. Therefore
the same bounds hold for $R_y(e),R_y(a_4),R_y(a_6)$ and $y$,
respectively, and $R_y(bd)=-y$. The replay is in
\texttt{check41.py}, using the earlier grid for the curvature
bound and the sixth-coefficient routines for the other boxes.

\begin{theorem}[Necessary and sufficient test for the scaled rate]\label{test41}
Suppose $h=h_k=o(k)$ and the shifted sites remain regular.
Set $c_0=1/(6\sqrt2)$, and, with the unshifted residual forms,
\[
 B_k^*=|h|+(|L|+|S|)/X+1/k,\quad
 (A_k,B_k,C_k,E_k)=
 (c_0h,L/X,S/X,\kappa/k)/B_k^* .
\]
Uniformly in noise level, the rate
\[
 \mathcal E_k(h)\asymp
 \min\{1,\epsilon k^{8/3}/B_k^*\}
\]
holds if and only if every limit vector $(A,B,C,E)$ satisfies
\[
 A R_y(e)+B R_y(a_4)-Cy+E R_y(a_6)\ne0
 \quad\text{at every level }y. \tag{4}
\]
A strict change of sign across levels for a limit vector forces
exact collisions eventually along that convergent subsequence.
A zero without a sign change by itself rules out the stated
uniform rate, but need not establish an exact collision.
\end{theorem}

\begin{proof}
Let $D_{2,h}$ be the shifted normalized phase and $D_2$ its
original version. Put
$\widetilde W=W+D_2-D_{2,h}$ with the original curvature
subtraction. The pair $(D_1,\widetilde W)$ is a uniformly
bi-Lipschitz transformation of $(D_1,D_{2,h})$ on the bounded
noiseless range. By the regular sine condition, the original
value distances are comparable to $X^{-3/2}$ times the distances
in these coordinates, using the maximum norm.

For clarity, the normalized response at fixed nodes satisfies
$\partial_vD=X^{-1}e+O_{C^1}(X^{-2})$ with $v=X/T$ near
$1/2$. Indeed the scaled Lagrange weights and their first
derivatives are bounded there, as is the reciprocal of the
scaled phase factor $X^{3/2}P$. Differentiating the position
interpolation formula and the phase conversion therefore gives
(1) through first order with one additional $v$ derivative:
a derivative of the chart remainder costs $O(X)$ from $T=X/v$
and gains an inverse power by the spatial estimates. The
inverse slope stays bounded away from zero. Intermediate sites
do not require a sine bound for this phase calculation.
Since $v=(k/T^{3/2})^{2/3}$, the change in $v$ is
$-(c_0+o(1))h/k$, uniformly also for arbitrarily small nonzero
$h$. Hence $kX(D_2-D_{2,h})=c_0he+o_{C^1}(|h|)$,
with zero difference for $h=0$.

For the unshifted pair, the fourth-order argument gives
\[
 W=X^{-2}(\mu a_4+\nu bd)+X^{-4}\kappa a_6+o_{C^1}(X^{-4})
\]
uniformly also when $\mu,\nu=O(1/k)$: in this range
$\Delta D=O_{C^1}(X^{-3})$ still holds, and $X^{-3}/k=o(X^{-4})$.
Insert $k\mu=L+O(1/k)$ and $k\nu=S+O(1/k)$. We obtain
\[
 (D_1,kX\widetilde W/B_k^*)=
 (d,A_ke+B_ka_4+C_kbd+E_ka_6)+o_{C^1}(1). \tag{5}
\]
The vector coefficients are bounded. Condition (4) says exactly
that all limiting vector divided differences are nonzero, including
the diagonal by Lemma~\ref{fold41}. Compactness gives uniform
lower separation. Undoing the scaling yields value separation
at least $c k^{-8/3}B_k^*|s-t|$, and closest fitting gives the
upper risk bound. For the lower bound a sliding pair with equal
$D_1$ at any small distance $\delta$ has value gap at most
$C k^{-8/3}B_k^*\delta$ by (5). Use midpoint replies.

Conversely, if (4) fails, approximate the offending level by
interior levels with nonzero branch derivatives. For each fixed
such level, $D_1$ has inverse points converging to the two branch
points by $C^1$ convergence. Along a diagonal subsequence the two
$D_1$ values agree exactly while the divided difference of the
scaled second coordinate tends to zero, by (5) and continuity
of divided differences up to the diagonal. Even if the points
approach each other, half the actual maximum value gap as noise
forces at least half their separation as error. This contradicts
any uniform upper constant in the proposed rate. In the strict
sign-change case take two interior levels with opposite signs.
On the closed interval between them the two inverse branches
persist continuously for $D_1$ by the derivative bounds.
The intermediate value theorem gives exact equality of the
second readings, with parameters separated by a fixed distance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scales41}]
For (i), $kX^2\widetilde W/L$ differs from the old scaled
response by $c_0 Xh e/L+o_{C^1}(1)$ for bounded $Xh$.
The opposite endpoint margins in Theorem~\ref{bad40} exceed
$.0014$ in absolute value; the added limiting quotient is at
most $.118(10^{-6})/.0004<.0014$.
For (ii), scale by $X^4/\kappa$ instead. The added quotient
is bounded in the limit by $.118(10^{-5})/\kappa<.0012$,
below the corresponding margins. Thus both collisions persist
on the same two parameter intervals.

For $h=64/X$, use $|S|<.82$ and $|L|<.41$ from
$\sum c_n/2<.82$. After multiplying the unnormalized coefficients
by $X$, the positive contribution dominates since
\[
 .117(64)(.019)>.41(.17)+.82(.015).
\]
For $h=2/k$ in (ii), $kL/X=p_k+o(1)$ and
$kS/X=q_k+o(1)$. Here the corresponding inequality is
\[
 .117(2)(.019)>\kappa(.01(.17)+19.5(.015)+.11).
\]
Apply (4). The small shifts preserve regularity since they
vanish. A unit shift preserves the sine magnitude and leaves
only the $e$ direction in (4). For the integer shift
$\lfloor k/8\rfloor$, the limiting second reciprocal site is
$(2^{3/2}+1/8)^{-2/3}$, strictly inside the original gap and
different from $1/2$. The two reciprocal sums now differ by
a nonzero limiting constant. Formula (1) gives a rescaled pair
converging to $(d,e)$ after subtracting the phases and dividing
their difference by $\Delta B/X$. The same separation and
sliding arguments give exponent $5/3$.
\end{proof}

\begin{theorem}[Keeping the two original readings]\label{third41}
Add a third value at the second node list with phase index
increased by $h$, $0<|h|=o(k)$, still regular.
Then the three-reading risk satisfies
\[
 \mathcal E_k^{(3)}\lesssim\min(1,\epsilon k^{8/3}/|h|).
\]
The order is sharp when $|h|\gtrsim (|L|+|S|)/X+1/k$.
On either collision set of Theorem~\ref{bad40}, noise
$\epsilon\ge C|h|k^{-8/3}$ forces error at least $.10$.
\end{theorem}
\begin{proof}
Use the second and third normalized readings alone:
$(D_2,kX(D_2-D_{2,h})/h)$ converges in $C^1$ to $(d,c_0 e)$,
even for a vanishing shift. This gives the upper bound.
For a sliding pair with equal $D_1$, both remaining value gaps
are $O(k^{-8/3}B_k^*\delta)$ by (5) applied with and without
the shift. This proves sharpness in the stated range.
For an actual unshifted collision the first two replies agree,
and the third gap is $O(k^{-8/3}|h|)$ by the phase difference
estimate and bounded parameter diameter. Midpoint replies
prove the final assertion.
\end{proof}
\section{The exact interval of critical shifts}\label{boundary42}
We resolve the ambiguity left by a zero without a sign change
in (4) by retaining the finite-$k$ equal-level pairs. In
particular the two ends predicted by the leading term behave
differently. The result is local in the shift $h$ of the second
phase index, with the eight nearest integers unchanged.

Put $t=X^{-1}=k^{-2/3}$, $d_*=d(s_0)$ and
$R^2=\min(d(a),d(b_*))-d_*>0$. Use $R_y$ from the preceding
section. For $0\le u\le1$ set $y=d_*+R^2u^2$ and define
\[
 U_k(u)=\frac{Sy-LR_y(a_4)}{c_0 R_y(e)},\qquad
 V(u)=\frac{-\kappa R_y(a_6)}{c_0 R_y(e)}.
\]
Here $L,S$ are the original rounding forms, not fitted parameters.
Let $\ell_k=t\min U_k$ and $r_k=t\max U_k$.
For the vector of two noiseless values $Y_{k,h}$ put
\[
 m_k(h)=\inf_{s\ne s'\in I}
 \frac{\|Y_{k,h}(s)-Y_{k,h}(s')\|_\infty}{|s-s'|}.
\]

\begin{theorem}[Critical shifts and the cost of approaching them]\label{band42}
For all sufficiently large $k$, there is a continuous function
$H_k$ on $[0,1]$ with
\[
 H_k(u)=tU_k(u)+k^{-1}V(u)+O(t^2),
 \qquad .0002<V(u)<.32 ,                                      \tag{6}
\]
uniformly in $u$ and the admissible original phases.
Write $J_k=H_k([0,1])=[\alpha_k,\beta_k]$.
For $|h|\le64t$:
\begin{enumerate}
\item Exact nonidentifiability holds if and only if
$h\in H_k((0,1])$. Every interior point of $J_k$ gives a
collision. An endpoint gives a collision exactly when attained
at some $u>0$.
\item The minimum separation per unit parameter distance obeys
\[
 m_k(h)\asymp k^{-8/3}\operatorname{dist}(h,J_k).
\]
In particular, if $h$ is attained only at $u=0$, the map is
injective but has no Lipschitz inverse.
\item The endpoints satisfy
\[
 .0002/k<\alpha_k-\ell_k<.32/k,\qquad
 .0002/k<\beta_k-r_k<.32/k .
\]
\end{enumerate}
The constants in the separation comparison are independent of
how close $h$ is to an endpoint.
\end{theorem}

\paragraph{Regularity used in the proof.}
We spell out why the differentiated chart estimates used here
can be taken with any fixed finite number of parameter derivatives.
For the full manuscript's $Q_s(v)=e^{h_0v}r_s(v)$ with $h_0=-H$,
the vertical-line inversion for $r_s$ permits any fixed number
of $v$ derivatives: retain sufficiently many fixed product
factors to absorb the resulting polynomial. This gives arbitrary
exponential decay on the positive half-line and at most exponential
growth on the negative half-line, locally uniformly in $s$,
including the inward endpoint. The same estimates hold after
any fixed number of parameter derivatives by induction in
\[
 \partial_s Q_s(\pm v)=
 \int_0^\infty (2w+v)Q_s(\pm(v+w))Q_s(\mp w)\,\dd w,\quad v\ge0.
\]
For each sign the positive argument supplies arbitrary decay
in $w$; differentiate the parameter-integrated identity on
each half-line, using right derivatives at zero for the Laplace
expansion. The smoothness of $h_0$ follows from the all-order
variation result. Taylor expansion at zero in the Laplace
integral for $V_s$, with the tail controlled by decay, now
permits the same differentiations. Induction in the chart flow
$\partial_s G_s=V_s(0)-V_s(G_s)$ propagates the expansion:
the next derivative uses only already controlled chart derivatives
and mixed derivatives of the velocity. Spatial differentiation
inserts powers of the integration variable. Coefficient identities
follow by integration over parameter subintervals as before.
These are the flow and inversion inputs from this supplement.

\begin{proof}[Proof of Theorem~\ref{band42}]
All estimates below in a smooth norm are for a fixed finite
order, which can be increased before the argument. By the
preceding regularity and fixed scaled node gaps the interpolation
and implicit phase calculations retain these norms. Write
$G_{k,h}^*=kX\widetilde W$ for the scaled second coordinate
from Theorem~\ref{test41}. Uniformly on the stated shift range,
\[
 \begin{aligned}
 D_1&=d+O(t),\\
 G_{k,h}^*&=c_0he+t(La_4+Sbd)+k^{-1}\kappa a_6+O(t^2),\\
 \partial_hG_{k,h}^*&=c_0e+O(t).
 \end{aligned}                                                   \tag{7}
\]
For the unshifted formula the errors before multiplication by
$kX$ are $O(t^2/k^2+t^3/k+t^4/k+t^5)$: these come from the
two linear rounding formulas, the third-order difference,
the fourth-order coefficient error and the Taylor remainder,
respectively. Here the augmented reciprocal nodes differ from
their limits by $O(1/k)$, so the fourth-order error has this
same relative scale in the polynomial expression. The curvature
subtraction leaves an additional $O(t^6)$. The shift derivative
follows from $\partial_v D=t e+O(t^2)$ and
$-k\partial_h v=c_0+O(1/k)$ on this range. Integration over
$|h|\le64t$ gives the claimed remainder.

By Lemma~\ref{fold41} and (7), $D_1$ has exactly one minimum
at $s_k=s_0+O(t)$: use positive second derivative nearby and
nonzero first derivative on the complement. Introduce
\[
 x_k(s)=\operatorname{sgn}(s-s_k)
          \sqrt{D_1(s)-D_1(s_k)} .
\]
This is a smooth increasing coordinate with derivative uniformly
bounded above and away from zero. Indeed the square of the
quotient by $s-s_k$ is the integral of
$(1-v)D_1''(s_k+v(s-s_k))$ from zero to one. It stays positive
near the minimum, and away from it the assertion follows by
compactness. This proof also gives $O(t)$ closeness in fixed
smooth norms to the analogous coordinate for $d$.
Write $\psi_k$ for the inverse and
$R_k=\min(-x_k(a),x_k(b_*))=R+O(t)$.
All distinct equal-$D_1$ pairs are precisely
$\psi_k(\pm R_k u)$ for $0<u\le1$.

Let $R_{k,u}(f)$ denote the quotient of the differences of $f$
and $z=-b$ across these points (right minus left), extended
at zero by $f_z(s_k)$. For smooth $f$ this differs from
$R_y(f)$ by $O(t)$ uniformly, including at zero. In fact take
the ratio of the averages of $f'$ and $z'$ along each segment;
the endpoints differ from the limiting ones by $O(t)$ by the
coordinate estimates, and $z'$ is bounded below.
Set $\Phi_k(u,h)=R_{k,u}(G_{k,h}^*)$. By (7),
\[
 \Phi_k=c_0 R_y(e)(h-tU_k(u)-k^{-1}V(u))+O(t^2),\qquad
 \partial_h\Phi_k=c_0R_y(e)+O(t).
\]
The derivative is uniformly positive. The bounds before
Theorem~\ref{test41} give $|U_k|<40$ since
$.41(.17)+.82(.015)<40(.117)(.019)$. They also give
\[
 \frac{\kappa(.004)}{.118}<V(u)<
 \frac{\kappa(.11)}{.117(.019)} .
\]
Both bounds are strictly inside $(.0002,.32)$.
Thus there is exactly one root $h=H_k(u)$ in $[-64t,64t]$,
continuous in $u$, with expansion (6). Taking minima and maxima
proves the endpoint bounds. Regularity persists since the
shifts vanish. The exact phase transformation therefore proves
the collision criterion. The image of $(0,1]$ contains the
interior of the full image by continuity.

It remains to control pairs off the equal-level set.
Write $F=G_{k,h}^*\circ\psi_k$ and $\lambda=(kX)^{-1}$.
In the $x_k$ coordinate the value distance divided by the
parameter distance is comparable to
\[
 k^{-1}\max\{|x+x'|,\lambda |[F]_{x,x'}|\},                       \tag{8}
\]
where brackets denote divided differences. This follows from
the regular sine and phase factors and the bounded shear used
in (5). For $r=R_k u$, $|[F]_{-r,r}|\asymp |h-H_k(u)|$
by the derivative bound on $\Phi_k$ and the bounds on
$(z\circ\psi_k)'$. The case $r=0$ uses a derivative.
For opposite signs take $r=\min(|x|,|x'|)$, and for equal
signs take $r=0$. In either case, after ordering the arguments,
the total endpoint displacement to $(-r,r)$ is at most
$|x+x'|$. Divided differences are uniformly Lipschitz in the
endpoints by the bounded second derivative of $F$. Consequently
(8) dominates a constant times
$k^{-1}\lambda\operatorname{dist}(h,J_k)$.
For the reverse bound use a symmetric pair realizing the nearest
shift, or take $r\downarrow0$ if necessary. This proves the claim.
\end{proof}

\begin{theorem}[Opposite outcomes at the two predicted boundaries]\label{ends42}
On condition (i) of Theorem~\ref{bad40}, for all sufficiently
large $k$ the predicted lower endpoint $h=\ell_k$ gives
$m_k(h)\asymp k^{-11/3}$. The predicted upper endpoint $h=r_k$
gives an exact collision with parameter gap bounded below by
a positive constant independent of $k$. The shift $r_k+1/k$
restores $m_k(h)\asymp k^{-11/3}$. On condition (ii) the
lower-endpoint and restored-separation statements still hold;
the upper-endpoint collision here is asserted only for (i).
\end{theorem}
\begin{proof}
The exterior estimates follow directly from the endpoint bounds
and actually hold for every $k$ sufficiently large. For (i)
the strict opposite signs in the proof of Theorem~\ref{bad40}
give a positive value of $U_k$ bounded away from zero at
$y=d(0)$ and a negative one bounded away from zero at
$y=d(.35)$. At the minimum, $U_k(0)$ is uniformly negative:
$S/L\le31$, $d_*<.000671$, and $R_{d_*}(a_4)>.0296$.
Here the last bound uses the central interval of the collision
certificate. Thus $r_k$ is interior to $J_k$ and the root
$H_k(u)=r_k$ cannot approach $u=0$, by (6) and uniform
continuity of the bounded linear combinations defining $U_k$.
The parameter distance is uniformly positive.
\end{proof}

\paragraph{Noise at a fold-only endpoint.}
For fixed sufficiently large $k$, suppose $h=H_k(0)$ is never
attained for $u>0$ and $|H_k(u)-H_k(0)|\asymp_k u^{2j}$
near zero, $j\ge1$. Then
\[
 \mathcal E_k(h)\asymp_k \epsilon^{1/(2j+1)}
 \quad(\epsilon\downarrow0).
\]
Indeed the symmetric pair has value gap comparable, with
$k$ fixed, to $r^{2j+1}$. For arbitrary pairs the proof of
(8) bounds the gap below by a constant depending on $k$ times
$|x-x'|\max(|x+x'|,r^{2j})$ with the same choice of $r$.
This dominates a constant times $|x-x'|^{2j+1}$ since
$|x-x'|\le |x+x'|+2r$. Apply midpoint replies and closest
fitting. In particular a nonzero quadratic term gives a cube
root law. This is a conditional local statement; Theorem~\ref{law43}
below establishes existence for the quadratic case.
\section{A realized cube-root law and its two sides}\label{cube43}
Use the same parameter interval, nearest-integer node lists and
admissible starting sites as in the preceding section. The shift
is a real phase-index adjustment; only the node indices are
required to be integers. Put $t=k^{-2/3}$ as before.

\begin{theorem}[A critical shift on a positive-density set]\label{law43}
There is a set of integers of positive lower natural density
on which, for every sufficiently large $k$ and every admissible
choice of original sites, the lower endpoint is
$h_k^*=H_k(0)$ and
\[
 H_k(u)-h_k^*\asymp t u^2,\qquad 0\le u\le1 .
\]
At this exact shift the two readings are injective. Uniformly
over the indicated $k$ and noise levels,
\[
 \boxed{\mathcal E_k(h_k^*)\asymp
 \min\{1,(\epsilon k^{10/3})^{1/3}\}.}
\]
More precisely, write $h=h_k^*+t\delta$, $N=\epsilon k^{10/3}$.
For some fixed $\delta_0>0$, when $|\delta|\le\delta_0$,
\[
 \mathcal E_k(h)\asymp
 \begin{cases}
 \min(1,N/|\delta|,N^{1/3}),&\delta<0,\\
 \min(1,\sqrt{\delta}+N^{1/3}),&\delta\ge0 .
 \end{cases}                                                     \tag{9}
\]
In particular on the positive side there are exact collisions
at separation of order $\sqrt{\delta}$, including for shifts
arbitrarily close to the critical one.
\end{theorem}

\begin{lemma}[A coefficient ratio at the minimum]\label{ratio43}
Write $z=-b$, $d_*=d(s_0)$, $E_*=e_z(s_0)$, and retain the
equal-level quotient $R_y$ of the preceding sections. Then
\[
 \frac{y}{R_y(e)}-\frac{d_*}{E_*}\asymp y-d_*
 \qquad (d_*\le y\le d_*+R^2).
\]
\end{lemma}
\begin{proof}
Use $M_1=d_z$, $e_z=-z-M_2$ from the sixth-coefficient
calculation. The interval certificate below gives throughout
$.275\le s\le .60$
\[
 (M_1)_z>1.5,\qquad |(M_1)_{zz}|<26,\qquad (M_2)_{zz}>-6 .
\]
On $[.45,.50]$ it also gives $0<(1+(M_2)_z)/(M_1)_z<1$.
Freeze this last ratio at the minimum and call it $\lambda$.
Then $G=e_z+\lambda d_z$ satisfies $G(z_*)=E_*$,
$G_z(z_*)=0$ and $G_{zz}<32<22d_{zz}$ on the central interval,
where $z_*=z(s_0)$. Integration on either side yields
$G\le E_*+22(d-d_*)$.

Both endpoints of the central interval have $d>.0011$.
For $y\le .0011$, average the last bound in $z$ between the
two points at level $y$. The average of $d_z$ is zero, and
$d\le y$ throughout the segment. Hence
\[
 yE_*-d_*R_y(e)\ge(E_*-22d_*)(y-d_*).
\]
For $y\ge .0011$, use $E_*>.057$, $R_y(e)<.084$ and
$d_*<.000671$ to obtain a uniform positive lower bound for
the left side. The bounds on $E_*$ and $R_y(e)$ follow from
the earlier boxes for $(e+.7d)_z$ since $d_z(s_0)=0$ and
the average of $d_z$ vanishes. Denominators are bounded away
from zero. For the upper estimate both quotients extend smoothly
in the squared signed coordinate: after division by the radius
their numerator and denominator are even smooth functions of
the radius, with nonvanishing denominator. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{law43}]
In the notation of (6), $y=d_*+R^2u^2$. The preceding lemma
shows that the $S$ contribution to $U_k(u)-U_k(0)$ is positive
and comparable to $S u^2$ for $S>0$. The absolute contribution
of $L$ is at most $C|L|u^2$ by the same even smoothness for
$R_y(a_4)/R_y(e)$. Choose a fixed small $S_0>0$, keep
$S_0<S<2S_0$ and take $|L|<\eta S$ with $\eta>0$ sufficiently
small. These conditions hold on an open residual box:
near zero the map to $(L,S)$ has rank two by its $5,11$
minor, and the dependent residuals there are linear.
The rotation argument of Theorem~\ref{nearest38} gives positive
lower density for the integers visiting this box.

We need the error in the critical curve also to vanish to
second order after subtracting its value at zero. In the proof
of Theorem~\ref{band42}, put $h=t w$ and divide $\Phi_k$ by $t$.
On bounded $w$ intervals, this gives
\[
 t^{-1}\Phi_k(u,tw)=c_0R_y(e)(w-U_k(u))+O_{C^2}(k^{-1/3}).
\]
Here the norm includes $u,w$: (7) holds with extra spatial and
parameter derivatives by the same implicit differentiation,
and a further shift derivative acts via the smooth site variable
$v$, with $\partial_h^j v=O(k^{-j})$ for $j=1,2$.
The symmetric quotient is a ratio of averages over $[-1,1]$
in the signed coordinate, of derivatives of the two composed
functions. Thus the coordinate estimates persist under two
$u$ derivatives without division by a small radius.
Implicit differentiation twice, using the positive derivative
in $w$, gives $H_k/t-U_k=O_{C^2}(k^{-1/3})$. Both functions
extend evenly across zero. Subtracting their values at zero
therefore costs at most $Ck^{-1/3}u^2$ in the difference.
This proves the claimed uniform quadratic gap. The critical
shift is defined by the exact derivative equation at the fold;
using a truncated expansion as the shift need not give (9).

For the noise comparison let $x,x'$ be the signed coordinates
of Theorem~\ref{band42}. Set $l=|x-x'|$, $a=|x+x'|$ and
$r=\min(|x|,|x'|)$ for opposite signs, $r=0$ otherwise.
Write $B_k(r)=(H_k(r/R_k)-h_k^*)/t\asymp r^2$ for
$0\le r\le R_k$. The proof of (8), comparing each divided
difference with that of the symmetric pair, gives
\[
 \|Y_{k,h}(s)-Y_{k,h}(s')\|_\infty
 \gtrsim k^{-10/3}l\big(a+|\delta-B_k(r)|\big).                \tag{10}
\]
Indeed before weakening the first term it has factor $k^{-1}$
instead of $k^{-10/3}$, absorbing the $O(a)$ comparison error
from (8). For symmetric pairs the gap is comparable to
$k^{-10/3}r|\delta-B_k(r)|$. All constants are uniform because
$R_k$ stays positive and the coordinate changes have bounded
derivatives and inverse derivatives.

For $\delta\le0$, (10) dominates a constant times
$k^{-10/3}l(|\delta|+l^2)$ since $l\le a+2r$ and the domain
is bounded. For $\delta>0$, either $l\le C\sqrt\delta$ or
$a\ge l/2$ or $r\ge l/4$ with $B_k(r)\ge2\delta$, taking
$C$ sufficiently large. In the latter two cases the cubic
lower bound applies. Closest fitting proves the upper estimates.
Conversely for $\delta\le0$ use symmetric pairs at a small
constant times the proposed error radius. For $\delta>0$,
continuity gives an exact collision at $r\asymp\sqrt\delta$
for $\delta_0$ sufficiently small. When $N^{1/3}\ge\sqrt\delta$,
also use $r=c\min(1,N^{1/3})$ with $c$ small so the gap is
at most $2\epsilon$. Midpoint replies and the coordinate bounds
prove (9).
\end{proof}

\subsection*{Certificate for the derivatives in Lemma~\ref{ratio43}}
The script \texttt{check43.py} uses the anchor and product
enclosures of the sixth-coefficient calculation. The following
details give the additional integral identities and error bounds.
Write $P(u)=D(c-u)$, $J(u)=D(c+u)$, $p=J(0)$, and
$J_l=(\partial_u+H)^lJ$ for $l=0,1,2$, setting negative
subscripts to zero. With $B_l(u)=2uJ_l(u)+lJ_{l-1}(u)$ put
\[
 T_l=\int_0^\infty P(u)B_l(u)\,\dd u .
\]
Define $W_l$ by integrating the following expression over
$u,v\ge0$:
\[
\begin{aligned}
 &(2v+u)P(u+v)J(v)B_l(u)\\
 &+P(u)P(v)\big[2u(2v+u)J_l(u+v)\\
 &\hspace{42mm}+l(3u+2v)J_{l-1}(u+v)+l(l-1)J_{l-2}(u+v)\big].
\end{aligned}
\]
Indeed $q_l=\partial_v^l Q_s(-v)|_{v=0}=J_l(0)/K_s$.
Differentiating the two half-line evolution identities gives
$q_l'=T_l/K_s^2$, $q_l''=W_l/K_s^3$: the first term in the
double integral differentiates the positive factor and the
others differentiate the negative factor. All exponential
translations cancel. Since $z'=q_0$ and $M_l=q_l/q_0$,
\[
 (M_l)_z=(T_l-M_lT_0)/p^2,\qquad
 (M_l)_{zz}=(W_l-M_lW_0)/p^3-3T_0(M_l)_z/p^2 .
\]

\paragraph{Evaluation of the profiles.}
Use the frequency mesh $1/32$ through seven as in the
sixth-coefficient certificate. For $J,J',J''$ use its first
three inversion formulas with $c$ replaced by $c+u$,
$0\le u\le40$. The zero term in the distribution sum uses
$c+u$. The period is $64\pi$; the additional translates for
the density and its derivative are bounded by
$32\cdot6^8 e^{10}/(e^{16\pi}-1)<10^{-8}$, and the analogous
distribution bound uses 16 in the numerator in place of
$32\cdot6^8$. For the decreasing profile use the transform
of $e^{u/2}P(u)$ on the whole line,
$\chi(\xi+i/2)/(1/2-i\xi)$, with inverse phase $e^{i\xi u}$.
This follows by integrating the indicator of $u\le c-S_0$.
Here $0<c<2.5$, $\operatorname{Var} S_0<5$ by the checks.
The centered exponential product gives
$\mathbb E e^{-aS_0}\le e^{5a^2/2}$ for $a\ge0$ by
$x-\log(1+x)\le x^2/2$. Thus the tilted profile is at most
$e^5 e^{-|u|/2}$ and the other translates contribute less
than $10^{-8}$. Undo the tilt after enclosing the sum.

For the complex frequencies the same log errors apply with
the modulus of the argument, since every denominator along
the expansion segment has real part at least one.
At frequency seven the centered tail beyond 64, normalized
by its value at $i/2$, has rates $w_j+1/2$ and modulus at most
$e^{-.26\cdot49}$ by the previous $T_2>.72$, $w_j>15$
and $\log(1+x)\ge x/(1+x)$. Its modulus decreases thereafter.
The extracted exponential and the tail at $i/2$ contribute
at most $e^7$ by $C<13$ and $T_2<.82$.
The omitted tilted sum is below
$5\cdot10^6 e^{7-.26\cdot49}/(12\pi\,7^{12})<10^{-6}$
using the first twelve factors. The real sums have the
previous truncation allowance. All four sums use padding
$10^{-5}$ in addition to product and arithmetic errors.

\paragraph{Spatial integration.}
Take respectively eight and ten equal $H$ cells per anchor
interval, with spatial steps $1/n$ for $n=32,40$.
On each step use monotonicity for $P$ and endpoint hulls
padded by $1/n^2$ for $J,J',J''$. Their second derivatives
are bounded by eight: integrate $\xi^j|\chi(\xi)|/\pi$
for $1\le j\le3$, using $e^{-.28\xi^2}$ through seven and
$5\cdot10^6 e^{-.28\cdot49}\xi^{-12}$ thereafter.
Integrate by rectangles on $[0,20]$ and its square; an
argument $u+v$ uses the hull of two adjacent steps.
Integer convolutions merely group rectangles of equal index sum.
For example the coefficient $l(3u+2v)$ gives five times
the convolution of $uP$ with $P$ before multiplication by $l$.

The discarded parts of $T_l,W_l$ each cost less than $.0001$.
Indeed $P(w)\le e^{5-w}$ and for $w\ge20$ the optimized
bound $e^{-(w-2.5)^2/10}$ is at most $e^{-30-3(w-20)}$.
The same real Fourier majorants give $|J_l|\le4$.
The double integrand is bounded by
$100(1+u+v)^2(P(u+v)+P(u)P(v))$.
On $u\ge20$ use
$e^{-30-3(u-20)}(1+e^5)e^{-v}$ for the parenthesis,
then double the integral for symmetry; the single tail is smaller.

\paragraph{Arithmetic.}
The previous $2^{-300}$ intervals enclose spectral coefficients.
The phase table uses at most 358400 rotations by $1/(32n)$
with increments and products rounded down on a $2^{-120}$
grid. Each step adds at most $10\cdot2^{-120}$ error for
vectors of norm at most two, so induction gives total error
below $10^{-24}$. Tabulation at scale $10^8$ thus costs at
most two units per component. Coefficients use the same scale
with their interval radii and rounding included. Array bounds
for spatial integration use outward integer endpoints at scale
$10^6$, checking product and accumulation sizes before integer
convolutions. The two runs share the implementation. All 108
cells satisfy the inequalities used above.
\section{A sharp profile in the original noise metric}\label{profile44}
The exponents in the preceding section have a simple geometric
source. The ordinary plane cusp has a standard one-parameter
unfolding $(x^2,x^3+ux)$, explicitly given in Appendix B of
\cite{SMC44}. The signs here correspond to $u=-\delta$.
For the recovery problem one must also track the observation norm.
A change of target coordinates can alter the leading constant,
even if it preserves the germ of the curve. Worst-case analysis
using the radius and diameter of feasible sets is classical;
see, for example, the bounded-disturbance identification setting
of \cite{TDT44}. We give the scalar argument directly.

For a continuous observation vector $Y$ on a compact real interval,
with coordinatewise absolute noise at most $\epsilon$ and absolute
parameter loss, the exact minimax error is
\[
 \mathcal E(\epsilon)=\tfrac12\max\{|s-s'|:
       \|Y(s)-Y(s')\|_\infty\le 2\epsilon\}.                 \tag{11}
\]
Indeed the midpoint of the two readings is feasible for both
parameters. Conversely at any feasible reply take the midpoint
of the extreme feasible parameters, even if their feasible set
is disconnected. Define $\mathcal C(\eta,\tau)$ as the unique
root
\[
 r(r^2-\tau)=\eta,\qquad r\ge\sqrt{\max(0,\tau)},\quad \eta\ge0.
\]
For $Y(x)=(x^2,x^3-\tau x)$ on $[-1,1]$ with $|\tau|\le1$,
(11) gives exactly $\min(1,\mathcal C(\epsilon,\tau))$.
Indeed two points $m\pm r$ have half-difference
$r(2m,r^2+3m^2-\tau)$. Above the indicated threshold the second
component is minimized at zero center, and the extremal symmetric
pair is feasible. This elementary calculation alone does not
give the original measurement constant.

\begin{theorem}[Uniform cubic profile]\label{metric44}
Let $s=\psi(x)$ be a smooth increasing parameterization near zero.
In observation units in which the noise bound is $e_0$, suppose
the two readings are
\[
 Y(x,\delta)=
 \big(f(x^2),\ g(x^2,\delta)+\lambda x B(x^2,\delta)\big),
 \qquad 0<\lambda\le1 .
\]
Assume uniform $C^2$ bounds on the displayed functions on fixed
neighborhoods, $B(0,0)=0$, and put
\[
 a=f'(0),\quad b=g_1(0,0),\quad
 c=B_1(0,0),\quad d_0=-B_2(0,0).
\]
Subscripts denote partial derivatives. Suppose $|a|,|c|,\psi'(0)$
and $d_0/c$ are bounded below by positive constants. Require
localization: as $|\delta|+e_0/\lambda\to0$, feasible pairs
outside each fixed neighborhood of the origin have parameter
separation $O(e_0/\lambda)$ whenever at least one point lies
outside. All bounds are uniform in the family. Then, writing
$N=e_0/\lambda$,
\[
 \boxed{\displaystyle
 \mathcal E=(1+o(1))\psi'(0)
 \mathcal C\left(\frac{1+|b/a|}{|c|}\,N,\frac{d_0}{c}\delta\right)}
                                                               \tag{12}
\]
in the joint limit $N+|\delta|\to0$ along positive values of the
root. When $N=0$ and $\delta\le0$ the error is zero locally
and, under localization, globally for sufficiently small $|\delta|$.
Coefficients may vary with the family member.
\end{theorem}
\begin{proof}
Write $R$ for the root, $\tau=d_0\delta/c$ and
$A=1+|b/a|$. Then $N/R=|c|(R^2-\tau)/A=o(1)$
for $R>0$. We need only consider pairs with half-width $r$
comparable to or larger than $R$; more precisely, a pair with
parameter half-gap at least a fixed positive multiple of $R$
must have $m,r\to0$ by localization and $r\gtrsim R$.
For a feasible pair $m\pm r$ the first coordinate gives
$|m|\lesssim e_0/r=O(\lambda(R^2+|\delta|))$.
Divide each output difference by $2r$. The result is
\[
 \big(2am,\ 2bm+\lambda c(r^2-\tau)\big)
       +o\big(\lambda(r^2+|\delta|)\big).
\]
Indeed the odd part contributes $c(r^2+3m^2)-d_0\delta$
before multiplication by $\lambda$, with error
$O((r^2+m^2+|\delta|)^2)$ by differentiation. The even parts
have errors $O(|m|(m^2+r^2+|\delta|))$.
Subtract $b/a$ times the first component from the second.
Feasibility implies
\[
 |c|(r^2-\tau)\le A N/r+o(r^2+|\delta|).
\]
For any fixed $\xi>0$, $r\ge(1+\xi)R$ is impossible:
$r^2-\tau-(R/r)(R^2-\tau)$ then dominates a positive
multiple of $r^2+|\delta|$, separately for $\tau\ge0$ and
$\tau<0$. Conversion to parameter distance costs
$\psi'(0)+o(1)$.

For the reverse inequality, first consider sequences with
$N/R=o(R^2+|\delta|)$. Then $\tau>0$ eventually and
$\tau/R^2\to1$. The exact zero $B(v,\delta)=0$ has
$v=\tau+O(\delta^2)$ by the implicit function theorem, giving
the symmetric pair $\pm\sqrt v$.
Otherwise pass to a subsequence with
$N/R\gtrsim R^2+|\delta|$. For $r=(1-\xi)R$ with small fixed
$\xi>0$, choose $2am$ to minimize
$\max(|2am|,|2bm+\lambda c(r^2-\tau)|)$.
The minimum is $\lambda |c||r^2-\tau|/A$ by balancing the
two coordinates (take $m=0$ for $b=0$).
For sufficiently small fixed $\xi$ the difference $r^2-\tau$
is positive, and the minimum is at most $(1-\xi)e_0/r$.
This leaves room for the uniform remainder. Sending $\xi$ to
zero gives the lower bound. The two subsequence cases exhaust
all possible failures of the limit. For zero noise the first
coordinate forces a symmetric pair if the points are distinct;
the local root in $v$ is nonpositive when $\delta\le0$.
\end{proof}

\paragraph{Application to the actual readings.}
On the set of Theorem~\ref{law43} take $x=x_k(s)$,
$\psi=\psi_k$, $h=h_k^*+t\delta$ and multiply both raw readings
by $k$. Thus $e_0=k\epsilon$, $\lambda=k^{-7/3}$ and
$N=\epsilon k^{10/3}$. Take $f$ from the first coordinate,
$g$ as the even part of the second, and define $B$ by its
odd part divided by $\lambda x$ with the derivative at zero.
Constant offsets independent of $x$ may be subtracted.
These choices use the original responses before any nonlinear
normalization of the noise.

Here are details verifying uniformity. Write $v=x^2$.
In the normalized phases $D_1=D_1(s_k)+v$ and
\[
 D_{2,h}=D_1-t^3(\Delta J)D_1^2-\lambda\, G_{k,h}^*/t .
\]
The first two terms are even. The last quotient $G_{k,h}^*/t$
has uniform smooth bounds in $x,\delta$ by (7) and its
differentiated form. The maps from each normalized phase $D$
to its scaled raw reading are, up to orientation and translation,
$k\cos(\theta+P D)$ with $|P|\asymp k^{-1}$ and sine bounded
away from zero. After subtracting the value at $D=0$ they have
uniform smooth bounds locally, with slopes bounded away from
zero. Here $\lambda$ is $t$ times the factor in (8). The second phase index changes by $t\delta$, so the same
bounds hold for mixed derivatives. Taking the odd difference
by the integral mean-value formula preserves the factor
$\lambda$; division by $x$ and passage to $v$ use even smoothness
as in the preceding section. In particular $|a|$ stays positive.
On symmetric pairs the odd quotient $B(v,\delta)$ vanishes
exactly for
\[
 \delta=\frac{H_k(\sqrt v/R_k)-h_k^*}{t}.
\]
Its $\delta$ derivative at the origin is bounded away from
zero by $\partial_h\Phi_k$ in the proof of Theorem~\ref{band42},
the scaled raw slope, and $(z\circ\psi_k)'(0)$.
The displayed root has positive slope uniformly bounded above
and below by Theorem~\ref{law43}. Hence $|c|$ and $d_0/c$
satisfy the hypotheses. Finally (10) gives localization: away
from the origin either the sum of the two signed coordinates
is bounded away from zero or the symmetric radius is, in which
case the quadratic gap applies. Formula (12) follows for these
raw readings. In particular at criticality the leading multiplier
of $N^{1/3}$ is
\[
 \psi_k'(0)\left(\frac{1+|b/a|}{|c|}\right)^{1/3}.
\]
It need not have a common limit over the integer subsequence.

\paragraph{Scope.}
The cubic and square-root powers are consistent with the
classical ordinary cusp. Formula (12) concerns the input metric,
the coordinatewise bounded output error and uniform localization.
For instance the shear $(x^2,bx^2+x^3)$ changes the leading
constant to $(1+|b|)^{1/3}$. Also $(x^2,x^5-\delta x)$ gives
fifth-root error at zero shift and fourth-root collision radius
for positive shift, by the same symmetric-pair calculation
(the secant slope of the fifth power is $r^4+10m^2r^2+5m^4$).
No claim of universality across degenerate curves, stochastic
noise models or unknown phase errors is made.

\paragraph{A phase tolerance for a known setting.}
Let $L=((1+|b/a|)N/|c|)^{1/3}>0$. At
$\delta=(c/d_0)L^2 z$ for bounded $z$, the ratio to the
critical error tends uniformly to the positive outer root
$w$ of $w^3-zw=1$. Indeed divide (12) by its value at zero
shift and rescale the defining cubic. Since $z=w^2-1/w$
is strictly increasing, a factor $q>1$ corresponds to
\[
 h-h_k^*=t(c/d_0)L^2(q^2-q^{-1}).
\]
This gives the asymptotic crossing, with strict inequalities
on either side at fixed scaled margins. For example, doubling
the error corresponds to $z=7/2$. This does not certify a
finite-index threshold or an unobserved calibration drift.

\section{An explicit residual cone and a rounded design}\label{sec45}
This section certifies the leading curve, with exact rounding at
one index. It distinguishes coefficient enclosures from bounds
on the unexpanded observations. Use $z=-b$, $A=a_4$ and
write $U(y)$ for $U_k(u)$ with $y=d_*+R^2u^2$.

\begin{theorem}[Explicit sufficient cone]\label{cone45}
For $S>0$ and $|L|\le 2\cdot10^{-8} S$ one has
\[
 U(y)-U(d_*)\ge 5S(y-d_*) .
\]
Consequently the positive-density argument of Theorem~\ref{law43}
works with this explicit ratio bound and any fixed positive lower
cutoff for $S$ that leaves an open residual box.
The index $233313609$ satisfies the cone condition.
\end{theorem}
\begin{proof}
The previous integral certificate extends algebraically to $l=3$:
differentiate the same quadratic kernels three times, with the
same integrable majorants up to constants. Here we need only
coarse bounds on $.275\le s\le .60$. We have $p>.75$,
$|H|<.41$ and $|J_l|\le10$ through $l=3$ by the Fourier
majorants above (integrate $1,\xi,\xi^2$ against the modulus
bound divided by $\pi$, each giving less than two, and expand
$(\partial_u+H)^l$). The first four moments of $P$ starting
at order zero are at most $6,19,80,400$ by integration against
$\min(1,e^{5-u})$. Thus
\[
 |T_0|\le38,\quad |T_3|\le560,\quad
 |W_0|\le4100,\quad |W_3|\le65000 .
\]
Indeed the first double-integral term for $l=3$ costs at most
$10(4\cdot400+6\cdot80)$ by setting $w=u+v$.
The rest costs at most
$10(4\cdot19^2+2\cdot80\cdot6+15\cdot19\cdot6+6\cdot6^2)$.
For $l=0$ drop the lower-order terms and use $J\le1$.
It follows that $|M_3|<14$, $|(M_3)_z|<2000$,
$|(M_3)_{zz}|<700000$. Since $A_z=M_3+2zM_1+d$,
the earlier boxes give $|A_{zz}|<2100$, $|A_{zzz}|<710000$.
For $F=A,e$ set
$G_F=F_z-(F_{zz}/d_{zz})_*d_z$. Then
$G_F'(z_*)=0$ and $|G_F''|\le750000,48$, respectively,
using $|(M_2)_{zz}|<22$ from the saved cells.
Integrate twice using $d_{zz}>1.5$ and average over the two
branches in $z$. The added multiple of $d_z$ averages to zero.
For $y\le .0011$ this gives
\[
 |R_y(A)-A_z^*|\le500000(y-d_*),\qquad
 |R_y(e)-E_*|\le32(y-d_*).
\]
Here a star denotes evaluation at the minimum. The earlier
bounds give $.057<E_*<.084$, $0<R_y(e)<.084$,
$0<R_y(A)<.164$ and $d_*<.000671$. Multiply the desired
difference by $c_0 E_* R_y(e)/S$. The result is
\[
 yE_*-d_*R_y(e)-(L/S)(E_* R_y(A)-A_z^*R_y(e)).
\]
Below the cutoff this exceeds $.034(y-d_*)$ for $y>d_*$
by the two bounds just proved. Above it the expression is at
least $.057 y-.000671\cdot.084-4\cdot10^{-8}(.084)(.164)
>.005y$. Since $5c_0(.084)^2<.005$, the claim follows.
For the stated index the two sorted node lists are
\[
\begin{array}{rrrr}
263077212&483303700&978137915&10935914347\\
299754749&345823976&2104617697&3866429597 .
\end{array}
\]
The interval replay gives $.10465<S<.10466$ and
$1.2797\cdot10^{-8}<L/S<1.2799\cdot10^{-8}$.
\end{proof}

\paragraph{Enclosing the leading constants.}
Use phase index $659910540.5$ and match $B$ exactly as before.
Set $D_*=d_{zz}(z_*)$, $Z=\sqrt{2/D_*}$.
For any smooth $F$ the right derivative is
\[
 \partial_y R_y(F)|_{d_*}=
 \frac{F_{zzz}^*-F_{zz}^*d_{zzz}^*/D_*}{3D_*}.
\]
Indeed the equal-level endpoints in $z$ have offsets
$\pm Z\sqrt{y-d_*}+O(y-d_*)$. Average $G_F$ there,
using the mean squared offset $Z^2(y-d_*)/3+o(y-d_*)$.
In particular the absolute derivative for $A$ is below
$170000$. For $e$ use $e_z=-z-M_2$ and the ten-cell
partition retaining every cell that can contain $M_1=0$.
Write $E_y$ and $A_y$ for these two quotient derivatives.
Then $Q=c_0 E_* U'(d_*)=S-LA_y-c_0 U(d_*)E_y$.

Let $a_0,b_0$ be the absolute slopes $k|P_i\sin(\pi T_i^{3/2})|$
at the two original sites. With $C_k$ denoting the exact
critical multiplier of $N^{1/3}$ in (12), its leading proxy is
\[
 C^{(0)}=\frac{Z}{z'(s_0)}
 \left(\frac{1+b_0/a_0}{b_0 Z Q}\right)^{1/3}.
\]
Indeed (7) at $h=tw$ gives the odd part of the normalized
difference from $c_0we+LA+Sbd$ to error $O(k^{-1/3})$
in fixed smooth norms. On symmetric levels the divided
difference in $z$ is $c_0 R_y(e)(w-U(y))$. Differentiating
in squared radius at $w=U(d_*)$ supplies $-Q$, and converting
the secant to signed coordinates supplies $Z$. The raw slope
contributes $b_0$ in absolute value. The two even slopes tend
to their respective signed proxies up to $O(t)$, by the phase
formula and the $O(t)$ tuning. Thus on the cone with $S$
bounded below, $C_k=C^{(0)}+O(k^{-1/3})$ for sufficiently
large indices. To enclose $z'(s_0)$ use $z''=T_0/K_s^2>0$
and the adjacent secants on $[.40,.45]$ and $[.50,.55]$.

The script \texttt{check45.py} uses outward integer arithmetic
at scale $2^{300}$ and the saved derivative and anchor tables.
For this design it gives
\[
\begin{aligned}
 1.813\cdot10^{-8}&<tU(d_*)+V(0)/k<2.711\cdot10^{-8},\\
 10.68&<U'(d_*)<16.03,\qquad 32.83<C^{(0)}<43.33 .
\end{aligned}
\]
These intervals concern the displayed proxies only. For example,
a bound of $100t^2$ on the absolute shift remainder at this
index would place the fold shift in $(1.74,2.79)10^{-8}$,
since $100t^2<7.0\cdot10^{-10}$. Neither that bound nor the
global finite-index separation is assumed verified.

\paragraph{A direct finite-index test.}
One can bypass the asymptotic coefficient remainders locally.
Let $Y_i$ be the readings multiplied by $k$, with derivatives
in the original parameter $s$. At a common stationary point
with $Y_1''\ne0$ define
\[
 J=Y_2'''-(Y_2''/Y_1'')Y_1''' .
\]
If $J\ne0$, the exact local critical multiplier is
$[6k^{-7/3}(1+|Y_2''/Y_1''|)/|J|]^{1/3}$.
Indeed subtract the indicated multiple of the first reading
to cancel the second derivative. In the signed coordinate the
remaining third derivative is $J\psi_k'(0)^3$, so (12) at zero
shift gives the formula (its critical-case proof needs no
shift derivative). For a global result one must additionally
check localization. The two stationary equations and this
third derivative provide targets for a direct interval test.

\section{A simultaneous stationary point at a fixed integer}\label{finite46}
We now use the actual observations, including the velocity
remainders. This step uses this supplement's transport equation,
doubling relation and normalized distribution, in addition to
the coefficient tables of the preceding sections.

\begin{theorem}[Finite stationary pair, computer assisted]\label{pair46}
Fix the nodes and original sites of Theorem~\ref{cone45} and its
numerical example, $k=233313609$. Adjust only the second phase
index by $h$. On
\[
 .45\le s\le .50,\qquad 1.85\cdot10^{-8}\le h\le2.70\cdot10^{-8}
\]
there is exactly one pair at which both original readings have
zero $s$ derivative. It is interior, with $.4539<s<.4700$.
The first reading has nonzero second derivative there and
the second stationary equation is transverse in $h$.
This does not yet test the cubic determinant $J$ or global separation.
\end{theorem}
\begin{proof}
Use $z=-b$, $p=D(c)$, $P(r)=D(c-r)$, $J_0(r)=D(c+r)$.
In this proof the velocity in the $z$ coordinate is
\[
 W(x)=H_z-\int_0^\infty e^{-xr}P(r)\,dr/p .
\]
At reciprocal site $y=X/T$ put
$g=-y^2\prod_i(1-x_i/y)$, and let $l_i=R_i L_i(T)/T$
be the weights in $u=\sum l_i w_{j_i}$. Define
\[
 B(y)=\frac{\sum l_i W(w_{j_i})-W(u)}{g t^2}.
\]
Here $B$ temporarily denotes a velocity difference, not a reciprocal
sum. By transport the reading derivative in $z$ is exactly
$(-1)^K F_s'(u)g t^2 B(y)$. Below we verify the nonzero factors.

\paragraph{Remainders at the knots.}
Repeat this supplement's uniform high-order remainder argument
through $.50$ with the first seven upper node bounds at $.50$
from the anchor table. They bound earlier nodes by monotonicity.
The first is below $.883$, so $K_s>.6$ for $0\le s\le.50$
by the same product bound. The integrated multiplier is at most
$.5/.6+1/(8.47(2^{4/3}-1))<.92$. The same bound $.70$
on $|H+\delta_j|$ holds because $H(.50)<0$.
Use $C_0=1$, $C_m=2^{m-1}\prod_{i=1}^m w_i(.50)$
with upper endpoints, $U_0=.70$, and
\[
 R_{m,1}=C_m/.93,\quad
 R_{m,n}=R_{m+1,n-1}+\sum_{i=0}^{n-2}U_i R_{m,n-1-i},
 \qquad U_n=1.05R_{0,n},\quad m+n\le8 .
\]
Indeed integration by parts for the Laplace integrals of
$P^{(m)}$ gives the recursion with $q=-H-\delta_j$ and
$x=1/R_i$, by writing each integral as $x$ times its boundary
value plus $x$ times the next integral and $xq$ times itself.
The integrated bound gives at most $.92 R_{0,n}x^n$ for
the position remainder after degrees below $n$.
For velocity the corresponding bound is $R_{0,n}x^n/p$
since $p>.75$ here. The velocity coefficients are $(a_j)_z$
by the flow, with $a_1=b,a_2=d,a_3=e$.

At the site use the auxiliary polynomial
$w^\circ=T+H+\sum_{j=1}^6 a_j(ty)^j$.
The same velocity expansion through degree seven holds at this
argument: the recursion needs the coefficients of $q$ only
through degree six. Its partial tails obey the same $U_n$
bounds by the slack above and the finite geometric checks in
\texttt{check46.py}. No chart equality at this auxiliary point is
required. These estimates hold also for complex site reciprocals
within $.01$ of the real sites, using absolute values:
$\Re w^\circ>.93/|ty|$, which suffices for the initial integral bound.

\paragraph{Evaluation without subtracting two large velocities.}
Let $h_j$ be the complete homogeneous polynomials of the five
reciprocals and $A_n=(\sum|l_i|x_i^n+|y|^n)/|g|$.
The interpolation identity from (1) gives
\[
 D_0=(u-w^\circ)/(gt^2)
 =d+teh_1+t^2a_4h_2+t^3a_5h_3+E_D,\quad
 |E_D|\le 2U_6 A_6 t^4.
\]
Let $L_0$ denote the mean spatial derivative of $W$ along
the segment from $w^\circ$ to $u$. Then
\[
 B(y)=\sum_{j=0}^5t^jh_j(a_{j+2})_z-L_0D_0+E_B,
 \qquad |E_B|\le(4/3)U_8 A_8 t^6 .
\]
At real sites $|D_0|<.001$ and
\[
 L_0=t^2y^2-2M_1t^3y^3+(3M_2-2b)t^4y^4+E_L,\quad
 |E_L|\le200t^5.
\]
For details, write the spatial argument as $T+H+\delta$.
Here $|\delta-bty|<4t^2$, $|\delta|<2t$.
The first three Taylor coefficients in derivative convention
of $e^{-(H+\delta)r}P(r)/p$ are
$1,-M_1-\delta,M_2+2\delta M_1+\delta^2$.
Its third derivative is bounded by $20e^{.14r}$ using
$C_1<1,C_2<3,C_3<11$. Integrating against $re^{-Tr}$
costs at most $80/(T-.14)^5$ for the remainder. Substitution
gives the stated allowance. The code retains product degrees
through four and bounds all omitted products absolutely.

Both site phases have fractional parts between $.3$ and $.7$.
The neighboring integer knots have leading positions differing
from $T$ by more than $10^{-4}$ by the mean value theorem,
whereas the errors after the common translation $H$ are below
$2t$ for the knots and the interpolated point. Thus $u$ lies
strictly between consecutive critical points and $F_s'(u)\ne0$.

\paragraph{First stationary equation.}
The first velocity difference satisfies
$3.28\cdot10^{-7}<B_1-M_1<5.53\cdot10^{-7}$.
The saved end cells for $M_1$ give opposite signs.
We verify simplicity without differentiating a remainder.
Set $L(r)=e^{-Hr}P(r)/p=Q_s(r)/Q_s(0)$. The positive
half-line evolution gives
\[
 L_z=e^{-Hr}N(r)/p^2-(T_0/p^2)L,\quad
 N(r)=\int_r^\infty(2v-r)P(v)J_0(v-r)\,dv .
\]
Thus $L_z(0)=0$, $\partial_r L_z(0)=-(M_1)_z$ and
$|\partial_r^2 L_z|\le1000e^r$. Indeed the bounds for $N,N',N''$
are respectively $38,44+r,126+2r$ by the moments of $P$,
$|P'|,|J_0'|\le1$, $|J_0''|\le3$ and the lower-limit terms.
Use $T_0\le38$ and $|H|\le.13$.
For each knot and for $u$, write the argument as
$R+H+\delta$, $R^{-1}=x$. In both cases
$|\delta|\le2t$ and $|\delta_z|\le10t$ for the first design,
using the integral for the knot velocities and the first
absolute weight sum below two. Differentiating
$W-H_z=-\int e^{-Rr-\delta r}L(r)\,dr$
along these arguments therefore gives
$(M_1)_z x^2$ with error at most $2000x^3$
by Taylor integration ($x>.07t$). Interpolation gives
$|(B_1)_z-(M_1)_z|\le2000t A_3$, where $A_3<47$.
Hence $(B_1)_z>1.2$.

\paragraph{Second equation and the interval replay.}
At the unique first root set $M_1=-(B_1-M_1)$.
Retain the four compatible cells from the ten-cell partition.
The mean value theorem applied to $M_1$ from $.45$ brackets
$z$, and the adjacent secant bounds on $z'$ give the stated
$s$ interval. Strong convexity bounds the decrease of $d$ from
$.45$ by $M_1(.45)^2/(2\inf d_{zz})$. Use also $e_z=-z-M_2$.
Factoring each shared coefficient before subtracting the two
expansions gives the following outward bounds:
\[
\begin{array}{c|c}
 10^8h & 10^6 k (B_1-B_2)/t^2\\ \hline
 1.85 &[-21.8,-3.0]\\
 2.70 &[3.2,24.6]
\end{array}
\]
The combined remainder allowance in each row is below $1.43$
in table units. Continuity gives existence.

Finally on the complex discs above, $.005<|g|<.1$ and
$\sum|l_i|<100$ by the product bounds in the replay.
Consequently $A_n<20200$ and $|h_j|\le\binom{4+j}4$.
The expansion gives $|D_0|<.002$ and $|L_0|<2t^2$ by the
Laplace integral. Using $|(a_4)_z|<.05$ and the recurrence
for higher coefficients gives
$|B_2-M_1-th_1 e_z|<20t^2$.
Cauchy's estimate in $y$ bounds the derivative of this
remainder by $2000t^2$. Since $e_z>.06$ at the first root,
$\partial_y B_2>.05t$. The reciprocal site decreases strictly
with nonzero derivative in $h$, proving transversality and uniqueness.
\end{proof}

\paragraph{Remaining test.}
The cubic determinant requires two $z$ derivatives of the
velocity differences, including their small difference after
eliminating the first slope. The simple simultaneous root alone
does not certify a cubic law at this index.

\section{A finite cubic certificate in the observation metric}\label{finite47}
Retain the unique point $(s_c,h_c)$ of Theorem~\ref{pair46}.
Here $Y_i$ denotes the original reading multiplied by $k$,
$z=-b$, $t=k^{-2/3}$ and $\lambda=t^2/k$.
\begin{theorem}[Local cubic law at $k=233313609$, computer assisted]\label{local47}
At this point, with derivatives taken in $s$ at fixed phase,
\[
 .000318<\lambda^{-1}
 \left|Y_2'''-\frac{Y_2''}{Y_1''}Y_1'''\right|<.000728 .
\]
On every sufficiently small fixed closed neighborhood of $s_c$
with $s_c$ interior, the two readings at $h_c$ are injective and
their minimax error under componentwise noise $\epsilon$ in
the original units satisfies
\[
 \lim_{\epsilon\downarrow0}
 \frac{\mathcal E_{\rm loc}(\epsilon)}{(\epsilon k^{10/3})^{1/3}}
 = C_k,\qquad 33.15<C_k<43.69 .
\]
For every sufficiently small positive increment of the phase
two nearby parameters have identical readings. For sufficiently
small negative increments the local collision is absent.
\end{theorem}

\begin{proof}
Write $Y_{i,z}=A_iB_i$ with the velocity differences from
Theorem~\ref{pair46}. Here the multiplier is $A_i=k(-1)^{K_i}F_s'(u_i)g_i t^2$.
At the common stationary point transport gives
$(\log |A_i|)_z=-W_x(u_i)$ because $(u_i)_z=W(u_i)$ there.
Put $G=(B_1-B_2)/\lambda$, $X_0=(W_x(u_1)-W_x(u_2))/\lambda$.
Differentiating twice and eliminating the second derivative gives
\[
 \mathcal D=
 \frac{Y_{2,zzz}-(Y_{2,zz}/Y_{1,zz})Y_{1,zzz}}{\lambda A_2}
 =-G_{zz}+G_z\frac{B_{1,zz}}{B_{1,z}}+2B_{2,z}X_0 .
\]
The transport term is essential. The enclosures below give
$.492<\mathcal D<.703$. Changing coordinates multiplies the
numerator by $(dz/ds)^3$. The critical-case argument of (12)
applies locally after a signed square-root coordinate for the
first reading, since the odd cubic of the second is nonzero.
In particular there is no other local collision at criticality,
and compactness and a nonvanishing first slope away from the
fold give localization. Explicitly
\[
 C_k^3=\frac{6(1+|A_2 B_{2,z}/(A_1 B_{1,z})|)}
 {|A_2|\mathcal D (dz/ds)^3}.
\]

For two parameters $z=m\pm r$, divide the two differences
by $2r$, extending evenly to $r=0$. The first equation determines
the center, with derivative in $r^2$ at zero equal to
$-Y_{1,zzz}/(6Y_{1,zz})$. In the second equation the derivative
in $h$ is $A_2 B_{2,h}$ at the center. Thus the local collision
branch has
\[
 h-h_c=t\,\frac{\mathcal D}{6(-k B_{2,h}/t)}\,r^2+O(r^4).
\]
The site derivative estimate in Theorem~\ref{pair46}
gives $-k B_{2,h}/t=(2/3)y_2^{5/2}(e_z+[-2000,2000]t)$
in interval notation. The coefficient multiplying $tr^2$ is
between $8.93$ and $16.44$. This proves the direction assertion.
\end{proof}

\subsection*{Numerical proof of the enclosures}
The replay is \texttt{python check47.py}. It imports the finite
stationary test, then uses the four compatible cells of the
ten-cell partition. The option \texttt{--coarse} changes the
derivative boxes to the eight-cell partition, retaining the
previous stationary test. The two runs share the analytic
bounds and code.

\paragraph{Differentiated integral bounds.}
At fixed spatial argument use jets $(f,f_z,f_{zz}/2)$ with
truncated multiplication and the sum of absolute component
bounds as norm. Put $L(r)=Q_s(r)/Q_s(0)$ as above.
We detail a bound for all spatial derivatives through eight:
\[
 \|\partial_r^j L(r)\|\le 10^4 e^{3r}\qquad(r\ge0,\ 0\le j\le8).
\]
Write $F_j$ here for an upper bound on $|J_j|$ on the whole
line, $J_j=(\partial+H)^jD(c+\cdot)$. Use the binomial sum
with $|H|\le.13$, distribution bound one, and derivative
bounds from integrating $\xi^{i-1}|\chi(\xi)|/\pi$ for
$1\le i\le8$. Up to seven, on steps of $1/64$, bound the
power at the right endpoint and use at the left endpoint
\[
 e^{-.28\xi^2}\prod_{j=1}^{12}(1+\xi^2/w_j(.50)^2)^{-1/2}.
\]
These disjoint factors use the tail beyond 64 and the first
twelve rates. Beyond seven use the earlier
$5\cdot10^6 e^{-.28\cdot49}\xi^{-12}$ bound.

Let $r_i$ bound $\int_0^\infty u^i P(u)\,du$, $0\le i\le3$.
For the centered exponential sum $S_0$, these integrals are
$\mathbb E(c-S_0)_+^{i+1}/(i+1)$. Put
$V=2.02^2+4.18$ and
$U=2.02^4+6(2.02)^2(4.18)+3(4.18)^2+18$.
Then use $\sqrt V,V/2,\sqrt{VU}/3,U/4$. Indeed the rate
table gives variance below $4.18$ and sum of inverse fourth
powers below three. Expanding the fourth moment drops a
nonpositive skew term and the fourth cumulant is six times
that sum. The grid gives $p>.838$.

For clarity the majorants for $T_j,W_j$ of the earlier integral
certificate are given explicitly. Put $a=F_j$, $b=jF_{j-1}$,
$c'=j(j-1)F_{j-2}$, using zero for negative indices. At zero use
\[
 \begin{aligned}
 T&=2r_1 a+r_0 b,\\
 W_*&=4r_3a+2r_2b+(4r_1^2+2r_2r_0)a+5r_1r_0b+r_0^2c'.
 \end{aligned}
\]
For evaluation at $Q_s(r)$ instead of $Q_s(0)$ add $r_0a$
to $T$ and
$2r_2a+(5r_1r_0+2r_0^2)a+2r_0^2 b$ to $W_*$, extracting
a common $e^{3r}$. Indeed the all-real evolution permits lower
limit zero by reflection. In the first double integral replace
$2u$ in $B_j$ by $2u-r$. In the second replace the quadratic
by $(2u-r)(2v+u-r)$ and the linear factor by $3u+2v-2r$,
translating the final $J$ arguments by $-r$.
Bound the new powers $r,r^2$ by $e^{2r}$ and include
$e^{-Hr}$. The quotient rule now bounds the three unscaled
derivatives by
\[
 a/p,\qquad b_*=(T+(a/p)T_0)/p^2,\qquad
 (W_*+(a/p)W_0)/p^3+3T_0 b_*/p^2 ,
\]
where $T_0,W_0$ use the unshifted majorants for index zero.
Their sum is below $10^4$ after removing the exponential.
At zero use the sharper unshifted bounds for $M_j$ and the
saved cells for $M_1,M_2$, with $M_0=1$.

\paragraph{Jets of the velocity.}
Use $x=1/R$ and $\delta=w-R-H$ at a knot. The jet of
$W(w)-H_z$ is enclosed by
\[
 \sum_{j=0}^7(-1)^{j+1}x^{j+1}
 \sum_{i=0}^j \binom{j}{i} M_i\delta^{j-i}
 +[-4,4]\,10^6 x^9
\]
componentwise. This is Taylor integration of $-e^{-\delta r}L(r)$
against $e^{-r/x}$. If $\|\delta\|\le1$, the eighth spatial
derivative is bounded by $2^8 10^4 e^{4r}$, giving the stated
allowance for $x\le t$. There is no assumption on derivatives
of a position remainder. Start with the position polynomial
through six with last interval $[-U_7,U_7]x^7$. First take only
the value of this velocity to obtain $\delta_z$. Next use
the first derivative to obtain $\delta_{zz}$. The norm condition
is checked before the final pass (each partial jet has norm
at most $2x$). For a polynomial truncated at degree $n$,
move each higher term down one degree at a time multiplying
by $[0,t]$. The coefficient of degree $n$ then includes its
tail. Use $n=7$ for position jets and $n=9$ for the last
velocity pass. Thus velocity coefficients $V_j$ through eight
are shared, since the unknown position term of degree seven
first enters velocity at degree nine.

\paragraph{Subtraction at the two sites.}
Use the same polynomial site as in Theorem~\ref{pair46},
now with its differentiated coefficients through six.
With the same $A_n$ and $D_0$ as there, enclose the jet of
$D_0$ through degree four by $a_{j+2}h_j$ for $0\le j\le4$,
adding the degree-seven position bound times $A_7t^5$.
The norm is below two. The first part of $B$ before subtraction
of $L_0D_0$ has coefficients $V_{j+2}h_j$ through degree six,
with allowance $\|V_9\| A_9t^7$. Both statements follow
from the interpolation identity applied componentwise.
For both the mean derivative $L_0$ and the endpoint $W_x(u)$
use the previous three terms through degree four with jet
allowance $10^5t^5$ per component. Indeed on the segment
$\|\delta-bty\|<4t^2$, $\|\delta\|<2t$.
Taylor integration through degree two costs at most
$4(1+2t)^3 10^4/(T-4)^5$, and the substitution of $bty$
in the linear correction and zero in the quadratic correction
costs less than $100t^5$ using the first two saved jets.

Retain products of total degree through four in $L_0D_0$,
adding absolute bounds for all higher products. Factor
shared coefficients before taking differences, including
$y_1^{i+2}h_{1,j}-y_2^{i+2}h_{2,j}$ for the product terms.
The two tail budgets combined after division by $\lambda$
are below $.003$ per jet component. The resulting intervals
include
\[
\begin{array}{c|c@{\qquad}c|c}
 B_{1,z}&[1.785,2.047]&B_{1,zz}&[-8.13,19.20]\\
 G_z&[-.00446,.00181]&G_{zz}&[-.251,-.169]\\
 X_0&[.10379,.10552]&\mathcal D&[.492,.703].
\end{array}
\]
Use $B_{2,z}/B_{1,z}=1-\lambda G_z/B_{1,z}$ in the coefficient.

\paragraph{Returning to raw values.}
Let $\widehat R=G_s^{-1}(u)$, where here $G_s$ is the phase
chart. Then
$|A_i|=k|g_i|t^2(3\pi/2)\sqrt{\widehat R}
|\sin(\pi\widehat R^{3/2})|/G_s'(\widehat R)$.
For $R>700000$ the absolute logarithm of $G_s'(R)$ is below
$10^{-10}$. Indeed $G_{-1}'(2^{2/3}R)=G_0'(R)$ by doubling.
Iterate toward infinity where the derivative tends to one,
summing the flow derivative bounds
$1/(8.47(2^{2j/3}R-.41)^2)$ for $j\ge0$ and adding at most
$1.5/(.6(R-.41)^2)$ for the flow to $s$.
The position remainder argument applies at real phases by
the same doubling and flow. Reproduction through $b/R$ and
the absolute weight sum below ten give $|u-G_s(T)|<22t^2$.
Thus $|\widehat R-T|<44t^2$, the phase-index change is below
$10^{-6}$ and the relative correction to $\sqrt T$ including
the chart derivative is below $10^{-9}$. This yields
$.063525<|A_1|<.063527$ and $.217346<|A_2|<.217349$.
Combining with the adjacent secants for $dz/ds$ proves the
stated bounds. The certificate gives neither an explicit
neighborhood size nor exclusion of remote collisions.

\section{Global separation on the benchmark interval}\label{global48}
Here the parameter interval is exactly $I=[0,.75]$. The
integer, both sites and the exact shift $h_c$ are those of
Theorem~\ref{pair46}. Write $Y$ for the vector of readings
multiplied by $k$, $\lambda=k^{-7/3}$ and
$N=k\epsilon/\lambda=\epsilon k^{10/3}$.

\begin{theorem}[Fixed-index global cubic law, computer assisted]\label{fixed48}
For all $s,s'\in I$,
\[
 \|Y(s)-Y(s')\|_\infty\ge 2\cdot10^{-7}\lambda |s-s'|^3 .
\]
The minimax absolute error in the original deterministic noise
model satisfies, for every $\epsilon\ge0$,
\[
 \min(.094,6N^{1/3})\le\mathcal E_I(\epsilon)
 \le\min(.375,108N^{1/3}).
\]
Moreover $\mathcal E_I(\epsilon)/N^{1/3}\to C_k$ as
$\epsilon\downarrow0$ with the same $33.15<C_k<43.69$
as in Theorem~\ref{local47}.
\end{theorem}

\begin{proof}
We first describe the change of observations used to compare
noiseless pairs. Write $\Gamma_s$ for the inverse phase chart
previously denoted by $G_s$, to distinguish it from the velocity
difference $G=(B_1-B_2)/\lambda$. Put
\[
 R_i^*=\Gamma_s^{-1}(u_i),\quad
 P_i^*=\frac{R_i^*-T_i}{g_i t^2},\quad
 H_i^*=\Gamma_s'(R_i^*),\quad R=H_1^*/H_2^* .
\]
All these definitions use the exact sites at $h_c$.
Each $P_i^*$ is a function of its own noiseless reading on the
single phase branch checked below. Transport gives
$(P_i^*)_z=B_i/H_i^*$. Use a subscript $c$ for evaluation
at the stationary point. Define the constant and scalar
\[
 q=G_z(z_c)/(B_1)_z(z_c),\qquad
 D_* = P_2^*/R_c-(1-\lambda q)P_1^* .
\]
Here $D_*$ is a scalar observation, local to this section.
By construction $F=-G+q B_1$ has a double zero at $z_c$
in the sense that $F(z_c)=F_z(z_c)=0$. Exactly,
\[
 \frac{H_1^*}{\lambda}(D_*)_z
 = F+\frac{R/R_c-1}{\lambda}B_2 .                       \tag{13}
\]
The variation of the ratio of chart slopes supplies a positive
term on both sides of the stationary point.

The interval computations below and Theorem~\ref{local47} give
\[
\begin{aligned}
 1.43<(B_i)_z<2.58,\quad & |(B_1)_{zz}|<38,\quad |q|<.0025,\\
 -.422<G_{zz}<-.019,\quad & -.077<F_{zz}<.518,\\
 .095<\lambda^{-1}(R/R_c)_z&<.115 .
\end{aligned}
\]
In particular the first term of (13) divided by $(z-z_c)^2$
lies between $-.077/2$ and $.518/2$. The second divided by
the same square lies between $.095(1.43)$ and $.115(2.58)$,
by two mean value estimates using $B_2(z_c)=0$.
Since $1/H_1^*\in[.99999,1.00001]$ we obtain the uniform bound
\[
 .09\lambda(z-z_c)^2\le (D_*)_z
 \le .58\lambda(z-z_c)^2 .                               \tag{14}
\]
The derivative magnitudes of $Y_i$ as functions of $P_i^*$
are in $(.063,.064)$ and $(.217,.218)$ respectively, on the
entire ranges. Thus $|\Delta D_*|\le21\|\Delta Y\|_\infty$.
The outer secants from $[-.125,0]$ and $[.75,.80]$ give
$.085<dz/ds<.32$ by convexity of $z$.
Integrating the square over an interval of length $l$ costs
at least $l^3/12$. Consequently the separation multiplier
is at least $.09(.085)^3/(12\cdot21)>2\cdot10^{-7}$.
The pair formula (11), now with noise $k\epsilon$ for $Y$,
proves the upper error bound.

For the lower bound let $r=\min(.035,(12N)^{1/3})>0$.
Both ends of the $z$ interval are more than $.05$ from $z_c$.
On each side $|(P_1^*)_z|/|z-z_c|$ is between $1.42$ and $2.59$.
Therefore the point $z_c-r$ has a unique partner $z_c+r'$
at the same first reading, with $.72r<r'<1.38r$.
Indeed integrate the two linear bounds and use
$1.38(.035)<.05$. For this pair
\[
 |\Delta Y_2|\le .22|\Delta D_*|
 \le .22(.58)\lambda(1+1.38^3)r^3/3
 <.16\lambda r^3\le 2k\epsilon .
\]
Its parameter half-gap exceeds $1.72r/.64$.
This proves the lower estimate, including the trivial zero-noise
case by continuity of the bounds. Finally a pair with at least
one endpoint outside any fixed neighborhood of $s_c$ has
average squared distance in $z$ from $z_c$ bounded below:
the average is $(a^2+ab+b^2)/3\ge a^2/4$ for endpoint offsets
$a,b$. By (14) such a feasible pair has separation $O(N)$.
This verifies localization and transfers the exact local limit
to $I$.
\end{proof}

\subsection*{Verification of the uniform inputs}
\paragraph{Chart slopes.}
The first knot at $.75$ is below one, hence $K_s>.25$ on
$I$ by the same product bound. In the preceding real-phase
doubling estimates one can use $K_s>.25$ up to $.75$ and
$K_s>8.47$ up to zero. For $r>700000$ this gives
\[
 |\log\Gamma_s'(r)|<10^{-9},\qquad
 |(\log\Gamma_s')'(r)|<10^{-16}.
\]
In detail the logarithm of the derivative at time $-1$ is
the negative sum of flow log derivatives on $[-1,0]$ at
arguments $2^{2j/3}r$, $j\ge0$, by the differentiated doubling
identity. Add the flow integral from $-1$ to $s$.
The integrands in absolute value are at most
$1/(K_s(r-.41)^2)$ at the base argument and similarly at the
dilates. For their spatial derivatives use
$2|\Gamma_s'(r)|/(K_s(r-.41)^3)$ and include the dilation
factor $2^{2j/3}$ at each dilate. Both sums converge by
comparison with the geometric series of ratio $2^{-4/3}$.
These bounds give the displayed estimates.

Reproduction through $b/T_i$ and the position estimate below
give $|u_i-\Gamma_s(T_i)|\le11 U_2 t^2$, so the shift from
the original adjusted phase index is below $4\cdot10^{-6}$.
In particular the chart stays on one monotone cosine branch.
The derivative magnitude in the observation comparison is
$k|g_i|t^2(3\pi/2)\sqrt{R_i^*}|\sin(\pi(R_i^*)^{3/2})|$.
The replay encloses it over this entire phase range.
Differentiating the chart slope along the moving argument gives
\[
 (\log H_i^*)_z=W_x(u_i)+
 (\log\Gamma_s')'(R_i^*)g_i t^2 B_i/H_i^* .
\]
Since $|B_i|<.13$, $|g_i|<.04$, the error in replacing
$(\log R)_z/\lambda$ by $X_0$ is at most
$2\cdot10^{-15}(.04)k(.13)$. The chart bounds themselves
give $.99999<R/R_c<1.00001$, proving the ratio estimate
from $.096<X_0<.114$.

\paragraph{Uniform derivative boxes.}
The scripts \texttt{extend48.py} and \texttt{check48.py}
use the integral certificate of Lemma~\ref{ratio43} and
the jet arithmetic of Theorem~\ref{local47}. Add the six
anchor intervals outside $[.275,.60]$ in $I$ on both meshes,
giving 108 new cells and 216 in total. Use the same quadrature,
tail allowances and convolution bounds. In particular the
checks $0<c<2.5$, variance below five and $p>.75$ hold on
the added cells. The following changes give the wider constants
needed in the jet calculation.
\begin{enumerate}
\item For the position recurrence use the first seven upper
rates at $.75$, $U_0=.8$ and $U_n=4R_{0,n}$.
The integrated multiplier is below $3.2$ by
$1/(8.47(2^{4/3}-1))+.75/.25$.
The earlier bound on $H+\delta$ extends since
$H(.75)<.04$ and the decrease in $\delta$ from zero to
$.75$ is at most $H(.75)-H(0)<.30$. This gives $U_2<8$.
\item Use $|H|<.26$, $p>.77$, $c<2.5$, variance below
$4.64$ and sum of inverse fourth powers below five. Use the
rates at $.75$ in the Fourier majorant and at zero for
inverse moments. Thus the fourth-moment bound becomes
$2.5^4+6(2.5)^2(4.64)+3(4.64)^2+30$.
The bound on the kernel jet is now $10^5e^{3r}$ through
order eight. Use $4\cdot10^7 x^9$ in the velocity expansion.
\item The position jet norm is below $2x$, the site displacement
jet after division by $g_i t^2$ is below four, and the segment
offset from $bty$ has norm below $4t^2$. For the mean and
endpoint spatial derivatives allow $10^6 t^5$ per component,
by the same Taylor integration with $\|M_1\|<22$.
The combined scaled tail is below $.037$ per component.
\end{enumerate}
The test uses the certified phase bracket, with the double
zero imposed only at the exact stationary point. Both runs
use the fine stationary quotient bound of Theorem~\ref{local47}.
The resulting common interval arithmetic bound for
$(D_*)_z/(\lambda(z-z_c)^2)$ is enclosed in $[.109,.541]$
on the ten-cell mesh and $[.099,.554]$ on the eight-cell
mesh, with $z\ne z_c$. The two runs share code and input data.
No statement here extends the finite-index result to arbitrary
larger parameter intervals or arbitrary settings in the bracket.

\section{Unknown phase and loss of the second reading}\label{unknown49}
Keep $I=[0,.75]$, $k=233313609$ and the eight knots fixed.
Write $f(s)$ and $g(s,h)$ for the two \emph{unscaled} readings,
so $Y=k(f,g)$, and set $g_0(s)=g(s,h_c)$.
In a single observation pair the actual phase shift is
$h_c+\delta$ with $|\delta|\le\rho$. The estimator knows
the center and the radius but does not observe $\delta$.
The phase unit is the index in $\cos(\pi p)$.
Each reading also has an additive error of magnitude at most
$\epsilon$. Denote the minimax absolute error in $s$ by
$E(\epsilon,\rho)$ and the error using only $f$ by $E_1(\epsilon)$.
No separate phase reference or repeated calibration data are available.
Throughout, $K=k^{10/3}$ in this section only.

\begin{theorem}[Joint limit and saturation, computer assisted]\label{phase49}
For every positive radius the noiseless minimax error is positive.
As $\epsilon+\rho\downarrow0$ with either contribution allowed
to vanish,
\[
 E(\epsilon,\rho)\sim C_k[K(\epsilon+\eta\rho)]^{1/3},
 \qquad
 \eta=\frac{|g_h(s_c,h_c)|}{1+|g_0''(s_c)/f''(s_c)|},
 \qquad .66700<\eta<.66705 .
\]
Here $C_k$ is the same constant as in Theorem~\ref{fixed48}.
For $0\le\rho\le.001$ and every $\epsilon\ge0$,
\[
\begin{aligned}
 E(\epsilon,\rho)&\ge\min\{.094,6[K(\epsilon+2.93\rho)]^{1/3}\},\\
 E(\epsilon,\rho)&\le\min\{.375,108[K(\epsilon+.65\rho)]^{1/3}\}.
\end{aligned}
\]
There is a threshold $\rho_*$ satisfying
\[
 3.76\cdot10^{-35}<\rho_*<2.832\cdot10^{-34}
\]
such that $E(0,\rho)=E_1(0)$ exactly when $\rho\ge\rho_*$,
and $.3608<E_1(0)<.3635$. More generally
\[
 \rho\ge .84\epsilon+3.45\cdot10^{-34}
 \quad\Longrightarrow\quad E(\epsilon,\rho)=E_1(\epsilon).
\]
The last implication is a sufficient condition, not a
characterization of the positive-noise threshold.
\end{theorem}

\begin{proof}
Put $J_s(\rho)=g(s,[h_c-\rho,h_c+\rho])$, a compact interval.
The set of possible replies is a rectangle. Its intersection
with another such rectangle is nonempty exactly when
\[
 |f(s)-f(s')|\le2\epsilon,\qquad
 \operatorname{dist}(J_s(\rho),J_{s'}(\rho))\le2\epsilon .
 \tag{15}
\]
The risk is half the largest feasible parameter distance, by
the same extreme-point estimator as in (11). Two candidate
explanations of the same data may have different unknown shifts.

The numerical bounds below give $2.9366<|g_h|<2.9618$ with constant
sign throughout the radius $.001$. Thus each $J_s$ contains
the interval of radius $2.93\rho$ around $g_0(s)$ and lies in
the interval of radius $2.9618\rho$. Apply the equal-first-reading
construction of Theorem~\ref{fixed48} with
$N=K(\epsilon+2.93\rho)$ for the lower bound. This also proves
strict positivity at zero noise by monotonicity in $\rho$.
For the upper bound use the scalar $D_*$ of (13) on the
\emph{nominal} pair. By (15), for feasible parameters,
\[
 |\Delta D_*|
 \le 2k(1.00001)\left(\frac{\epsilon}{.063}+
                \frac{\epsilon+2.9618\rho}{.217}\right)
 \le 42k(\epsilon+.65\rho).
\]
Integration of (14) gives the upper bound as before.

\paragraph{Leading coefficient.}
Put $\beta=|g_h(s_c,h_c)|$, $a=g_0''(s_c)/f''(s_c)$
and $j=g_0'''(s_c)-a f'''(s_c)\ne0$.
By (14) feasible pairs outside any fixed neighborhood of
$s_c$ (at least one point outside) have distance
$O(\epsilon+\rho)$. Locally straighten the first reading by
the signed coordinate $x$ with $x_s(s_c)=1$ and
$f=f(s_c)+f''(s_c)x^2/2$. Then
$g_0-af$ has no linear or quadratic term and cubic coefficient
$j/6$. For two points $m\pm r$ the first half-difference is
$f''(s_c)mr$ and the residual half-difference is
\[
 (j/6)r(r^2+3m^2)+O(r(|m|+r)^3).
\]
The two admissible phase intervals each have left and right
extensions $(\beta+o(1))\rho$ at these points. Write
$B=(1+|a|)\epsilon+\beta\rho$. Feasibility bounds the absolute
residual half-difference by $B+o(B)$, giving
$r\le(1+o(1))(6B/|j|)^{1/3}$.

Conversely fix $0<\xi<1$ and take
$r=(1-\xi)(6B/|j|)^{1/3}$. Choose the first half-difference
in $[-\epsilon,\epsilon]$ to minimize the magnitude of
$a$ times that difference plus $jr^3/6$. This fixes
$m=O(\epsilon/r)=O(r^2)$. The resulting nominal second
half-difference has magnitude at most
$\max(0,(1-\xi)^3 B-|a|\epsilon)+o(B)$.
There is slack of order $B$ below $\epsilon+\beta\rho$
since $\epsilon+\beta\rho\ge B/(1+|a|)$.
Thus (15) holds, even on the noise-free axis. Let $\xi$ tend
to zero. Converting back to $s$ and using $C_k^3 K=
6(1+|a|)/|j|$ proves the joint limit.

\paragraph{Exact noiseless plateau.}
The first normalized phase $P_1^*$ decreases up to $s_c$ and
increases thereafter by the signs of $B_1$ and $H_1^*$.
The numerical checks below give
$P_1^*(.70)<P_1^*(0)<P_1^*(.75)$. Hence the unique widest
first-reading pair is $0,s_+$, where $s_+>.70$ has the
same first reading as zero. Its half-gap is $E_1(0)$.
The nominal second readings are distinct. For increasing radius,
their phase intervals first touch at a unique radius below
$.001$, since both inward extensions have slopes in
$[2.9366,2.9618]$. Indeed put $z_+=z(s_+)$ and
$M=(z_c-z(0))^3+(z_+-z_c)^3$. Integrating (14) and using
the common first reading bounds the touching radius by the
interval product
\[
 \rho_*\in
 \frac{[.217,.218][.99999,1.00001][.09,.58]M}
 {6K[2.9366,2.9618]} .                                      \tag{16}
\]
One may use the tighter derivative bounds from the replay
in this expression. Compactness in (15) and uniqueness of the
widest pair give the claimed equivalence.

For nonzero noise, every pair satisfying the first constraint
obeys, with $M_{\rm all}$ obtained by replacing $z_+$ by $z(.75)$,
\[
 |\Delta g_0|\le .218(1.00001)
 \left(\frac{.58M_{\rm all}}{3K}
       +\frac{2(1.00001)\epsilon}{.063}\right).
\]
The bound follows by solving the definition of $D_*$ for
$\Delta P_2^*$ and using (14). This is at most
$2\epsilon+2(2.93)\rho$ under the stated sufficient condition.
If the required radius exceeds $.001$, then
$\epsilon>.0011$. The entire nominal second range is already
smaller than $2\epsilon$ in that case, since $|B_2|<.13$,
$1/H_2^*<1.00001$ and the $z$ interval has length below $.12$
(remember the factor $1/k$). Otherwise use the smaller
sufficient radius and monotonicity. Thus every first-feasible
pair is jointly feasible.
\end{proof}

\subsection*{Phase and endpoint checks}
The script \texttt{check49.py} uses the uniform estimates of
Theorem~\ref{fixed48}. In this paragraph $y=X/T$ is the second
reciprocal site and $p=T^{3/2}$ the adjusted index. The signed
weights $l_i$ of the interpolation satisfy
\[
 \sum|l_i|<10,\qquad
 |(l_i)_y|\le |l_i|\left(2/y+\sum_{j\ne i}|x_j-y|^{-1}\right).
\]
The knot expansion through $b/R_i$ has remainder bounded by
$U_2t^2$. The weights reproduce $T+H+b/T$ exactly on these
terms. As $|dy/dT|=y/T$, the replay gives
$|du/dT-1|<10^{-11}$ on the radius $.001$.
With $\widehat R=\Gamma_s^{-1}(u)$ the exact sensitivity is
\[
 |g_h|=\pi|\sin(\pi\widehat R^{3/2})|
 \sqrt{\widehat R/T}\,|du/dT|/\Gamma_s'(\widehat R).
\]
As in the preceding section, $|\widehat R^{3/2}-p|<4\cdot10^{-6}$
and the factor after the sine has relative error below $10^{-8}$
from one. At the nominal phase the replay gives
$2.9491<\beta<2.9493$. Using the unrounded enclosures and
$|a|=|A_2/A_1|(1-\lambda G_z/(B_1)_z)$ at the critical point
gives the stated $\eta$. In particular the phase-only
coefficient $C_k\eta^{1/3}$ is in $(28.97,38.17)$.

To bracket $s_+$, subtract $M_1=d_z$ symbolically from the
first velocity expansion before applying intervals. Both
partitions give $|(P_1^*-d)_z|<9\cdot10^{-7}$.
The anchor boxes at $0,.70,.75$ thus verify the endpoint
ordering above. On $[z(.70),z(.75)]$ write $l=z(.75)-z(.70)$
and let $L(r)$ be the chord of $d$ at distance $r$ from
the left end. Since $1.43<d_{zz}<2.58$, the function lies in
\[
 L(r)-[1.43,2.58]r(l-r)/2 .
\]
Comparing with $d(0)$ enlarged by the integrated error gives
$.00571<z_+-z(.70)<.00621$. The chord of the convex function
$z(s)$ gives a lower bound for $s_+$, and the preceding
secant on $[.65,.70]$ gives an upper bound. The result is
$.72160<s_+<.72699$. Substitution into (16) uses the
$z$ boxes directly. The very small threshold refers to
the single unknown phase in this raw-value experiment.

\section{A shared phase reference and an offset design}\label{ref50}
Keep $k=233313609$, the same eight knots and $I=[0,.75]$.
We add a reference channel, a new measurement assumption.
For a commanded index displacement $b_0$ the three readings are
\[
 f(s),\qquad g(s,b_0+\delta),\qquad r(\delta)=\sin(\pi\delta),
 \qquad |\delta|\le\rho\le .00025 .
\]
The first two have absolute errors at most $\epsilon$ each,
the reference at most $\tau$. The reference samples the same
additive displacement, with no drift or unknown gain. It can
be read before the second channel if the command is adjusted.
We use rectangular deterministic error sets, and estimate $s$
under absolute loss. Two candidate pairs $(s,\delta)$ and
$(s',\delta')$ are indistinguishable precisely when their three
noiseless differences are bounded by $2\epsilon,2\epsilon,2\tau$,
respectively, in absolute value. The extreme-point argument
of (11) again applies to the projection onto $s$.

\begin{theorem}[Three uses of a reference]\label{three50}
The following conclusions hold for the stated observation model.
\begin{enumerate}
\item With fixed $b_0=h_c$ even an exact reference leaves
positive worst-case error for every $\rho>0$ at $\epsilon=0$.
As $\rho\downarrow0$ that error is asymptotic to $L\sqrt{\rho}$
where $902<L<1433$.
\item Given the reference reply, let $m$ be the midpoint of
the compatible interval of displacements. Command $b_0=h_c-m$.
The resulting minimax error is exactly $E(\epsilon,w)$ from
Theorem~\ref{phase49}, with
\[
 w=\frac12\left(\rho-\frac1\pi
 \arcsin\big(\sin(\pi\rho)-2\min(\tau,\sin(\pi\rho))\big)\right).
\]
\item Command $b_0=-.00050$ relative to the original unshifted
second site, without using the reference to move the site.
At zero noise the three readings determine both $s$ and
$\delta$ uniquely. With
$w_-=\min(\rho,\tau/\pi)$ and
$w_+=\min(\rho,\tau/3.14159)$, the minimax error $E_-$ obeys
\[
\begin{aligned}
 E_-&\ge\min\{.094,\,2.77\cdot10^{28}(\epsilon+2.93w_-)\},\\
 E_-&\le\min\{.375,\,3.79\cdot10^{30}(\epsilon+2w_+/3)\}.
\end{aligned}
\]
The reference alone determines $\delta$ to worst-case error
at most $w_+$ by interval midpoint estimation.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first claim the phase is exactly observed, but
the positive side of the critical point has collisions by
Theorem~\ref{local47}. The equal-reading branch there satisfies
$h-h_c=t q r_z^2+O(r_z^4)$ where $r_z$ is the $z$ half-gap,
$t=k^{-2/3}$ and $q$ is the exact coefficient in that proof.
Every collision for sufficiently small $\rho$ is local.
Otherwise a converging subsequence either gives a distinct pair
at $h_c$, contrary to Theorem~\ref{fixed48}, or coalesces at a
stationary point of $f$, necessarily $s_c$ by (14) and the
first-reading slope bounds. The local branch is unique and its
half-gap in $s$ is asymptotic to
$\sqrt{(h-h_c)/(tq)}/z'(s_c)$. Taking the supremum for
$0<h-h_c\le\rho$ gives $L=1/(z'(s_c)\sqrt{tq})$.

For the second claim, after the reference reply the compatible
set is an interval because $r$ is strictly increasing. Centering
leaves a symmetric residual interval. Conditional on that reply
every residual in the interval is attainable, and the two-channel
problem is exactly the one in the previous section. The largest
possible half-width is $w$: in the reference range take an
interval of length $\min(2\tau,2\sin(\pi\rho))$ abutting an
endpoint. Indeed the inverse derivative is even and increasing
in absolute argument, so the integral over a fixed length is
maximal at an endpoint. Such a reply is attainable. Taking
the worst conditional risk and using monotonicity gives equality.
The bound $w_-\le w\le w_+$ follows from
$3.14159<r'(\delta)\le\pi$ on the stated range.

\paragraph{Moving below the critical index.}
For the third claim we first compare noiseless pairs at a
common known shift $h\in[-.00075,-.00025]$. Let
$y=X/T_2$ be the second reciprocal site and $y_c$ its value
at $h_c$. Use the normalized phases $P_i^*$ and the constants
$R_c,\lambda$ of (13). The letter $q_0$ below denotes the
constant called $q$ in (13), not the branch coefficient.
Write $P_2^*(y)$ with its dependence on $s$ implicit.
Define
\[
 D_h=\frac{P_2^*(y)}{R_c}
 -\big(1-\lambda q_0-.7t(y-y_c)\big)P_1^* .
\]
It equals the observation in (13) at $h_c$.
The uniform estimate verified below is
\[
 .046<
 \frac1t\partial_y\left(\frac{(P_2^*)_z(y)}{R_c}\right)
 +.7(P_1^*)_z <.085 .                                    \tag{17}
\]
The added first-channel term is chosen to use the separating
combination $e_z+.7d_z$. Since $-k\,dy/dh=(2/3)y^{5/2}$
lies in $(.117,.119)$, we have
\[
 .117(.00025)/k < y-y_c < .119(.000751)/k.
\]
Integration of (17) and (14) now gives
\[
 .046t(y-y_c)\le (D_h)_z
 \le .58\lambda(z-z_c)^2+.085t(y-y_c).                     \tag{18}
\]
This uniform positive slope is the reason the offset design
has a linear noise bound.

Let $\Delta$ denote the difference of two candidates. The
reference constraint implies $|\Delta\delta|\le2w_+$.
Compare the first two channels at the first candidate's shift
by transporting the second reply back to that shift.
The nominal unscaled differences are then bounded by
$2\epsilon$ and $2\epsilon+2(2.97)w_+$, respectively, by
Theorem~\ref{phase49}. The derivative magnitudes of the scaled
readings $k f,k g$ with respect to their normalized phases are
above $.063,.216$ respectively, and the two absolute coefficients
of $D_h$ are below $1.00001$. Thus
\[
 |\Delta D_h|\le 2k(21\epsilon+14w_+).
\]
Use $dz/ds>.085$ in (18) and divide by two for the minimax
upper bound. In particular at any common shift in the stated
interval the unscaled maximum reading difference exceeds
$2.63\cdot10^{-31}|s-s'|$ for distinct parameters.
This proves joint uniqueness when both errors vanish.

For the reverse bound take the common reference reply zero,
so all $|\delta|\le w_-$ are feasible. Use the paired points
of Theorem~\ref{fixed48}, at $z_c-r$ and $z_c+r'$ with
$.72r<r'<1.38r$, $0<r\le.035$. The first readings agree.
At $h=-.00050$, the second difference in raw units is at most
$P r$, where integrating (18) gives
\[
 P=\frac{.221}{k}\left(
 \frac{.58\lambda(1+1.38^3)(.035)^2}{3}
 +.085t\,\frac{.119(.000751)}{k}\,2.38\right).
\]
Here $.221$ bounds the second slope times $R_c$.
Each second-reading range extends at least $2.93w_-$ in both
directions. Choose $r=\min(.035,2(\epsilon+2.93w_-)/P)$
when positive. This yields a common reply and a half-gap
at least $1.72r/.64$. The zero case is immediate.
\end{proof}

\subsection*{Uniform check of (17)}
Use the constants $U_n$ and derivative boxes on $[0,.75]$
from Theorem~\ref{fixed48}. On complex discs of radius $.01$
about any real $y$ between $y_c$ and the shifted site the
same product checks as for Theorem~\ref{pair46} give
$.005<|g_2|<.1$, $\sum|l_i|<100$ and $A_n<20200$.
Here $g_2$ is the interpolation factor, distinct from the
reading $g(s,h)$. In the velocity expansion there,
$|D_0|<.006$, $|L_0|<2t^2$, $|(a_4)_z|<.09$.
Thus $|B_2-M_1-th_1 e_z|/t^2$ is bounded by
\[
 15(.09)+\sum_{j=3}^5 \binom{4+j}4 t^{j-2}
 (4/3)U_{j+2}+20200(4/3)U_8 t^4+.012<2 .
\]
The auxiliary polynomial and integral are analytic on the discs
by the same positive real-part bounds. Cauchy's estimate and
$\partial_y h_1=1$ give $|(B_2)_y/t-e_z|\le200t$.

For the real sites $|B_2|<.13$. By the interpolation derivative
bound of the preceding section and the chart slope estimates,
$|\partial_y R_2^*|<2\cdot10^6$ and hence
$|\partial_y\log H_2^*|<2\cdot10^{-10}$.
Now $(P_2^*)_z=B_2/H_2^*$, $|1/(R_c H_2^*)-1|<10^{-8}$
and $|(P_1^*)_z-d_z|<9\cdot10^{-7}$.
The saved seven-cell coefficient boxes give
$.047<e_z+.7d_z<.084$. The total correction is bounded by
\[
 1.00001(200t+.13(2\cdot10^{-10})/t)
 +10^{-8}(.084+.7|M_1|)+.7(9\cdot10^{-7})<.001 ,
\]
proving (17). Over the enlarged real phase range the
second raw slope in the scaled units of (14) lies in
$(.216,.22)$ by the same $4\cdot10^{-6}$ phase allowance.
The script \texttt{check50.py} replays these bounds.

\paragraph{A scale comparison.}
For $\rho=.00025$ and $\epsilon=\tau=10^{-35}$ the fixed
negative shift gives $E_-<4.60\cdot10^{-5}$, whereas midpoint
recentering has error greater than $.03$ by the lower bound
of Theorem~\ref{phase49} with $w\ge\tau/\pi$. This is a
mathematical comparison at very small noise levels. It does
not establish experimental feasibility, optimality of the shift,
or robustness to a difference between the two phase errors.

\section{Differential phase error after calibration}\label{mismatch51}
Keep $I=[0,.75]$, $k=233313609$, $b_0=-.00050$ and fix
$\rho=.00025$. In addition to the common displacement
$|\delta|\le\rho$, allow an unobserved error $|\xi|\le\nu$
only in the second channel. The three noiseless readings are
\[
 f(s),\qquad g(s,b_0+\delta+\xi),\qquad r(\delta)=\sin(\pi\delta).
\]
There is no relation between $\xi$ and $\delta$ beyond these
bounds. Take $0\le\nu\le.00020$ so the phase sensitivity bounds
of Theorem~\ref{phase49} hold over the entire perturbed range.
Let $E_b(\epsilon,\tau,\nu)$ be the minimax error in $s$,
with noise bounds $\epsilon,\epsilon,\tau$, and let
$F_b(\nu)=E_b(0,0,\nu)$. Write $P=E_1(0)\in(.3608,.3635)$
for the risk using only the first reading at zero noise.

\begin{theorem}[Error floor and comparison]\label{floor51}
With $w_\pm$ as in Theorem~\ref{three50},
\[
\begin{aligned}
 E_b&\ge\min\{.094,2.77\cdot10^{28}(\epsilon+2.93(w_-+\nu))\},\\
 E_b&\le\min\{.375,3.79\cdot10^{30}(\epsilon+2(w_++\nu)/3)\}.
\end{aligned}
\]
In particular, as $\epsilon+\tau\downarrow0$, a bound
$E_b=O(\epsilon+\tau)$ holds exactly when $\nu=O(\epsilon+\tau)$.
For pure mismatch the sharper bounds are
\[
 \min(P,.543\cdot10^{30}\nu)\le F_b(\nu)
 \le\min(P,1.845\cdot10^{30}\nu).
\]
There is a threshold $\nu_b$ at which $F_b$ first equals $P$,
with
\[
 2.919\cdot10^{-31}<\nu_b<4.504\cdot10^{-31}.
\]
For all radii in the stated range,
\[
 F_b(\nu)\le E(0,\nu/1000).
\]
Here $E$ is the critical-setting risk of Theorem~\ref{phase49}.
For $0<\nu<\nu_b$ we have $F_b(\nu)<E(0,\nu)$.
\end{theorem}

\begin{proof}
For the general bounds, compare two feasible candidates at
the common nominal shift $h=b_0+\delta$ of the first candidate.
The total phase distance charged to the comparison is at most
$2w_++2\nu$, by moving each second reading to its nominal
shift and then comparing the two nominal shifts.
The lower bound uses a common reference reply zero, for which
every displacement in $[-w_--\nu,w_-+\nu]$ is available to
the second reading relative to $b_0$. The proof of
Theorem~\ref{three50} now gives both bounds. Only the phase
sensitivity estimate needs the enlarged range. The separation
estimate (18) is used at nominal shifts.

For the pure mismatch problem the two candidates must have the
same $\delta$ and the same first reading. Orient a distinct such
pair as $s_-<s_c<s_+$, writing $s_R$ for the partner of zero
called $s_+$ in the proof of Theorem~\ref{phase49}.
These pairs form a continuous nested family, from the coalescing
pair to $(0,s_R)$. The parameter half-gap ranges over $(0,P]$.
Let $u=z(s_-)$, $v=z(s_+)$ and $\ell=v-u$.
Put $\beta_-=2.9366$, $\beta_+=2.9618$. At a common nominal shift
$h$ define $d_h=|g(s_+,h)-g(s_-,h)|$.
The pair is feasible there if $d_h\le2\beta_-\nu$ and can
only be feasible if $d_h\le2\beta_+\nu$.
These claims follow by interval intersection, as both second
readings can move in either direction by varying $\xi$.

Let $Y=y(b_0+\rho)-y_c$ denote the smallest nominal increase
in the second reciprocal site. We use $Y$ only for this scalar
in this section. Put $R_c=H_1^*/H_2^*$ at the critical point
as before. Define
\[
 A(z,y)=t^{-1}\partial_y((P_2^*)_z/R_c)+.7(P_1^*)_z .
\]
For matched first readings (13)--(18) give exactly
\[
 d_h=\frac{a_h R_c}{k}\left[
 \Delta D_*+t\int_{y_c}^{y(h)}\!\int_u^v A(z,y)\,dz\,dy\right],
 \quad a_h\in[.216,.22],                                  \tag{19}
\]
where $\Delta D_*=D_*(v)-D_*(u)$ and $a_h$ is a secant
slope magnitude of the scaled second reading in its normalized
phase. Both terms are positive. In an upper bound for the
minimum gap we may use $h=b_0+\rho$. In a lower bound for
every shift use $y(h)-y_c\ge Y$. No monotonicity of $a_h$
is required.

\paragraph{All half-gaps.}
Let $Z=\max(z_c-z(0),z(s_R)-z_c)<.05456$.
Use interval brackets for $A$ from the verification of (17),
namely $[.04653,.08298]$. For the secant $\ell/(s_+-s_-)$,
convexity of $z$ places it between the secants on $[0,s_c]$
and $[s_c,s_R]$. Denote these outer bounds by $l_z,u_z$.
In the following formulas the replay uses the unrounded boxes.
Equation (19) gives
\[
 \begin{aligned}
 d_h/(s_+-s_-)&\ge .216 R_c\,l_z tY\inf A/k,\\
 d_{b_0+\rho}/(s_+-s_-)&\le
 .22 R_c\,u_z(tY\sup A+.58\lambda Z^2)/k .
 \end{aligned}
\]
The code tightens $.216,.22$ to the interval for the raw slope
from the same phase calculation. Dividing $\beta_+$ by the
lower slope and $\beta_-$ by the upper slope gives respectively
the upper and lower factors in the pure mismatch bounds, using
the full range of half-gaps.

\paragraph{The widest pair.}
The risk equals $P$ exactly when the unique widest pair
$(0,s_R)$ is feasible. The feasible set is compact and increases
with $\nu$, so the threshold is attained. For this pair use
\[
 \Delta D_*\in[.09,.58]\lambda
 \big((z_c-z(0))^3+(z(s_R)-z_c)^3\big)/3 .
\]
Integrating the anchor-wise slope bounds described below gives
$.0055826<\int_{z(0)}^{z(s_R)} A(z,y)\,dz<.0085049$.
The recentered phase slope $R_c$ lies within $10^{-8}$ of one.
Substitution into (19) bounds $\min_h d_h$ between
$1.7296\cdot10^{-30}$ and $2.6450\cdot10^{-30}$.
Use the unrounded lower bound divided by $2\beta_+$ and the
upper bound divided by $2\beta_-$ to enclose $\nu_b$.

\paragraph{Uniform comparison with critical recentering.}
For every straddling interval the average of $A$ is at least
$.051$ by the check below. The average of $(z-z_c)^2$ is at
most $Z^2/3$ since the offsets have opposite signs.
The fine and coarse enclosures at the end of the preceding
global separation calculation allow $.554$ instead of $.58$
in (14). Thus the same pair at $h_c$ satisfies
\[
 d_{h_c}\le .218 R_c(.554)\lambda Z^2\ell/(3k),
 \qquad d_h\ge .216 R_c\,tY(.051)\ell/k .
\]
The ratio of these latter lower and upper bounds times
$\beta_-/\beta_+$ exceeds $1017$.
Consequently any pair feasible with differential radius $\nu$
at an offset setting is feasible with radius $\nu/1000$ at
criticality. In fact there is strict slack for positive $\nu$.
If $F_b(\nu)<P$, its maximizing pair can therefore be widened
slightly at the critical setting. This proves strict improvement
at the same radius. With exact reference and midpoint recentering
the critical risk is exactly $E(0,\nu)$; with noisy reference
the same conditioning as in Theorem~\ref{three50} gives
$E(\epsilon,w+\nu)$ for that recentering policy.
\end{proof}

\begin{theorem}[First-order joint risk]\label{tangent51}
Put $T=\epsilon+\tau+\nu$. At $(s,h)=(s,b_0+\delta)$
write $f'=df/ds$ and $g_s,g_h$ for the two partial derivatives.
For this fixed positive $\rho$, as $T\downarrow0$,
\[
 E_b=\sup_{s\in I,\ |\delta|\le\rho}
 \min\left\{\frac{\epsilon}{|f'|},
 \frac{\epsilon+|g_h|(\nu+\tau/r'(\delta))}{|g_s|}\right\}
 +o(T),
\]
where division by zero in either constraint means no restriction,
even at zero numerator. In particular,
\[
 \lim_{\nu\downarrow0}\frac{F_b(\nu)}{\nu}
 =\max_{|\delta|\le\rho}
 \left|\frac{g_h(s_c,b_0+\delta)}{g_s(s_c,b_0+\delta)}\right|
 \in(.766,1.021)\cdot10^{30}.
\]
\end{theorem}
\begin{proof}
Consider any sequence with the three budgets divided by $T$
converging to $(e,a,n)$. The first theorem gives parameter
differences $O(T)$ for feasible pairs, and the reference gives
the same for common displacement differences. Take a subsequence
on which the base point converges. Let $x,d,b$ be limiting
half-differences of $s,\delta,\xi$ divided by $T$, with $x\ge0$.
Taylor expansion gives
\[
 |f'|x\le e,\quad |g_s x+g_h(d+b)|\le e,\quad
 |d|\le a/r'(\delta),\quad |b|\le n .
\]
Eliminating $d,b$ yields the minimum in the statement with
normalized budgets. The two parameter slopes cannot vanish
simultaneously by (18). This also bounds $x$ uniformly.

For the converse choose $x>0$ strictly below this minimum.
If $e>0$, take an interior base point, by a small perturbation
if necessary. Use parameter half-gap $Tx$. The reference and
mismatch intervals provide, to first order, any total signed
phase half-gap of magnitude strictly below
$T(n+a/r'(\delta))$ when this is positive, by symmetric
displacements and inverse reference values. If it is zero use
zero displacement. The two main inequalities hold with slack
by the strict choice of $x$ and suitable cancellation.

If $e=0$, necessarily $s=s_c$. Use the exact matched pair
of the first reading with parameter half-gap $Tx$.
Its endpoints tend to $s_c$. Choose an interior reference base
by approximation. Each second reply can vary continuously to
either side of its nominal value by at least
$T|g_h|(n+a/r'(\delta))+o(T)$ using a common reference reply
and the two independent mismatch choices. Strict slack allows
exact equality of second replies. This works also when one
of the two phase budgets is zero. Finally the normalized
supremum is continuous in $(e,a,n)$ on the budget simplex:
the linear constraints have a compact graph after bounding
$x,d,b$, giving upper semicontinuity, and the same strict
choices of $x$ persist for nearby budgets at the fixed base
point, including $f'=0$. This proves the joint remainder claim.

At $s_c$ the first slope vanishes. In (19) the corresponding
pointwise slope $|g_s|$ is obtained by replacing the bracket
by $t z'(s_c)\int_{y_c}^{y(h)} A(z_c,y)\,dy$.
Use the enclosure in Section~\ref{finite46} of $e_z$ and $d_z=M_1$ at that point
in (17). This gives $.06518<A(z_c,y)<.07322$.
Using $Y$ for the lower bound at every shift and for the
upper bound at $b_0+\rho$ brackets the minimum of $|g_s|$
between $2.9033\cdot10^{-30}$ and $3.8301\cdot10^{-30}$.
The phase bounds give the displayed interval for the limit.
\end{proof}

\paragraph{Reproducible interval checks.}
The script \texttt{check51.py} uses the saved seven-cell
enclosures for $e_z+.7d_z$ on each of the twelve anchor
intervals, widened by the error allowance of (17). To check
the average bound, integrate the resulting piecewise constant
lower bound minus $.051$ from $z_c$ outward on each side.
All cumulative integrals at successive anchors are strictly
positive, with interval lower endpoints above zero. Between
anchors the integral is affine, and it starts at zero.
Adding the two sides proves the bound for every straddling pair.
The upper end of the last cell is clipped to $z(s_R)$ only
for the widest-pair integral. The phase shift bounds for
$\xi$ concern a single experiment. They do not describe
random drift or calibration learned over repeated observations.

\section{One calibration at a known parameter}\label{cal52}
Retain the three readings of Theorem~\ref{floor51} and set
$h=b_0+\delta+\xi$. For a known $a\in I$ take one more reading
\[
 C(u)=g(a,u),\qquad h,u\in H=[b_0-\rho-\nu,b_0+\rho+\nu],
 \qquad |u-h|\le d .
\]
Here $d\ge0$ bounds the change of total phase index between
calibration and measurement. The fourth noise bound is $\eta$.
No separate reference is required at calibration. Write $L$ for
the minimax absolute error in $s$ and put
\[
 v_- = d+\eta/\beta_+,\qquad v_+=d+\eta/\beta_-,
 \qquad \beta_-=2.9366,\quad\beta_+=2.9618 .
\]
The phase derivative bounds apply to every choice of $a$.
The additional reading identifies the total shift when exact and
shared, even if its two components cannot be recovered separately.

\begin{theorem}[Calibration and drift]\label{drift52}
Uniformly in $a$ and the reference noise,
\[
 E_b(\epsilon,0,\min\{\nu,v_-\})\le L
 \le\min\{E_b(\epsilon,\tau,\nu),
 1.895\cdot10^{31}(\epsilon+2v_+/3)\}.
\]
For $\epsilon=0$ one also has
\[
 L\le \min\{P,K_\nu\,10^{30} v_+\},\qquad
 K_\nu=\begin{cases}1.854&\nu\le10^{-6},\\
 9.226&\text{otherwise}.\end{cases}
\]
Thus for fixed positive $\nu$, at $\epsilon=0$ exact recovery
holds precisely when $d=\eta=0$. If $\tau=0$ and
$v_-\ge\nu$, calibration gives exactly the original risk
$E_b(\epsilon,0,\nu)$. For fixed positive $\nu$ the condition
for $L=O(\epsilon)$ as $\epsilon\downarrow0$ is
$d+\eta=O(\epsilon)$, irrespective of $\tau$.
\end{theorem}
\begin{proof}
For any two candidates with a common calibration reply,
monotonicity and the lower derivative bound imply
$|h_1-h_2|\le2v_+$. Conversely, if $|h_1-h_2|\le2v_-$,
move each phase toward their midpoint by the smaller of $d$
and half their distance. The resulting calibration phases lie
in $H$ and their readings differ by at most $2\eta$.
With exact reference and mismatch radius $\min\{\nu,v_-\}$,
every feasible pair therefore survives the fourth observation.
The half-diameter rule proves the lower bound. Ignoring the
fourth reading gives the first upper bound.

For the other upper bound use (17)--(18) throughout $H$.
Here $-.00095\le h\le-.00005$ and
$.00005<h_c-h<.001$. The disc estimates are unchanged since
the real sites remain within $.00001$ of $.5$. The check below
verifies the raw slope and coefficient bounds on this larger
interval. The lower bound on $y-y_c$ in the proof of
Theorem~\ref{three50} decreases by a factor of five. Transport
the second reply to the other candidate's phase at cost at
most $2\beta_+v_+$. The same proof now gives five times the
previous upper coefficient with $w_+$ replaced by $v_+$.

If $\epsilon=0$, the first readings agree. Use (19) at $h_1$
with $Y_\nu=y(b_0+\rho+\nu)-y_c$. The second difference
at that common phase is at most $2\beta_+v_+$. Dropping
$\Delta D_*\ge0$ in (19) bounds the parameter half-gap by
\[
 \frac{\beta_+ k}{a_{\min}R_c l_z t Y_\nu\inf A}\,v_+ ,
\]
where $a_{\min}$ is the certified lower scaled slope on $H$.
Evaluating at the largest radius in each range gives the
stated constants. The claims on exactness, redundancy and
rates follow from the bounds and Theorem~\ref{floor51}.
\end{proof}

\begin{theorem}[Local cost of one calibration]\label{local52}
Fix $0<\nu\le .00020$. Uniformly over reference noise levels,
as $T=\epsilon+d+\eta\downarrow0$,
\[
 L=\sup_{s\in I,\ h\in H}\min\left\{
 \frac{\epsilon}{|f'(s)|},
 \frac{\epsilon+|g_h(s,h)|(d+\eta/|C'(h)|)}{|g_s(s,h)|}
 \right\}+o(T).
\]
Use the zero-denominator convention of Theorem~\ref{tangent51}.
In particular, if only drift remains, the limiting ratio $L/d$
is $\max_H|g_h(s_c,h)/g_s(s_c,h)|$. At $\nu=.00020$ this
lies between $3.83\cdot10^{30}$ and $5.102\cdot10^{30}$.
\end{theorem}
\begin{proof}
For the upper bound discard the reference. The preceding bounds
force candidate separations in $s,h,u$ to be $O(T)$. Along
any subsequence where the normalized budgets tend to $(e,p,q)$
and the base tends to $(s,h)$, the limiting signed half-gaps
$x,b,c$ in $s,h,u$, divided by $T$, satisfy
\[
 |f'x|\le e,\quad |g_s x+g_h b|\le e,\quad
 |b-c|\le p,\quad |C'c|\le q .
\]
Eliminating $b,c$ gives the asserted upper expression.

For the converse impose even an exact reference. Every interior
$h$ has a representation with $|\xi|<\nu$ and $|\delta|<\rho$.
Keep this $\delta$ fixed for both candidates. With common
calibration reply $C(h)$ the attainable measurement phases
contain a two-sided interval about $h$ of radius
$d+\eta/|C'(h)|+o(T)$ by local inversion and the drift bound.
For $e>0$ take any positive $x$ strictly below the pointwise
minimum for normalized budgets, perturbing to interior points
first if needed. Symmetric parameter changes $\pm Tx$ and
opposite phase changes within that interval satisfy the two
reading constraints by strict slack. When $p=q=0$ use no
phase change. For $e=0$ a positive $x$ requires $s=s_c$.
Take the exact equal-first-reading pair of half-gap $Tx$.
The second difference is $2T|g_s|x+o(T)$, strictly less
than the combined available motion for small $T$, so the
two second replies can coincide. Interior phases approximate
the endpoints. The normalized supremum is continuous by
compactness of the bounded linear constraints and the same
strict choices at fixed base points, as in
Theorem~\ref{tangent51}. This proves the remainder for arbitrary
sequences. The drift coefficient follows from the fold estimate
in that theorem with $Y_\nu$ replacing $Y$, using the right
endpoint for the reverse bound.
\end{proof}

\paragraph{Numerical check and example.}
The script \texttt{check52.py} extends the real-site checks
of \texttt{check50.py} and uses the fold and secant enclosures of
\texttt{check51.py}. It gives scaled slopes in $(.21678,.21767)$
and $10^{14}Y_{.00020}\in(2.5265,2.5270)$.
For $\epsilon=\tau=d=0$, $\nu=10^{-30}$ and $\eta=10^{-35}$,
the original risk is $P>.3608$, while
$L\le1.854\cdot10^{30}\eta/2.9366<6.314\cdot10^{-6}$.
The ratio exceeds $57000$ under these particular assumptions.
This comparison presumes a known calibration parameter and a
shared shift. It does not establish attainable instrument precision.

\section{Uncertainty in the calibration parameter}\label{design53}
Fix $0<\nu\le .00020$ and the interval $H$ of
Theorem~\ref{drift52}. Set $\epsilon=\eta=d=0$ and take an
exact reference. The calibration reading is now $g(a+w,h)$
with $|w|\le\sigma$, where the commanded $a$ lies in
$I_\sigma=[\sigma,.75-\sigma]$. This convention retains a
two-sided tolerance even near the endpoints. Let $L_a(\sigma)$
be the minimax absolute error in the unknown sample parameter
$s$. The following coefficient measures that error per unit
of calibration-parameter uncertainty:
\[
 J(a)=\max_{h\in H}
 \left|\frac{g_h(s_c,h)}{g_s(s_c,h)}
             \frac{g_s(a,h)}{g_h(a,h)}\right|,\qquad
 J_*=\min_{a\in I}J(a).
\]
\begin{theorem}[Cost of a fixed calibration point]\label{fixed53}
Uniformly for $a\in I_\sigma$ as $\sigma\downarrow0$,
\[
 L_a(\sigma)=\sigma J(a)+o(\sigma),\qquad
 \inf_{a\in I_\sigma}L_a(\sigma)=\sigma J_*+o(\sigma).
\]
One has $J(s_c)=1$, $J_*>0$, and every minimizer lies within
$7\cdot10^{-18}$ of $s_c$. In particular,
\[
 \begin{array}{ll}
 .402<J_*<.532 & (0<\nu\le10^{-6}),\\
 .743<J_*<.930 & (\nu=.00020).
 \end{array}
\]
These are bounds on a limiting coefficient, not a finite
tolerance guarantee.
\end{theorem}
\begin{proof}
The derivative $g_h$ is bounded away from zero throughout, and
$g_s(s_c,h)$ is nonzero by (18). Calibration equality forces
a phase difference $O(\sigma)$ by boundedness of $g_s$.
The common-shift separation in Theorem~\ref{drift52} then
forces an $O(\sigma)$ sample difference. Any distinct pair
has equal first readings, so its endpoints straddle $s_c$
and converge to it. Along any sequence with $a\to a_0$ and
phases tending to $h$, let $x,b,c$ be limiting half-differences
of sample, phase and calibration parameter divided by $\sigma$.
Then
\[
 g_s(s_c,h)x+g_h(s_c,h)b=0,\qquad
 g_h(a_0,h)b+g_s(a_0,h)c=0,\qquad |c|\le1.
\]
This gives the upper bound. Conversely fix interior $h$ and
keep its common displacement fixed with $|\xi|<\nu$.
At calibration reply $g(a,h)$, local inversion in the phase
gives attainable phases on either side of $h$ extending to
distance $\sigma|g_s(a_0,h)/g_h(a_0,h)|+o(\sigma)$.
For a positive $x$ strictly below the product of ratios at
this $h$, use the exact first-reading pair of half-gap
$\sigma x$. Its two second-reading ranges intersect by the
strict inequality and Taylor expansion. Endpoints follow by
interior approximation. Compactness and continuity of $J$
give uniformity by the sequence argument, and $I_\sigma$
exhausts the interior. The value at $s_c$ follows directly.

\paragraph{Location and bounds.}
Write $z=z(a)$, $p(z)=(P_1^*)_z$ and
$N(z,h)=(P_2^*)_z(y(h))/R_c$. By (13) and (17),
\[
 N(z,h)=V(z)+t\int_{y_c}^{y(h)}[A(z,y)-.7p(z)]\,dy,\qquad
 V(z)=(D_*)_z+(1-\lambda q_0)p(z).
\]
Set $m(h)=N(z_c,h)$, with minimum $m_-$ at the right
endpoint and maximum $m_+$ at the left endpoint of $H$.
Indeed $.06518<A(z_c,y)<.07322$ and $p(z_c)=0$.
The integrand at general $z$ has a term independent of $y$,
so we also use the equivalent expression
\[
 N=(D_*)_z+(1-\lambda q_0-.7t(y(h)-y_c))p
       +t\int_{y_c}^{y(h)} A(z,y)\,dy .
\]
The last integral including $t$ has magnitude below
$1.08\cdot10^{-19}$. Equations (14), (18) and the bounds
on $|p|/|z-z_c|$ show that the first two terms together
have the sign of $z-z_c$ and magnitude at least
$1.41|z-z_c|$ away from $z_c$. The same holds for $V$.
The expression maximized in $J$ equals
\[
 W(a,h)\frac{z'(a)}{z'(s_c)}
          \frac{|N(z,h)|}{m(h)},\qquad
 .98747<W(a,h)<1.01269 ,
\]
where $W$ is the ratio of scaled raw slopes at $a,s_c$
times $|g_h(s_c,h)/g_h(a,h)|$. Thus $J>3$ outside
$|z-z_c|<10^{-18}$ using $.085<z'<.32$. Inside this
window both parameters lie in $[.45,.50]$, where the outer
secants give $.14378<z'<.16832$. This proves the location
claim by comparison with $J(s_c)$.

Within the window, $|A(z,y)-A(z_c,y)-.7p(z)|<.001077$.
Indeed (17) approximates $e_z+.7M_1$ with error below
$.000538211$ at each point, $e_z=-z-M_2$,
$|(M_2)_z|<2$, $|(M_1)_z|<2.59$ and $|p|\le2.59\cdot10^{-18}$.
Hence, with $E=.001077/.06518$,
\[
 |N(z,h)-V(z)-m(h)|\le E m(h).
\]
For an unrestricted scalar $V$, the minimum of
$\max_h|1+V/m(h)|$ is
$r=(m_+-m_-)/(m_++m_-)$, attained by
$V=-2m_-m_+/(m_-+m_+)$. This follows by balancing the
two endpoint values. Such a $V(z)$ occurs to the left of
$z_c$ within the window by continuity and the preceding
magnitude bound. At this choice $z'(a)/z'(s_c)\le1$ by
convexity. Consequently
\[
 W_{\min} Z_{\min}(r-E)\le J_*\le W_{\max}(r+E),
\]
where the $W$ bounds use the unrounded slope intervals and
$Z_{\min}$ is the lower ratio of the two local secant bounds.
The ratio $m_+/m_-$ is within factors $(1+E)^{\pm1}$ of
\[
 Q=\frac{y(b_0-\rho-\nu)-y_c}{y(b_0+\rho+\nu)-y_c}
\]
because the integrand at $z_c$ varies by at most twice the
error in (17). The increasing $Q$ is enclosed using
$-k\,dy/dh$ as in Theorem~\ref{drift52}. The script
\texttt{check53.py} bounds $r$ between $.49378$ and $.50811$
in the small-radius range and between $.89822$ and $.90167$
at the largest radius. The unrounded bounds give the stated
intervals, with a positive lower bound throughout.
\end{proof}

\begin{theorem}[Two successive calibrations]\label{adaptive53}
Allow one preliminary calibration before choosing the second
calibration point. Each actual calibration parameter may differ
from its command by up to $\sigma$, with no relation required
between the two errors. For a shared phase and noiseless readings
there is a design with worst-case error $O(\sigma^2)$.
\end{theorem}
\begin{proof}
Command $s_c$ first. Project the reply onto $g(s_c,H)$ and
invert $g(s_c,\cdot)$ to obtain $\widehat h$. Write
$M=\sup|g_s|$, $B=\sup|g_{ss}|$, $D=\sup|g_{sh}|$ on the
compact measurement rectangle. These are finite by smoothness.
Then $|\widehat h-h|\le M\sigma/\beta_-$.
Choose any zero of $N(z,\widehat h)$ between
$z_c-10^{-18}$ and $z_c$ as the second calibration command
in the $z$ coordinate. Existence follows from the sign change
above. Its corresponding parameter $a$ satisfies
$g_s(a,\widehat h)=0$, hence
\[
 |g(a+w,h)-g(a,h)|
 \le (DM/\beta_-+B/2)\sigma^2 .
\]
For each fixed preliminary reply the command is common to all
feasible explanations. Apply the zero-main-noise upper bound
of Theorem~\ref{drift52} with this effective calibration noise
and zero drift. This proves the claim without uniqueness of
the stationary point.
\end{proof}

The two-calibration result is an upper bound. It assumes exact
model evaluation and the ability to specify the nominal command
before its allowed perturbation. The tiny location window
illustrates the precision issue. No second-order optimality,
finite crossover tolerance or hardware feasibility is asserted.

\section{A sharp calibration floor and the order of observations}\label{sharp54}
Keep the noiseless common-phase model and two-sided input
tolerance of Theorem~\ref{fixed53}. Each command $a\in I_\sigma$
returns an arbitrary point of the interval
\[
 {\cal B}(a,h)=g([a-\sigma,a+\sigma],h).
\]
The input errors may vary freely from call to call. Policies
are deterministic and may depend on $\sigma$. Write $R_m$ for
the infimum worst absolute error when $m$ successive calibrations
precede the sample and reference, with later commands allowed
to use earlier calibration replies. Write $R_{\rm post}$ for
one calibration chosen after seeing the sample and reference.
All limits hold for fixed $0<\nu\le .00020$.

\paragraph{Curvature certificate.}
There is a unique point $b(h)$ with $g_s(b(h),h)=0$.
It is smooth and lies within $7\cdot10^{-18}$ of $s_c$.
Indeed the sign change of Theorem~\ref{adaptive53} gives existence.
In the notation of the velocity proof, $kg_z=A_2 B_2$,
where $A_2$ is nonzero. On the whole rectangle the calculation
of \texttt{check54.py} gives
$|B_2|<.13$ and $1.43<(B_2)_z<2.58$.
It evaluates the single-site jet of Theorem~\ref{fixed48}
directly at $y=((k/(p_2+h))^2)^{1/3}$ with $h\in H$,
using the same degree-nine tail. These bounds imply uniqueness
and smoothness. At the zero,
\[
 \kappa(h)=|g_{ss}(b(h),h)|
 =|A_2|(B_2)_z z'(b(h))^2/k
 \in(2.75,6.81)\cdot10^{-11}.
\]
Here the scaled raw slope is multiplied by $1/H_2^*$,
enclosed in $[.99999,1.00001]$. Define
\[
 U(h)=|g_h(b(h),h)|,\quad
 D(h)=\frac{\kappa(h)}{2U(h)},\quad
 S(h)=\left|\frac{g_h(s_c,h)}{g_s(s_c,h)}\right|,
\]
\[
 C(h)=\tfrac12 S(h)D(h),\quad C_*=\max_H C(h).
\]

\begin{theorem}[Uniform floor and sharp attainable constant]\label{floor54}
Every policy with finitely many calibration calls, even with a
budget depending on $\sigma$ and access to the main observations,
has worst error at least $(C_*-o(1))\sigma^2$, uniformly in the
policy. Moreover
\[
 \lim_{\sigma\downarrow0} R_{\rm post}/\sigma^2
 =\lim_{\sigma\downarrow0} R_m/\sigma^2=C_*
 \qquad(m\ge3).
\]
For $\nu=.00020$, $8.91\cdot10^{18}<C_*<2.956\cdot10^{19}$.
\end{theorem}
\begin{proof}
For any interior phase $h$ take two phases tending to it
with difference $q\sigma^2+o(\sigma^2)$, $0<q<D(h)$.
Their reply intervals overlap for \emph{every} command for
small $\sigma$. To see uniformity, take a sequence of commands.
If $|a-b(h_1)|/\sigma$ tends to infinity, the interval width
divided by $\sigma^2$ tends to infinity by the simple zero and
compactness. Corresponding endpoints of the two intervals
differ by $O(\sigma^2)$ by the phase derivative bound.
Otherwise pass to a subsequence with
$(a-b(h_1))/\sigma\to v$. Relative to the stationary value
and in units of $\sigma^2$, the limiting width is
\[
 \tfrac12\kappa(h)\,W(v),\qquad
 W(v)=(1+|v|)^2-(|v|-1)_+^2\ge1 .
\]
This follows by Taylor expansion on the full tolerance interval.
The other limiting interval is a translate by a distance
$U(h)q$, strictly less than the width. This argument also
gives overlap for any finite $q<D(h)W(v)$ in the bounded
case. Conversely overlap with phase gap $O(\sigma^2)$
requires $|q|\le D(h)W(v)$ for the limiting scaled gap.

Choose an equal-first-reading pair with parameter half-gap
$x\sigma^2$ about the fold in the sense of Theorem~\ref{floor51}.
Choose phases symmetrically around $h$ to make the second
readings agree. The nonzero phase derivative and Taylor expansion
give absolute phase gap $(2x/S(h)+o(1))\sigma^2$ by local
inversion. Use the same reference displacement with slack in
the mismatch for both. For $0<x<C(h)$ the overlap just proved
permits identical replies at each successive command, whatever
the common history. The half-gap lower bound follows, then
interior approximation gives $C_*$. The construction uses the
same two states for every policy and every finite budget.

For the post-sample upper bound, the first reading leaves at
most two parameters. For each, the second reading determines
at most one feasible phase by strict monotonicity. Choose any
surviving candidate phase $h_1$ and command $b(h_1)$.
Its band has width $O(\sigma^2)$. At a second phase both
band endpoints move in the same direction by at least
$\beta_-|h_2-h_1|$, by pointwise monotonicity with a uniform
slope bound. Thus overlap forces a gap $O(\sigma^2)$.
The limiting overlap bound with $v=0$ gives scaled gap at
most $D(h)$ at any limiting phase $h$. For distinct surviving
samples, common-shift separation forces a sample gap
$O(\sigma^2)$, the endpoints straddle $s_c$, and expansion
of the common second reading gives half-gap at most
$(C(h)+o(1))\sigma^2$. Taking the midpoint proves the claim.

For three preceding calls use the two commands of
Theorem~\ref{adaptive53}. Their second reply differs from the
nominal value at the true phase by $O(\sigma^2)$, so projection
and phase inversion give an estimate within $O(\sigma^2)$.
Command $b$ at this estimate. The preceding width and overlap
argument applies with $v\to0$. Additional calls may be ignored.
Finally $4.65<10^{12}D(h)<11.59$ and the bounds on $\max S$
in Theorem~\ref{local52} give the numerical enclosure using
unrounded endpoints.
\end{proof}

\begin{theorem}[Exactly two preceding calibrations]\label{two54}
Put $p(a,h)=|g_s(a,h)/g_h(a,h)|$. Then
\[
 \lim_{\sigma\downarrow0}\frac{R_2}{\sigma^2}
 =C_2=\min_{a\in I}\max_{h\in H}
 C(h)W\big(b'(h)p(a,h)\big),
 \qquad C_*\le C_2\le(1+3\cdot10^{-44})C_* .
\]
\end{theorem}
\begin{proof}
For the upper bound approximate a minimizing first command
$a$ by commands in $I_\sigma$. Project its reply to the
nominal range and invert as in Theorem~\ref{adaptive53}.
Along any sequence with phase tending to $h$, the absolute
phase estimation error is at most $(p(a,h)+o(1))\sigma$
by Taylor expansion and projection. Command $b$ at this
estimate. The normalized command offset has limiting magnitude
at most $|b'(h)|p(a,h)$. The band width is $O(\sigma^2)$,
so the overlap and half-gap argument gives the upper bound.

For the lower bound pass to a subsequence of first commands
$a_\sigma\to a$ and fix an interior $h$ with $p(a,h)>0$.
Give the first reply $g(a_\sigma,h)$. As in
Theorem~\ref{fixed53}, every phase within $p'\sigma$ of $h$
is feasible for any fixed $0<p'<p(a,h)$ and small $\sigma$.
This fixes the second command, without any continuity
requirement on the policy. Center the two candidate phases at
one of $h\pm p''\sigma$, where $0<p''<p'$. Choose the sign
so the second command is farther from the corresponding
stationary point. Its distance divided by $\sigma$ is at least
$|b'(h)|p''+o(1)$ by the triangle inequality.
Construct the matched pair as above with this moving center.
The $O(\sigma^2)$ phase perturbations stay feasible for the
first reply. Overlap for the second reply holds for every
$x<C(h)W(b'(h)p'')$, by the two subsequence cases in the
preceding proof. Let $p''$ increase to $p(a,h)$.
For $p=0$ the universal lower bound suffices. Continuity
extends the supremum to the closed interval. Taking subsequences
of nearly minimizing policies proves the formula.

For the relative bound use the pilot $a=s_c$. At the stationary
point $|b'|=|g_{sh}|/\kappa$. Differentiate the normalized
slope $N$ in Theorem~\ref{fixed53} at fixed $z$. The derivative
of its raw prefactor contributes zero there. Hence
\[
 |g_{sh}(b(h),h)|\le
 \frac{.22 R_c\, .32\, t\, .119\, .086}{k^2}
 <3.5\cdot10^{-26},
\]
using $|A-.7p(z)|<.086$ in the stationary window, where
$p(z)$ here denotes the normalized first slope.
Also $|g_s(s_c,h)|<1.46\cdot10^{-29}$ by the bound on
$m(h)$ there using $.07322$ and the local secants.
These bounds give $|b'|p(s_c,h)<7\cdot10^{-45}$,
which proves the displayed relative ceiling. This is an
upper bound on the relative excess, with no assertion that
it is positive.
\end{proof}

\paragraph{Scope.}
The large absolute coefficient and the small relative bound
refer to different quantities. Both concern the small-tolerance
limit. The lower construction needs freely varying input errors.
A single unknown bias shared across calls is a different model.
The numerical checks use \texttt{check54.py} and
\texttt{audit54.py} on both inherited partitions.

\section{Two fixed commands for a shared input bias}\label{bias55}
Keep the common phase $h\in H$ of Theorem~\ref{drift52}.
All calibrations now have the same additive input bias
$|w|\le\sigma\le .14$. Their centers are $g(a+w,h)$ with
readout error bounded by $\eta$ per call. The sample centers
are $f(s),g(s,h)$ with error bound $\epsilon$ each. Readout
errors may vary freely. Write $L_{LR}$ for the minimax absolute
sample error with commands $a_L=.14$ and $a_R=.61$.
Upper bounds require no reference and lower bounds hold even
with the exact reference of Theorem~\ref{floor51}.

\begin{theorem}[Global identification by opposite slopes]\label{global55}
The two noiseless calibrations determine $(h,w)$ uniquely.
With noisy replies the coordinatewise minimax errors in $h,w$
are at most $\eta/\beta_-$ and $4.49\cdot10^{11}\eta$.
Moreover
\[
 L_{LR}\le\min\{.375,\ 1.895\cdot10^{31}
  (\epsilon+2\eta/(3\beta_-))\}.
\]
For $\epsilon=0$, $L_{LR}\le\min(P,3.142\cdot10^{30}\eta)$.
For fixed $\nu>0$ and $0<\sigma\le .14$, two calls are
necessary and sufficient for exact sample recovery at zero
noise, even allowing calibration after seeing the sample.
\end{theorem}
\begin{proof}
By the enclosure of $s_c$ and Section~\ref{sharp54},
\[
 0\le a_L+w\le .28<b(h)<.47\le a_R+w\le .75 .
\]
The right margin exceeds $.000016$. The bias derivatives
have opposite signs, while the phase derivatives have a common
sign and magnitudes between $\beta_-=2.9366$ and
$\beta_+=2.9618$.

Integrate along the straight segment between two feasible
explanations. After a common sign change and possible reversal
of the bias coordinate the predicted differences are
\[
 u_L\Delta h-v_L\Delta w,\qquad u_R\Delta h+v_R\Delta w ,
\]
where $u_i,v_i$ average $|g_h|,|g_s|$ along the segment at
the corresponding inputs. Both differences have magnitude
at most $2\eta$. Weighting by $v_R,v_L$ and adding gives
$|\Delta h|\le2\eta/\beta_-$. The velocity certificate gives
\[
 |g_s(x,h)|\ge q|x-b(h)|,\qquad
 q=.216(.99999)(1.43)(.085)^2/k .
\]
Indeed integrate $(B_2)_z$ from its zero and use $z'>.085$
twice, for the distance and the derivative. The two distances
sum to $.47$ throughout, so $v_L+v_R\ge .47q>4.495\cdot10^{-12}$.
Eliminating $\Delta h$ gives
$|\Delta w|/2\le 2\beta_+\eta/(\beta_- .47q)$.
Take midpoints of the feasible coordinate ranges.
The sample bounds follow from the transport proof of
Theorem~\ref{drift52} with phase half-gap $\eta/\beta_-$.
At zero noise these imply uniqueness.

For only one call the shared-bias restriction is vacuous.
Restrict the adversary to any sufficiently small positive
sub-tolerance. The original command set is contained in
the command set for this smaller tolerance. Thus the positive
one-call lower bound of Theorem~\ref{floor54} applies, even
after seeing the sample.
\end{proof}

\paragraph{The cost of using two commands.}
Now put $u_i=|g_h(a_i+w,h)|$, $v_i=|g_s(a_i+w,h)|$ at
a single point. Define
\[
 B(w,h)=\frac{v_Ru_L+v_Lu_R}{v_L+v_R},\qquad
 \mathcal T(B)=\max_{s,h,w}\min\left\{
 \frac{\epsilon}{|f'(s)|},
 \frac{\epsilon+|g_h(s,h)|\,\eta/B(w,h)}{|g_s(s,h)|}\right\}.
\]
The maximum uses $s\in I$, $h\in H$, $|w|\le\sigma$ and
the zero-denominator convention of Theorem~\ref{tangent51}.
A constant argument means a constant function. Let $L_{\rm all}$
be the infimum risk over all deterministic finite calibration
policies with commands in $I_\sigma$, including after the sample.

\begin{theorem}[Joint noise law for a common bias]\label{noise55}
Fix $0<\sigma\le .14$ and $0<\nu\le .00020$. As
$T=\epsilon+\eta\downarrow0$,
\[
 L_{LR}=\mathcal T(B)+o(T),\qquad
 L_{\rm all}\ge\mathcal T(\beta_+)-o(T),\qquad
 \limsup_{T\downarrow0} L_{LR}/L_{\rm all}
 \le\beta_+/\beta_-<1.00859 .
\]
For $\epsilon=0$ the coefficient of $\eta$ for the two
commands is $\max_{h,w} S(h)/B(w,h)$ with $S$ from
Section~\ref{sharp54}. At $\nu=.00020$ it lies between
$1.293\cdot10^{30}$ and $1.738\cdot10^{30}$.
\end{theorem}
\begin{proof}
Take a sequence with $(\epsilon,\eta)/T\to(e,n)$.
All feasible coordinate differences are $O(T)$ by
Theorem~\ref{global55} and its proof. At a limiting base point
let $x,d,c$ be limiting signed half-differences in $s,h,w$
divided by $T$, reversing the sign of $c$ if needed. Then
\[
 |f'x|\le e,\quad |g_s x+g_h d|\le e,\quad
 |u_L d-v_L c|\le n,\quad |u_R d+v_R c|\le n .
\]
Eliminating $c$ gives exactly $B|d|\le n$. Necessity follows
by weighted addition and sufficiency by taking
$c=(u_L-u_R)d/(v_L+v_R)$. Eliminating $d$ gives the upper
expression.

For attainability take interior base points and hold the
reference displacement fixed with slack in $|\xi|<\nu$.
Prescribe the nominal calibration replies. The calibration
map has nonzero Jacobian by the opposite signs. Its local
inverse maps the square of allowed reply perturbations to
a set whose phase projection extends on each side of $h$
by $\eta/B+o(\eta)$, by the linear elimination above.
For zero $\eta$ use the nominal point. For $e>0$, choose
a sample half-gap $Tx$ with positive $x$ strictly below
the pointwise normalized minimum. Opposite phase changes
within the projection can meet the second sample constraint
with slack, using zero change when $n=0$. For $e=0$ positive
$x$ requires $s=s_c$. Use the exact matched first-reading
pair of half-gap $Tx$. The accessible second-reading intervals
overlap since $|g_s|x<|g_h|n/B$. Interior approximation handles
endpoints, keeping $s_c$ fixed when needed. As in
Theorem~\ref{tangent51}, compactness of the bounded linear
constraints and strict approximation give continuity in the
normalized budgets and hence the joint remainder.

For the policy-independent lower bound keep the same bias
in the two explanations and allow phase half-gap up to
$\eta/\beta_+$. At every command the predictions differ by
at most $2\eta$, allowing a common reply at every step.
The same sample construction gives $\mathcal T(\beta_+)$
to first order uniformly over policies. Since $B\ge\beta_-$,
the two expressions differ by a factor at most
$\beta_+/\beta_-$. The lower expression dominates a positive
multiple of $T$ by evaluation at $s_c$, justifying division.
The pure calibration formula follows there as well and uses
the bounds on $\max S$ in Theorem~\ref{local52}.
\end{proof}

\paragraph{Scope and checks.}
The scripts \texttt{check55.py} and \texttt{audit55.py}
verify the margins, inverse bounds and noise factors.
The radius $.14$ is a certified choice with no maximality
claim. The relative guarantee concerns the limit of vanishing
noise. Separate per-call input biases and phase drift are
outside the exact recovery statement.

\section{A shared bias with call-specific errors}\label{mixed56}
Use the noiseless shared-phase setting of Section~\ref{sharp54}
with fixed $0<\nu\le .00020$. The actual calibration inputs are
\[
 a_i+w+e_i,\qquad |w|\le c,\quad |e_i|\le r,\quad
 t_0=c+r\le .14,\qquad a_i\in I_{t_0}.
\]
Only $w$ is shared. Let $M_m(c,r)$ be minimax absolute sample
error with $m$ deterministic sequential calibrations completed
before the sample and reference are seen. The phase interval
$H$ and constants $b,\kappa,D,S,C,C_*$ are as in
Section~\ref{sharp54}. Here $b$ denotes the stationary point.
The limits below are for $r\downarrow0$ through positive values
and allow $c$ to vary.

\begin{theorem}[Two and three calls with mixed errors]\label{rate56}
Uniformly in the allowed common bias radius,
\[
 M_2(c,r)=\Theta\big(r(c+r)\big),\qquad
 M_3(c,r)=\Theta(r^2).
\]
For fixed $c>0$ with $c<.14$, or more generally $c/r\to\infty$,
\[
 \lim_{r\downarrow0} M_3(c,r)/r^2=4C_* .
\]
For $r=0$ two calls give zero error. For positive $r$, every
finite calibration policy, even after the sample, has error at
least $(C_*-o(1))r^2$. With $N\ge1$ additional calls after two
preliminary calibrations,
\[
 \limsup_{r\downarrow0} M_{2+N}(c,r)/r^2
 \le (1+1/N)^2 C_* .
\]
Thus the infimum over unrestricted finite budgets has leading
coefficient $C_*$.
\end{theorem}

\begin{proof}
The universal lower bound follows from Theorem~\ref{floor54}
by taking $w=0$ and allowing the larger command set $I_r$.
The case $r=0$ follows from Theorem~\ref{global55}.

\paragraph{A two-call upper bound.}
Write $M=3.89\cdot10^{-11}$, $L=3.5\cdot10^{-26}/(2.75\cdot10^{-11})$.
By Section~\ref{sharp54}, $|g_s|\le M$, $|b'|\le L$, and
$LM/\beta_-<1.7\cdot10^{-26}$. From the same velocity
calculation as for the lower slope bound $q$ in
Theorem~\ref{global55},
\[
 q|x-b(h)|\le |g_s(x,h)|\le K|x-b(h)|,\qquad
 K=.22(1.00001)(2.58)(.32)^2/k .
\]
For $t_0\le .0005$ first command $.14$. Project the reply
onto $g(.14,H)$ and invert to get $\widehat h$, so
$|\widehat h-h|\le Mt_0/\beta_-$. Then command $b(\widehat h)$.
For two feasible explanations, let $\Delta$ denote differences.
The first input always lies to the left with slope magnitude
at least $p=q(\min_H b-.28)>1.66\cdot10^{-12}$. Hence
\[
 |\Delta w|\le2r+\beta_+|\Delta h|/p .
\]
At the second command every possible input lies within $3t_0$
of the stationary point at either feasible phase. Comparing
first at a common phase and then changing phase gives
\[
 \beta_-|\Delta h|\le 3Kt_0(|\Delta w|+2r).
\]
Since $3K\beta_+/(\beta_-p)<454$, substitution gives
$|\Delta h|=O(rt_0)$. The common-shift separation of
Theorem~\ref{drift52} transfers phase differences to sample
differences with a uniform finite multiplier.

\paragraph{A short interval of possible stationary commands.}
Use $.14,.61$ as the initial commands. For a pair of feasible
explanations the integrated equations of
Theorem~\ref{global55} now have $\Delta w+\Delta e_i$ in
place of $\Delta w$, with zero reply differences.
The two signed input differences have opposite signs if
$\Delta h\ne0$, and each has magnitude at least
$\beta_-|\Delta h|/M$. Since $|\Delta e_i|\le2r$, this gives
\[
 |\Delta w|+\beta_-|\Delta h|/M\le2r .
\]
For equal phases both input differences vanish, giving the
same conclusion. This proves the remaining two-call upper
bound when $t_0>.0005$ and, more importantly, shows that
the feasible targets $b(h)-w$ have diameter at most $2r$.
All targets are admissible commands because $b(H)$ lies
strictly between $.28$ and $.47$ and $c+t_0\le .28$.

\paragraph{Covering the target interval.}
Divide the hull of feasible targets into $N$ equal pieces
and use their midpoints. Orient $g$ by a common sign so its
stationary value $G(h)=g(b(h),h)$ is a minimum.
For any pair of surviving explanations label the one with
smaller $G$ first. Some command is within $r/N$ of its target.
At that call the common reply is at least $G(h_2)$ and at most
\[
 G(h_1)+\tfrac12\kappa(h_1)(1+1/N)^2 r^2+o(r^2).
\]
Uniformity follows from smoothness on the compact rectangle.
Since $|G'|=U\ge\beta_-$, along any subsequence with limiting
phase $h$ the phase gap is at most
$(D(h)(1+1/N)^2+o(1))r^2$. The equal-first-reading argument
of Theorem~\ref{floor54} bounds the sample half-gap by
$(C(h)(1+1/N)^2+o(1))r^2$. This proves the upper claims,
including the unrestricted infimum by letting $N$ grow
after taking the upper limit.

\paragraph{Forcing two preliminary commands away from the minimum.}
Fix an interior $h_0\in H$ and any sequence of policies with
$c/r\to\infty$. Write $a_1$ for the first command and give
reply $g(a_1,h_0)$. For
$|w|\le d_0=\min(c/2,\sqrt r)$ there is a smooth solution
\[
 g(a_1+w,h(w))=g(a_1,h_0),\qquad |h'(w)|\le M/\beta_- .
\]
Indeed the phase is strictly monotone and $d_0\to0$ keeps
the inverse inside $H$. The second command $a_2$ is fixed
by that reply. The target $b(h(w))-w$ decreases with speed
greater than $.99$. The preimages of the two neighborhoods
of radius $d_0/5$ around $a_1,a_2$ together have length
at most $4d_0/(5\cdot .99)<2d_0$. Choose $w_0$ outside
them and put $h_*=h(w_0)$. Give second reply $g(a_2+w_0,h_*)$.
Both nominal inputs are at distance at least $d_0/5$ from
$b(h_*)$, and $d_0/r\to\infty$.

For the two-call lower bound one needs distance proportional
to $c$, even for fixed positive $c$. In this paragraph only,
replace $\sqrt r$ in $d_0$ by a sufficiently small fixed
positive constant so that $h(w)$ stays in a compact interior
interval about $h_0$. Then $d_0$ is bounded below by a fixed
positive multiple of $c$. With bias $w_0$ held fixed, both
calibration replies remain attainable for all phases within
$\gamma d_0 r$ of $h_*$, for a uniform $\gamma>0$.
Indeed at the original phase the input intervals of radius
$r$ have slope magnitude at least $qd_0/10$ throughout for
small $r/d_0$, and phase motion costs at most
$\beta_+\gamma d_0r$. Take $\gamma=q/(20\beta_+)$.
The matched sample pair construction of
Theorem~\ref{floor54}, centered at $h_*$, now gives a
sample half-gap at least a fixed positive multiple of $cr$,
using the positive minimum of $S$ and interior reference slack.
For bounded $c/r$ the universal lower bound suffices.
If a uniform lower bound failed along a sequence, a subsequence
would have bounded $c/r$ or $c/r\to\infty$, contradicting
one of these arguments.

\paragraph{Sharp lower bound at three calls.}
Restore $d_0=\min(c/2,\sqrt r)$, so $h_*\to h_0$. Fix
$0<\alpha<1$. After the first two replies the third command
is fixed. Choose a common bias for both explanations from
$w_0\pm\alpha r$ so that the third nominal input is at least
$\alpha r$ from $b(h_*)$. Both choices are admissible.
The first two replies remain attainable under any bounded
$O(r^2)$ phase perturbations: cancel the bias change using
part of each input allowance. The remaining $(1-\alpha)r$
gives reply motion at least $qd_0(1-\alpha)r/10$ on
each side, which dominates $r^2$.

Choose equal-first-reading samples of half-gap $xr^2$ and
symmetric phases around $h_*$ making their second readings
equal. Their phase gap is $(2x/S(h_0)+o(1))r^2$. The bias
is identical in the two explanations. The third bands
therefore overlap whenever $x<C(h_0)(1+\alpha)^2$:
in the bounded scaled-offset case the width factor $W$ of
Theorem~\ref{floor54} is at least $(1+\alpha)^2$ in the
limit, and in the unbounded case the scaled width diverges.
The reference displacement can be shared as before. Let
$\alpha\uparrow1$ and approximate the maximizing phase by
interior phases. This gives $4C_*$, matching the upper bound.
\end{proof}

\paragraph{Scope and replay.}
The scripts \texttt{check56.py} and \texttt{audit56.py}
verify the slope and margin inequalities and the absorption
factor. At $\nu=.00020$ the three-call coefficient in the
dominant common-bias regime lies between $3.564\cdot10^{19}$
and $1.1824\cdot10^{20}$. The main paper, Theorem 1, proves equality in the upper
coefficient for all fixed budgets above three when $c/r\to\infty$.
The intermediate regime remains open.

\section{Scope and replay}
Use the separate reproducibility package. Start in the
\texttt{certificates/} directory unless otherwise specified.
The code and data are not embedded in this TeX deposit.

For the application in the paper, the script \texttt{replay56.sh}
runs the local and global interval checks and the final
calibration calculations. The archive guide lists the earlier
input tables and the more expensive regeneration steps.
Script numbers refer to computational stages, not theorem numbers.

The results concern a one-parameter slice. Exact positions,
exact velocities and noisy normalized displacements are
distinct observation models. Theorem~\ref{native} uses a known
family and deterministic errors. Theorem~\ref{sparse17}
reconstructs the transform from an infinite record and makes
no assertion about optimal sampling density. The more general
probability model and finite site comparisons are treated
separately in the companion design draft.

The analytic endpoint and radius arguments are independent of
the old numerical certificates. Run \texttt{python check20.py}, \texttt{python check21.py}, \texttt{python check22.py} and \texttt{python check23.py}
in the \texttt{certificates/} directory for ancillary exact checks.
Run \texttt{python check24.py} there with assertions enabled
for the midpoint certificate using the reference chart.
Run \texttt{python check25.py} for the design constants and identities.
Run \texttt{python check26.py} for the block comparisons.
Run \texttt{python check27.py} for the registration tests.
Run \texttt{python check28.py} for the signed interpolation
bounds and the finite cancellation test.
Run \texttt{python check29.py} for the second connection identities
and the two-site algebra.
Run \texttt{python check30.py} for the arbitrary-order examples
and recovery tests.
Run \texttt{python check31.py} for the exchanged knots,
noise examples and compact-design matrices.
Run \texttt{python check32.py} for the endpoint and sampling
algebra. Run \texttt{python check33.py} for the moving design,
two-site examples and simulated collisions.
Run \texttt{python check34.py --full} to regenerate the twelve
seam tables and the positivity certificate. Omitting the flag
uses the stored panel enclosures. The earlier reference
curvature inputs are checked by the reference replay below.
Run \texttt{python check35.py --full} for the additional
panels, Fourier boxes and separation certificate. Without
the flag the panel tables are reused.
For a combined replay of the earlier calculations use \texttt{bash replay19.sh} in a
freshly extracted archive. It runs the panel programs once per
parameter, then reuses those results in the coefficient,
crossing and design checks. The file \texttt{audit19.csv}
lists the comparisons with saved data and the new position test.
The following describes the reference calculation in isolation.

In \texttt{run}, execute \texttt{python independent.py} and then
\texttt{python sensitivity.py}, with assertions enabled. The first
writes the nine panel summaries and the 24 position intervals.
The second reads those intervals and checks both comparison profiles
and probability brackets. This is a separate implementation of the
same analytic comparison. It shares the underlying model and fitted
chart coefficients. It is neither external review nor a formal
verification of the programs. The numerical sensitivity enclosure
is specific to the reference. Next run \texttt{python block.py}
in the same directory to obtain \texttt{blocks.csv} and
\texttt{doubling.csv}. For a separate check of the two original
verification programs, \texttt{python audit.py} compares all
three baseline CSV files in isolation and tests three deliberately
modified inputs. These controls test selected failure modes only. No numerical lower bound on the
neighborhood of validity of the minimax expansion is claimed.

\end{document}